\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1in,footskip=25pt,includefoot]{geometry}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,tabularx,enumitem}
\usepackage{tikz}
\usepackage{microtype}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,bookmarksopen=false,
            pdfdisplaydoctitle=true,pdfpagemode=UseNone]{hyperref}
\hypersetup{pdftitle={Computing the 2-Closure of a Permutation Group in Polynomial Time},
            pdfauthor={},pdfsubject={Computational group theory and permutation groups}}
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt,leftmargin=1.8em}
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.15em}
\allowdisplaybreaks[2]
\makeatletter
\newcommand{\lead}[1]{\par\smallskip\noindent\textit{#1\@addpunct{.}}\enspace\ignorespaces}
\makeatother
\newcounter{algorithm}
\newenvironment{algorithmoutline}[2]{%
  \par\medskip\noindent\begin{minipage}{\linewidth}
  \hrule height .65pt\smallskip
  \refstepcounter{algorithm}\label{#1}%
  \noindent\textbf{Algorithm \thealgorithm.\enspace #2}\par\smallskip
  \setlist[enumerate,1]{label=\arabic*.,leftmargin=1.7em,
    topsep=3pt,itemsep=2pt,parsep=0pt}%
  \setlength{\parindent}{0pt}\ignorespaces
}{%
  \par\smallskip\hrule height .65pt\end{minipage}\par\medskip
  \ignorespacesafterend}
\newcommand{\algref}[1]{Algorithm~\ref{#1}}
\makeatletter
\long\def\@makecaption#1#2{%
  \vskip\abovecaptionskip
  \noindent\textbf{#1.}\enspace #2\par
  \vskip\belowcaptionskip}
\makeatother
\newcommand{\beginproofs}{\clearpage\appendix}
\newcommand{\secref}[1]{Section~\ref{#1}}

\newcommand{\lemref}[1]{Lemma~\ref{#1}}
\newcommand{\thmref}[1]{Theorem~\ref{#1}}
\newcommand{\propref}[1]{Proposition~\ref{#1}}
\newcommand{\corref}[1]{Corollary~\ref{#1}}
\newcommand{\defref}[1]{Definition~\ref{#1}}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Alt}{Alt}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Out}{Out}
\DeclareMathOperator{\Inn}{Inn}
\DeclareMathOperator{\Iso}{Iso}

\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\AGL}{AGL}

\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Soc}{Soc}

\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\im}{im}

\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\lcm}{lcm}
\newcommand{\FF}{\mathbb F}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\angles}[1]{\langle #1\rangle}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}

\newcommand{\into}{\hookrightarrow}
\newcommand{\onto}{\twoheadrightarrow}

\newcommand{\poly}{\operatorname{poly}}

\newcommand{\calD}{\mathcal D}
\newcommand{\calP}{\mathcal P}

\newcommand{\calA}{\mathcal A}
\newcommand{\calF}{\mathcal F}
\newcommand{\calB}{\mathcal B}

\newcommand{\calC}{\mathcal C}

\newcommand{\calE}{\mathcal E}

\newcommand{\calJ}{\mathcal J}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\Hol}{Hol}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\PSU}{PSU}
\DeclareMathOperator{\POm}{P\Omega}
\DeclareMathOperator{\GammaL}{\Gamma L}
\DeclareMathOperator{\PGammaL}{P\Gamma L}
\DeclareMathOperator{\Rad}{Rad}
\DeclareMathOperator{\Mult}{Mult}
\DeclareMathOperator{\Int}{Int}
\newcommand{\Isom}{\operatorname{Isom}}
\newcommand{\normal}{\trianglelefteq}
\newcommand{\wreath}{\mathbin{\mathrm{wr}}}
\newcommand{\fix}{\mathrm{fix}}
\newcommand{\tabref}[1]{Table~\ref{#1}}
\DeclareMathOperator{\Ind}{Ind}

\hypersetup{pdfauthor={Minyu Chen and Guoqiang Li}}
\title{Computing the 2-Closure of a Permutation Group in Polynomial Time}
\author{Minyu Chen \and Guoqiang Li}
\date{}
\begin{document}
\begin{center}
  {\LARGE Computing the 2-Closure of a Permutation Group\\[3pt]
          in Polynomial Time\par}
  \medskip
  \begin{minipage}[t]{.49\linewidth}
    \centering
    {\large\href{https://orcid.org/0009-0006-3406-7520}{Minyu Chen}\par}
    \smallskip
    School of Artificial Intelligence\\
    Shenzhen Technology University\\
    \href{mailto:minkow@sjtu.edu.cn}{\ttfamily minkow@sjtu.edu.cn}
  \end{minipage}\hfill
  \begin{minipage}[t]{.49\linewidth}
    \centering
    {\large\href{https://orcid.org/0000-0001-9005-7112}{Guoqiang Li}\par}
    \smallskip
    School of Computer Science\\
    Shanghai Jiao Tong University\\
    \href{mailto:li.g@sjtu.edu.cn}{\ttfamily li.g@sjtu.edu.cn}
  \end{minipage}
\end{center}
\begin{abstract}
\normalsize
Given generators of a permutation group $A$ on a finite set,
we compute generators of its $2$-closure in deterministic
polynomial time. The $2$-closure is the largest group having
the same orbits as $A$ on ordered pairs. The problem was
open even for solvable groups. The same method gives a polynomial-time
algorithm for $k$-closure for every fixed $k\ge2$.

The $2$-closure of a solvable group can have alternating
composition factors of arbitrarily large degree. We recover
the closure by intersecting it with groups whose nonabelian
composition factors have polynomially bounded order. We prove
that the intersection of two permutation groups can be computed
in time polynomial in the input length and in such a bound
for just one of the groups.

On each orbit we fix a chain of block systems of $A$. At
the first level where a new large simple factor occurs,
projection kernels of a known subgroup determine which copies
of the factor act diagonally. Extending the action of a
single stabilizer gives the possible identifications of all
these copies. At subsequent levels the number of choices is
bounded by a fixed power of the local block index. The product
of these bounds is polynomial in the orbit size.
\end{abstract}

\section{Introduction}\label{main:problem}

Let $A$ be a permutation group on a finite set $Y$. The
\emph{$2$-closure} of $A$, in the sense of Wielandt
\cite{Wielandt}, is
\begin{equation}\label{eq:definition}
 A^{(2)}=\{g\in\Sym(Y):(gx,gy)\in A(x,y)
                                 \text{ for all }x,y\in Y\},
\end{equation}
where $A(x,y)$ denotes the orbit of the ordered pair $(x,y)$.
Thus $A^{(2)}$ is the automorphism group of the family of all
$A$-invariant binary relations on $Y$, with each relation
preserved individually. Given generators of $A$, one can test
membership in $A^{(2)}$ in polynomial time by computing the
orbits on $Y^2$. The problem is to find generators of $A^{(2)}$.

Evdokimov and Ponomarenko \cite{EPodd} solved this problem in
polynomial time for groups of odd order. Subsequent polynomial-time
algorithms include those of Vasil'ev and Churikov \cite{VC} for
$3/2$-transitive groups, Ponomarenko and Vasil'ev \cite{PVsuper}
for supersolvable groups, and Skresanov \cite{Skr} for groups
of rank three. As Ponomarenko and Vasil'ev \cite[p.~3]{PV26}
observe, the problem remained open even for solvable groups.
We prove the following theorem.

\begin{theorem}\label{thm:main}
There is a deterministic algorithm that, given generators of
$A\le\Sym(Y)$, computes generators of $A^{(2)}$ in time
polynomial in $|Y|$ and the bit length of the generators.
\end{theorem}

The degree of the polynomial is independent of the number of
orbits and the composition factors of $A$. We count bit operations,
with points indexed explicitly and permutations given by their
lists of images. Logarithms are to base two.

\subsection{Scope of the result}\label{sec:scope}

Color the arcs of the complete directed graph on $Y$, including
the loops, by their $A$-orbits. Computing the automorphism group
of this colored graph gives a quasipolynomial-time algorithm by
Babai's theorem \cite{Babai}. Indeed, one may represent an arc by a
vertex of its color joined to its ends through vertices of two
distinct colors specifying their order. A further color singles
out the original points. Individualizing points then gives
transversals for a stabilizer chain.

What does the group $A$ give us beyond this colored graph?
It acts transitively on each color class. Every equivalence
relation invariant under $A$ is a union of such classes and is
therefore invariant under each $H$ with $A\le H\le A^{(2)}$.
We may therefore fix a maximal chain of systems of blocks on
each orbit of $A$ \emph{before} computing any further generators.
There is a local consequence of the same observation. Let $v$ be
a block and let $u,w$ be two of its children in the chain. Given
$h\in H_v$, choose $x\in u$, $y\in w$ and $a\in A$ with
$(ax,ay)=(hx,hy)$. Then $a$ fixes $v$ setwise and agrees with
$h$ on $(u,w)$. Thus $A_v$ and $H_v$ induce the same orbits
on ordered pairs of children.

For an arbitrary graph, even a known subgroup of its
automorphism group may have two orbits of edges interchanged
by an automorphism. Its block systems could then exclude
some of the automorphisms we seek. Our result makes no claim
that general graph isomorphism is in $\mathrm P$.

\subsection{Closure and intersection}\label{sec:history}

A standard approach to closure is to construct an overgroup
of the answer in which the orbit colors can be stabilized
efficiently. For example, if every nonabelian composition factor
of the overgroup embeds in $\Sym(r)$ for a fixed $r$
(the class $\Gamma_r$), the methods of Babai and Luks \cite[Section~3.3]{BL83} and Luks
\cite[Corollary~6.4]{Luks93} give a polynomial bound.
For relative closure see \cite[p.~2]{PV26}.

Replacing ordered pairs in \eqref{eq:definition} by ordered
$k$-tuples, with repetitions allowed, defines the $k$-closure
$A^{(k)}$. For longer tuples the restrictions on composition
factors have proved particularly useful. Ponomarenko and Vasil'ev \cite{PVembed} compute the
$k$-closure of a solvable group in polynomial time for fixed
$k\ge3$. For fixed $k\ge4$ they obtain a bound polynomial in
$|Y|^r$ for groups with no section isomorphic to $\Alt(r)$
\cite[Theorem~1.1]{PV26}. For pairs, even the solvable group
$\AGL_1(p)$ of affine transformations of a prime field is doubly
transitive, so its closure is $\Sym(p)$. For $p\ge5$ the order
of the resulting nonabelian composition factor is $p!/2$.

We use a bound on composition factors only for the groups in
which we query the unknown closure. Write $\calC_B$ for the
class of finite groups all of whose nonabelian composition
factors have order at most $B$.

\begin{theorem}[One-sided intersection]\label{thm:intersectionmain}
Given $J,E\le\Sym(\Omega)$ by generators, $g\in\Sym(\Omega)$
and an integer $B\ge1$ with $J\in\calC_B$, one can compute
$J\cap gE$ deterministically in time polynomial in $|\Omega|$,
$B$ and the input length. For a nonempty intersection the output
consists of a representative and generators of $J\cap E$.
\end{theorem}

The dependence on the \emph{value} of $B$ allows us to take
$B$ polynomial in the degree. A bound of the form
$|\Omega|^{f(B)}$ with $f$ unbounded would not suffice.

The recovery theorem (\thmref{thm:recovery}) lets us use
such intersections to impose constraints on any bounded number
of point orbits at a time. Two suffice for \thmref{thm:main}.
Using $k$ orbits gives a polynomial bound for $k$-closure for
every fixed $k\ge2$ (Corollaries~\ref{cor:localconstraints}
and~\ref{cor:higher}).

\section{Outline of the proof}\label{sec:overview}

\subsection{The action on two orbits}\label{sec:twoorbits}

Let $O_1,\ldots,O_t$ be the point orbits of $A$ and denote by
$A^{O_i}$ its image on $O_i$. Applying \eqref{eq:definition}
first to $(x,x)$ and then to pairs in a common orbit gives
\begin{equation}\label{eq:initialproduct}
       A\le A^{(2)}\le D_0=\prod_{i=1}^t(A^{O_i})^{(2)} .
\end{equation}
Even if $A^{(2)}$ projects onto each factor, its index can be large.
For a prime $p$ let $A$ consist of all permutations applying the
same affine map $x\mapsto ax+b$, $a\ne0$, to each of $t$ copies
of $\FF_p$. By double transitivity the orbit of
a pair in two specified copies depends only on whether its entries
agree. Thus $D_0=\Sym(p)^t$, and $(\sigma_1,\ldots,\sigma_t)\in D_0$ preserves the
orbits on $O_i\times O_j$ precisely when $\sigma_i=\sigma_j$.
Each connected component of the graph of imposed pairs contributes
one independent copy of $\Sym(p)$, so $A^{(2)}=\diag\Sym(p)$ has index $(p!)^{t-1}$.

Let $D$ be the subgroup of $D_0$ preserving the pair orbits
considered so far, and let $\pi_{ij}$ denote restriction to
$O_i\cup O_j$. The diagram shows two successive constraints
on three copies of $\FF_5$, with $\sigma,\tau,\rho$ ranging
independently over $S=\Sym(5)$.
\[
\begin{tikzpicture}[x=1pt,y=1pt,
    orbit/.style={circle,draw,line width=.6pt,minimum size=17pt,inner sep=0pt},
    every node/.style={inner sep=1pt}]
  \foreach \x/\step/\u/\v in {0/0/\tau/\rho, 158/1/\sigma/\rho, 316/2/\sigma/\sigma}{
    \begin{scope}[xshift=\x pt]
      \foreach \i/\pos in {1/-35,2/0,3/35}
         \node[orbit] (o\step\i) at (\pos,0) {$\i$};
      \ifnum\step>0 \draw[line width=.85pt] (o\step1)--(o\step2); \fi
      \ifnum\step>1 \draw[line width=.85pt] (o\step2)--(o\step3); \fi
      \node at (-35,-19) {$\sigma$};
      \node at (0,-19) {$\u$};
      \node at (35,-19) {$\v$};
    \end{scope}
  }
  \foreach \x/\i/\j in {79/1/2,237/2/3}{
     \draw[->,>=stealth,line width=.6pt] (\x-23,0)--(\x+23,0);
     \node at (\x,10) {\small $O_{\i}\times O_{\j}$};
  }
  \node at (0,-42) {$|D|=120^3$};
  \node at (158,-42) {$|D|=120^2$};
  \node at (316,-42) {$|D|=120$};
  \node at (0,-60) {$\pi_{13}D=S\times S$};
  \node at (158,-60) {$\pi_{13}D=S\times S$};
  \node at (316,-60) {$\pi_{13}D=\operatorname{diag} S$};
\end{tikzpicture}%

\]
Each individual image remains $S$, yet the action on copies
$1$ and $3$ is already diagonal before we impose their constraint.

In general we must impose the next constraint in $\pi_{ij}D$.
We have no bound on its composition factors, but we know
a subgroup $\pi_{ij}A$ of the required group with the correct
pair orbits within $O_i$ and within $O_j$. This leads to the
following problem.

\subsection{Recovery from intersections}\label{sec:recoveryproblem}

Let $H_{\rm in}$ be given by generators on $d$ points, with
point orbits $O$. Suppose that the group $P$ to be computed satisfies
\begin{equation}\label{eq:recoverypromise}
     H_{\rm in}\le P\le \prod_O(H_{\rm in}^O)^{(2)},
                      \qquad M=\prod_O |O|.
\end{equation}
No further condition is imposed on pairs from different orbits.
By \emph{intersection access} to $P$
at cutoff $B$ we mean an oracle which, given generators of a
group $J\in\calC_B$ preserving each $O$, returns generators
of $J\cap P$. All queries are in the given action. We use
generating sets of size at most $\log(d!)$ in the answers.

\begin{theorem}[Recovery]\label{thm:recovery}
There is an absolute constant $\alpha$ such that, under
\eqref{eq:recoverypromise}, intersection access at
$B=\max(2,d)^\alpha$ suffices to compute generators of $P$.
The algorithm is deterministic and takes time polynomial in
$M$, $d$ and the input length, counting each oracle call as
one step. Each query has length polynomial in $d$.
\end{theorem}

For fixed $p$ the product $M=p^t$ grows exponentially with the
degree. On two orbits, however, $M=|O_i||O_j|\le (|O_i|+|O_j|)^2/4$.
We answer a query by computing $J\cap\pi_{ij}D$ by
\thmref{thm:intersectionmain} and stabilizing the cross colors
in this group. Retaining generators of $D$ avoids any recursive
call to recovery. On one orbit we simply stabilize the pair
coloring in $J$, and $M$ is the degree.

\subsection{Large composition factors}\label{sec:testidea}

One query would suffice if we knew an overgroup of $P$ in
$\calC_B$ preserving each orbit. In the affine example with
two copies, however, every overgroup contains a copy of $\Alt(p)$.
Since $p!/2>(2p)^\alpha$ for sufficiently large $p$, no such
query is available, even though double transitivity determines
the closure on each orbit.

The same difficulty arises inside a transitive group.
On $r$ blocks of size $m$, the kernel of the action on blocks
may induce $\Alt(m)$ on each block but be a single diagonal copy
of $\Alt(m)$. Lifting a prescribed block permutation separately
on each block would lose this information.

For a finite group $G$ let $\mathcal T(G)$ be the multiset
of its nonabelian composition factors and put
\begin{equation}\label{eq:bmain}
       b_B(G)=\prod_{\substack{T\in\mathcal T(G)\\|T|>B}} |T|.
\end{equation}
Thus $G\in\calC_B$ precisely when $b_B(G)=1$. For intersection
we prove that, with $k_*=17\,836$ and $E^+=E^{(k_*)}$,
\[
              E\le X\le E^+\quad\Longrightarrow\quad
                         b_B(X)=b_B(E).
\]
One can impose the orbits of $E$ on $k_*$-tuples in $J$
without first computing $E^+$. The equality allows the
remaining intersection to be computed along a chief series,
omitting every factor above the cutoff.

For recovery we start with $H=H_{\rm in}$ and seek an element
of $P\setminus H$. Given $X\ge H$ preserving each $O$ with
$b_B(X)=b_B(H)$, we can find $J\le X$ in $\calC_B$ with $X=JH$.
Since $H\le P$, it follows that $X\cap P=(J\cap P)H$.
Thus one query suffices to compute $X\cap P$, however large
$b_B(H)$ is. But every such $X$ might meet $P$ only in $H$.
We must then find the factors missing from $H$.
\hyperref[argument:start]{Figure~\ref*{fig:argument}} shows
where this step enters the proof.

\subsection{The first new diagonal}\label{sec:differenceidea}

Fix the block systems of \secref{sec:scope}. The children
of a block may be represented by words on $m$ letters in
such a way that the block stabilizer permutes the positions
and acts by a permutation of the letters at each position.
The set of positions in which two words differ can be an
arbitrary subset. Since $H$ and $P$ agree on pair orbits
within the given point orbit, both preserve the Hamming
graph and their position groups have the same orbits on
subsets. Pairs differing at just one position give the
analogous agreement on ordered pairs of letters.

\begin{figure}[!htb]
\centering
\pdfbookmark[3]{Figure 1. Main implications}{argument-figure}%
\phantomsection\label{argument:start}%
\begin{tikzpicture}[
  x=1pt,y=.905pt,>=latex,
  every node/.style={align=center,inner sep=2pt,outer sep=1.5pt},
  implication/.style={->,line width=.55pt}]
\node (tables) at (96,0)
  {\hyperref[thm:givenint]{Affine transporters} and
   \hyperref[thm:smallint]{coset intersection}\\
   Appendices~\ref{app:affine} and~\ref{app:intersection}};
\node (tuple) at (-114,0)
  {\hyperref[sec:inclusion]{Agreement on tuples}\\\thmref{thm:tuples}};
\node (query) at (96,-54)
  {\hyperref[sec:comparisons]{One-sided intersection}\\
   \thmref{thm:intersectionmain}};
\node (point) at (-114,-54)
  {\hyperref[thm:factorization]{Point stabilizers}\\\corref{cor:commonorbit}};
\node (series) at (0,-108)
  {\hyperref[sec:ordinarymain]{Lifting with known inner actions}\\
   \thmref{thm:layered}};
\node (tree) at (-114,-159)
  {\hyperref[sec:blockmain]{Actions on blocks}\\\lemref{lem:tree}};
\node (list) at (108,-159)
  {\hyperref[thm:locallists]{Local overgroups}\\
   \propref{prop:localmain}};
\node (difference) at (0,-210)
  {\hyperref[sec:firstmain]{Diagonal subgroups}\\
   \thmref{thm:diagonal}};
\node (descent) at (0,-264)
  {\hyperref[sec:descentmain]{Lifting a prescribed action}\\
   Theorems~\ref{thm:ordinarylower} and~\ref{thm:missinglower}};
\node (recover) at (-114,-318)
  {\hyperref[sec:finish]{Recovery}\\\thmref{thm:recovery}};
\node (main) at (96,-318)
  {\hyperref[sec:closure]{$2$-closure}\\\thmref{thm:main}};
\draw[implication] (tables.south) -- (query.north);
\draw[implication] (tuple.south east) -- (query.north west);
\draw[implication] (query.south) -- (series.north east);
\draw[implication] (point.south) -- (series.north west);
\draw[implication] (series.south) -- (difference.north);
\draw[implication] (tree.south east) -- (difference.north west);
\draw[implication] (list.south west) -- (difference.north east);
\draw[implication] (difference.south) -- (descent.north);
\draw[implication] (descent.south west) -- (recover.north);
\draw[implication] (recover.east) -- (main.west);
\draw[implication] (query.east) -- (202,-54) |- (main.east);
\end{tikzpicture}
\caption{The two uses of one-sided intersection. It allows us
to lift local actions in the recovery algorithm and to impose
the conditions on a pair of orbits in the proof of
\thmref{thm:main}.}
\label{fig:argument}
\end{figure}

Suppose $H<P$ but no enlargement of $H$ in $P$ preserves
$b_B$ at every local action. Order these actions from the
leaves towards the root. At each level compare the kernels
of $H$ and $P$ on the actions above it. At the first
difference we show that a new large simple group $T$ must
occur locally. By the classification it is alternating on
the letters or arises as a classical group in an affine
point stabilizer. In either case we obtain a product of full
diagonal subgroups of $T^I$, where $I$ indexes the positions
at this level. We know neither these subgroups nor their
supports.

For each possible $T$ we compute from $H$ a subgroup $U_0$
of $T^I$. For the right choice it lies in the unknown product
and induces a nontrivial proper subgroup $F$ of $T$ on each
diagonal. The key point is that these actions are independent
on distinct supports. Consequently, for the coordinate
projections $\pi_i$,
\[
      i,j\text{ belong to the same support}
      \quad\Longleftrightarrow\quad
      \ker(\pi_i|_{U_0})=\ker(\pi_j|_{U_0}).
\]
For example, $\{(f,f): f\in F\}$ lies in both the diagonal
of $T\times T$ and the full product. Only in the first case
does it act independently on distinct supports. To prove
independence we show that each single diagonal with a prescribed
root value in $F$ admits a lift whose adjunction preserves
$b_B$ locally. Such a lift must already lie in $H$ by the
choice of the first difference (\secref{sec:readmain}).

Even after finding the supports we have only the restrictions
to $F$ of the isomorphisms between the copies of $T$. They
need not extend uniquely. If each restriction admitted just
two extensions, choosing them separately on one support
$\Delta$ could already cost $2^{|\Delta|-1}$. We instead
extend the action of the setwise stabilizer $H_\Delta$ on one
diagonal. Its action on $T$ is prescribed on a point stabilizer
of index $|\Delta|$. By counting relative $1$-cocycles we
bound the number of extensions of this one homomorphism by
a polynomial in $m|\Delta|$. Transitivity then determines
the actions on the other supports.

\subsection{The cost of lifting}\label{sec:liftidea}

The preceding bound would be too large if used at every
level. Even on a complete binary tree of height $\log d$,
allowing $d$ choices at each level would cost $d^{\log d}$. Below the first
difference we exploit the action already prescribed above.
If a further simple group is missing, it must occur as a
section of a particular stabilizer in the prescribed group.
The known subgroups $F$ distinguish the one possible source
among the factors on which that stabilizer projects fully.
The indices of the remaining projections bound the number
of other sources.

Consequently each subsequent level admits at most $m^C$
possibilities for an absolute $C$, with $m$ the number of
letters at the current level. If the local block index
at depth $j$ is $m_j^{r_j}$, the total number of these choices
is at most
\[
       \prod_O\prod_{j\text{ in }O}m_j^C
         \le\prod_O\biggl(\prod_{j\text{ in }O}m_j^{r_j}\biggr)^C=M^C .
\]
Thus the polynomial in the number of positions is paid only
once, at the first difference. Finally we use the equality
of the products $b_B$ on the two kernels to test for a lift
by one restricted intersection.

\section{One-sided intersection}\label{sec:comparisons}

Let $J,E\le\Sym(\Omega)$ and $J\in\calC_B$. If
$\angles{J,E}$ also belongs to $\calC_B$, we can work
inside that group. In general we shall first replace $E$
by an overgroup whose defining relations can be imposed
in $J$. The important point is that the cost of returning
from the overgroup to $E$ can be bounded in terms of $B$
even when $E$ has large composition factors.

We use left actions. The \emph{transporter} from $x$ to $y$
in $J$ is $\{g\in J:gx=y\}$. If nonempty it is a coset
$gJ_x$, represented by $g$ and generators of $J_x$. We use
the same convention for sections $\Gamma/Z$ of permutation
groups, representing their subgroups by the full preimages
in $\Gamma$ (\secref{sec:permutation}). Relative to the
cutoff $B$, we call a group in $\calC_B$ \emph{small} and a
nonabelian simple group of order greater than $B$ \emph{large}.
A small group may have arbitrarily large order.

\subsection{Intersection in a common group}\label{sec:whyweights}

We use two conclusions of \thmref{thm:smallint}. For a given
$J\in\calC_B$ we can intersect cosets of subgroups of $J$
and compute the transporter between two colorings of a set
on which $J$ acts. The cost is polynomial in $B$, the degree
and the explicit input length. For the latter application
of \thmref{thm:smallint}(iii), a transporter between two
individual entries is empty if their colors differ and is
a point transporter otherwise.

Both conclusions rest on the affine transporter problem.
Here each generator $g$ of
an affine group acts by $v\mapsto L_gv+c_g$, where
$L_{gh}=L_gL_h$ and $c_{gh}=c_g+L_gc_h$. The characteristic
and the dimension over the prime field enter the time bound
by value. Thus the vector space may be too large to enumerate
even when the input consists of a single affine point.

The link between the two problems is the following
construction. Given $S<L\le J$, we seek an affine action
of $L$ with a point $v$ satisfying $S\le L_v<L$. In a chief series of $L$ let
$U<V$ be the step at which $SU<L=SV$.
The cosets of $SU$ in $L$ are identified with the cosets
of $(V\cap SU)/U$ in $V/U$. When $V/U$ is elementary
abelian, the latter subgroup is normalized by both $SU$
and $V$, hence trivial by minimal normality. The action
on the cosets is then affine. When $V/U$ is a product of
nonabelian simple groups, take the projections to the individual
factors. If these are all full, take the two-factor
projections. A proper subdirect subgroup has some nontrivial
diagonal relation, so the latter projections suffice to give
a nonconstant condition. Use indicator vectors for the
projected cosets. Each component table has size at most $B^2$.
The group acts linearly on the span of the encoded orbit,
which can be computed without listing the orbit. This
restriction to the span is essential for the relations of
$L$ to hold. See \secref{sec:weightedend}.

To see why this solves the intersection problem, consider
$H_0\cap aS$ with $H_0,S\le J$ and $a\in J$. Starting with
$L=J$, suppose $S\le L$ and $H_0\cap aL=xK$ is nonempty.
Since $x^{-1}a\in L$ and $K=H_0\cap L$, we have
\[
             H_0\cap aL_v=x\{k\in K:kv=x^{-1}av\}.
\]
Thus one affine transporter computation allows us to replace
$L$ by $L_v$. Each successful step at least halves the order
of $L$, while an empty transporter proves $H_0\cap aS$
empty.

To solve $gx=y$ in $J$, it suffices at each nontrivial
step to find a proper coset satisfying
\begin{equation}\label{eq:restrictionmain}
               \{g\in J:gx=y\}\subseteq sL,\qquad
                              J_x\le L<J ,
\end{equation}
or to prove that there is no solution. Unless the identity
and all generators send $x$ to $y$, such a restriction allows
us to continue with $L,x,s^{-1}y$. An equivariant necessary
condition violated by one of these elements suffices, since
the stabilizer of its source contains $J_x$. For an assignment
we may therefore restrict attention to one orbit of positions
on which a violation occurs.

A direct use of coset intersection in this affine algorithm
would be circular. We first establish it for a normal series
whose individual factors and conjugation images have bounded
orders. Alignment modulo one term is refined by an orbit
search on the next factor. The same series permits affine
comparisons, including actions on tensor products
(\thmref{thm:fixedpoint}). We then prove a conditional reduction
from position and affine comparisons to intersection in the
\emph{given} group (\thmref{thm:givenint}). Finally we
construct intersection in the local images used by the
reduction of a general affine problem. For example, an
irreducible linear part gives a direct sum of subspaces
permuted transitively. In the actual affine image of a
summand stabilizer, with translations projected onto that
summand, we construct intersection independently
(\thmref{thm:rational}). In particular, computing the
individual transporters by the conditional reduction uses
intersection only in these local images.

Passing from a subgroup to the whole group in this reduction
may require comparing all translates of a chosen object. To
avoid multiplying the indices along a chain of subgroups,
we weight a call with source $x$ by
$1+\log[J:J_x]$ times a dimension bound. Over successive
restrictions the logarithms of the indices telescope.
Even a failed comparison of a single entry is paid for,
since the source stabilizer of the assignment fixes that
entry in the position stabilizer (\lemref{lem:charge}).
In \secref{sec:movecost} the dimension bound also accounts
for the number of permuted tensor factors. The total weight
of the immediate recursive calls is at most $1/32$ of the
weight of the parent.

For the unconditional affine algorithm we retain only
one violated comparison until obtaining
\eqref{eq:restrictionmain}. A minimal normal subgroup is
used either to handle the fiber of an orbit comparison or
to pass a condition to a proper quotient. Besides an affine
point we allow a transitive set $I$ of positions with $t$
letters at each. The two weights are
\[
                 m\log p,\qquad \tfrac34 |I|\log t
\]
for a point in $\FF_p^m$ and for a letter comparison,
respectively. In the second comparison one or two simple
factors act at a position. Two factors can give an
isomorphism between them, represented by its graph. Since
we may need all translates of the pair, we bound the cost
of the entire pair orbit in \secref{sec:paircost}. Combining
parallel edges leaves at most $B^2$ different isomorphisms
at given ends, but we must still check compatibility along
closed walks. Equality of walk values and the
remaining corrections at one root per component are handled
in \secref{sec:twoends}.

Put $l=\max(2,\ceil{\log|J|})$, increasing $B$ to include
the original permutation degree. Throughout one restriction
the weight stays below the maximum of the initial weight
and a \emph{fixed} polynomial in $B,l$. The latter bound
is applied to these original parameters at every step.
There are at most $l+1$ rounds between restarts and at most
$l+1$ starts. This proves polynomial cost without a recursive
call to intersection in successive quotients. In
Sections~\ref{sec:weighted}--\ref{sec:weightedend} we obtain
the affine algorithm first, then coset intersection, and
finally the general assignment algorithm.

\subsection{Removing the restriction on the second group}\label{sec:unrestricted}

For $J,E,g$ as in \thmref{thm:intersectionmain}, consider
the inclusion
\begin{equation}\label{eq:compgoal}
                     J\cap gE\ \subseteq\ J\cap gE^{(k)} .
\end{equation}
The right hand side is a transporter of colorings in $J$.
Indeed, color $\Omega^k$ by the orbits of $E$, each with its
own name, and take the $g$-translate of this coloring as the
target. Orbit search and \thmref{thm:smallint}(iii) give the
transporter in time polynomial in $|\Omega|^k$, $B$ and the
input length. For $k=2$, passing from $E$ to $E^{(k)}$ can
introduce an alternating composition factor of unbounded
degree, as the affine example in \secref{sec:history} shows.

For sufficiently long tuples there is no such loss of
control. By \thmref{thm:tuples}, the absolute constant
\[
                       k_*=26(26^2+4+6)=17\,836
\]
has the following property. Whenever $E\le X\le E^{(k_*)}$,
the image of $E$ in each quotient of $X$ contains every
nonabelian minimal normal subgroup of that quotient. In particular
$b_B(E)=b_B(X)$. The length $26$ suffices for a normal
inclusion to have solvable quotient. We apply this fact to
the action on the orbits of a normal subgroup on $26$-tuples.
Of the $26^2+4+6$ entries in the induced action, four
distinguish a simple direct factor and six test the induced
automorphism. The other $26^2$ allow a further application
of the solvability assertion.

\begin{proof}[Proof of \thmref{thm:intersectionmain}]
Put $E^+=E^{(k_*)}$ and compute the right hand side of
\eqref{eq:compgoal} for $k=k_*$. If it is empty we are done.
Otherwise write $J\cap gE^+=jJ_0$, where $J_0=J\cap E^+$
and $j^{-1}g\in E^+$.
Consequently
\begin{equation}\label{eq:compgroup}
                        E\le X=\angles{E,J_0,j^{-1}g}\le E^+ .
\end{equation}
We have generators of $X$ without computing generators of $E^+$.
By \thmref{thm:tuples} the groups $E$ and $X$ have the same
value of $b_B$. Since $J_0\le J$ belongs to $\calC_B$,
\lemref{lem:equalint} applied in $X$ computes
$J_0\cap j^{-1}gE$. In that lemma a large chief factor
$V/U$ of $X$ requires no test because $EV=EU$. A small
chief factor leads to a coset intersection in a common
group in $\calC_B$.

Since $J\cap gE\subseteq jJ_0$, the desired intersection
is $j(J_0\cap j^{-1}gE)$. If $x$ belongs to this intersection,
then $J=xJ$ and $gE=xE$, so the subgroup in the answer
is $J\cap E$. The table has $|\Omega|^{k_*}$ entries
and $k_*$ is absolute. All remaining operations have the
claimed polynomial bound.
\end{proof}

\subsection{Intersection with a group specified by queries}\label{sec:supplement}

Suppose that we know generators of $A\le X$, with $A\le P$
and $b_B(A)=b_B(X)$, but can access $P$ only by intersecting
it with small subgroups of $X$. Under \eqref{eq:recoverypromise}
we can make these queries whenever $X$ preserves each point
orbit of $H_{\rm in}$.
By \lemref{lem:cover} we can compute $J\le X$ in $\calC_B$
with $X=JA$. In fact $J$ can be chosen before $A$ is known.
Successive Sylow normalizer computations ensure that the
intersection of $J$ with the numerator of each small chief
factor maps onto that factor. The group $A$ has the same
property at every large chief factor by \lemref{lem:monotone}.
Thus one query gives
\begin{equation}\label{eq:acceptmain}
                       X\cap P=(J\cap P)A .
\end{equation}
Indeed, if $ja\in P$ with $j\in J$ and $a\in A$ then $j\in P$.
We will apply this identity to a kernel during the lifting
argument. No normality assumption on $A$ is needed.

\section{Block systems and local actions}\label{sec:blockmain}

We turn to \thmref{thm:recovery}. Let $P$ be given by
intersection access as in \eqref{eq:recoverypromise}. Each
singleton orbit is fixed by $P$. We omit it from the trees
and fix it in every query, retaining the original degree $d$.
Starting with $H=H_{\rm in}$,
we seek either an element of $P\setminus H$ or a proof that
$H=P$. During the computation we have
\begin{equation}\label{eq:chainmain}
       H_{\rm in}\le H\le P\le\prod_O(H_{\rm in}^{O})^{(2)} .
\end{equation}
In particular every intermediate group has the same ordered
pair orbits \emph{within} each $O$. We shall use $H_{\rm in}$ alone to choose the trees and
their coordinates. Below, $H_v$ denotes a setwise stabilizer
and $H^O$ the image on an invariant set $O$.

\subsection{Blocks and Cartesian decompositions}\label{sec:twotreesmain}

For each nonsingleton orbit $O$ we construct a rooted tree
with root $O$ and leaves the points of $O$. At a nonsingleton
vertex $v$ choose a maximal proper equivalence relation
invariant under $(H_{\rm in})_v$. Its classes are the children
of $v$, on which $(H_{\rm in})_v$ acts primitively. Transport
by $H_{\rm in}$ defines the children of every other vertex
at this depth, independently of the choice of transport
because the partition of $v$ is invariant. The resulting
equivalence relation on $O$ is preserved by $P$. The argument
of \secref{sec:scope} now gives equality of the ordered pair
orbits of the induced actions on the children of $v$.

A primitive group is called basic if it preserves no
nontrivial homogeneous Cartesian decomposition. Using
\lemref{lem:tree}, write the children at $v$ as words
\begin{equation}\label{eq:wordmain}
            \prod_{i\in I_v} X_i,\qquad |I_v|=r,\quad |X_i|=m.
\end{equation}
A \emph{slot} is a position together with this parent.
We have $m\ge2$, $r\ge1$. The slot stabilizer acts on its
letters as a basic primitive group. Indeed, the decomposition
algorithm of \cite{PVembed} applies to the primitive action,
and decomposing again in the letters gives the required
coordinates. The positions are permuted transitively.

To see that $P$ preserves this decomposition, join two
words when they differ in exactly one position. The edges
form a union of pair orbits. Since the directions of this
Hamming graph determine both the positions and the letter
partitions, $P$ permutes the slots. Moreover every subset of positions occurs
as the set of differences of a pair of words. Matching the
pair thus matches the image of the subset. In particular
the position groups have the same orbits on subsets.
Taking a single differing position shows that at a fixed
slot the letter groups agree on ordered pairs of distinct
letters, and transitivity handles equal letters. These
arguments apply to the images of the stabilizers even
when the projection has a kernel.

Apply the block construction again, now on $I_v$ with the
position group. At each internal node of this auxiliary tree
we have primitive groups with the same subset orbits. To
see this, use the union of the children in a proposed subset,
regarded as a set of positions. A match on a nonempty union
determines the parent. For these primitive actions one
upper group suffices, by \lemref{lem:setgroups}.
In large degree, unless there is an alternating group,
a regular orbit on subsets in the upper group forces equality.
The required upper group is obtained without listing subsets.

\subsection{The normal series associated with the trees}\label{sec:batchesmain}

A \emph{batch} consists of the slots at one depth of one
original tree, or of the nodes at one depth in the corresponding
family of position trees. It is one orbit of $H_{\rm in}$.
Identify the local sets with a reference set using elements
of $H_{\rm in}$. In these coordinates each local map of an
element of $H$ belongs to the group induced by the reference
stabilizer in $H$. Thus a single local upper group per batch
allows all the transports of $H$.

For a fixed choice in each batch, allow the local maps to
be taken independently. This gives a group of permutations
of the original points. Number the batches from below,
descendants before ancestors, letters before positions at
the same depth, and descendants before ancestors also in
the position trees. Break ties between original trees in
any fixed order. For the moment take the full symmetric
groups on letters and the upper groups just obtained on
positions. Write $W$ for the resulting group, and
\begin{equation}\label{eq:seriesmain}
        1=W_0\le W_1\le\cdots\le W_s=W,\qquad
        W_a=\ker(\text{action on batches above }a).
\end{equation}
Here $P\le W$. All terms are normal. By \lemref{lem:treeorder}
each layer is a product of independent copies of the
chosen local group. In a smaller ambient group the terms
are taken by intersection. In particular, after fixing an
upper group on the actions already exposed, adjoining
one batch below by full preimage gives the same independent
kernel for that batch.

Let $m_j^{r_j}$ be the number of children at depth $j$
of the tree of $O$. Transitivity gives the exact identity
\begin{equation}\label{eq:budgetmain}
             \prod_{j\text{ in }O}m_j
             \ \le\ \prod_{j\text{ in }O}m_j^{r_j}=|O|.
\end{equation}
It follows that $m_j^{O(1)}$ choices per letter batch and
one per position batch give $M^{O(1)}$ choices in all.
It is essential here that the choice is made once per depth
of a tree. Even two independent choices at each internal node
of a binary tree with $q$ leaves would give $2^{q-1}$
possibilities.

\subsection{The cutoff for the local actions}\label{sec:constants}

There are two order bounds. We have to construct lists of
local groups of length polynomial in $m$, even when $m$ is
much smaller than $d$. We use a local bound $M_0(m)$ for this
purpose. Only after constructing the lists do we impose the
same cutoff $N$ on every action in the trees. In particular
the cost of an intersection query at this cutoff can be
charged to the original degree.

\begin{table}[!htbp]
\centering
\caption{Parameters in \thmref{thm:recovery}. The local bound
$M_0(m)$ controls the length of the lists. The global bound
$N$ applies to every intersection query.}\label{tab:parameters}
\smallskip
\begin{tabularx}{\textwidth}{@{}lX@{}}
\toprule
Parameter & Use in the proof\\
\midrule
$d,\ n=\max(2,d)^{a_0}$ & Original degree and a fixed
polynomial bound on the numbers of nodes, slots and factors.\\
$m,\ r$ & Alphabet size and number of positions at a node,
with $m^r$ children.\\
$M=\prod_O|O|$ & The number of branches is $M^{O(1)}$ by
\eqref{eq:budgetmain}. For two orbits $M\le d^2/4$.\\
$M_0(m)=m^{c_0}$ & Cutoff for constructing the two local
lists of \thmref{thm:locallists}.\\
$e,\ C_*=456$ & Index exponent in \thmref{thm:indexvectors}
and exponent in \lemref{lem:classicalquotient}.\\
$N=n^c$ & Order cutoff for the entire chain, with
$\alpha=a_0c$ in \thmref{thm:recovery}.\\
$k_*=17\,836$ & Fixed tuple length in \secref{sec:unrestricted}.
It is independent of every cutoff.\\
\bottomrule
\end{tabularx}
\end{table}

We use $B$ for an arbitrary order bound and $N$ for the
particular bound in \tabref{tab:parameters}. Choose
$n=\max(2,d)^{a_0}$ to bound the numbers of nodes, slots
and simple factors, including their sums over all trees.
Such an absolute $a_0$ exists since each tree has fewer
than twice as many vertices as leaves, $r\le m^r$, and a
group on the original points has at most $\log(d!)$
composition factors. Fix the absolute
small-degree threshold $m_0$ of \secref{sec:twotrans}, then
$c_0$ of \secref{sec:actualfield} and $e\ge c_0+32$ of
\thmref{thm:indexvectors}. Take
\[
      c\ge\max\{2^{16},\,c_0+470,\,(C_*+10)e\}.
\]
Increase $c$ so that $2^c\ge\max(276!,l_0!)$, where
$l_0\ge m_0$ and $2^{16(\log l)^2}<(l!/2)^{1/2}$ for all
$l>l_0$. Finally require $n^c$ to dominate the fixed
polynomial of \lemref{lem:smallclass} in degree $d$.
This is possible because the ambient groups in
\eqref{eq:seriesmain} act on the original points.
In particular \eqref{eq:layercutoff} with $B_0=N$
still gives $N$. We make these choices once, independently
of the number of levels. In \thmref{thm:recovery} we
may take $\alpha=a_0c$.

\subsection{Overgroups of the local actions}\label{sec:localmain}

For $H_{\rm in}\le\Gamma\le P$, distinguish the stabilizer
$\Gamma_s$ of a slot from its image $\Gamma(s)$ on the
$m$ letters. Fix the current $H$ and one representative
$s$ of a letter batch. For $H\le L\le P$ we call the
batch ordinary for $L$ if
\begin{equation}\label{eq:localordinarymain}
                       b_N(L(s))=b_N(H(s)).
\end{equation}
At a position batch the upper group already constructed
has this property. At a letter batch we need a list of
overgroups. In using the list we must be able to choose
one member containing the whole of $L(s)$, since the same
choice must accommodate every element of $L$.

\begin{proposition}\label{prop:localmain}
At a letter batch we can list $m^{O(1)}$ groups $E\ge H(s)$
with $b_N(E)=b_N(H(s))$ so that each ordinary $L(s)$ lies
in one of them. For each $L(s)$ violating
\eqref{eq:localordinarymain}, one of the following holds.
\begin{enumerate}
\item $L(s)\ge\Alt(m)$, $|\Alt(m)|>N$, and $H(s)$ is doubly
transitive without $\Alt(m)$.
\item In known affine coordinates $H(s)=V\rtimes A$ and
$L(s)=V\rtimes \Lambda$, where $A\le \Lambda$ are linearly primitive
with identical vector orbits. There is a quasisimple
$R\normal \Lambda$ with $R\not\le A$, $|R/Z(R)|>N$ and $[\Lambda:R]\le m^4$.
One list of length $m^{O(1)}$ contains such an $R$ for each
possible $L(s)$. The groups are given on $V$ itself.
\end{enumerate}
Both lists have length $m^{O(1)}$ uniformly in $N$ and can be
constructed in time polynomial in $m$, $\log N$ and the input length.
\end{proposition}

\begin{proof}
The group $\Sym(m)$ suffices whenever $m\le m_0$,
$|\Alt(m)|\le N$ or $\Alt(m)\le H(s)$. In the remaining
cases, if $L(s)$ contains $\Alt(m)$, then
$(H_{\rm in})(s)$ and $H(s)$ are doubly transitive by
\eqref{eq:slotpairs}. By \eqref{eq:doubleorder} the known
group has order less than $|\Alt(m)|$, so equality fails.
This case takes one additional choice.

Suppose $\Alt(m)\nleq L(s)$. Apply \lemref{lem:twoprimitive}
to the original basic primitive group $(H_{\rm in})(s)$.
If this group is nonaffine, the lemma gives a common
overgroup with the same $b_N$ as $(H_{\rm in})(s)$.
Whenever it contains $H(s)$, it also has the same $b_N$
as $H(s)$ by monotonicity.

In the affine case all such $L(s)$ normalize the translation
group $V$ of $(H_{\rm in})(s)$, a condition we can first
test on $H(s)$. Translating the first entry of a pair to
zero identifies the pair orbits with the orbits of the
linear part on differences. We may therefore apply
\thmref{thm:locallists} to $A$. Adjoining $V$ to the first
list preserves $b_N$ since $V$ is abelian, and the second
list gives the groups required in (ii).
\end{proof}

\subsection{Large factors in the affine case}\label{sec:localaffinemain}

Write $m=p^f$ with $f=\dim_{\FF_p}V$. The proof of
\thmref{thm:locallists} uses linear primitivity of $A$
in two ways. If a unital subalgebra of $\End_{\FF_p}V$
is normalized by $A$, the common nullspace of its radical
is nonzero and $A$-invariant. Irreducibility makes the
radical zero. The primitive central idempotents would give
a permuted direct sum, so there is only one and the algebra
is simple.

At a cutoff $B_*\ge m^{64}$, if $\Lambda$ has no large simple
factor, then $|\Lambda|\le m^{18}B_*$. Otherwise, up to index
$m^4$ it is a single quasisimple group acting on one
tensor factor. In either case, when $b_{B_*}(\Lambda)=b_{B_*}(A)$
one can cover $\Lambda$ with a list computed from $A$ in time
polynomial in $m,B_*$. This stronger covering statement
of \thmref{thm:linearcover} does not require agreement
on vectors.

An order bound by itself does not give such a list in
the input coordinates. For instance, enumerating bases
can cost $p^{\Theta(f^2)}$. We list normalized fields and
simple matrix algebras. To specify an embedded algebra
one first lists the action by conjugation of $A$ on an
abstract algebra, then uses equivariant maps into the
given endomorphism algebra, testing the multiplication.
The smaller tensor factor has matrix degree squared at
most the dimension of the tensor product. The costs at
subsequent splits are summable, as in
\eqref{eq:actioncost}. For a simple group given by a
small table, the list of possible projective actions and
the identifications with the input group are separate
calculations (\thmref{thm:simplelist}). Multiplying a
length bound polynomial in $m$ at each of $\log f$ steps
would not give the required running time. In the passage
to the larger tensor factor, the successive numbers of
vectors are at most $m,\sqrt m,m^{1/4},\ldots$, with
product at most $m^2$.

To bound the orders of the factors, run this construction at $B_*=M_0(m)$.
An equality of products at $M_0(m)$ persists at $N$
by \lemref{lem:monotone}. To account for an inequality
at $M_0(m)$, let $R$ be the quasisimple group just
described. Its prime-field algebra supplies an intrinsic
field and a tensor product
\begin{equation}\label{eq:fieldmain}
             V=X\otimes_k Y,\qquad
             \FF_p[R]=1\otimes\End_k Y,\qquad
             \dim_k Y>c_0\dim_k X.
\end{equation}
Match the action of $r\in R$ on $x\otimes y$ for $x\ne0$.
On $Y$ this gives $Ry\subseteq\widehat A y$, where
$\widehat A$ is the semilinear action on the second
factor with the scalars adjoined. The large order rules
out a base of six vectors there. By the theorem of Lee
and Liebeck \cite{LeeLiebeck} only the natural classical
and deleted alternating modules need consideration.
The latter would force $R\le A$ by testing vectors whose
supports encode subsets (\lemref{lem:actualtypes}).
This is incompatible with the inequality of products.

For the classical groups we list the factor algebras in
\eqref{eq:fieldmain} and the possible forms on $Y$.
The spaces of forms for different lists of multipliers
are independent. Within each space the ratio of two
nonzero pairings commutes with the irreducible linear
part and is determined by the image of one vector.
Quadratic refinements in characteristic two require a
further $|Y|$ choices. The resulting groups have computable
normalizers $E_0$ in $\GL(V)$ with
\begin{equation}\label{eq:normalizermain}
       [E_0:R]\le m^4,\qquad
          |\ker(E_0\longrightarrow\Aut(R/Z(R)))|\le m^5 .
\end{equation}
When $M_0(m)<|R/Z(R)|\le N$, the normalizer belongs
to $\calC_N$ and hence to the ordinary list of candidates.
If $|R/Z(R)|>N$ we retain $R$ as a possible missing group.
Only this last comparison of orders depends on $N$.

We also need a bound after passage to a stabilizer. For
linearly primitive $A\le \Lambda$ with the same orbits on
the $m$ vectors, \thmref{thm:indexvectors} gives
\begin{equation}\label{eq:indexmain}
                [\Lambda:A]\le h,\quad N\ge(mh)^e
                   \quad\Longrightarrow\quad b_N(A)=b_N(\Lambda).
\end{equation}
Comparing the orders of $A$ and $\Lambda$ alone would leave open
the inclusion of an orthogonal group in a symplectic group
in characteristic two. The proof in \secref{sec:indexvectors}
first puts both groups over a common field by using their
matrix algebras, then excludes this inclusion by the
nonzero singular vectors. The test will apply even after
a subgroup of polynomial index has been taken to fix a
slot.

\section{Enlargement with prescribed local groups}\label{sec:ordinarymain}

Suppose there is a group $H<L\le P$ for which every batch
is ordinary. We show how to obtain an element of $P\setminus H$
without knowing $L$.

Fix one ordinary overgroup from \propref{prop:localmain} at
each letter batch, and the prescribed overgroups at the
position batches. Let $W'$ be the resulting group of
independent local actions. We have $H\le W'$ and intersection
access to $P\cap W'$ by querying $P$ on subgroups of $W'$.

Equality in \eqref{eq:localordinarymain} holds for the chosen
local overgroups. It need not give $b_N(H)=b_N(W')$. For
example, the diagonal of two copies of a nonabelian simple group $T$
of order greater than $N$ projects onto both factors, whereas
its contribution to $b_N$ is $|T|$ and that of the product
is $|T|^2$. To compute $P\cap W'$ we use the inner actions
of the node stabilizers and determine which of these actions
can be realized independently.

\subsection{Inner automorphisms on a chief factor}\label{sec:normalmain}

Refine \eqref{eq:seriesmain} inside $W'$ by using the same
chief series at each copy of the chosen local group. By
\lemref{lem:treeorder}, a layer is small or it has the form
\begin{equation}\label{eq:nodemain}
     V=\prod_v V_v,\qquad V_v=\prod_{i\in I_v} T_i,\qquad
                                  |T_i|>N ,
\end{equation}
with $T_i$ nonabelian simple. The nodes $v$ are transported
by $W'$, each $H$-orbit of nodes is preserved individually
by the target, and $H_v$ induces all inner automorphisms
of $V_v$. To get the last condition take the intersection
of the local group of $H_v$ with the numerator of the
chosen chief factor. Equality in \eqref{eq:localordinarymain}
for the upper group gives surjectivity. A lift in $H_v$
can act at other nodes and on higher levels.

These are the hypotheses of \thmref{thm:layered} with
target $P\cap W'$. The proof constructs an overgroup of all
enlargements with the same $b_N$ as $H$ and intersects it
with the target. If this intersection equals $H$, a proper
enlargement has to increase $b_N$. We then seek a single
diagonal factor witnessing the increase.

To pass from the whole group to a stabilizer we need a
factorization result. By \thmref{thm:factorization}, for
$A,\Lambda\le\Gamma$ and $B\ge276!$,
\[
    \Gamma=A\Lambda,\quad b_B(A)=b_B(\Gamma)
         \quad\Longrightarrow\quad b_B(A\cap\Lambda)=b_B(\Lambda).
\]
In particular, $Av=\Gamma v$ implies $\Gamma=A\Gamma_v$.
If $b_N(A)=b_N(\Gamma)$ as well, then
\begin{equation}\label{eq:stabilizermain}
                           b_N(A_v)=b_N(\Gamma_v).
\end{equation}
This cancellation does not follow from equality of orbit
lengths alone. The proof of \thmref{thm:factorization} reduces the
factorization to a primitive coset action with a small
minimal normal subgroup. A transitive subgroup of an affine group retains
its large factors at a point, even if it has no translations
(\lemref{lem:transitiveaffine}). For a nonabelian minimal
normal subgroup one lifts to the full product of the simple
groups and includes right multiplications transitive in
the fibers. The resulting action is transitive on the
\emph{entire} product. This is just the hypothesis needed
in \thmref{thm:productretain}. In particular we do not
apply that theorem directly on a diagonal orbit.

\subsection{Enlargements preserving the product}\label{sec:markedmain}

To handle enlargements retaining $b_N(H)$ we descend the
refined series. Let $\pi:Y\to Y/V$ be the next projection
and $A$ the image of $H$ in $Y$. The group $Q$ already
constructed in $Y/V$ contains $\pi A$ and satisfies
$b_N(Q)=b_N(\pi A)$. If $V$ is small, the full preimage
$\pi^{-1}Q$ has the required product. At a layer of the
form \eqref{eq:nodemain}, we first restrict $Q$ to preserve
each node orbit of $\pi A$, applying \eqref{eq:acceptmain}
to the table of orbit names.

The subgroup $K=A\cap V$ projects onto products of full
factors at each node, by normality under the known inner
actions. Thus $K$ is a product of diagonals whose supports
and isomorphisms we record. To account for a factor at $v$
omitted by $K$, take a chief series of $Q_v$. By \eqref{eq:stabilizermain}, $\pi A_v$ supplies
every large layer of this series. For a layer with numerator
$R$ we record the pairs consisting of the action of $a\in A_v$
at $v$ and the image of $\pi a$ in the layer, restricting to
inner actions with $\pi a\in R$ (\eqref{eq:crosslayer}).
At the first occurrence of the omitted factor the record
gives an isomorphism to a single upper simple factor. Indeed,
an independent copy would already have had a preimage in
the preceding term.

These records agree for every proposed enlargement retaining
the product. Indeed the relevant restrictions use normal
subgroups and common homomorphisms, preserving equality by
\eqref{eq:monotone} and \eqref{eq:stabilizermain}. The
recorded groups are products of large diagonal groups,
so their orders equal their $b_N$ values. Inclusion and
equality of orders give equality of the records.

Each recorded isomorphism $\theta:T_i\to T_j$ is tested
under a proposed transport $(\alpha_i,\alpha_j)$ to a
destination with isomorphism $\theta'$. First test
\[
                [\alpha_j][\theta]=[\theta'][\alpha_i]
\]
modulo inner automorphisms. The test uses tables of polynomial size in the
action of $Q$. Once a transport passes, choose one map in
each diagonal of $K$ and propagate it to the other members.
For an omitted factor the actual map on its upper partner
already determines the required map. All differences from any
initial lift are inner and can be corrected independently
in $V$. For the identity transport the kernel is exactly
$K$. This proves the inductive step of \lemref{lem:marked}
with all factors marked. At the bottom intersect the
resulting group with the target by \eqref{eq:acceptmain}.

\subsection{An additional diagonal factor}\label{sec:extramain}

If this calculation gives no growth, a first difference
in the refined series must increase the product. Take its
layer $V$ as in \eqref{eq:nodemain}. The intersections of
the two groups with the numerator project to nested
products of diagonals $K<\Gamma$ in $V$. This uses the known
inner actions for both. Some diagonal factor of $\Gamma$
meets $K$ trivially. For one of its coordinates $i$
specify a nonidentity $u_i\in T_i$ from \lemref{lem:smallclass}.
There is a unique element of this diagonal with that entry.
It is fixed by $C=H_{(i,u_i)}$, of index at most $N$.

By minimality of the layer, $H$ and the target have
the same intersection $U$ with the denominator. Thus a
target lift of the specified element normalizes $U$ and
commutes with $C$ modulo $U$. To find such a lift we try
every layer and coordinate. In the descent use $U$ in place of $H$ and
mark the factors where the node stabilizer in $U$ supplies
inner actions. Its conjugation on the unmarked factors
at that node is trivial, by taking commutators with the
independent inner actions of $H$. On the unmarked factors,
commutation modulo $U$ gives an intertwining condition
after identifying copies along $U$-orbits. Its kernel on
each propagated copy lies in a simple group and centralizes
a subgroup of index at most $[H:C]$. This centralizer
has order at most $[H:C]$ by \lemref{lem:smallcentralizer}.
Consequently \lemref{lem:unmarked} gives an overgroup
with product $b_N(U)$ in which \eqref{eq:acceptmain} finds
the lift. Both descents keep just one group at each layer.
In particular there is no recursive invocation of recovery
on a shorter tree.

\begin{algorithmoutline}{alg:ordinary}{Enlargement by ordinary local actions}
\begin{enumerate}
\item For each batch choose a listed overgroup at one
representative and transport it to the other nodes by $H$.
\item Let $W'$ allow these local actions independently.
Apply \thmref{thm:layered} to compute $P\cap W'$.
\item If a generator lies outside $H$, return it. Otherwise
continue until all combinations have been exhausted.
\end{enumerate}
\end{algorithmoutline}

\begin{lemma}\label{lem:ordinarytest}
Under \eqref{eq:chainmain}, in time polynomial in $M$, $d$
and the input length, \algref{alg:ordinary} either finds an element of $P\setminus H$
or establishes that
\begin{equation}\label{eq:stoppedmain}
 H\le L\le P,\qquad L\text{ ordinary at every batch}
                              \quad\Longrightarrow\quad L=H .
\end{equation}
\end{lemma}
\begin{proof}
For such an $L$, \propref{prop:localmain} supplies one
overgroup containing its whole image at a representative
of each letter batch. The reference identifications are
induced by elements of $H\le L$, so the same choices give
$L\le W'$ at all nodes. The refinement in
\secref{sec:normalmain} verifies the hypotheses of
\thmref{thm:layered} for $H\le P\cap W'\le W'$. If $L>H$,
at least one of the returned generators lies outside $H$.
Conversely every element returned belongs to $P\setminus H$.

By \eqref{eq:budgetmain} there are $M^{O(1)}$ choices.
For each choice the series has length at most $\log(d!)$
after repeated terms have been removed. The choice of $N$
in \secref{sec:constants} covers the cutoff in
\thmref{thm:layered}, whose polynomial bound is independent
of the length of the series.
\end{proof}

\section{The first missing simple factor}\label{sec:firstmain}

Suppose \algref{alg:ordinary} has found no new element,
although $H<P$. By \eqref{eq:stoppedmain}, every strict
enlargement of $H$ in $P$ has a nonordinary local action.
To locate one such action, consider the series
\eqref{eq:seriesmain} before the refinement into chief layers. Let $a$ be the first batch with
$H\cap W_a<P\cap W_a$. Put
\begin{equation}\label{eq:firstmain}
         K=P\cap W_a,\qquad L=HK,\qquad
                   L\cap W_{a-1}=H\cap W_{a-1}.
\end{equation}
Since $K\normal P$, the product $L$ is a group, and the
equality follows from the minimality of $a$ and
$H\le L\le P$. We use $K$ and $L$ only in the proof.
The algorithm considers each possible $a$.

\begin{lemma}\label{lem:forcefirstmain}
If $H\le \Gamma\le P$, $\Gamma=H(\Gamma\cap W_a)$ and $\Gamma\cap W_{a-1}\le H$,
then ordinariness for $\Gamma$ at batch $a$ implies ordinariness
at every batch.
\end{lemma}
\begin{proof}
Above $a$ the group $\Gamma$ has exactly the image of $H$.
Take that image as the entire upper group. A chief series
of this group has the required inner actions at all large
layers, using a single node per layer. At $a$ take an
ordinary upper group covering the local image of $\Gamma$
and refine this batch by \lemref{lem:treeorder}. These
refinements give a normal series above $W_{a-1}$ with
the inner actions of \eqref{eq:nodemain}. Lower choices
are left unrestricted.

If a lower batch is nonordinary, at a slot $s$ choose
the corresponding missing simple group $T'$ from
\propref{prop:localmain}. The action of $\Gamma_s$ on $T'$
contains $\Inn T'$, whereas the known action does not.
Here we use the last assertion in the proof of
\lemref{lem:actualtypes} for a classical group. The
image of $\Gamma_s\cap W_{a-1}$ is normal in the former
and lies in the latter, so it is trivial. Indeed a
normal subgroup of a group between $T'$ and $\Aut T'$
missing $T'$ centralizes $T'$ and is trivial.

This is ruled out by \lemref{lem:ordinarysource}. The
index calculation in that lemma is useful. At the first
higher layer acting nontrivially on $T'$, the action
factors through a single coordinate of the product, by
taking successive commutators of the coordinate kernels.
The projection before fixing $s$ is full by the known
inner actions at the higher node. Fixing $s$ costs index
at most $n$. The independent inner actions available
from the known node stabilizer also lose index at most
$n$ upon fixing $s$. On the intersection of these groups,
conjugation in the higher factor determines the action
on $T'$, since its centralizer in $\Aut T'$ is trivial.
Thus the known action contains a subgroup of $T'$ of
index at most $n$, by \eqref{eq:projectionindex}. This
contradicts \eqref{eq:altgaps} in the alternating case.
In the classical case the actual linear group has index
over the known one at most $n(m')^5$ for $m'$ letters.
Use \eqref{eq:indexmain} at $N\ge(n(m')^6)^e$.
\end{proof}

By \lemref{lem:forcefirstmain} and \eqref{eq:stoppedmain},
the strict inclusion $H<L$ forces $a$ to be a nonordinary
letter batch for $L$. Let $I$ be its set of slots, identified
locally by transports in $H$ from a reference slot $s$.
The two cases of \propref{prop:localmain} give the following
local homomorphisms.
\begin{enumerate}
\item For the alternating group put $T=\Alt(m)$ and take
$\rho$ to be the letter action, with $\Sym(m)=\Aut T$
since $m$ is large.
\item For an affine group choose the proposed $R$ of
\propref{prop:localmain}(ii), take $T=R/Z(R)$ and let
$\rho$ take the linear part and then its conjugation on
$T$. Allow all translations and the linear normalizer
$E_0$ of \eqref{eq:normalizermain}.
\end{enumerate}
In either case identify $T$ with $\Inn T$ and put
\begin{equation}\label{eq:knownmain}
                   A_0=\rho(H(s)),\qquad F=A_0\cap T .
\end{equation}
By \lemref{lem:altsource} and \lemref{lem:projectivecentralizer},
$1\ne F<T$. In the classical case the second lemma uses
the large vector orbits on the actual factor $Y$ of
\eqref{eq:fieldmain}.

\begin{lemma}\label{lem:saturatemain}
For the choices belonging to $L$, the image of $K$ at each
slot under $\rho$ contains $T$. For any $H(s)\le E\le L(s)$
with $b_N(E)=b_N(H(s))$, we have
\begin{equation}\label{eq:saturatemain}
           K_E=\{x\in K:x\text{ has local value in }E
                                  \text{ at every slot}\}\le H .
\end{equation}
\end{lemma}
\begin{proof}
The group $K$ fixes all slots, and $L_s=H_sK$.
The image of $K$ at $s$ under $\rho$ is normal in
$\rho(L(s))$, which contains $T$. If the image did not
contain $T$ it would be trivial, contrary to
$\rho(L(s))>A_0$.

In the chosen coordinates $H$ transports slots with values
in $H(s)$, so $H$ normalizes $K_E$. The group $HK_E$
satisfies the kernel condition of \lemref{lem:forcefirstmain}
by \eqref{eq:firstmain}, and its local image is contained
in $E$. Monotonicity makes it ordinary at $a$. Apply that
lemma and \eqref{eq:stoppedmain}.
\end{proof}

\subsection{Recognizing a diagonal subgroup}\label{sec:readmain}

Apply $\rho$ at all the slots, writing $\rho^I$ on the
kernel of the upper action. Consider
\begin{equation}\label{eq:twoprodmain}
        X=\rho^I(K)\cap T^I,\qquad
        U_0=\rho^I(H\cap W_a)\cap T^I .
\end{equation}
There is no need here to intersect two arbitrary subgroups
of $\Aut(T)^I$. On $H\cap W_a$ compute the kernel of the
product of the local maps to $\Out T$ and apply $\rho^I$
to its generators. This gives $U_0$. The corresponding
group $X$ for $K$ is unknown.

By solvability of $\Out T$,
the stable derived term of $\rho^I(K)$ lies in $X$.
It projects onto $T$ at every slot by
\lemref{lem:saturatemain}. The subdirect product description of \lemref{lem:strips}
therefore gives
\[
                      X=\prod_{\Delta\in\calD}T_\Delta ,
\]
where $\calD$ partitions $I$ and $T_\Delta$ is a full
diagonal on $\Delta$. One entry in each $\Delta$
determines the others by isomorphisms that may be outer.

The partition $\calD$ will be uniquely determined by the
projection kernels of $U_0$
(\hyperref[supports:start]{Figure~\ref*{fig:supports}}).
The corresponding isomorphisms on $T$ need not be determined
by their restrictions to $F$. For an elementary example of
this ambiguity, conjugation by a five-cycle in $\Alt(5)$
agrees with the identity on the cyclic subgroup it generates.
The same example with an odd cycle works in alternating
groups of arbitrarily large degree.

\begin{figure}[!htbp]
\centering
\pdfbookmark[3]{Figure 2. Reading two diagonal supports}{support-figure}%
\phantomsection\label{supports:start}%
\begin{tikzpicture}[x=1pt,y=1pt, every node/.style={inner sep=1pt}]
\draw[black, line width=.85pt] (-84,7) .. controls (-84,54) and (153,54) .. (153,7);
\draw[black, line width=.75pt,densely dashed] (-5,7) .. controls (-5,29) and (74,29) .. (74,7);
\node[fill=white,text=black] at (34.5,42) {$\{1,4\}$};
\node[fill=white] at (34.5,23.5) {$\{2,3\}$};
\foreach \slot/\pos/\value/\known/\kernel in
  {1/-84/t/f/{f=1},2/-5/s/g/{g=1},3/74/{\alpha(s)}/{\alpha(g)}/{g=1},
   4/153/{\beta(t)}/{\beta(f)}/{f=1}} {
  \node at (\pos,0) {$\slot$};
  \node at (\pos,-20) {$\value$};
  \node at (\pos,-38) {$\known$};
  \node at (\pos,-58) {$\kernel$};
}
\draw[line width=.5pt] (-213,-9) -- (199,-9);
\draw[line width=.3pt] (-213,-47) -- (199,-47);
\draw[line width=.5pt] (-213,-68) -- (199,-68);
\node[anchor=west] at (-213,0) {Slot};
\node[anchor=west] at (-213,-20) {\hyperref[eq:twoprodmain]{Unknown $X$}};
\node[anchor=west] at (-213,-38) {\hyperref[eq:twoprodmain]{Known $U_0$}};
\node[anchor=west] at (-213,-58) {Kernel on $U_0$};
\end{tikzpicture}
\caption{Reading two supports in \propref{prop:readmain}. The
variables $t,s\in T$ vary independently, as do $f,g\in F$.
Here $\alpha,\beta\in\Aut T$. Equal kernels in the last
row give the two supports. To obtain the first row of
values from the second we still need the
\hyperref[prop:actionextension]{extension of an action}.}
\label{fig:supports}
\end{figure}

\begin{proposition}\label{prop:readmain}
With each diagonal identified by one root coordinate,
\[
              U_0=\prod_{\Delta\in\calD}F_\Delta,\qquad
                  F_\Delta\simeq F\le T\simeq T_\Delta .
\]
From the known data we can list $(m|I|)^{O(1)}$ candidates
for $X$, including the true one, in polynomial time.
Furthermore the group induced by $H_\Delta$ on $T_\Delta$
has order at most $|I|\,|A_0|$.
\end{proposition}
\begin{proof}
We apply \thmref{thm:diagonal} with the local group of
\lemref{lem:saturatemain}. To verify why a restriction on
one coordinate suffices, consider first a single support. For $s\in\Delta$
let $\alpha:H_\Delta\to\Aut T$ be the action on the
diagonal with root $s$. Its image $\calB$ contains
$\alpha(H_s)=A_0$ with index at most $|I|$. For a
reference transport $h_t:s\mapsto t$ in $\Delta$, the
map of diagonal values from $s$ to $t$ is
$\alpha(h_t)^{-1}$. In fact the transport has identity
local map, so at $t$ it puts the former root value, while
changing the root by $\alpha(h_t)$.

Put $F'=\calB\cap T$. A diagonal with root in $F'$
and identity elsewhere has all entries in $F'$.
There is a group $E$ as in \eqref{eq:saturatemain}
containing all actual local lifts of these entries.
For alternating groups use $A_0F'$ and
\lemref{lem:altsource}(ii). For classical groups lift
$A_0F'$ on the second tensor factor. The additional
elements are inner and can be taken in $R$. They
preserve every $\widehat A$-orbit on vectors by
\eqref{eq:vectorcontainment}. The index is at most
$|I|$, so \eqref{eq:indexmain} applies. Pull back through
the small kernels of \eqref{eq:normalizermain} and
intersect with the actual letter image. This last
intersection ensures that $E$ is in the required interval.
We have made no assumption that every automorphism in
$\calB$ is semilinear on $Y$.

Consequently each such diagonal lifts into $K_E\le H$,
giving $F'\le F$. Since $A_0\le\calB$, the reverse
inclusion holds as well. The lifts realize all root values
in $F$ on this support independently of the others.
Conjugating by $H$ supplies these values on every support,
and \eqref{eq:twoprodmain} gives the reverse inclusion for
$U_0$.

Since $F\ne1$, equality of the projection kernels of
$U_0$ detects membership in the same support. Lifting
generators of $F$ gives the restrictions of the diagonal
maps. These need not have unique extensions to $T$.
Instead list the extensions of the action of $H_\Delta$
on $F$ that agree on $H_s$ with its given action on $T$.
By \propref{prop:actionextension} there are
$(m[H_\Delta:H_s])^{O(1)}$ choices. Its proof bounds
relative $1$-cocycles on a series of the centralizer of
$F$ in $\Aut T$, allowing $H_s$ to be nonnormal. Make
this choice on a single support. The maps $\alpha(h_t)^{-1}$
give the entire diagonal there. Transitivity of $H$ on
supports supplies all remaining diagonals. Test the
restrictions, normalization by $H$ and the order bound
on each induced automorphism group.
\end{proof}

\subsection{The prescribed upper action}\label{sec:topmain}

Consider the group with the prescribed image of $H$ above
$a$ and with independent copies of the chosen domain of
$\rho$ at $a$. Let $\tau$ retain the action above $a$ and
the local $\rho$-maps, composed according to the induced
permutation of the slots. Put
\begin{equation}\label{eq:topmain}
                     J=\tau H,\qquad G=JX .
\end{equation}
Here $X$ acts trivially above $a$. We retain a candidate
only if $J$ normalizes $X$, $J\cap X=U_0$ and $G>J$.
These conditions can be checked on the represented groups.
In the affine case, for instance, the inner actions admit
representatives in $R$.

\begin{lemma}\label{lem:witnessmain}
For the true choices the checks pass and
\begin{equation}\label{eq:witnessmain}
    L_0=L\cap\tau^{-1}G,\qquad H\le L_0\le P,\qquad
          \tau L_0=G,\qquad L_0\cap\tau^{-1}J=H .
\end{equation}
\end{lemma}
\begin{proof}
We have $X\le\tau K$ and $J$ normalizes $X$. A member
of $H$ mapping into $X$ fixes all higher actions, hence
lies in $H\cap W_a$. This gives $J\cap X=U_0$, which
is proper in $X$ by \propref{prop:readmain}. Surjectivity
of $L_0$ follows. The kernel on $L$ lies in $K$ and
has local values in $\ker\rho$. This is trivial or
an extension of a group of order at most $m^5$ by
translations. The product of $H(s)$ with the local
kernel in $L(s)$ thus has the same $b_N$ as $H(s)$.
Use \eqref{eq:saturatemain} to obtain $\ker(\tau|_L)\le H$.
Removing a member of $H$ with the same $\tau$-value
now proves the last equality.
\end{proof}

\section{Lifting and recovery}\label{sec:descentmain}

Fix a choice of $G=JX$ in \eqref{eq:topmain}. To obtain
an element of $P$ mapping outside $J$ we restore the lower
actions one batch at a time. We have generators of $G$ and
$J$ for each choice, but for the correct choice the subgroup
$L_0$ mapping onto $G$ in \lemref{lem:witnessmain} is still
unknown. We must preserve the possibility of lifting through
this same subgroup at each step.

At each stage work in the quotient retaining the actions
exposed so far. Write $U=\ker(\tau|_H)$ and use the same
letters $H,U,L_0$ for the images there. Since the subgroups
factored out lie in $\ker\tau$, the equality
$L_0\cap\tau^{-1}J=H$ persists for the choices of
\lemref{lem:witnessmain}. We require each candidate $Q$ to satisfy
\begin{equation}\label{eq:keepmain}
       H\le Q,\qquad \tau Q=G,\qquad K_\tau=\ker(\tau|_Q),
                                      \qquad b_N(K_\tau)=b_N(U).
\end{equation}
Initially $Q=G$ and $\tau$ is the identity in this quotient.
By \eqref{eq:normalizermain} the remaining kernel at batch
$a$ is small, including the translations. Here and at any
subsequent small layer we can take the full preimage since
neither kernel product changes.

\subsection{An intersection test for a lift}\label{sec:restrictmain}

For the choices of \lemref{lem:witnessmain} we have
$U=\ker(\tau|_{L_0})$. We must retain at least one $Q$
containing $L_0$, using only tests that can be performed
without knowing $L_0$.

\begin{lemma}\label{lem:acceptmain}
Assume \eqref{eq:keepmain} and let $\Gamma\ge U$ be given
by intersection access at cutoff $N$ on subgroups of $Q$.
We can compute $\Gamma\cap K_\tau$ and decide for any $g\in G$
whether $\Gamma\cap Q$ has an element over $g$, producing one
on success. If $\tau(\Gamma\cap Q)=G$ we can compute
$\Gamma\cap Q$.
\end{lemma}
\begin{proof}
Use \eqref{eq:acceptmain} first on $K_\tau$ and then on
$Q_g=(\tau|_Q)^{-1}\angles{g}$. We have
$b_N(Q_g)=b_N(K_\tau)=b_N(U)$ because $Q_g/K_\tau$ is cyclic.
Membership and lifting in the image give the assertion.
To generate, take lifts of generators of $G$ together
with the kernel. For named tables in a section use
\lemref{lem:cyclicaccept}.
\end{proof}

We use the lemma with $\Gamma$ the stabilizer of a proposed
table. Require the table to be preserved by $H$ and the
intersection still to map onto $G$. If both tests pass,
replace $Q$ by the intersection. Monotonicity preserves
\eqref{eq:keepmain}. For completeness each table must
be preserved by $L_0$ on a true branch. Only at the
bottom will $\Gamma$ be the unknown group $P$.

At a layer \eqref{eq:nodemain} take the full ambient
preimage of $Q$ with independent lower groups. Denote
the projections just above and below the layer by $+,-$.
Write $L=L_0$ for this descent. Require $Q$ to preserve
each orbit of $H^+$ on nodes and the partition into
$U^+$-orbits. This retains $L^+$ by \lemref{lem:tree}
and $U^+\normal L^+$. For a node $v$ we separate the part of the upper
stabilizer in $X$ from its image modulo $X$. For
$R\in\{Q,L^+,H^+\}$ put
\[
           X_R=\tau(R_v)\cap X,\qquad Z_R=\tau(R_v)X/X .
\]
We write $X_L,X_H,Z_L,Z_H$ without the superscript.
When $L^+\le Q$, the groups $Q,L^+$ have equal products
by \eqref{eq:keepmain} and the same orbit of $v$.
Using \eqref{eq:stabilizermain} and
\lemref{lem:three} gives
\begin{equation}\label{eq:threemain}
\begin{aligned}
       b_N(X_Q)&=b_N(X_L), & b_N(Z_Q)&=b_N(Z_L),\\
  [X:X_Q]&\le[X:X_L]\le n, & [G/X:Z_H]&\le n,\qquad
                                 X_H=X_L\cap J .
\end{aligned}
\end{equation}
The last equality uses $L\cap\tau^{-1}J=H$.
We also have $b_N((K_\tau)_v)=b_N(U^+_v)$ by working in
the setwise stabilizer of the $U^+$-orbit of $v$.

The two cases are distinguished by the action of $X_L$.
On the part of an ordinary layer where $U$ supplies no
inner actions, $X_L$ acts trivially. At a second missing
group $X_L$ supplies the entire inner group. We therefore
seek the relevant simple factor in $Z_Q$ in the first case
and in $X_Q$ in the second.

\subsection{Lifting through an ordinary batch}

Fix an ordinary choice and refine the batch. At each
large layer \thmref{thm:ordinarylower} either rejects the
choice or produces a single group satisfying
\eqref{eq:keepmain}. The reason for uniqueness of the
required isomorphisms is as follows.

Mark at a node the factors on which $U^-_v$ supplies the
independent inner actions. The other factors are fixed
pointwise by its action, by taking commutators with
the inner groups supplied by $H^-_v$. On the marked
factors use the records of \secref{sec:normalmain} for
$U^-$, relative to $(K_\tau)_v$ above. Take a series in $(K_\tau)_v$
normal in $Q_v$, by using the initial segment of a chief
series of $Q_v$ through $(K_\tau)_v$. In this way an element
of $L^-$ transports the records even if its projection
lies outside $K_\tau$. The free kernel on marked factors
is exactly $U^-\cap V$.

On the product of unmarked factors the true action
of $L^-_v$ factors through $\tau(L^+_v)$. Its normal
subgroup $X_L$ must act trivially. Otherwise the image
contains a whole inner group $T_i$ by taking commutators.
Fixing $i$ gives a subgroup of $X$ of index at most
$n^2$ with a quotient between $T_i$ and $\Aut T_i$.
By \corref{cor:sourcequotient}, the quotient comes from
a coordinate $\delta$ and
\[
                             |T_i|>n^4|A_0|.
\]
The known group at $v$ induces all inner actions on $T_i$,
and fixing $\delta$ reduces their order by a factor of at
most $n$. The remaining image therefore has order at least
$|T_i|/n$. Since conjugation on the source determines
conjugation on the quotient, its order is at most $n|A_0|$
by \propref{prop:readmain}, a contradiction.

Thus the remaining action factors through $Z_L$. In a
chief series of $Z_Q$, the first occurrence of each
unmarked inner group can be read on $Z_H$. Indeed on
intersecting a series term with $Z_H\le Z_L$ the index
loss is at most $n$, less than the order of a new factor.
The true group surjects onto each large layer by
\eqref{eq:threemain}. At first occurrence the action
comes from a single simple factor of this layer.
Two possible partners on the known group would put
the joint projection in a diagonal, again losing index
greater than $n$. The partner and its isomorphism are
therefore read uniquely. Require the isomorphisms to
be transported, first modulo inner automorphisms by the
table tests, then exactly by corrections in $V$. This
forces the unmarked maps for each upper element. The
kernel in $V$ is $U^-\cap V$, giving \eqref{eq:keepmain}.

\subsection{A second missing simple factor}\label{sec:secondmain}

Suppose a lower letter batch has a missing group $T'$,
of alphabet size $m'$. Use its proposed local domain,
first exposing the outer action, which gives a small
layer. The next layer is one copy of $T'$ per slot.
The remaining kernel is small. Fix a slot $s$.
The true action at $s$ on $T'$ contains $T'$ and is
trivial on $U^-_s$, since the latter has normal image
contained in the known group. Thus the action factors
through $\tau(L^+_s)$. If $X_L$ acted trivially, the
index over the known image would be at most
$[Z_L:Z_H]\le n$, contradicting the index test used in
\lemref{lem:forcefirstmain}. The image of $X_L$ is
therefore nontrivial and normal, so contains $T'$.

Apply \corref{cor:sourcequotient} to $X_L$. Both missing
groups are alternating or both are classical. If
$T=\Alt(l)$ then $m'\le l\le(m')^2$. For $X_Q$ the
same corollary gives
\begin{equation}\label{eq:deficientmain}
     X_Q=\prod_{\delta\notin I_0}T_\delta
                     \times X_Q^{I_0},\qquad
     I_0=\{\delta:X_Q^\delta<T_\delta\},\quad |I_0|\le3\log n .
\end{equation}
Indeed the product of the projection indices is at most
$n$, and a full projection forces the intersection with
its coordinate to be normal of index smaller than
$|T|$. Take this entire first product as the first term
of a series in $X_Q$ normal in $\tau(Q_s)$. Continue
on the remaining coordinates. By \eqref{eq:threemain}
the intersection of $X_L$ with each large numerator
maps onto that layer. At the first term acting
nontrivially, the image is a quotient of a product of
simple groups containing $T'$ as a normal subgroup with
trivial centralizer. It is therefore exactly $T'$.
It comes from a single factor $S$ by an isomorphism
$T'\to S$ read in the reverse direction.

It remains to count the possible sources of the new action.
The first product in \eqref{eq:deficientmain} lies in
$X_L$. For each full coordinate its independent
$F_\delta$ lies in $X_H=X_L\cap J$. If a full coordinate
supplies $T'$, its $F_\delta$ acts nontrivially on
$T'$ and every other such $F_\epsilon$ acts trivially.
This pattern is tested entirely on the known stabilizer.
It leaves at most one full coordinate, regardless of
the number of slots in the upper batch.

For classical $T$ the other coordinates have at most
$3(\log n)^3$ composition factors in all, since
$|T|\le n^{\log n}$. As $n^c<|T'|\le(m')^{\log m'}$,
this costs $(m')^{O(1)}$ choices. In the alternating
case the analogous bound is
\[
             3(\log n)\log(l!)
                      \le3\log(m'!)\log(((m')^2)!) .
\]
We can test a proposed source $S$ without knowing $L$.
First require $\tau(H^+_s)$ to fix $S$. On the subgroup of
$H^-_s$ inducing inner automorphisms on $T'$, the action
on $S$ must also be inner and must factor through the action
on $T'$. Thus after lifting generators of the known inner
subgroup of $T'$ we know their required images in $S$.
By \lemref{lem:altsource} or \corref{cor:innerimages} this
leaves at most $(m')^{O(1)}$ isomorphisms. Test each on
generators of the entire stabilizer $H^-_s$.

Choose one such isomorphism at $s$ and transport it by $H$
to all slots. To see why this suffices, match the image of
$s$ under any proposed lift by an element of $H$. What
remains fixes $s$, where the true isomorphism intertwines
the two stabilizer actions. As before, correct the maps by
independent inner actions below the upper group. Each lower
factor now has a specified partner, so the free kernel in
the simple layer is trivial. This agrees with $U^-\cap V$.

The full argument is given in \thmref{thm:missinglower}.
In particular we check the types and the bounds on the
degrees before enumerating the simple sections. Even on a
trial admitting no lift, testing all full coordinates takes
polynomial time in $n$ and the number of continuations is
bounded by a fixed polynomial in $m'$.

\subsection{The recovery algorithm}\label{sec:finish}

The preceding construction prescribes a group above the
first difference and lists the ways of continuing it. We
need only one element outside the known group, so at the
last step it suffices to test a single generator for each
proposed upper action.

\begin{algorithmoutline}{alg:recovery}{Recovery of $P$ from its intersections}
Set $H=H_{\rm in}$. On finding an element of $P\setminus H$,
adjoin it to $H$, shorten the generating set and repeat from step 1.
\begin{enumerate}
\item Apply \algref{alg:ordinary} to $H$.
\item For each letter batch $a$ and each listed simple group,
compute the candidates for $X$. Require that $J$ normalize
$X$, that $J\cap X=U_0$ and that $G=JX>J$.
\item For each such $G$, start with $Q=G$. Restore the
kernel at $a$ and the lower batches in descending order
by \secref{sec:descentmain}, subject to \eqref{eq:keepmain}.
\item For each resulting $Q$, test one generator of $G$
outside $J$ for a lift to $P\cap Q$. If all tests fail,
return generators of $H$.
\end{enumerate}
\end{algorithmoutline}

\begin{proof}[Proof of \thmref{thm:recovery}]
The assertion is immediate if all points are fixed. Otherwise
construct the trees on the nonsingleton orbits and choose $N$
as in \secref{sec:blockmain}. We verify that each round of
\algref{alg:recovery} either strictly enlarges $H$ within $P$
or terminates with $H=P$.

Step 1 can only enlarge $H$ within $P$, by
\lemref{lem:ordinarytest}. In step 4, \lemref{lem:acceptmain}
with $\Gamma=P$ tests for a lift in $P\cap Q$ on the
original points. Any lift found lies outside $H$ because
its image is outside $J=\tau H$. Thus $H_{\rm in}\le H\le P$
is preserved even when the local choices have no relation to
an enlargement of $H$.

Suppose, towards a contradiction, that a round ends without
an enlargement although $H<P$. By \lemref{lem:ordinarytest},
step 1 gives \eqref{eq:stoppedmain}. For $a,K,L$ as in \eqref{eq:firstmain},
\lemref{lem:forcefirstmain} implies that batch $a$ is
nonordinary for $L$. By \propref{prop:localmain},
\lemref{lem:saturatemain} and \propref{prop:readmain}, step 2
includes the local group and the diagonal product arising from
$L$. Fix this choice. By \lemref{lem:witnessmain} it passes
all the tests and gives a subgroup $L_0\le P$ satisfying
\[
              \tau L_0=G>J,\qquad L_0\cap\tau^{-1}J=H .
\]
We keep this $L_0$ fixed for the entire descent.

We claim that at each stage of step 3 some candidate contains
the image of $L_0$. Initially this follows from $\tau L_0=G$.
Taking the full preimage across the remaining small kernel
at $a$ preserves the inclusion. Suppose it holds immediately
above a subsequent batch.
\begin{enumerate}
\item If the batch is ordinary for $L_0$, one of the listed
overgroups contains its local image. This includes the case
of a position batch. By \lemref{lem:treeorder} the full
preimage with these independent local groups contains the
required image. At small layers we take full preimages, and
at large layers \thmref{thm:ordinarylower} preserves the inclusion.
\item If the batch is nonordinary for $L_0$, its missing
simple group occurs on the list of \propref{prop:localmain}.
By \thmref{thm:missinglower} the types agree, the tests on
projections and kernels admit the choice induced by $L_0$,
and at least one of the resulting groups contains its image.
\end{enumerate}
This proves the claim. At the end there is a candidate $Q$
with $L_0\le P\cap Q$. It follows that $\tau(P\cap Q)=G$.
In particular the single generator of $G$ outside $J$ used
in step 4 has a lift, contrary to termination.

Each strict enlargement at least doubles the order of $H$. There are therefore at most
$1+\lfloor\log(d!)\rfloor$ rounds, including the final
one. By \eqref{eq:budgetmain} the number of ordinary choices
in step 1 is $M^{O(1)}$. For step 2 there are at most
$d^{O(1)}$ choices in total, including the batch, the local
group and the $(m|I|)^{O(1)}$ extensions. This bound occurs
once per round.

Fix such a choice. At a subsequent letter batch with $m'$
letters there are at most $(m')^{C}$ continuations, for an
absolute $C$ covering both cases of the induction. Refining
an ordinary batch introduces no further choices, and a
position batch gives at most one continuation. Consequently
at each depth the number of candidates is at most
\[
           d^{O(1)}\prod_O\prod_{j\text{ in }O}m_j^C
                   \le d^{O(1)} M^C .
\]
The list bounds are imposed on every candidate, including
those for which no $L_0$ exists. Failure of any required
homomorphism, inclusion, index, order, table or projection
test discards that candidate. Summing over the polynomial
number of levels preserves the bound up to a polynomial
factor in $d$.

It remains to bound the work on an individual candidate.
A subgroup in an intermediate quotient is represented by
its full preimage in the original permutation group. Adding
a local group below the exposed action leaves the preceding
projection unchanged. We can therefore recompute the maps
at each step from the original tree and the current generators.
Keeping a generator only when it lies outside the group
generated by its predecessors leaves at most $\log(d!)$
generators. Word calculations use shared expressions as in
\secref{sec:permutation}, and we evaluate the corresponding
permutations before passing to the next step.

In particular the refined series have length at most
$\log(d!)$. Auxiliary representations have size bounded by
a fixed polynomial in $d$ and are used only within the
current computation. The algorithms on layers and the
comparisons in \secref{sec:descentmain} use
\eqref{eq:acceptmain}, \secref{sec:comparisons} and operations
on known groups, independently of \thmref{thm:recovery}.
Every query to $P$ is on the original points at cutoff at
most $N=\max(2,d)^\alpha$. The choice of constants in
\secref{sec:blockmain} gives an absolute exponent for the
cost per candidate. Together with the preceding count this
proves the theorem.
\end{proof}

\section{Proof of the main theorem}\label{sec:closure}

We now have both ingredients for the reduction of
\secref{sec:twoorbits}. The recovery theorem gives a
polynomial bound when the orbit product is small. The
one-sided intersection theorem lets us use that bound
successively on pairs of orbits, retaining all conditions
already imposed.

\begin{corollary}\label{cor:transitive}
The $2$-closure of a transitive permutation group given by
generators can be computed in deterministic polynomial time.
More generally, the conclusion of \thmref{thm:recovery} gives
a polynomial-time algorithm for a bounded number of point orbits
whenever the required queries can be answered in polynomial time.
\end{corollary}
\begin{proof}
In the transitive case put $P=H_{\rm in}^{(2)}$ and color
the ordered pairs by their $H_{\rm in}$-orbits. For a query
group $J$, the intersection $J\cap P$ is the stabilizer of
this coloring in $J$, computable by \thmref{thm:smallint}(iii).
The orbit product in \thmref{thm:recovery} is $M=d$.
For at most $k$ point orbits the bound follows from
$M\le\max(1,d)^k$.
\end{proof}

\subsection{Restriction to pairs of point orbits}\label{sec:crossmain}

Write $D$ for the current subgroup of $D_0$ in
\eqref{eq:initialproduct}, so $A\le D\le D_0$.
For $i<j$ use the original $A$-orbits to define
\begin{equation}\label{eq:jointmain}
 C_{ij}=\{g\in\pi_{ij}D:(gx,gy)\in A(x,y)
                              \text{ for }x\in O_i,\ y\in O_j\}.
\end{equation}

\begin{algorithmoutline}{alg:main}{Computing $A^{(2)}$ from generators of $A$}
\begin{enumerate}
\item Compute the orbits of $A$ on $Y$ and $Y^2$. Use
\corref{cor:transitive} on each $O_i$ to form $D=D_0$.
\item For each $i<j$ in turn, compute $C_{ij}$ by
\algref{alg:recovery} with $H_{\rm in}=\pi_{ij}A$. Answer each
query $J$ by stabilizing the coloring of $O_i\times O_j$ in
$J\cap\pi_{ij}D$. Before proceeding to the next pair, replace
$D$ by the full preimage of $C_{ij}$ in $D$ and shorten its
generating set.
\item Return the resulting generators of $D$.
\end{enumerate}
\end{algorithmoutline}

\begin{proof}[Proof of \thmref{thm:main}]
The answer is trivial for $|Y|\le1$. We show by induction
that $D$ consists of all elements of $D_0$
preserving the orbits on the pairs considered so far. In
particular $A\le A^{(2)}\le D$. This holds initially by
\eqref{eq:initialproduct}. At the iteration for $i,j$ we have
\[
        \pi_{ij}A\le C_{ij}\le\pi_{ij}D
             \le (A^{O_i})^{(2)}\times(A^{O_j})^{(2)} .
\]
The two point orbits of $\pi_{ij}A$ are $O_i,O_j$ and the
induced groups are $A^{O_i},A^{O_j}$, irrespective of the
kernel of restriction on $A$. Thus \eqref{eq:recoverypromise}
holds. For a query $J\in\calC_B$, \thmref{thm:intersectionmain}
computes $J\cap\pi_{ij}D$. This group belongs to $\calC_B$
by \lemref{lem:monotone}, so \thmref{thm:smallint}(iii) gives
its subgroup preserving the cross colors, namely $J\cap C_{ij}$.

To form the full preimage, take generators of
$\ker(\pi_{ij}|_D)$ together with one lift in $D$ of each
generator of $C_{ij}$. Indeed, multiplying any member of the preimage by
a suitable word in the lifts brings it into the kernel.
Since reversal of an ordered pair commutes with $A$, the
condition on $O_i\times O_j$ also imposes the condition on
$O_j\times O_i$. This proves the induction step. At termination
\eqref{eq:definition} gives $D=A^{(2)}$.

For a call on $d_{ij}=|O_i|+|O_j|$ points we have
\begin{equation}\label{eq:twoboundmain}
             M=|O_i||O_j|\le d_{ij}^2/4\le |Y|^2/4 .
\end{equation}
There are $t$ initial computations with $M\le|Y|$ and
$\binom t2$ subsequent calls. Each oracle uses only the
current generators and the original coloring. In particular
the cost of preparing these generators is incurred once per
pair of orbits, independently of the number of queries.
The cutoff is at most $\max(2,|Y|)^\alpha$ throughout.
Kernels and lifts are computed in degree $|Y|$, and we retain
at most $\log(|Y|!)$ generators after each iteration.
This proves the polynomial bit bound.
\end{proof}

\subsection{Simultaneous constraints and higher closures}\label{sec:longer}

For $S\subseteq\{1,\ldots,t\}$ put $U_S=\bigcup_{i\in S}O_i$
and let $\pi_S$ denote restriction to $U_S$.

\begin{corollary}[Local constraints]\label{cor:localconstraints}
Let $A\le D\le D_0$ be given by generators. For each set $S$
in a list of nonempty subsets of $\{1,\ldots,t\}$ suppose
$\pi_S A\le C_S\le\Sym(U_S)$ is given by generators or by
intersection access as in \thmref{thm:recovery} on $U_S$.
Generators of
\[
                D\cap\bigcap_S \pi_S^{-1}(C_S)
\]
can be computed in deterministic time polynomial in the input
length, $|Y|$ and $\max_S\prod_{i\in S}|O_i|$, counting oracle
calls. In particular the time is polynomial for bounded $|S|$
and uniformly polynomial-time access.
\end{corollary}
\begin{proof}
For the empty list return $D$. Otherwise, at each iteration
apply \thmref{thm:recovery} with lower group $\pi_S A$ and
target $C_S\cap\pi_S D$. The latter satisfies
\eqref{eq:recoverypromise} because $\pi_S D\le\pi_S D_0$.
To answer a query intersect first with $\pi_S D$ by
\thmref{thm:intersectionmain}, then with $C_S$ by the same
theorem or the given access. Taking the full preimage in
the current $D$ imposes exactly this constraint. Summing
over the list gives the claimed bound.
\end{proof}

Since entries may repeat, padding a tuple gives
$A\le A^{(k+1)}\le A^{(k)}\le A^{(2)}$ for $k\ge2$.

\begin{corollary}\label{cor:higher}
For each fixed $k\ge2$ there is a deterministic polynomial-time
algorithm computing generators of $A^{(k)}$ from generators of
$A\le\Sym(Y)$.
\end{corollary}
\begin{proof}
Compute $D=A^{(2)}$ by \thmref{thm:main}. For each nonempty
$S$ of size at most $k$ take $C_S=(\pi_S A)^{(k)}$. We need
only intersection access to this group. Color $U_S^k$ by
the orbits of $\pi_S A$ and stabilize the coloring in the
query group by \thmref{thm:smallint}(iii).

Every tuple in $Y^k$ belongs to some $U_S^k$ and its
$\pi_S A$-orbit there is its $A$-orbit. The group computed
by \corref{cor:localconstraints} is therefore $A^{(k)}$.
For $Y\ne\varnothing$ each table size and each orbit product
are at most $|Y|^k$. There are at most $t^k$ sets $S$,
as is seen by listing their indices in increasing order and
repeating the last index to obtain length $k$. For the
empty set the group is trivial.
\end{proof}

Both steps can be strict. For $A=\Alt(4)\times\Alt(5)$
on disjoint sets of four and five points,
\[
 A^{(2)}=\Sym(4)\times\Sym(5),\qquad
 A^{(3)}=\Alt(4)\times\Sym(5),\qquad A^{(4)}=A .
\]
On $m-2$ of $m$ points one can reverse parity by swapping
the two unused images, whereas $m-1$ images determine the
permutation. The factors act independently.

For even arity there is also a direct reduction to
\thmref{thm:main}. Let $\Delta_r A$ act on $Y^r$ by applying
the same element of $A$ in every coordinate. Then
\[
                 (\Delta_r A)^{(2)}=\Delta_r(A^{(2r)})
                    \qquad(r\ge1).
\]
For $u,v\in Y^r$ each relation $u_i=v_j$ is a union of pair
orbits of $\Delta_r A$. The relations with $i=j$ force every
element of the left-hand side to act coordinatewise. Each
coordinate map is a permutation by surjectivity, and the
relations with $i\ne j$ force these permutations to agree.
The pair condition is now exactly the orbit condition on the
concatenation of $u$ and $v$. Restricting to constant tuples
gives generators on $Y$.

With \hyperref[disc:scope]{AI assistance} we checked the case
$r=2$ for all groups of degree at most six and verified the
orders in \secref{sec:twoorbits} by enumerating all $120^3$
triples of permutations.

\phantomsection\label{disc:scope}
\pdfbookmark[1]{AI Disclosure}{disclosure}
\section*{AI Disclosure}
We used our agent framework, which includes GPT-Astra and Gemini-Neon,
to help design the algorithm and develop and check the proofs.
In particular, the agents assisted with the intersection algorithms,
the recovery of diagonal actions and the running time analysis in
Sections~\ref{sec:comparisons}--\ref{sec:closure} and
Appendices~\ref{app:affine}--\ref{app:diagonals}. They also helped us
search for counterexamples, check references, implement finite group
tests and draft, revise and typeset the manuscript, including
Sections~\ref{main:problem} and~\ref{sec:overview}.
The authors take full responsibility for the accuracy, originality
and integrity of the paper, including its proofs and references.

\beginproofs
\section{Affine transporters}\label{app:affine}

We reduce the transporter problem for an affine action to
coset intersection in the given group (\thmref{thm:givenint}).
We first treat the case in which a normal series bounds the
orders of the factors and of the groups induced on them by
conjugation. In that case we obtain the transporter directly
(\thmref{thm:fixedpoint}).

\subsection{Permutation groups and their sections}\label{sec:permutation}

A quotient of a permutation group need not have a convenient
faithful action on points. We describe calculations with
quotients using the original permutation representation,
and with matrix algebras using bases over the ground field
without enumerating the vectors.

All groups are finite and act on the left. We write
\[
   \Iso_G(x,y)=\{g\in G:gx=y\},\qquad G_x=\Iso_G(x,x).
\]
If the transporter $\Iso_G(x,y)$ contains $g$ then it is the
coset $gG_x$, so an answer consists of either the empty set
or a representative $g$ and generators of $G_x$. To impose
several conditions in succession, suppose the preceding
conditions have given $sH$. The next one, $gx=y$, amounts
to comparing $x$ with $s^{-1}y$ in $H$. On a product we
allow permutations of coordinates with bijections between
the corresponding sets. For a coloring $c$ we use $(gc)(z)=c(g^{-1}z)$.

\lead{Taking a union}
Suppose a nonempty transporter is the union of cosets $s_iH_i$.
For any one representative $s$ its source stabilizer is
\begin{equation}\label{eq:union}
                 \angles{H_i,\,s^{-1}s_i:i}.
\end{equation}
Indeed each displayed generator fixes the source, and the group
they generate contains $s^{-1}g$ for every $g$ in the transporter.
The same formula applies to right cosets after conjugating the
subgroups. If the search imposes only a necessary condition, the
formula gives the transporter for that condition.

\lead{Permutation operations}
A permutation of degree $d$ is specified by the $d$ images. We use
the deterministic algorithms of \cite[Theorem~3.1]{LM} for orbits,
blocks, order, membership, words in generators, derived series and
actions specified on generators, and the composition series algorithm
of \cite[Section~6]{Comp}. Costs are polynomial in the explicit degrees
and bit lengths. Here and below a word can share subexpressions. We give
details about the use of these operations in quotients.

Fix a base consisting of all points in order. At row $i$ take
representatives $r_x$ for the possible images of point $i$ after
fixing the earlier points, with $r_i=1$. Sifting at the row removes
$r_x$ on the left. To construct the rows start with identity entries.
Sift the original generators, their inverses and, from row $i$,
all products $h r_x$ with $h$ an entry of row $i$ or a later row, or
its inverse. Insert a remainder when its required entry is missing
and repeat the checks. There are at most $d^2$ insertions. At
termination the row is closed on images under the generators there
and below. By inserting consecutive representatives along a walk,
the elements $r_{h x}^{-1}h r_x$ generate the next stabilizer.
Induction gives the complete chain. The same argument gives an orbit
and a stabilizer in any specified action, in time polynomial in the
size of the orbit if equality and the generator steps are available.

\begin{lemma}\label{lem:sectioncalculus}
In a section $\Gamma/Z$ of a permutation group one can perform the following
operations in deterministic polynomial time with subgroups specified
by their full preimages in $\Gamma$.
\begin{enumerate}
\item Compute orders, membership, words, normal closures, a presentation
with shared words, and intersection when one subgroup normalizes the other.
In the last case one can factor an element of the product.
\item Compute kernels and lifts for a map to another such section
specified by generator images, with lifts requested only in the image.
Compute a basis and coordinates in an elementary abelian section.
\item Enumerate a subgroup of given polynomial order, or cosets of a
given subgroup of polynomial index, retaining representatives. These
two bounds are in the respective groups where enumeration is performed.
\end{enumerate}
\end{lemma}

\begin{proof}
For the presentation record a relation for every successful final
sift above and record each entry by its defining expression.
Multiplying a collected form on the left by one generator can now be
collected again row by row. At each row the remainder word uses only
lower entries. This proves that the presented order is at most the
product of the row sizes. Surjectivity gives equality. Eliminate the
extra entries by their stored expressions and set generators of the
denominator equal to one for a quotient. Any change of generating set
uses words in both directions and the corresponding defining relations.
All substitutions use circuits of products and inverses. A normal
closure is computed by adjoining conjugates by generators until the
order stops growing. There are at most $\log |\Gamma|$ strict increases.

For $A$ normalizing $C$, present $AC$ on both lists. Delete the $C$
letters in the relators and take their normal closure $W$ in $A$.
Reduction modulo $C$ gives $W\le A\cap C$. Conversely killing $C$
and taking the images of the $A$ letters in $A/W$ respects the
presentation. Thus $A\cap C\le W$. Deleting $C$ letters in a word
for an element of $AC$ gives an $A$ representative modulo $C$.
This also proves the assertion in a quotient on taking full preimages.

For a map, include the paired generators and all generators of the
target denominator in the second coordinate alone, in a direct product
on disjoint point sets. Intersect with the subgroup requiring the
second coordinate to be in that denominator. The latter subgroup is normal
in the ambient product of the two numerators and hence normalized
by the paired group. The preceding deletion argument gives both
kernels and lifts. Equivalently, lift each generator of the image and
substitute in a membership word. For an elementary abelian section
of exponent $p$, adjoin generators to its denominator greedily whenever
the order increases. This gives a basis. Exponent sums modulo $p$ in
a membership word give the coordinates. The kernel of a map to such
a space can be read one coordinate at a time, by translations on $p$
points. Enumeration uses the multiplication or coset orbit and
membership in the denominator. Recompress after each operation by
the original chain.
\end{proof}

In particular an image specified by its kernel is always available as
a section. For a subgroup of this image we keep the whole preimage,
including that kernel. For a map between two small tables, or to a
table, the regular action is available. When a matrix action of large
degree as a permutation action is specified, we give separate algorithms
for its kernel. We never infer an algorithm for arbitrary subgroup
intersection from \lemref{lem:sectioncalculus}.

\lead{Sizes and descriptions}
The order of an element of $\Sym(d)$ is the least common multiple of
its cycle lengths. Every prime power dividing that order is at most
$d$. The same bound passes to all sections and to direct products
of groups with that bound. Denote any available such bound by $R$.
The bit length of a group order and the number of strict steps in a
subgroup chain are polynomial in the original degree. We store new
generators in the original permutation representation, together with
their actual matrices or table values when appropriate. A direct
product uses the sum of the degrees. A change of representation in a
chain of calls is evaluated on the new generators before the next
call. This convention will also apply to auxiliary groups with
nonfaithful actions.

\subsection{Finite fields and invariant subspaces}\label{sec:algebra}

In this subsection time is polynomial in the characteristic $p$, the
degrees of all displayed fields over $\FF_p$ and the matrix sizes.
A field can be specified by a basis and its multiplication. We use
the elementary facts that finite fields of a given order are
isomorphic, their multiplicative groups are cyclic, and the embeddings
of a degree $e$ extension into an algebraic closure are the $e$ powers
of the relative Frobenius. Fields and their algebras in the algorithms
have explicit bases over the prime field.

\lead{Splitting and norm equations}
In a commutative algebra the subspace $x^p=x$ is obtained by linear
equations. For a nonscalar solution the elements
$1-(x-a)^{p-1}$, $a\in\FF_p$, are orthogonal idempotents summing
to one, at least two of them nonzero. This follows by reduction
modulo $X^p-X$. A sufficiently high Frobenius kernel finds the
nilpotents. Applied to the polynomial quotient algebra, these tests
and Euclidean division give factorization. More explicitly, the
nilpotents give the ideal of the product of distinct irreducibles
modulo the input polynomial. Lift that ideal by taking a gcd with
the polynomial, factor the resulting square-free product by the
idempotents, and determine multiplicities by division. On a product
of fields the fixed subspace has one prime-field coordinate for
each factor. This includes the case of inseparable input.

A center factor already supplies an extension of its field, and
all other factors of the same degree can be embedded there by
factoring the successive minimal polynomials in a tower of generators.
The tower is obtained by adjoining a basis element outside the current
subfield until the whole field is reached. At any step any embedding
of the intermediate field extends. When we explicitly enumerate
fields of order at most a numerical bound, enumeration of monic
polynomials of the required degree over the prime field suffices.

\begin{lemma}\label{lem:norm}
Given $K/F$ of finite fields and $c\in F^\times$, one can find
$u\in K^\times$ with norm $c$ in the above time.
\end{lemma}
\begin{proof}
Use the tower of prime degrees obtained by taking fixed spaces of
Frobenius powers. Norms compose. Suppose $[K:F]=\ell$ is prime,
$|F|=Q$. If $\ell$ is prime to $Q-1$, use an $\ell$th root in $F$.
Otherwise start with a nonidentity $\ell$th root of unity in $K$
and take $\ell$th roots there as long as possible. Each step
increases the order by a factor of $\ell$. By cyclicity the last
element $z$ has order the full $\ell$-part of $|K^\times|$.
Its norm $z^{(|K|-1)/(Q-1)}$ has order the full $\ell$-part of
$Q-1$. Among $0\le i<\ell$ there is a choice with
$c/N(z)^i=w^\ell$ in $F$. Return $z^i w$. All factorizations have
degree at most $\ell$ and the number of root extractions is at most
$\log |K|$. In particular this argument works for $\ell=2$ in odd
characteristic, when the norm of a root of an irreducible $X^2-c$
is $-c$.
\end{proof}

All algebras below are associative and unital. A prime denotes the
commutant in the stated endomorphism algebra. We recall the necessary
algorithmic form of the structure of finite algebras.

\begin{lemma}\label{lem:algebra}
Given generators of a matrix algebra $A$ over a finite field $k$,
one can compute its radical, a complete system of primitive
orthogonal idempotents, matrix units in every simple component of
the semisimple quotient over its center, and a composition flag on
the given module. The work is polynomial in $p$, $[k:\FF_p]$ and
the explicit input sizes.
\end{lemma}

\begin{proof}
Obtain a basis by closing a linearly independent list under
multiplication by generators. Include a basis of $k$ acting by
scalars and work over $\FF_p$. This does not change the invariant
$k$-subspaces. Write $n$ for the prime-field dimension of the module.

\lead{Removing the radical}
For the proof only, extend scalars to an algebraic closure and take a
composition flag. On a simple factor $S$ the image is the full matrix
algebra. Indeed every commuting operator is scalar by its eigenspace.
The orbit of a nonzero vector under the algebra is all of $S$. If the
images of $j-1$ independent vectors can be prescribed, operators killing
them send a further independent vector either onto $S$ or to zero.
In the latter case its image is a linear function of the first $j-1$
images, each summand a commuting operator. This contradicts independence
on applying the identity. This proves the assertion by induction.
A simple module for a full matrix algebra is the column module, by
applying the matrix units to a vector fixed by the first diagonal unit.
Group the factors by their kernels, with projections $\phi_j$ and
multiplicities $m_j$. Distinct kernels are comaximal maximal two-sided
ideals. The simultaneous projection is onto the product, by multiplying
elements which are identity in one chosen factor and zero in one other.

Write $c_i(a)=[t^i]\det(1+ta)$. Starting with $I_0=A$, form
\[
 I_{h+1}=\{a\in I_h:c_{p^h}(ab)=0\text{ for all basis elements }b\in A\}
                    \qquad (p^h\le n).
\]
After scalar extension $I_h$ is the common kernel of the factors
with $\nu_p(m_j)<h$. Indeed the determinant along the flag is
$\prod_j\det(1+t\phi_j(ab))^{m_j}$. For $a\in I_h$ its coefficient
of $t^{p^h}$ is
\[
 \left(\sum_{\nu_p(m_j)=h}
      (m_j/p^h)\tr(\phi_j(a)\phi_j(b))\right)^{p^h}.
\]
On prime-field inputs this is equal to the quantity in parentheses.
Thus computing the coefficients on bases gives linear equations,
whose scalar extensions use the indicated trace pairing. Each weight
is nonzero in the field. Surjectivity and the matrix units give the
induction. The last kernel $J$ lowers the flag, so $J^n=0$.
The quotient over the algebraic closure is a product of full matrix
algebras, so $J=\rad A$. Characteristic polynomials here require
only polynomial arithmetic, for example by fraction-free elimination.

\lead{Constructing matrix units}
Split the center of $A/J$ by the Frobenius test. In a component $C$
with center $L$, Frobenius is transitive on the absolute center
idempotents, since an orbit sum descends. Thus $C$ has dimension
$d^2$ over $L$ and becomes $\Mat_d$ after extending $L$ to the
algebraic closure. Indeed the absolute matrix factors have equal
degrees, their number is $[L:\FF_p]$, and projection onto any one
is surjective.

Find a nontrivial idempotent if $d>1$. Start with a subfield
$K=L$ of $C$. If $r=[K:L]$, over the algebraic closure the $r$
embeddings give eigenspaces of equal dimension $d/r$, again by
Frobenius. The centralizer of $K$ has dimension $d^2/r$ over $L$,
by the block diagonal description after extension. For $r<d$ choose
a commuting element $x$ outside $K$. In $K[x]$ split by idempotents
or find a nonzero nilpotent by the Frobenius test. If neither occurs,
$K[x]$ is a field. In fact a nonzero nonunit would be nilpotent or
give a nontrivial projection onto the stable image of multiplication,
by the relatively prime factors of its minimal polynomial. In the
field case increase $K$.

If $r=d$, choose a prime $\ell\mid d$, let $F$ have index $\ell$
in $K$, and let $\sigma$ generate $\Gal(K/F)$. Solve
\[
             t x=\sigma(x)t\qquad(x\in K)
\]
linearly in $C$. Over the algebraic closure the solutions have one
allowed entry in each column and row, between the corresponding
eigenlines. Hence a nonzero solution exists over $L$, and it uses
every allowed entry by Frobenius transitivity. It is invertible.
Then $t^\ell\in K^\times$ by the centralizer dimension, and
$t^\ell\in F^\times$ since it commutes with $t$.
Use \lemref{lem:norm} to find $u$ with $N_{K/F}(u)=t^\ell$.
Then $v=u^{-1}t$ satisfies $v^\ell=N_{K/F}(u)^{-1}t^\ell=1$.
The supports of $1,v,\ldots,v^{\ell-1}$ on the eigenlines are
disjoint. Thus $1-v$ is a nonzero nonunit, annihilating their sum.

For any nonzero nonunit $y$ so found solve $yzy=y$ in $C$.
A solution exists over the algebraic closure by taking a section
on the image, hence over $L$ by linearity. Then $yz$ is a
nontrivial idempotent. Split and repeat in the two corners, which
become full matrix algebras of smaller complementary ranks.
There are at most $2d-1$ nodes. Primitive corners now have dimension
one over $L$. For each diagonal unit $e_i$ choose a nonzero element
of $e_iCe_1$ and its inverse between the corners in $e_1Ce_i$,
by solving for the product $e_1$. Their reverse product is $e_i$.
Products through the first corner give all the matrix units.

\lead{Returning to the module}
A lift $a$ of an idempotent modulo $J$ gives an idempotent $a^{p^h}$
for $p^h\ge n$, since $(a^2-a)^{p^h}=0$. Lift the next unit in the
complementary corner. Primitivity is preserved, since a nilpotent
ideal contains no nonzero idempotent and the same lifting applies
in any corner. On each layer of $J^iV$ modulo $J^{i+1}V$ choose
a nonzero vector in the image of a primitive unit. The submodule it
generates is simple, being a nonzero image of a minimal left ideal
of $A/J$. Take the quotient and continue. This gives the flag.
Every calculation used an explicit subspace of an algebra of
polynomial dimension.
\end{proof}

\begin{lemma}[A common change of basis]\label{lem:units}
Let $A\le\End_k V$ be a unital algebra. For lists of subspaces
$C_i,C'_i\le V$ one can find $u\in A^\times$ with $uC_i=C'_i$ for
every $i$, or decide that there is none, within the bounds of
\lemref{lem:algebra}.
\end{lemma}
\begin{proof}
Test the dimensions and write $M(C,C')$ for the space of $a\in A$
with $aC_i\le C'_i$ for all $i$. On $V\oplus V$ take the algebra
\[
        \begin{pmatrix}M(C,C)&M(C',C)\\ M(C,C')&M(C',C')\end{pmatrix}.
\]
Decompose each diagonal identity into primitive orthogonal units.
These are still primitive in the whole algebra, since their corners
are unchanged, and modulo the radical by corner lifting. In the
semisimple quotient each lies in one simple component and has rank
one there. A unit giving the desired equivalence and its inverse
give inverse corner maps, so the counts from the two sides in each
component must agree. Conversely, for opposite units $e,f$ in one
component there are $x\in fM(C,C')e$, $y\in eM(C',C)f$ whose product
$yx$ is nonzero modulo the radical. Use a pair of basis elements,
which exists by bilinearity and surjectivity on the two corners.
The reverse product is also nonzero modulo the radical by rank one.
The products are therefore invertible in their corners, so $x$
maps $eV$ bijectively to $fV$. Pair the units within each component
and sum the resulting $x$. The sum is invertible on $V$ and lies in
$M(C,C')$. Its inverse belongs to $A$, for example by the minimal
polynomial. This uses a single operator for all the conditions.
\end{proof}

\lead{Semisimple actions}
We use the following consequences also for projective actions.
Choose any representative of each projective matrix. Changing a
representative by a scalar in the ground field does not affect the
generated algebra, its invariant subspaces or its conjugation action.
For a normal subgroup of an irreducible group, the translates of
one simple submodule span the whole module, so restriction is
semisimple. This argument allows an ambient semilinear action, with
the restricted subgroup linear. Equivalently, for a normalized algebra
its radical image is invariant and is proper by nilpotence, hence
zero in the irreducible case. The isotypic components, namely the
sums of the simple submodules of each type, are the images of the
primitive central idempotents. They are permuted transitively.
For a simple module the algebra is the full matrix algebra over
the endomorphism field. Taking that field as scalars makes the
module absolutely irreducible without changing its set of vectors.

For a semisimple algebra $\calE$ acting on $V$, matrix units in each
component give $V_i=L_i^{a_i}\otimes_{L_i} L_i^{b_i}$ with $\calE_i$
acting as all matrices on the first space. The commutant acts as all
matrices on the second, since it commutes with the center and the
matrix units. In particular $\calE''=\calE$. If there is just one component,
\begin{equation}\label{eq:dimensions}
       \dim_k \calE\cdot\dim_k \calE'=(\dim_k V)^2 .
\end{equation}
Two commuting semisimple algebras generate a semisimple algebra.
Their product is an image of their tensor product, which over an
algebraic closure splits into full matrix algebras, as finite fields
are separable. All these decompositions are effective by
\lemref{lem:algebra}. A center-fixing automorphism of a full matrix
algebra is inner. If $f_{ij}$ are the images of the matrix units
and $0\ne v\in\im f_{11}$, use the basis $f_{i1}v$. Consequently
a normalizer of such an algebra over the ground field acts as a
tensor product on its two spaces. If the center is extended, first
remove the common field automorphism on both spaces. When factors
are permuted use this description after identifying their bases.

\begin{lemma}[Central splitting]\label{lem:split}
Let $V$ be absolutely irreducible under a linear or projective
linear group over $k$. Suppose it normalizes an algebra $\calE$ with
center of dimension $t>1$ over $k$. Over an extension $k'/k$ of
degree at most $t$, $V$ splits as a direct sum of $t$ summands of
equal dimension permuted transitively. The stabilizer of a summand
acts absolutely irreducibly there. If a semilinear group also
normalizes $\calE$, all extensions of its field maps preserve the family
of summands.
\end{lemma}
\begin{proof}
The algebra is semisimple, and the center fields of its components
all have the same degree $e$ by transitivity. Take $[k':k]=e$ and
use the $t$ central idempotents after splitting. Over an algebraic
closure any proper orbit sum would be invariant. A proper nonzero
invariant subspace in a summand under its stabilizer would likewise
give a proper nonzero invariant sum of translates. The construction
of the family uses only the center and extension of scalars.
\end{proof}

\subsection{Normal sections and their coordinates}\label{sec:chief}

A chief factor of $G$ is a section $N/K$ with both terms normal in
$G$ and no intermediate $G$-normal term. Such a factor is elementary
abelian or a direct power of a nonabelian simple group, with the
factors conjugate in $G$. To see this, take a minimal normal subgroup
of $N/K$ and all its $G$-conjugates. Distinct ones commute and they
generate. In the abelian case use characteristic subgroups. In the
other case each has trivial center, so the product is direct, and
each is simple by minimality.

\begin{lemma}\label{lem:subnormal}
The normal closure of a subnormal subgroup of prime order $p$ is
a $p$-group. Distinct subnormal nonabelian simple subgroups commute.
One can construct a chief series through a specified normal subgroup
in the setting of \lemref{lem:sectioncalculus}. For a given
nonabelian chief factor one can also find the individual simple
factors and the conjugation maps between them.
\end{lemma}
\begin{proof}
The largest normal $p$-subgroup is characteristic, since products of
normal $p$-subgroups are normal $p$-subgroups. Apply this observation
up a subnormal chain. If a subnormal nonabelian simple $S$ is not
contained in a normal subgroup $\Gamma$, then $S$ centralizes $\Gamma$.
This is immediate for $S$ normal. Otherwise take a proper normal
$L$ containing $S$ as a subnormal subgroup. By induction $S$
centralizes $\Gamma\cap L$, as do its conjugates. For $d\in \Gamma$ the
differences $s^{-1}dsd^{-1}$ lie in $Z(\Gamma\cap L)$ and define a
homomorphism of $S$ there. This map is trivial by perfectness.
Now compare $S$ with a second subnormal simple subgroup by moving
down a subnormal chain for the second until the groups coincide
or the assertion applies.

In a prescribed nontrivial normal section take the first nontrivial
term from the bottom of the image of a composition series of the
numerator. It is simple and subnormal. In the nonabelian case its
distinct conjugates generate their direct product and are transitive
under the ambient group. Every normal subgroup of a product of
nonabelian simple groups is a product of some of the factors, as is
seen by commuting with one factor at a time. Hence the product is
minimal normal. Find the conjugates by orbit search, testing equality
on generators modulo the denominator. There are at most $\log |G|$
of them. An element of the product is written on the lifted lists
and denominator, so every component can be read. In the abelian
case take the normal closure $U$ of the simple term. Repeatedly
replace $U$ by $U^p[U,U]$ until the next term is trivial. To do
this take the derived subgroup and the $p$th powers of the
generators, which suffice modulo that subgroup. A nontrivial
finite $p$-group has a quotient of order $p$, so the last nontrivial
term is elementary abelian. Use \lemref{lem:algebra} for the
conjugation module to select a minimal normal subgroup. Passing to
the next quotient proves the assertion. If computing in a table of
order $b$, a composition series can alternatively be obtained by
trying the normal closures of individual nonidentity elements, then
recursing on a proper nontrivial normal subgroup and its quotient.
There are at most $\log b$ leaves.
\end{proof}

We often need only the first nontrivial \emph{projective} image
inside a normal subgroup. Scan a chief series in that subgroup
invariant under the full normalizing group, starting at the bottom.
Test scalar action on generators. The first nontrivial image is
isomorphic to that entire chief factor since the scalar test gives
a normal kernel. This avoids computing an arbitrary matrix kernel
before splitting. In a representation on a multiplicity space
perform the scalar test there.

\begin{lemma}[Subdirect products]\label{lem:strips}
Let $S$ be a subgroup of $\prod_{i\in I} T_i$ for isomorphic
nonabelian simple groups $T_i$. On the coordinates where the
projection is full, its image is a product of diagonal subgroups on
disjoint supports, using isomorphisms between the factors.
This image and the joint projection on the remaining coordinates
occur independently in $S$. On the full coordinates the partition
is given by equality of projection kernels.
\end{lemma}
\begin{proof}
Insert full projections one at a time. The kernel on the earlier
ones projects onto the new simple group or trivially. In the latter
case the map to the new group factors through the preceding product
and is an isomorphism on just one simple factor. This proves the
description and the criterion using kernels. On the other coordinates,
filter by successive kernels. The factors of this filtration have
orders less than $|T_i|$, and the same holds for the induced
filtration in any quotient. Thus there is no nontrivial common
quotient with the first product. In a subdirect product of two
groups, factoring each by the elements occurring alone gives
isomorphic quotients, by the given pairing. These quotients must
therefore be trivial.
\end{proof}

\begin{corollary}\label{cor:lognames}
If $T^a$ acts faithfully and transitively on $s$ points, with $T$
nonabelian simple, then $2^a\le s$. If a point stabilizer has $j$
proper projections, then in fact
\[
                s\ \ge\ \mu(T)^j |T|^{(a-j)/2},
\]
where $\mu(T)$ denotes the least index of a proper subgroup.
If some projection is full, $s\ge |T|$.
\end{corollary}
\begin{proof}
No individual factor can lie in a point stabilizer, since it is
normal and the action is faithful and transitive. Thus each diagonal
support in \lemref{lem:strips} has size at least two. Its contribution
to the index is $|T|^{h-1}$ for size $h$. Each proper projection
contributes at least $\mu(T)$.
\end{proof}

\begin{lemma}[A coordinate detecting a chief factor]\label{lem:witness}
Suppose $K$ embeds in a product with coordinate kernels $Z_i$.
For every chief factor $U/V$ of $K$ there is an $i$ with
$[Z_i,U]\le V$. If $U/V$ is nonabelian, this choice can be made
with $U\cap Z_i\le V$.
\end{lemma}
\begin{proof}
Starting at $K$, intersect successive $Z_i$. At the first step
where the intersection with $U$ ceases to map onto $U/V$, its
image becomes trivial by normality. Commuting $Z_i$ with the previous
intersection inside $U$ gives elements of the new intersection.
Since $Z_i$ thus centralizes the full image, $U\cap Z_i$ maps
into the center of $U/V$.
\end{proof}

\lead{Simple group facts}
In addition to the structural theorems cited at their uses we use
the following consequences of the classification of finite simple
groups for a nonabelian simple $T$:
\begin{equation}\label{eq:outer}
 \Out T\text{ is solvable},\qquad
 |\Out T|\le\min\{\mu(T),\,3\log\mu(T)\},\qquad \mu(T)\ge5 .
\end{equation}
See \cite[Lemma~3.2]{Schreier} and \cite[Lemma~7.7]{GMP}.
For the latter use a nontrivial action of degree $\mu(T)$.
Solvability of $\Sym(4)$ gives $\mu(T)\ge5$, so
$2\sqrt{\mu(T)}\le\mu(T)$.
We use $|T|\ge60$ and the fact that $|T|\ne96$. For example, below
$60$ the Sylow counts for a nonabelian simple group must all be
divisors of the corresponding prime-free parts, congruent to one
modulo the prime and greater than one, with the order dividing the
factorial of each count. This leaves $30,56$. For $30$ there would
be $24$ elements of order five and $20$ of order three. For $56$
there would be $48$ elements of order seven, leaving room for only
one subgroup of order eight. Order $96$ would give an index-three
Sylow subgroup.

\subsection{Tensor factors of an irreducible module}\label{sec:tensor}

Let an irreducible action over $k$ normalize a full matrix algebra
over $k$ in $\End_k V$. We sometimes split off this algebra and
continue in its commutant, on the multiplicity space. The action
there may be projective. We record how the factors are obtained.

\begin{lemma}\label{lem:simpletensor}
Suppose $P$ is an elementary abelian group or a direct product of
nonabelian simple groups inside $\PGL(V)$. Assume that the
representatives of $P$ span a full matrix algebra over $k$ with
center $k$, possibly with multiplicity on $V$.
\begin{enumerate}
\item If $P=T_1\times\cdots\times T_a$ with simple nonabelian
factors, its algebra is a tensor product of the full matrix
algebras spanned by the individual factors. The degrees of these
algebras are at least two. The projective action on the tensor
space has trivial centralizer in its projective linear group.
\item If $P$ is elementary abelian of exponent $\ell$, commutators
of representatives give a nondegenerate alternating form on $P$
over $\FF_\ell$, after identifying its values with the $\ell$th
roots of unity. We have $\ell\mid |k|-1$, $|P|=\ell^{2u}$ and
the algebra has degree $\ell^u$ for some $u$, provided $P\ne1$.
An orthogonal direct sum into nondegenerate subspaces gives a
tensor product as in \textup{(i)}.
\end{enumerate}
A linear normalizer in \textup{(ii)} induces a symplectic map.
In either case the kernel of the action on $P$ acts on its
algebra by multiplicative characters of $P$.
\end{lemma}
\begin{proof}
On two distinct simple factors the scalar commutator is multiplicative
in each argument and hence trivial. The algebras commute. The center
of each is central in their product and each radical would give a
nilpotent ideal on multiplication by the others. Thus each algebra
is full over $k$. The multiplication map from the tensor product
is a surjection between simple algebras, hence an isomorphism.
Any normalizer fixing $P$ pointwise conjugates its representatives
to scalar multiples of themselves. The scalars form a character,
trivial for perfect $P$, proving the first assertion on the space
without multiplicity.

For an elementary abelian group the scalar commutator is alternating
and bimultiplicative. Its radical would be represented by central
matrices of the algebra, hence is trivial. This proves the assertion
about $\ell$ and gives the form. The representatives are simultaneous
eigenvectors of all conjugations by representatives, with distinct
characters. They are linearly independent. Indeed in any shortest
dependence subtract a scalar multiple of it from its image under
a map distinguishing two eigenvalues. They span, giving the degree.
The same argument on a nondegenerate subspace gives its full matrix
algebra, and orthogonal summands commute. A character in this case
is realized by conjugating by a representative of $P$. This last
observation identifies the projective centralizer on the tensor
space with $P$ itself.
\end{proof}

Each factor splitting in the lemma is computed by matrix units,
with the individual groups read by \lemref{lem:subnormal}. A
permutation of the groups transports the corresponding algebras,
so relative to the chosen bases the maps between tensor factors
are determined up to scalar. To find these maps apply the
matrix-unit construction to the transported units. To find the
form, use commutators of basis representatives. In the elementary
case one may list $P$ once the algebra has center $k$, since then
$|P|\le(\dim_k V)^2$.

\begin{lemma}[Restriction of scalars]\label{lem:subfield}
Suppose $H\normal J$ and $E$ is a $kJ$-module with $k[\rho(H)]$
a full matrix algebra with center $k$. Then one can compute a
subfield $k_0\le k$ and spaces $V_0$ over $k$ and $Z$ over $k_0$
such that
\begin{equation}\label{eq:subfield}
 E=V_0\otimes_k(k\otimes_{k_0} Z),\qquad
 \FF_p[\rho(H)]=1\otimes\End_{k_0}Z .
\end{equation}
The matrices of $J$ are products of a $k$-matrix on $V_0$ and a
$k_0$-matrix on $Z$, determined up to opposite $k_0$-scalars.
For $H$ the first matrix can be taken to be the identity.
\end{lemma}
\begin{proof}
The $k$-span of the radical of $\FF_p[\rho(H)]$ is a nilpotent
ideal in $k[\rho(H)]$, so is zero. Its prime-field algebra has
center contained in the center $k$ of its $k$-span. Thus it is
a full matrix algebra over a subfield $k_0$. Extending from $k_0$
to $k$ gives a surjection from a simple algebra, hence an isomorphism.
Use matrix units and take $V_0$ to be the image of the first
diagonal unit. Every element of $J$ fixes the center pointwise, so
its action on the prime-field algebra is inner over $k_0$. Removing
this action leaves just a matrix on $V_0$. The intersection consists
of the $k_0$-scalars.
\end{proof}

\subsection{Normal series with small conjugation groups}\label{sec:fixed}

A bound on the order of a factor need not give a polynomial
bound on the order of its automorphism group. We begin with
a normal series in which both the factors and the groups
induced on them by conjugation have bounded order. This covers
subgroups of direct products of groups given by tables, even
when the affine action respects no such decomposition.

In Sections~\ref{sec:fixed}--\ref{sec:auxiliary} let $G$ be a section as in
\secref{sec:permutation}, with a specified series
\begin{equation}\label{eq:fixed}
 \begin{gathered}
 G=G_0\ge G_1\ge\cdots\ge G_c=1,\quad G_i\normal G,\qquad
 F_i=G_{i-1}/G_i,\\
      |F_i|\,|\im(G\to\Aut F_i)|\le b,\qquad b\ge2 .
 \end{gathered}
\end{equation}
Here $G$ acts by conjugation, and we count both $b$ and the
prime power bound $R$ of \secref{sec:permutation} by value.
Intersecting with a subgroup gives invariant subgroups of the
factors under the restricted action, while projection to a quotient
gives equivariant quotients. In either case the same bound holds.
For a subgroup of a direct product of groups of orders at most $a$,
take successive coordinate kernels. Each factor embeds in a
single table and the conjugation action factors through that same
table, so $b=a^2$ suffices regardless of the number of tables.

\begin{lemma}\label{lem:fixedint}
Under \eqref{eq:fixed} one can intersect cosets of arbitrary
subgroups in polynomial time. Suppose in addition $G$ permutes an
explicit set $I$ of positions. At position $i$ there is a set of
values, with bijections along the action satisfying the composition
law. Given all the transporters sending a source position with its
value to a target position with its value, one can compute the
transporter of the entire assignment. No comparisons of two target
values are needed.
\end{lemma}

\begin{proof}
For $xU,yV$ begin with all right multipliers in $U\times V$.
Having aligned the two representatives $x',y'$ modulo $G_{i-1}$,
let $\Gamma$ consist of all multiplier pairs preserving this alignment.
For $(u,v)\in \Gamma$ we have $u^{-1}v\in G_{i-1}$. On $F_i$ take
the right action
\begin{equation}\label{eq:align}
                      z\longmapsto u^{-1}zv .
\end{equation}
Normality makes this action well defined. If orbit search finds
a multiplier sending $(x')^{-1}y'$ to the identity, absorb it
into the representatives and replace $\Gamma$ by the stabilizer
of the identity. Otherwise the intersection is empty. After one
search per factor we obtain the required group by projecting the
diagonal multiplier group onto the first coordinate.

For the second assertion partition $I$ by the orbits of the $G_i$.
Compute for every pair of blocks at a level the transporter of the
source assignment on one to the target assignment on the other,
including the specified block map. At the bottom these are given.
For a parent $G_{i-1}j$, its stabilizer permutes its $G_i$-orbits.
If $h j=k_0 j$ for $k_0\in G_{i-1}$, then
\[
            h(G_i k j)=G_i(h k h^{-1})k_0 j
                  \qquad(k\in G_{i-1}).
\]
The conjugation action and $k_0G_i$ determine the permutation,
so there are at most $b$ possibilities. We compute their lifts
and the kernel. For two parents, orbit search either rules out
a map or gives one representative. For each induced bijection
of children we intersect its coset with the stored answers for
the corresponding children. Combining by \eqref{eq:union} and
intersecting over the $G$-orbits gives the required answer.
All entries are in the original group. There are at most
$(c+1)|I|^2$ of them, since no entry has to be recomputed under
an extra condition from its parent.
\end{proof}

Both operations also apply if \eqref{eq:fixed} holds in a quotient
through which the positions act, and intersection is available in
the original group. For the assignment algorithm only the bound
on the number of possible child maps uses the quotient. The cosets
for comparing contents stay in the original group. For intersection
in a quotient take the intersection of the complete preimages.

\begin{lemma}[Transitive images]\label{lem:transitivebound}
Under \eqref{eq:fixed}, the image on any transitive set of size $s$
has order at most $b4^{s-1}$.
\end{lemma}
\begin{proof}
Pass to the faithful image and induct on $s$. For $s>1$ take a
system of blocks of minimum size $d>1$, allowing the entire set,
and put $t=s/d$. The action of a block stabilizer on its block is
primitive, since a refinement would transport to the other blocks.
Write $K$ for the kernel on the blocks. If $K=1$, use induction.
Otherwise let $N$ be the last nontrivial intersection of $K$ with
a series term. It embeds equivariantly in a factor, so
$[G:C_G(N)]\le b$. Its image in each block is nontrivial and
normal in a primitive group, hence transitive.

Label each block by the kernel in $N$ on that block. Equal labels
form classes of equal size $r$. A permutation on a block centralizing
a transitive group is determined by one point image. If $r\le d$,
the centralizer of $N$ permutes blocks within classes, giving
\[
          |G|\le b(r!)^{t/r}d^t\le b d^{2t}\le b4^{s-t}.
\]
If $r>d$, record the action of $K$ on one block per class. The
kernel acts trivially by conjugation on each of the quotients of
$N$ so recorded, hence centralizes $N$ on all blocks. Thus
$|K|\le(d!)^{t/r}d^t\le4^{s-t}$. Multiply by the inductive bound
on $t$ blocks. Only the first case uses the index $b$ directly.
\end{proof}

\begin{lemma}[Irreducible images]\label{lem:irreduciblebound}
The image on an irreducible $n$-dimensional $\FF_q G$-module
under \eqref{eq:fixed} has order at most $b q^{9n}$.
\end{lemma}
\begin{proof}
Pass to the faithful image and take a permuted direct sum with
as many summands as possible, say $t$ of dimension $d=n/t$.
The stabilizer on each summand is linearly primitive, meaning
irreducible with no finer permuted direct sum. Write $K$ for the
kernel on summands. Every normal subgroup of the local primitive
group acts homogeneously, by the isotypic decomposition. Thus its
algebra is simple and satisfies \eqref{eq:dimensions}.

We first bound the local cost of acting trivially on a section.
Suppose $P<N$ are normal in the local group and the algebras
$\calE_P,\calE_N$ that they span satisfy
$\dim \calE_P\le d<\dim \calE_N$. Among matrices normalizing both groups
and acting trivially on $N/P$, recording the action on
$\calE_P=\Mat_f(\FF_{q^e})$ costs at most
$e q^{ef^2}\le q^{2d}$ choices. In the kernel take $x$. For $a\in N$,
\[
               z_x(a)=xax^{-1}a^{-1}\in Z(P)\le\FF_{q^e}^\times
\]
since both $x$ and $a x^{-1}a^{-1}$ centralize $P$. For $a$ in
the kernel $N_0$ on the center field, the equation
$a x a^{-1}=z_x(a)^{-1}x$ is an eigenvector equation over that
field on $\calE_P'$. Thus at most $d^2$ distinct restrictions to
$N_0$ occur, by linear independence of joint eigenvectors of
distinct types. Record also $z_x$ on one lift generating the cyclic
quotient $N/N_0$, at cost at most $q^e$. Equal records give the
same conjugation on $N$, with at most $q^d$ matrices left by
\eqref{eq:dimensions}. The total is at most $q^{6d}$.

If the algebra of $K$ on one, hence each, summand has dimension
at most $d$, use $|K|\le q^n$ and \lemref{lem:transitivebound}.
Otherwise intersect the series with $K$ and move up to adjacent
terms $P<N$ whose projections on each summand cross $d$ as above.
Label summand $i$ by the kernel of $N/P\to N_i/P_i$, with subscripts
denoting projections. Equal labels have a common multiplicity $r$.
The kernel of conjugation on $N/P$ has index at most $b$. If
$r\le d$, it permutes summands in at most $d^t$ ways, then has
at most $q^{6n}$ choices by the local bound. If $r>d$, the matrices
of $K$ on one summand per class have at most $q^{d^2t/r}\le q^n$
choices. In the kernel, conjugation is trivial on every $N_i/P_i$
by equality of labels. Hence $|K|\le q^{7n}$. Multiply by
$b4^{t-1}$ in this case. The stated estimate follows.
\end{proof}

\subsection{The inverse image of a matrix}\label{sec:wholematrix}

\begin{lemma}\label{lem:abelianmatrix}
For a representation $\rho$ with abelian image, given on generators
of a section as in \secref{sec:permutation}, one can solve
$\rho(g)=Y$ in polynomial time, counting $R$ and the characteristic
by value. No hypothesis \eqref{eq:fixed} is required.
\end{lemma}
\begin{proof}
Reject a singular target. Use a composition flag for the representation.
On a simple layer the commuting algebra generated by the matrices
is a field and the layer has dimension one over it. Test that the
target preserves the flag and its diagonal blocks belong to the
corresponding multiplicative groups. For each field map put
$\ell_*=\lcm(1,\ldots,R)$. For every prime $\ell\mid \ell_*$ use the power
$\ell_*/\ell^{\nu_\ell(\ell_*)}$, taking just the first power if $\ell_*=1$.
Each powered image is cyclic of order at most $R$, so its fibers
can be found by orbit search. Impose the powered conditions in
turn, retaining one representative and the new kernel. The powers
have gcd one, so this matches the original target, even without a
bound on its order. The powers have polynomial bit length.

Remove the resulting representative from the target. In block
upper unitriangular matrices the successive positive block distances
are additive when shorter distances vanish. Read them in increasing
order by prime-field coordinates, updating the target each time.
\end{proof}

\begin{lemma}\label{lem:wholematrix}
Under \eqref{eq:fixed} the same conclusion holds for an arbitrary
linear representation, on the whole group or any given subgroup.
\end{lemma}
\begin{proof}
Use the inherited series. Align conjugation by $\rho(g)$ with that
by $Y$ first on $\rho(G_c)$, then successively on the larger terms.
Suppose the present condition through $G_i$ has answer $rL$ and put
$U=\rho(r)^{-1}Y$. Both $U$ and $\rho(L)$ centralize $\rho(G_i)$.
For a new generator $h\in G_{i-1}$ put $P_h=\rho(h)$ and let $K$
be the kernel in $L$ on $F_i$, of index at most $b$. Then
\[
 k\longmapsto \psi(k)=\rho(k)P_h\rho(k)^{-1}P_h^{-1}
                         \in Z(\rho(G_i))\qquad(k\in K)
\]
is a homomorphism. The commutator belongs to $\rho(G_i)$, and its
two factors $\rho(k)$ and $P_h\rho(k)^{-1}P_h^{-1}$ both centralize
that group. Expanding a product now proves multiplicativity.
On $rsK$ the new condition is
\[
        \psi(k)=(\rho(s)^{-1}U)P_h(\rho(s)^{-1}U)^{-1}P_h^{-1}.
\]
Use \lemref{lem:abelianmatrix} and \eqref{eq:union}, then update
$r,L,U$. At the top $\rho(L)$ is central in $\rho(G)$. Apply the
same abelian algorithm once more to the remaining target $U$.
The argument compares complete matrices.
\end{proof}

\subsection{Restrictions preserving the source stabilizer}\label{sec:weak}

The next device will be used in three algorithms. Suppose the
identity and the generators do not all send $x$ to $y$. A
\emph{restriction} either reports an empty answer correctly or gives
\begin{equation}\label{eq:weak}
         \Iso_J(x,y)\subseteq sL,\qquad J_x\le L<J,\quad s\in J .
\end{equation}
The stabilizer inclusion is required even if the transporter is
empty. We can work through any number of equivariant necessary
conditions in the same group, passing on just one violated
condition. Its source stabilizer contains the former one.
If a condition is an equality in a quotient and the whole group
passes, one must still check the fiber. If a violated condition
has been solved exactly, a nonempty answer to that condition gives
\eqref{eq:weak}.

\begin{lemma}\label{lem:charge}
A complete solution is obtained by repeating restrictions, keeping
$x$ and replacing $(J,y)$ by $(L,s^{-1}y)$. Define
\[
                    \eta(J,x)=1+\log[J:J_x].
\]
For each step charge $\gamma=1+\log[J:L]$ for a restriction,
$\gamma=1$ for an all-pass step, and $\gamma=\eta(J,x)$ for an
empty answer, using the current group. The charges sum to at most
$2\eta(J_{\rm in},x)$. Suppose a step ends by solving exactly an
equivariant necessary condition, an assignment $z$ on positions.
Each full comparison of a source value $z_i$ within its position
stabilizer $J_i$ has
\begin{equation}\label{eq:childcharge}
                      \eta(J_i,z_i)\le\eta(J,z)\le\gamma .
\end{equation}
\end{lemma}
\begin{proof}
Accumulate representatives on the right. All elements of the final
coset are solutions when the unit and generators pass. Every earlier
restriction retained all solutions, and all the groups contain the
initial source stabilizer. The logarithms of the successive indices
telescope, paying also for the unit charge at each strict decrease.
The last charge uses at most one plus the remaining index logarithm.
For the second claim $J_i\cap J_z$ fixes $z_i$. In case of success
$J_z$ is exactly the returned direction. In case of failure it still
contains $J_x$. A choice of representative to pull a target back
does not affect this argument.
\end{proof}

\lead{Affine actions}
Write $g*x=A_g x+c(g)$, where $c(gh)=c(g)+A_g c(h)$.
If $K\normal J$ acts by translations, its translation image $T$ is
a prime-field subspace stable under the linear action of $J$. On
the quotient the action factors through $J/K$. If we have a full
solution on this quotient, lift its representative, then correct
by a translation on the left. Lift and correct every source generator
to fix $x$, and adjoin the kernel of the translation map in $K$.
These generate the whole source stabilizer, by projection and kernel.
The translations and corrections are found by prime-field elimination.
This also works when $T$ is the entire space or zero.

\begin{lemma}\label{lem:affineorigin}
Suppose an affine action of $H$ has linear module a sum of copies
of a faithful simple module over the prime field. If $H$ has two
nontrivial normal subgroups $N,\Gamma$ commuting elementwise, there is
a unique common affine fixed point. If $H$ is normal in a larger
group acting on the same affine space, the point is fixed by that
group.
\end{lemma}
\begin{proof}
Work on one copy. The $N$-fixed linear subspace is zero, and
likewise for $\Gamma$. The span of $A_t-1$ for $t\in \Gamma$ is a two-sided
ideal in the semisimple algebra of $\Gamma$. A missing component would
give a nonzero $\Gamma$-fixed vector. Write
$1=\sum_{t\in \Gamma}a_t(A_t-1)$. Commutation gives
\[
       (A_t-1)c(n)=(A_n-1)c(t) \qquad(n\in N).
\]
Hence $-\sum_t a_t c(t)$ is fixed by $N$ in the affine action.
It is unique and so fixed by $H$. Combining the copies proves the
claim, including the last assertion by uniqueness. The algorithm
just solves the generator equations for a fixed point.
\end{proof}

\subsection{Affine transporters for a fixed series}\label{sec:fixedpoint}

\begin{theorem}\label{thm:fixedpoint}
For groups with \eqref{eq:fixed} one can compute all transporters
of points in an arbitrary affine representation of a given subgroup
over a finite field of characteristic $p$. The deterministic time
is polynomial in $b,R,p$, the degree of the field, the dimension
and the input length, with absolute exponents.
\end{theorem}

Expand scalars to prime-field coordinates at entry and let $m\ge1$
be the resulting dimension. A zero space is immediate. Here and
in \secref{sec:givenint}, an additional tensor factor carries the
effect of a small action that was separated in the preceding
comparison. Its size must be kept out of the dimension that will
be squared.

\subsubsection*{The data of a call}\label{sec:fixeddata}

Write $P=b^2$. In the current subgroup $J$ consider
\begin{equation}\label{eq:tagged}
 Y\otimes_k E,\qquad g*x=(\sigma(g)\otimes\rho(g))x+c(g),
 \qquad H=\ker\tau .
\end{equation}
Here $\sigma,\rho$ are actual representations, $\tau$ is a
homomorphism with image of order at most $P$, $\sigma$ factors
through $\tau$ and $\dim_k Y\le P$. Put $n=\dim_k E$,
$d=[k:\FF_p]n$. Initially $Y=k=\FF_p$, $\tau=1$,
$r=\floor{\log m}$. Use the reverse of \eqref{eq:fixed} intersected
with $J$ as an increasing series ending at $H=J$. In later calls
we have $r$ homomorphisms $\pi_i$ to groups of orders at most $b$
with
\begin{equation}\label{eq:oldtables}
                  \rho\left(H\cap\bigcap_i\ker\pi_i\right)
                           \text{ abelian}.
\end{equation}
Use the indicated intersection as the first term of the series
and release one coordinate at a time until $H$. Every term is
normal in $J$. At each step the order of the factor and the order
of the conjugation image are each at most $b$. All these conditions
pass to subgroups, ordinary subquotients of $E$ and invariant
summands after scalar extension.

\lead{First reductions}
In seeking \eqref{eq:weak}, for $0<E_1<E$ invariant first test
the comparison modulo $Y\otimes E_1$ on the identity and generators.
If violated, continue there. Otherwise take the fiber of the common
quotient value with the source as origin. The new translation is
$g*x-x$ and the new target is $y-x$ in $Y\otimes E_1$. Continue in
just this space. Once $E$ is simple, use its endomorphism field
$k'$ to make it absolutely irreducible, replacing $Y$ by
$k'\otimes_k Y$. This preserves $d$ and the dimension of the extra
factor over the new field. Rename the field $k$.

If an algebra of a series term has center larger than $k$, apply
\lemref{lem:split} to $E$. Extend both factors. The maps on block
values have the form
\[
  (i,z)\longmapsto
     (gi,(\sigma(g)\otimes\rho(g))z+(1\otimes e_{gi})c(g)),
\]
where the $e_i$ are the block projections. On the original vectors
equality after extension is equivalent to equality before it. Pull
each target value back by a representative taking one specified
source position to it. Obtain the \emph{full} content transporter
in the stabilizer of the source position. At most $t^2$ such calls
are made, each with
\begin{equation}\label{eq:centercost}
                    d'\le d,\qquad n'=n/t,\qquad r'=r.
\end{equation}
Apply \lemref{lem:fixedint}. This terminates the current restriction.

\subsubsection*{Factoring the ordinary space}

In the remaining case the first algebra is scalar by
\eqref{eq:oldtables} or triviality of the first term. The last one
need not be all of $\End_k E$. Use \lemref{lem:subfield} on $H$.
All algebras of the increasing series inside $\End_{k_0} Z$ are
full matrix algebras over $k_0$ with center $k_0$, since after
scalar extension their images have this property over $k$. Both
the commutation equations for the center and the injection into
the matrix algebra commute with scalar extension. The ordinary
space is now $Z$, of dimension $d_Z\le n$ over $k_0$. Use the extra
space
\[
             V=\operatorname{Res}_{k/k_0}(Y\otimes_k V_0).
\]
Here restriction of scalars changes no vectors. The projective
action on $V$ factors through $\tau$, and $H$ acts by actual
matrices on $Z$ alone. In particular the prime-field span of these
matrices is all of $\End_{k_0} Z$.

\begin{lemma}\label{lem:fixedfactors}
We have $Z=X_1\otimes\cdots\otimes X_l$, with $\dim X_j\ge2$
and $l\le r$. Each factor is preserved projectively. Its projective
image has order at most $P$. There is for each factor a homomorphism
of order at most $b$ on whose kernel the conjugation action on
$\End X_j$ has abelian image.
\end{lemma}
\begin{proof}
For adjacent terms $K\le N$ with algebras $\calE_K\le \calE_N$ take
$\calE_N\cap \calE_K'$. Matrix units give
$\calE_N=\calE_K\otimes(\calE_N\cap \calE_K')$. Keep the second matrix factor
if nontrivial. Iteration proves the decomposition and gives
$l\le\log \calE$ initially and at most one factor per coordinate later.

For this step choose $\pi$ to be the conjugation on $N/K$ initially,
or the original $\pi_i$ released at this step. In either case
$\ker\pi$ centralizes $N/K$. For $s\in N$ the matrix on the new
factor is a projective matrix $q_s$ depending projectively just on
$sK$. These representatives span the new algebra, since the
matrices of $N$ span $\calE_N$ and normalize $\calE_K$. For $g\in\ker\pi$
conjugation sends
\[
                 q_s\longmapsto\chi_g(sK)q_s .
\]
The multiplication law modulo scalars makes $\chi_g$ a character
of $N/K$ and $g\mapsto\chi_g$ a homomorphism. Its values determine
the action on the whole factor. There are at most $|N/K|$ characters,
by linear independence. This proves both bounds. We retain $\pi$
itself in subsequent calls.
\end{proof}

\lead{Translations and small cases}
Compute $K=\ker(\rho|_H)$ by \lemref{lem:wholematrix}. Its translation
image, first computed as a prime-field span, has the form
$V_T\otimes_{k_0}Z$, since it is stable under the prime-field
algebra of $H$. Apply the matrix units to isolate and copy any
coordinate to see this. Taking the $k$-span at the outset could
enlarge the image. Pass to the quotient, replacing $V$ by $V/V_T$.
If the entire group passes, lift by translations as in
\secref{sec:weak}. Otherwise a restriction in this quotient suffices.
The affine action of $H$ there factors through $L=\rho(H)$.

If $d_Z=1$, $L$ is scalar. For $L=1$ enumerate $J/H$. Otherwise
any nonidentity scalar gives a unique affine fixed point, fixed
by $J$ since the $H$-action factors through the abelian $L$ and
$H$ is normal. With this origin, in each coset of $H$ match a scalar
by \lemref{lem:abelianmatrix}, checking the zero vector separately.
If $d_Z>1$, take the first term $N$ with nonscalar algebra.
The centralizer in $L$ of $\rho(N)$ has index at most $P$, by
\lemref{lem:fixedfactors} on the first matrix factor. If this
centralizer is trivial enumerate the quotient affine image, of
order at most $P^2$. Otherwise \lemref{lem:affineorigin} gives a
common origin. Its simplicity hypothesis holds for $Z$ over $\FF_p$
by \eqref{eq:subfield}, and the quotient module is a sum of copies
of this module. Equivalently we can first solve for the common
origin and enumerate only upon failure.

Henceforth we have a linear point comparison. Zero is immediate.
For $l\le4$ enumerate the joint projective image on $V$ and
the factors, of order at most $P^5$, then solve the remaining
scalar condition in each fiber. In every direct solution combine
all successful fibers before returning. Assume $l\ge5$.

\subsubsection*{One smaller point comparison}\label{sec:contract}

Contract $x$ against $Z^*$ and likewise $y$. Require the resulting
subspaces in $V$ to be carried to each other. This uses the small
projective image on $V$. A failure or a proper restriction ends
the step. Otherwise use the common invariant subspace in place
of $V$. Its dimension $v$ is at most $d_Z$. Now the orbit of $x$
under $H$ spans $V\otimes Z$, since $H$ spans the matrix algebra
on $Z$. In particular no proper subspace containing $x$ is invariant.

Order the ordinary factors by nondecreasing dimension. Take the
longest initial product $U$ with
\begin{equation}\label{eq:prefix}
      u^2<v d_Z,\quad Z=U\otimes W,\quad u=\dim U,\quad w=\dim W.
\end{equation}
The empty product qualifies and the whole product does not.
Contract against $U^*$ to obtain $C\le V\otimes W$ and the
corresponding target $C'$. We have $0<\dim C\le u<vw$. The
subspace $U\otimes C$ contains $x$, so $C$ is moved by $J$.
Use the algebra
\[
                 L=\{a\in\End W:(1\otimes a)C\le C\}.
\]
If its radical is nonzero, replace $C$ by $(\rad L)W$ in $W$.
This is nonzero by faithfulness and proper by nilpotence. Apply
the same operation to the target, rejecting inconsistent dimensions
or radical tests. The new source is moved, since $H$ spans all
matrices on the suffix, as follows by contraction from the full
span on $Z$. Take the first remaining ordinary factor as the new
$V$ and the rest as $W$ and repeat. The new extra factor has
projective image of order at most $P$. If $W$ is one-dimensional
the radical must vanish.

We give the precise linear comparison used when the radical
vanishes. The following form will also apply in
\secref{sec:givenint}.

\begin{lemma}[Compensating a change of basis]\label{lem:compensate}
Let a group $J$ act on data $C$ and normalize an algebra $A$ of
operators on $W$. Assume $g(aC)=(gag^{-1})gC$ for $a\in A^\times$.
The action on the operators is by conjugation, using a possibly
projective matrix on $W$. Let $L^\times$ be the stabilizer of $C$
in $A^\times$. Suppose $gC=u_g C$ with $u_g\in A^\times$ for every
$g$. Let $T\le E\le\End W$ be spaces with $E$ invariant under
$J,A^\times$, $T$ normalized by $u_g^{-1}g$, and
$C_{A^\times}(T)=L^\times$. Then
\begin{equation}\label{eq:compensate}
 \begin{split}
   f(aC)&=\Ad_a|_T\in\Hom(T,E),\\
   f(gC')&=\Ad_g f(C')\beta_g^{-1},\qquad
   \beta_g=\Ad_{u_g^{-1}g}|_T
 \end{split}
\end{equation}
defines an equivariant injection on $A^\times C$, with $\beta$ an
actual representation.
\end{lemma}
\begin{proof}
Choices of $a$ or $u_g$ differ on the right by $L^\times$.
The centralizer identity therefore gives well-definedness and
injectivity. Taking $u_{gh}=g u_h g^{-1}u_g$ yields
$u_{gh}^{-1}gh=u_g^{-1}g u_h^{-1}h$, which gives the
representation law upon passing to conjugations. The same
calculation with $a$ in place of $u_h$ gives equivariance.
\end{proof}

Apply this with $A=E=\End W$, $T=L'$. First compare the
$A^\times$-orbits of the two subspaces under $J$. The action on
these orbits factors through the projective action on $V$, so
enumeration and \lemref{lem:units} give all solutions to this
necessary condition. Return on a failure or a proper restriction.
Otherwise choose the $u_g$ for the generators and $a$ with $aC=C'$.
The compensating action together with the action on $V$ preserves
$C$, hence normalizes $L$ and $L'$. The centralizer identity follows
from $L''=L$. When $g$ acts by a scalar on $V$ use its $W$-matrix
for $u_g$. Thus $\beta$ has order of image at most $P$.

The comparison of $f(C)$ and $f(C')$ is violated. Choose $t\in T$
on which equality fails for the identity or for one of the
generators. Restrict the two maps to
$T_0=\Span\{\beta_g t:g\in J\}$. This is still a violated comparison
and is a true linear point comparison on
\begin{equation}\label{eq:single}
                         T_0^*\otimes\End W .
\end{equation}
A comparison on $t$ alone need not have a coset of solutions.
Use $\beta|_{T_0}$ as the new $\tau$. Both its image order and
$\dim T_0$ are at most $P$. The ordinary action is the tensor
product of the conjugations on the suffix factors. The original
maps retained in \lemref{lem:fixedfactors} give
\eqref{eq:oldtables}. Continue with just one request for a
restriction on \eqref{eq:single}. Every map used either is
equivariant or was restricted to an invariant domain containing
both data, so the original source stabilizer is retained.

\subsubsection*{Counting all complete comparisons}\label{sec:fixedcost}

Put $\lambda_0(r)=1$ for $r\le2$ and $4(1-2/r)$ otherwise. If
$q$ ordinary factors remain in $W$ in \eqref{eq:single}, then
\begin{equation}\label{eq:fixedbudget}
 q\le\floor{r/2}+1<r,\qquad
        (w^2)^{\lambda_0(q)}\le d_Z^{\lambda_0(r)} .
\end{equation}
Indeed let $q_0,w_0$ be the suffix length and dimension just after
\eqref{eq:prefix}. The product of strictly fewer than half the
smallest factors has square less than $d_Z$, so
$q_0\le\floor{l/2}+1$. For the first suffix dimension $a$ we have
$(ua)^2\ge v d_Z$, $w_0^2\le d_Z a^2/v$, $a^{q_0}\le w_0$.
For $q_0\ge3$ use
\[
   \lambda_0(q_0)q_0/(q_0-1)=4(1-1/(q_0-1))\le\lambda_0(r).
\]
For $q_0\le2$ use $w_0^2\le d_Z^2$ and $r\ge5$. The radical
steps only decrease the suffix. This proves the claim, also with
the same field degree multiplying both $w^2$ and $d_Z$.

\begin{proof}[Proof of \thmref{thm:fixedpoint}]
A complete comparison repeats \eqref{eq:weak}. One restriction
follows a single sequence of reductions until it returns directly
or uses the full comparisons at a central splitting. Correctness
and termination follow by induction on $(r,n)$ lexicographically,
then on the group order for repetitions. In \eqref{eq:single}
$r$ drops, while at a central splitting or a proper ordinary
subquotient $n$ drops. The full answers at a central splitting end
that restriction, even on failure.

Throughout, $n^{\lambda_0(r)}$ and $d^{\lambda_0(r)}$ do not
increase, by \eqref{eq:centercost}, \eqref{eq:fixedbudget} and
$[k_0:\FF_p]\le[k:\FF_p]$. In particular $n,d\le m^4$.
All extra dimensions at call boundaries are at most $P$.
Weight a full call by $\eta(J,x)n^{4\lambda_0(r)}$.
For any one restriction with charge $\gamma$, the sum of the
weights of its full children is at most
\[
              \gamma\,t^{2-4} n_{\rm in}^{4\lambda_0(r_{\rm in})}
\]
at a central splitting into $t$ parts, by \eqref{eq:childcharge}.
Here the subscript refers to the start of the full call.
The sum over restrictions is at most half the parent weight by
\lemref{lem:charge}. Thus the total weight is at most
$2(1+\log |G|)m^{16}$. Between calls the number of ordinary
dimension decreases is polynomial between successive decreases of
$r$, and all computations and stored actions have polynomial size.
This proves the asserted time bound.
\end{proof}

\subsection{A normal series on one tensor factor}\label{sec:auxiliary}

Let a group $J$ act projectively on $W=R_1\otimes Z_1$, preserving
the two factors, over $k$. Suppose $W$ is irreducible. Assume a
surjection $\theta:J\to G$ through which the projective action on
$R_1$ factors, with \eqref{eq:fixed} for $G$ and with lifts. We
act on $W$ by the matrices of $G$ on $R_1$ tensored with $1$.
Call these the auxiliary matrices. They need not be actions of
elements of $J$ on $W$. Put $m=\dim W$.

\begin{lemma}\label{lem:virtual}
Given $0<C<W$, one can choose an equivariant map on an invariant
domain containing $C$ whose value at $C$ is moved by $J$. The
result is one of the following.
\begin{enumerate}
\item An assignment on at most $m$ positions with each position and
its value in an orbit of size at most $b m^4$.
\item An assignment on $t$ positions, each value a linear map
$T_i\to E_i$, with both dimensions at most $(m/t)^2$.
The stabilizer of $i$ has image of order at most $b m^4$ on $T_i$,
and $E_i$ is a submodule of $\End W$ under conjugation by that
stabilizer.
\item A proper nonzero subspace of $\ell\otimes_k Z_1$ with the
extended projective action on $Z_1$, for a field $\ell$ with
$[\ell:k]\le\dim R_1$.
\end{enumerate}
The map, including its domain test, can be evaluated in polynomial
time under the bounds of \thmref{thm:fixedpoint}.
\end{lemma}

\begin{proof}
The action on $R_1$ is irreducible, since a proper nonzero
submodule times $Z_1$ would be invariant. The auxiliary algebras
of all the series terms are therefore semisimple by normality.
Ascend the series from the identity. Suppose $C$ is invariant
under the current auxiliary term $K$, and let $N$ be the next one.
Write
\[
     \calE=k[K],\qquad A=k[N]',\qquad L=\{a\in A:a C\le C\},
\]
using the auxiliary matrices. Let $O$ range over the $N$-orbits on
the isotypic components for $\calE$. Write $W_O$ for their sum over
$O$, $C_O=C\cap W_O$. The corresponding projections belong to $\calE$,
so $C=\bigoplus_O C_O$. As every element of $A$ preserves the
components and commutation with $N$ can be checked on each $W_O$,
$A=\prod_O A_O$ with $A_O=\End_N W_O$ for the auxiliary matrices.
The $t$ spaces $W_O$ are permuted transitively by $J$.

\lead{The local orbit}
Fix a component $W_i$ in $W_O$. At cost in index at most $b m^2$
fix $i$, the center field $F$ of $\calE_i$ pointwise, and the
conjugation on $N/K$ via $\theta$. Then every component in $O$
is fixed, since $K$ fixes all components. On $W_i$ write the
actual matrix of such a $g$ as $a_g z_g$ with $a_g\in \calE_i^\times$
and $z_g\in(\calE_i')^\times$ by innerness over $F$. For an auxiliary
representative $s$ of an element of $N_i$, the stabilizer of $i$
in $N$, write $\sigma_s$ for its action on $F$. We have
\[
        z_g s z_g^{-1}s^{-1}=\chi_g(s)\in F^\times .
\]
Indeed it lies in $\calE_i'$ by normalization, and it lies in $\calE_i$
because the commutator of $g$ with $s$ is represented by an
auxiliary $K$-matrix up to scalar. This uses only that the other
tensor factor commutes with all auxiliary matrices.

On the kernel of $\sigma$ this is a well-defined multiplicative
character independent of the scalar ambiguity over $F$. It depends
homomorphically on $g$, since one can multiply the $z_g$.
There are at most $m^2$ such characters, by considering the $z_g$
as joint eigenvectors in $\calE_i'$ over $F$. Pass to the kernel.
Now $\chi_g$ factors through the field action and satisfies
$\chi_g(st)=\chi_g(s)\sigma_s(\chi_g(t))$. For its induced function
$c$ on the field automorphisms, take
$w=\sum_\sigma c(\sigma)\sigma(v)\ne0$ for some $v\in F$.
Such $v$ exists by independence of distinct field homomorphisms,
proved by subtracting a multiple of a shortest relation from its
evaluation at a multiple of the argument. Then
$c(\tau)\tau(w)=w$. Replacing $z_g$ by $w^{-1}z_g$ makes it
commute with every $s$.

Extend this adjusted matrix to $W_O$ by conjugating it along the
auxiliary $N$-maps from $i$. Independence of the choice follows by
commutation with the stabilizer. The resulting operator $u$ is in
$A_O^\times$. On each component $s i$ the quotient of $g$ by the
transported $z_g$ is in the corresponding $\calE_{s i}^\times$,
since $gsg^{-1}s^{-1}$ is auxiliary from $K$ up to scalar.
Thus on a subgroup of index at most $b m^4$ we have
\begin{equation}\label{eq:virtualunit}
                 g|_{W_O}=u a,\qquad
                 u\in A_O^\times,\quad a\in \calE_O^\times .
\end{equation}
In particular the pair $(O,A_O^\times C_O)$ has orbit of size at
most $b m^4$.

\lead{Moving up the series}
Use the assignment of these orbit values if it is moved. We can
list the orbits by generator steps with \lemref{lem:units} as
equality test, restricting to their invariant union. If the
assignment is fixed, then $gC=u_g C$ for $u_g\in A^\times$,
which we compute on generators. If $\rad L\ne0$, take
$(\rad L)W$. This is a proper nonzero auxiliary $N$-submodule,
and hence moved by $J$ by irreducibility of $W$. Continue with
it in place of $C$. This operation is equivariant because the
ambient $J$ normalizes $A$.

Otherwise $\calE L$ is semisimple since $\calE$ and $L$ commute. Take
$T=(\calE L)'$. We have
\[
                         \calE L\cap A=L
\]
because all of $\calE L$ preserves $C$. The double commutant identity
therefore gives $C_{A^\times}(T)=L^\times$.
The matrices $u_g^{-1}g$ normalize $\calE,A,L$ and hence $T$.
Use \lemref{lem:compensate} with
$E=\bigoplus_O\End W_O$. Both $\calE$ and $L$ preserve the summands,
and $\calE$ contains their projections, so $T=\bigoplus_O T_O$
with $T_O\le\End W_O$. The map in \eqref{eq:compensate} is
blockwise and injective. On $O$, the subgroup in
\eqref{eq:virtualunit} can use $u$ there and any valid
compensation elsewhere. Consequently its $\beta$ on $T_O$ is
trivial, since $\calE_O^\times$ centralizes $T_O$. This gives (ii).

If we finish with an auxiliary $G$-submodule, write the auxiliary
algebra on $R_1$ as $\End_\ell R_1$. Its matrix units identify
\[
 W=R_1\otimes_\ell(\ell\otimes_k Z_1),\qquad
 C=R_1\otimes_\ell C_1 .
\]
Each first-factor representative lies in the auxiliary algebra.
Thus the induced operation on $C_1$ uses only the original
$Z_1$-matrix extended to $\ell$. The dimension bound and (iii)
follow. At each step restrict the domain to the required submodules,
ranks or invariant orbit, which are tested by linear algebra and
\lemref{lem:units}. Only the chosen sequence of operations needs
to be evaluated on other inputs.
\end{proof}

\begin{corollary}\label{cor:fixedsubspace}
Under \eqref{eq:fixed} one can compute transporters of subspaces
in arbitrary projective representations over finite fields in the
time bound of \thmref{thm:fixedpoint}.
\end{corollary}
\begin{proof}
For an irreducible representation apply \lemref{lem:virtual} with
$Z_1=k$ and $\theta$ the identity. Part (iii) is impossible.
Compare the resulting assignments by \lemref{lem:fixedint};
for (ii) use \thmref{thm:fixedpoint} in each position stabilizer.
Outside the invariant domain reject. This gives a restriction
since the source value moves. Reapply to the original comparison
in the smaller group.

For clarity, if the action becomes reducible choose a proper nonzero
invariant $V'\le V$. First compare the projections to $V/V'$ and
the intersections with $V'$ in that order, using the returned
group after the first comparison and pulling back the target.
Now these two subspaces $U_1,U_0$ agree at the two ends and are fixed
by the current group. Subspaces inducing them correspond, after a
linear choice of section over $U_1$, to points of
\begin{equation}\label{eq:graph}
                         \Hom(U_1,V'/U_0).
\end{equation}
Explicitly, let $s:U_1\to V$ be the section and let $\bar s$
be its reduction modulo $U_0$. To a subspace $C$ assign the
function sending $u$ to $c-s(u)+U_0$, where $c\in C$ is any
lift of $u$. The difference of two lifts belongs to $U_0$.
Conversely $C$ is the full preimage in $V$ of the graph
$\{\bar s(u)+f(u):u\in U_1\}$ in $V/U_0$. For a matrix representing
$g$, denote its maps on $U_1,V/U_0,V'/U_0$ by $a,b,b'$ respectively.
The new function is
\[
             f\longmapsto b'f a^{-1}+(b\bar s a^{-1}-\bar s).
\]
The parenthesis has image in $V'/U_0$ and all scalar ambiguities
cancel. This is an affine action by its construction on graphs.
Use \thmref{thm:fixedpoint} in dimension at most $(\dim V)^2$.

Unequal dimensions, the zero space and the whole space are
decided directly. A reducible split uses two comparisons whose
dimensions add to the original, then one affine comparison.
There are at most $2\dim V-1$ nodes and at most $\log|G|$
strict restrictions before each split. The affine algorithm
does not use this corollary.
\end{proof}

\subsection{Reduction to intersection in the given group}\label{sec:givenint}

The group can now permute the factors of a tensor product.
To compare affine points we first solve a problem on explicit
positions. This allows us to use a choice made in a subgroup
without paying for a separate recursive call at each point
of its orbit.

In Sections~\ref{sec:givenint}--\ref{sec:movecost} let $J$ be a permutation group or a section with
all the operations of \secref{sec:permutation}. Bound the orders of its
nonabelian simple composition factors by $B$ and increase $B$ to
include the prime power bound $R$ and 2. Intersecting a composition series with a subgroup or
projecting it to a quotient preserves the bound, since each
new composition factor is a section of an old one. We count
$B$ by value. Write $\Int(J)$ for the operation of intersecting
cosets of arbitrary subgroups of $J$. Whenever we use this
operation in a section of $J$, we take full preimages, call
$\Int(J)$ on the resulting cosets and project the answer.

\begin{theorem}\label{thm:givenint}
Given $\Int(J)$, one can perform the following operations on any
specified subgroup of $J$.
\begin{enumerate}
\item Compare assignments on explicit positions, given the complete
transporters from each source position and value to each target
position and value.
\item Compute point transporters in any affine representation over
a finite field of characteristic $p$ given on generators.
\end{enumerate}
The number of calls to $\Int(J)$, the size of each call and the
additional deterministic time are polynomial in $B$, the explicit
input lengths and, in \textup{(ii)}, $p$ and the dimension over
$\FF_p$. The exponents are absolute.
\end{theorem}

In particular, this theorem makes no assumption that the affine
representation extends from a subgroup to $J$. We establish (i)
before (ii). The intersection used in (i) is always a hypothesis.

\subsubsection*{Subgroups on short lists of positions}

\begin{lemma}\label{lem:chunks}
In a permutation image on $r$ positions there is a subgroup of
index $2^{O(r)}$ embedded by restriction into a product of groups
of orders $\poly(B,2^r)$. One can find its preimage and all cosets
in $\poly(B,2^r,\text{input length})$ time.
\end{lemma}
\begin{proof}
Work on each orbit of size $v>1$. Along a maximal chain of block
systems take adjacent sizes $u\le\sqrt v<uw$, with $z=v/(uw)$
upper blocks. The stabilizer of an upper block acts primitively
on its $w$ lower blocks. Fix the upper blocks individually at
cost at most $z!\le2^{2v}$. If the indicated primitive image
has order at most $4^w$, or $w\le2^u$, fix the $w$ lower
blocks in each upper block, at cost at most $4^{uw}$ there.
Each lower block has at most $u!\le2^{2v}$ permutations.

Otherwise the primitive group contains $\Alt(w)$ by the order
bound of Praeger and Saxl \cite[Section~3.1]{Maroti}. Thus $w!\le2B$
for $w\ge5$, with smaller degrees covered by a constant.
Inside each upper block partition the $w$ lower blocks into at
most $u$ groups of sizes at most $\ceil{w/u}$. Preserve each
group at index at most $u^w\le 2^{uw}$. Its union has size at
most $w+u\le 2w$, and
\[
                        (2w)!\le 4^w(w!)^2 .
\]
All index bounds multiply to $2^{O(r)}$, including for correlated
orbits. The order bound involving $B$ is used for each individual
table. The restrictions on their disjoint domains jointly determine
a permutation. Compute the subgroup by orbit searches on the
specified subsets or partitions and list each restriction image
separately. The bounds apply also after earlier restrictions.
\end{proof}

\subsubsection*{Small actions on summands}

\begin{lemma}\label{lem:smalllinear}
On an irreducible $\FF_q J$-module of dimension $d$, one can find
a permuted direct sum such that the stabilizer of each summand
has image there of order $B^{O(1)}q^{O(d)}$. In the presence
of an invariant nondegenerate alternating form the summands may
be taken nondegenerate and mutually orthogonal, with the same
bound. The construction takes time polynomial in $B,q^d$ and
the input length.
\end{lemma}
\begin{proof}
Choose a chief series. If the restriction to a term is not
homogeneous, take its isotypic components and repeat in a component
stabilizer, transporting the result to the other components. The
new module is irreducible, since translates of a submodule would
sum to an invariant subspace. Rechoose a series in the new group.
The dimensions of the final summands add to $d$.

In the presence of the form, components of different types pair to
zero unless they are dual. A self-dual component is nondegenerate.
For distinct paired components $W,W^\vee$ there is a perfect
pairing between them. They have the same individual stabilizer $S$,
normal of index at most two in the stabilizer $\Gamma$ of their unordered
pair. Use a series in $S$ with $\Gamma$-chief factors, taking the same
series on both sides. Isotypic components correspond dually and
an interchange of the sides preserves the resulting family.
Continue with the new stabilizers. At the end join the members of
each pair. The order on their sum is at most twice the order on
one member under its stabilizer. For an unpaired summand use
$\Gamma=S$.

\lead{Bounding a terminal action}
Write $e$ for the dimension on one side at termination. Dimension
one is immediate. For $X$ a series term put $A_X=\FF_q[X]$
on that side. These algebras are simple. Since $S$ acts
irreducibly, $\dim A_S\ge e$ by the matrix description.
Take adjacent $P<N$ with $\dim A_P<e\le\dim A_N$. The kernel
centralizing $N$ has order at most $q^e$ by \eqref{eq:dimensions}.
Fixing $A_P$ and $Z(A_N)$ pointwise costs at most $e^2 q^e$,
by matrix units and the two field degrees.

We justify using the $\Gamma$-chief property on a single side.
A side interchange induces on the matrices of $S$, up to fixed
bases, inverse transpose, by invariance of the perfect pairing.
In particular the two spanned algebras and their centers correspond
under an anti-isomorphism, since each representing group is closed
under inverses. The kernel in $N$ of its action on $Z(A_P)$
is therefore $\Gamma$-normal. If this action is nontrivial, $N/P$
embeds in a cyclic field group and is cyclic of prime order.
The subgroup fixing $A_P$ acts trivially on that quotient.
Recording the image of one generator lift now costs at most
$|\,\im(P\to\GL(W))\,|\le q^e$ on this side. What remains
centralizes $N$.

Otherwise $Z(A_P)\subseteq Z(A_N)=F$. The algebra generated by
$A_P,F$ is a full matrix algebra over $F$, by extending its center.
Write
\[
                  A_N=\Mat_f(F)\otimes_F\Mat_a(F),
                   \qquad [F:\FF_q]fa\le e ,
\]
with that algebra first. The projective action of $N/P$ on the
second factor spans its full matrix algebra. The kernel consists
of the elements whose matrices lie in the first algebra. It too
is $\Gamma$-normal by the anti-isomorphism observation. If $a>1$,
the action is faithful. After fixing the first algebra, the
remaining conjugations on $A_N$ are projective linear on the
second factor. If $a=1$ there is nothing left to record.

For elementary abelian $N/P$ use \lemref{lem:simpletensor}.
Its order is $a^2$ and the number of automorphisms is at most
$2^{4(\log a)^2}$, by choosing basis images. The remaining
character choices number at most $a^2$. For $N/P=T^h$ with
$h=1$ there are at most $|\Aut T|\le B^2$ choices by
\eqref{eq:outer} and perfectness. For $h\ge2$ the individual
matrix factors have equal degree $s$, as $\Gamma$ is transitive
and anti-isomorphisms also preserve degrees. Since $a=s^h$,
there are at most $h!|F|^{hs^2}$ actions, by first specifying
the permutation of factors. Here $hs^2\le2a$ and
$h!=2^{O(a)}$. The recording costs multiplied by the centralizer
bound give $B^{O(1)}q^{O(e)}$. All series and component operations
were given in \secref{sec:permutation}. The order argument does not
require finding any linearly primitive decomposition.
\end{proof}

\subsection{Transporters on sets of positions}\label{sec:explicit}

We describe an intermediate form of the group on positions.
Suppose $F\to Q$ is onto, $Q$ has \eqref{eq:fixed}, and the
kernel $K$ embeds in a product with kernels $Z_i\normal K$.
For each $i$, $[K:Z_i]\le a$, and a subgroup containing $K$ of
index at most $a$ normalizes $Z_i$ and induces at most $a$ different
automorphisms on $K/Z_i$. We have the coordinates and the given
actions. Subgroups inherit these data by intersection. If a family
$L_j\normal F_0$, for $K\le F_0\le F$, satisfies
$Z_{i(j)}\le L_j\le K$, then
\begin{equation}\label{eq:joinedseries}
             F_0/\bigcap_j L_j
  \quad\text{has \eqref{eq:fixed} with parameter }\max(b,a^3).
\end{equation}
Indeed on each $K/L_j$ the indicated subgroup of index at most
$a$ induces at most $a$ automorphisms. Thus the whole image has
order at most $a^2$. Read first $Q$, then these coordinates one
by one. The assertion permits repeated kernels and the empty family.

\begin{lemma}\label{lem:secondprimitive}
If such an $F$ acts primitively on $s>1$ positions, there is
a subgroup of index at most $bs^3$ whose position action factors
through a group with \eqref{eq:fixed} of parameter at most
$\max(b,a^3)$. It can be found in polynomial time in these
parameters, the explicit degrees and the input length.
\end{lemma}
\begin{proof}
If $K$ acts trivially use $Q$. Otherwise in the position image
choose a minimal nontrivial normal subgroup $N$ in the image of
$K$. It is transitive. If elementary abelian it is regular. Identify
the positions with $N$ by choosing an origin. Conjugation on $N$
is irreducible since invariant subspaces would give blocks. Take
isotypic components on restriction to $K$. The $F$-action on
their names is transitive and factors through $Q$. There are at
most $\log s$ names. The kernel in $K$ on each component contains
some $Z_i$ by \lemref{lem:witness} on one simple $K$-submodule,
regarded as a section in $K$. All copies have the same kernel.

If $N=T^h$ group the factors by $K$-orbits on their names. Again
there are at most $\log s$ groups by \corref{cor:lognames}, and
$Q$ is transitive on these groups. Each product is a chief factor
of $K$ after taking preimages. The kernel on it under conjugation
contains some $Z_i$ by \lemref{lem:witness}.

In both cases fixing all these names costs at most $bs^2$ by
\lemref{lem:transitivebound}. In this subgroup the indicated
kernels are normal. Their intersection in $K$ centralizes $N$
in the position action. By \eqref{eq:joinedseries} we may factor
out that intersection after additionally fixing a point, at cost
at most $s$, since a centralizer of a transitive group is
semiregular. More precisely take the image of the point stabilizer
in the quotient in \eqref{eq:joinedseries}. Its kernel acts
trivially on positions. All kernels in $K$ used here can be read
from the coordinates through which the corresponding actions
factor. One can also list each action image of $K$ separately,
since its order is at most $a$.
\end{proof}

\begin{lemma}\label{lem:firstprimitive}
In a primitive action of degree $s>1$ one can find a subgroup of
polynomial index whose position image has the form preceding
\eqref{eq:joinedseries}, with parameters polynomial in $s,B$.
\end{lemma}
\begin{proof}
Work in the faithful image and take a minimal normal subgroup $N$.
Fix one point at index $s$. Conjugation on $N$ is now faithful
by transitivity of $N$. For $N=T^h$ record the $h\le\log s$
factors and the isomorphisms between them. A factor stabilizer
induces a group of order at most $B^2$ by \eqref{eq:outer}.
If $N$ is elementary abelian, the point stabilizer acts irreducibly
on this module of cardinality $s$. Apply \lemref{lem:smalllinear},
obtaining at most $\log s$ summands and groups of order $\poly(B,s)$
in their stabilizers. In both cases \lemref{lem:chunks} on the
names gives a subgroup of polynomial index whose name image has
\eqref{eq:fixed}. Its kernel embeds by the local maps. The stabilizer
of each name has polynomial index and its conjugation on that
coordinate is induced by the local map there. This gives the
required data.
\end{proof}

\begin{proof}[Proof of \thmref{thm:givenint}(i)]
Separate position orbits, intersecting the answers. On a transitive
orbit choose a coarsest proper block system, allowing singleton blocks.
Compute the transporter of the assignment on each source block to
each target block, including the specified block map. For this, use
a representative to pull the target back and recurse in the block
stabilizer. The answers give content transporters on the primitive
set of blocks, in the original group. No equality test on unknown
block values is required.

For the merge, take the subgroup of \lemref{lem:firstprimitive} on
the primitive image and pull it back, partitioning the search into
its cosets. On each coset, the data of the already computed
transporters restrict by $\Int(J)$, after translating by its
representative. Run the block procedure on this set of positions
once more, with the structure preceding \eqref{eq:joinedseries}
available on their acting image, inherited on every subgroup.
At a primitive merge in this second procedure use
\lemref{lem:secondprimitive} and pull back. Within each resulting
coset merge by \lemref{lem:fixedint} on the positions, always
intersecting contents by $\Int(J)$. The second procedure never
returns to the first. If the structure is on an image, use the
corresponding group before projection to the current positions
in \lemref{lem:secondprimitive}. Nonfaithfulness is allowed there.

For each procedure separately, splitting $v$ positions into $s$
blocks uses at most $s^2$ subproblems of size $v/s$. Separating
orbits cannot increase the sum of squares either. Only the merge
after these subproblems have returned uses an index enumeration.
Its many cosets reuse the same answers. Depth is at most the number
of positions, ignoring trivial steps. Thus the number of nodes
is polynomial, and substituting the second procedure at the merges
of the first preserves a fixed polynomial. This proves (i).
\end{proof}

\subsection{Initial reduction of an affine action}\label{sec:entry}

We explain how to obtain the original coordinates used throughout
one affine comparison. As in \hyperref[sec:fixeddata]{Section~\ref*{sec:fixedpoint}}, separate off
a proper invariant subspace if possible. Here solve the quotient
fully and then the fiber in the resulting subgroup. For a simple
module change to its endomorphism field. On an absolutely irreducible
module $X$ take a minimal nontrivial normal subgroup $P$ in the
projective image. Use the first nontrivial projective term as in
\secref{sec:chief}. If the image is trivial, the module has dimension
one. Otherwise split the center of the algebra of $P$ if larger
than the ground field. In the absence of a split use
\lemref{lem:simpletensor}. For a product of nonabelian groups keep
each simple factor separately. For an elementary abelian $P$ the
conjugation module is irreducible by minimal normality. Use
\lemref{lem:smalllinear} on its alternating form and keep the
resulting nondegenerate summands separately. They are permuted,
and their stabilizers on the corresponding tensor factors have
projective image of polynomial order. Indeed, in the nonabelian
case use $|\Aut T|\le B^2$, and in the abelian case
$|P|\le(\dim X)^2$ pays both for the small linear actions and
for the remaining multiplicative characters.

Continue in the multiplicity space, whose projective action is
absolutely irreducible, since an invariant subspace times the
removed tensor product would be invariant. If a center splits
there, tensor back all preceding factors and use the splitting of
the original module. At a split into $t$ summands use all $t^2$
source-to-target comparisons, with translations projected as in
\hyperref[sec:fixeddata]{Section~\ref*{sec:fixedpoint}}. Use (i) for the merge. For a module of
field dimension $n$, $t^2(n/t)^2=n^2$, and the prime-field
dimension at a child does not increase. A reducible split has
child dimensions adding to $n$. All descents strictly decrease
the field dimension. Thus from prime-field dimension $m$ there
are at most $m^2$ nonzero leaves and polynomially many calls,
without a new index factor at every split.

\lead{The original coordinates}
At a leaf with no further splitting the space is a tensor product
of at most $\log m$ factors of dimensions at least two, allowing
the empty product. The group permutes these factors and the projective
maps at the stabilizer of each have polynomial order as just proved.
Use \lemref{lem:chunks} on the factor names. Enumerate the cosets
of the resulting subgroup only at this leaf. Work within one such
subgroup $J$, with kernel $K$ on names, and put $Q=J/K$. Thus
$Q$ has \eqref{eq:fixed}, with parameter $b$ polynomial in $B,m$.
Let $Z_i$ be the kernel in $K$ on the $i$th projective factor.
For a common bound $a$ polynomial in $B,m$ we have
\begin{equation}\label{eq:original}
        [K:Z_i]\le a,\qquad [J:J_i]\le a,\qquad
        |\im(J_i\to\Aut(K/Z_i))|\le a .
\end{equation}
The $Z_i$ are permuted with their names. Their intersection acts
by scalars on the ordinary module. It may be nontrivial in the
external group. The data of $Q$ and these coordinates are fixed
for all subsequent calls at this leaf, restricted to the current
subgroup. In particular \eqref{eq:joinedseries} applies after
factoring out the common kernel in any retained subset of
coordinates stable under that subgroup.

\subsection{The induced action on tensor factors}\label{sec:which}

Return to \eqref{eq:tagged}, writing $J$ for the current subgroup
and $K$ for its intersection with the original name kernel.
The auxiliary homomorphism $\tau$ is initially trivial and
subsequently satisfies the polynomial order bounds specified
below. For the current invariant set $I$ of remaining original
names put
\begin{equation}\label{eq:witnesses}
 \begin{split}
 r&=|I|,\qquad Z(I)=K\cap\bigcap_{i\in I} Z_i,\qquad
            \rho(Z(I))\text{ abelian},\\
 H&=\ker\tau,\qquad A=H\cap K .
 \end{split}
\end{equation}
All original kernels are understood by restriction. The abelian
image in \eqref{eq:witnesses} is the induction hypothesis.
It holds initially by the scalar observation, and passes to the
ordinary subquotients and invariant summands.

Within a restriction as in \secref{sec:weak}, apply the initial
reductions of \hyperref[sec:fixeddata]{Section~\ref*{sec:fixedpoint}}, testing first for a central
split for $Z(I),A,H$. Any such split completes the restriction
by \eqref{eq:centercost} and \thmref{thm:givenint}(i).
Otherwise $Z(I)$ acts by scalars. We apply \eqref{eq:subfield}
to $H$, using the auxiliary space $V$ of \secref{sec:fixedpoint}.
In the next lemma the ground field of $Z$ is $k_0$.

\begin{lemma}\label{lem:refactor}
Unless one can make a central split, one can compute a decomposition
\begin{equation}\label{eq:refactor}
      Z=Z_{\fix}\otimes\bigotimes_{j\in\calJ} X_j,\qquad
                   Z_{\fix}=\bigotimes_\nu Z_\nu ,
\end{equation}
in which each displayed individual factor has dimension at least
two. The following hold.
\begin{enumerate}
\item The $Z_\nu$ are individually preserved, with projective image
orders at most $b^2$. The image of $K$ on each $\End Z_\nu$ is
abelian. The group $A$ acts projectively trivially on $Z_{\fix}$
and its representatives on the product of the $X_j$ span the
full matrix algebra.
\item The names of the $X_j$ are permuted through $Q$. Each
stabilizer has projective image on its factor of order at most
$P_*=\poly(a,b,n)$, independent of $\tau$, where $n=\dim_k E$.
\item There are nonempty equivariant subsets $R_j\subseteq I$.
For $i\in R_j$, the image of $Z_i$ on $\End X_j$ is abelian.
\end{enumerate}
\end{lemma}
\begin{proof}
Inside $H$ take the inverse images of the series of the image
$H/A$ in $Q$, using its intersections with the series terms of
$Q$. These groups are normal in $J$. Inspect the algebras from
$A$ up to $H$ on $Z$. By normality and extension to $k$ they
are semisimple. A center of dimension greater than one gives a
split in $E$ by extension and multiplication by the other tensor
factors. Otherwise adjacent algebras give the $Z_\nu$ by
\lemref{lem:fixedfactors}. The conjugations on their corresponding
group sections are trivial on $K$, proving the abelian image
assertion. The first algebra in this chain is the full algebra on
the remaining tensor space. In particular $A$ is projectively
trivial on all the $Z_\nu$.

In the nontrivial projective image of $A$ on the remaining space
take a minimal $J$-normal subgroup $P$ contained in that image.
Use the first nontrivial projective term of a $J$-chief series
through $A$. All preimages and their conjugations can thus be
used without an intersection computation in an unknown matrix
group. Inspect the algebra spanned by $P$. A central split again
applies on tensoring back. Otherwise apply \lemref{lem:simpletensor}
as follows.
\begin{enumerate}
\item For nonabelian $P$ group the simple factors by their $K$-orbits.
Each orbit product $P_j$ gives one $X_j$.
\item For elementary abelian $P$ take the isotypic components of
the conjugation module restricted to $K$. They are permuted
transitively since the module is $J$-irreducible. Join distinct
dual components and keep self-dual ones separately. The resulting
nondegenerate subspaces $P_j$ give the $X_j$.
\end{enumerate}
Their names are fixed by $K$. Repeat on the multiplicity space.
The representatives of $A$ still span the full algebra there, by
projection from the tensor product. Thus when its projective
action becomes trivial, only dimension one remains. This also
proves the span assertion on any subproduct.

Take for $R_j$ all $i\in I$ for which $Z_i$ acts trivially by
conjugation on $P_j$. This is an equivariant test. For the first projectively
nontrivial layer in the series through $A$, the kernel of the
projective action on the numerator is exactly the denominator,
by minimal normality of the layer. This is still true for
a subgroup of the layer taken by full preimage. For each
such $K$-section $U/L$ used here we have $U\cap Z(I)\le L$,
since $A\cap Z(I)$ acts by scalars also on the remaining
multiplicity space. Hence
\[
           U\cap LZ(I)=L,\qquad U/L\simeq UZ(I)/LZ(I)
\]
equivariantly for $K$ and the stabilizer of the section.
Both products are available on generators. This realizes the
section in $K/Z(I)$ embedded by the remaining coordinates,
even when the chosen denominator did not contain $A\cap Z(I)$.
For nonabelian $P_j$ the section is a $K$-chief factor. For an
elementary component use one simple $K$-submodule, a chief factor
on taking preimages. By \lemref{lem:witness} a coordinate kernel
centralizes this section. All isomorphic modules and their duals
have the same action kernel. Hence $R_j\ne\varnothing$. A kernel
centralizing $P_j$ acts by characters on its representatives,
so has abelian image on the full matrix algebra.

\lead{The orders in (ii)}
In the nonabelian case choose the coordinate $i$ given by the last
assertion of \lemref{lem:witness}. A factor stabilizer first fixes
$i$ at index at most $a$. Within this subgroup acting trivially on
$K/Z_i$ implies acting trivially on $P_j$. Indeed the conjugation
differences of elements of its numerator belong to the intersection
of the numerator with $Z_i$, trivial modulo its denominator. This
uses normality of the numerator under the factor stabilizer,
without requiring it to preserve an ordering of the coordinates.
Thus \eqref{eq:original} bounds the conjugation image by $a^2$,
and perfectness gives the same projective bound.

For an elementary isotypic component $U$ the kernel $L$ in $K$
on $U$ contains the witness kernel. The stabilizer $J_U$ acts
irreducibly on $U$ by transport of submodules, and $L\normal J_U$.
Use \eqref{eq:joinedseries} for $J_U/L$ and
\lemref{lem:irreduciblebound} to bound its image by
$\max(b,a^3)|U|^9$. An action on the dual partner is determined
by the pairing, with an additional factor at most two for exchange.
The possible character actions contribute at most $|P_j|$ and
$|P_j|\le n^2$. Thus $P_*=(2+a+b)^6(1+n)^{20}$ suffices.
The procedure uses the original $Z_i$ even if a new decomposition
has many more factors than before.
\end{proof}

\subsubsection*{Removing the translation}

We need a simple terminal case. Suppose the acting group has a
quotient with \eqref{eq:fixed} and its kernel acts on the given
linear module by scalars. On that kernel read the scalar powers
of \lemref{lem:abelianmatrix}. Each adds a central section of
order at most $R$. The subgroup left acts by translations, so
we can solve in the quotient by its translations using
\thmref{thm:fixedpoint} and correct the lifts. This applies also
when the original affine representation is reducible.

For $r<20$ fix every remaining name at index at most $19!$.
Read $Q$ and the remaining coordinates on $K$ by
\eqref{eq:joinedseries}, together with $\tau$ by taking the joint
image. Its kernel acts by scalars since it lies in $H\cap Z(I)$.
This terminates the reduction. If $\dim Z=1$, the map $\tau$
alone suffices.

Otherwise compute $U=\ker(\rho|_H)$ by successive kernels.
We first fix the names of the current $X_j$, then determine
the individual projective actions in \eqref{eq:refactor}
and finally the remaining scalar powers. A scalar must have fixed the
names since the individual nontrivial factor algebras are distinct.
As in \secref{sec:fixedpoint}, divide by the translations of $U$.
If all pass, correct and return. In the remaining quotient solve
for a common affine fixed point.

If there is no such point, let $N$ be the preimage of the first
nontrivial projective group extracted within $A$. If no such group
was extracted use the first nonscalar term above $A$. Its algebra
is the full matrix algebra of that first family of factors, with
multiplicity. In $\rho(H)$ the centralizer of $\rho(N)$ must be
trivial by \lemref{lem:affineorigin} and \eqref{eq:subfield}.
Enumerate $J/H$, then in $H$ fix the names of this first family.
Their permutation image has order at most $b4^{|\calJ|}\le b n^2$
by \lemref{lem:transitivebound} applied to the transitive $J$-image
through $Q$, or is trivial for a fixed factor. The joint projective
kernel on this family centralizes its entire algebra and hence is
trivial in $\rho(H)$. The quotient affine action thus factors
through a subgroup of a product of the small projective images.
Apply \thmref{thm:fixedpoint} there. This direct solution uses
no recursive call to the algorithm of \thmref{thm:givenint}(ii).

With a common origin, translate to it, check zeros, and compare
the supports in $V$ as in \hyperref[sec:contract]{Section~\ref*{sec:fixedpoint}}. The remaining
case is
\begin{equation}\label{eq:fullsource}
 \begin{gathered}
 x,y\in V\otimes Z,\qquad 1\le v=\dim V\le d_Z=\dim Z\le n,
                 \qquad r\ge20,\\
 Hx\text{ spans }V\otimes Z,\qquad
             A\text{ acts projectively trivially on } V .
 \end{gathered}
\end{equation}
Dimensions of $V,Z$ here are over $k_0$. The projective action
on $V$ factors through $\tau$. We will make a choice whose
stabilizer contains $A$ but may fail to contain $H$.

\subsection{Transport of a restriction from a subgroup}\label{sec:transportback}

\begin{lemma}\label{lem:alltranslates}
Suppose a subgroup $P\le J$ of index $a$ is available with cosets
$s_iP$, $s_1=1$. An equivariant operation $f$ for $P$ on a
$P$-invariant domain containing the source, with $f(x)$ moved by
$P$, gives a violated comparison for $J$. If $f$ takes values in
assignments on $t$ positions, the full comparison requires at most
$(at)^2$ full comparisons of individual contents and part (i) of
\thmref{thm:givenint}. Each comparison satisfies
\eqref{eq:childcharge} when charged to this step.
\end{lemma}
\begin{proof}
Give $f$ a separate fixed value outside its domain. For an assignment
distinguish the all-empty assignment from all valid ones. Take
\begin{equation}\label{eq:translates}
   \calF(z)_i=f(s_i^{-1} z),\qquad
            (g\calF(z))_{gi}=(s_{gi}^{-1}g s_i)\calF(z)_i .
\end{equation}
The formula is equivariant, since the middle representatives
cancel. A member of $P$ moves the entry at $1$ for the source.
For $i\to j$ every choice is $s_j h s_i^{-1}$, $h\in P$.
Thus a comparison of contents in $P$ gives the original coset by
translation. Treat any internal position as part of the index,
pulling back the target by one representative. This gives the
stated count. Use \lemref{lem:charge} on the entire assignment.
In particular we need no condition on a target stabilizer.
\end{proof}

Two more operations will be useful. Each is selected once for
the source and then used unchanged on its invariant domain.

\begin{lemma}\label{lem:induced}
Let $P$ act affinely on a subquotient $W$ of $Y\otimes E$, with
linear part the subquotient action and $Y$ a representation
through a homomorphism $\tau$ of small image. If $x\in W$ is
moved, it has a moved equivariant image on an invariant affine
domain in a space
\[
              \big(k[P/H_1]\otimes k^{\dim Y}\big)\otimes E_1,
             \qquad H_1=\ker\tau ,
\]
where $E_1$ is a simple subquotient of $E$ and $P$ acts on
the first parenthesis only by left translation of the cosets.
The action on this space is affine.
\end{lemma}
\begin{proof}
Induce a flag on $W$ from a composition flag of $E$ by tensoring
with $Y$, intersecting and projecting. If a quotient value moves,
continue with it. If it is fixed, use its fiber with a chosen
origin. We reach a moved point of an affine space with linear
module $W_1$ a subquotient of $Y\otimes E_1$. Restriction of
$E_1$ to $H_1$ is semisimple by normality. Hence there is a linear
$H_1$-embedding $j:W_1\to k^{\dim Y}\otimes E_1$, found by solving
the equivariant section equations on the defining submodule.
Use the linear embedding with coordinate at $gH_1$ given by
\[
                          (1\otimes g)j(g^{-1}z).
\]
The expression uses linear actions. It is independent of the
representative, equivariant by substitution, and injective by
the identity coordinate. Embed the translations by the same map.
The cocycle law gives an affine action on the whole stated space.
\end{proof}

\begin{lemma}\label{lem:movedspace}
Suppose $P$ preserves the projective factors of
$V\otimes W$, $W=R_1\otimes Z_1$, and the projective action on
$V$ factors through $\tau$. Let $A\normal P$ act projectively
trivially on $R_1$ and span $\End Z_1$ on the last factor.
From a subspace $C\le V\otimes W$ moved by $P$ one can obtain a
moved equivariant value of one of two kinds.
\begin{enumerate}
\item A subspace of $V\otimes W_1$, with $W_1=R_2\otimes Z_1$
an irreducible subquotient of $W$ and $R_2$ a subquotient of $R_1$.
\item An affine point as in \lemref{lem:induced}, for
$Y=\End V$, $E=\End W$ with their conjugation actions.
\end{enumerate}
\end{lemma}
\begin{proof}
Each invariant subspace of $W$ is of the form $R'\otimes Z_1$
by the span assumption and matrix units. Split at such a subspace
if $W$ is reducible. If the intersection or projection of $C$
is moved, continue on that side. If both are fixed, the description
\eqref{eq:graph} is an equivariant affine coordinate on the
invariant family with this intersection and projection. Its
linear module is a subquotient of $\End(V\otimes W)$. Indeed use
operators killing the subspace and with image in it, then restrict
the source and project the target. Linear maps extend from any
subspace, so these restrictions are onto. Use \lemref{lem:induced},
with the two endomorphism actions genuine even for projective
factors. In either outcome the domain restrictions were invariant.
\end{proof}

\subsubsection*{Choosing a prefix}

In \eqref{eq:refactor} let $d_0=\dim Z_{\fix}$, $d_j=\dim X_j$.
For $I_0\subseteq I$ and $i\notin I_0$ put
\begin{align*}
 u(I_0)&=\prod_{R_j\subseteq I_0}d_j,&
 \calD(I_0,i)&=\{j:i\in R_j\subseteq I_0\cup\{i\}\},&
 b(I_0,i)&=\prod_{j\in\calD(I_0,i)}d_j .
\end{align*}
A factor is removed at its last remaining coordinate. Starting at
the empty set add at each step an $i$ minimizing $b(I_0,i)$.
The successive increments are nondecreasing since for fixed
$i$ the set $\calD(I_0,i)$ can only increase before $i$ is added.
Choose the longest prefix $I_0$ with $u^2<v d_Z$, $u=u(I_0)$.
Write $q=r-|I_0|$ and $w=d_Z/u$. If $q>0$ and the next increment
is $b'$, then
\begin{equation}\label{eq:increment}
       q\le\floor{r/2}+1,\qquad w^2\le d_Z(b')^2/v,\qquad
                                 (b')^q\le w .
\end{equation}
Indeed the product of the first $j<r/2$ increments is at most
$(d_Z/d_0)^{j/r}$. The other inequalities follow from
$(ub')^2\ge v d_Z$ and monotonicity. Upon any continuation by minimum
increments, if $z$ coordinates remain and the next step removes
$h$ factors, then
\begin{equation}\label{eq:batchsize}
                              2^{hz}\le w .
\end{equation}

Take $P=J_{\{I_0\}}$, the setwise stabilizer, at index at most
$2^r$. Let $U$ be the product of the removed factors, $Z_1$ the
remaining moving product, $W=Z_{\fix}\otimes Z_1$. Form
\begin{equation}\label{eq:cut}
      C(x)=\{(f\otimes 1)x:f\in U^*\}\ \le\ V\otimes W
\end{equation}
after putting $U$ first. This subspace is nonzero and proper
since its dimension is at most $u<vw$. The operation is
$P$-equivariant. We have $A\le P$.

If $q=0$, or $C(x)$ is fixed by $P$, we have
$C(x)=C_0\otimes Z_1$. In the second case use the span of $A$
on $Z_1$ and its scalar actions on the other two factors.
The nonzero proper $C_0$ is obtained by contraction against
\emph{all} the moving factors, independently of $I_0$. It is
moved by $J$, for otherwise its product with all those factors
would be a proper invariant subspace containing $x$, contrary
to \eqref{eq:fullsource}. Compare this value for the two points
in the joint image of $\tau$ and the projective actions on the
$Z_\nu$. Since this image is a subgroup of a product of groups
given by small tables, pulling back the answer supplied by
\corref{cor:fixedsubspace} completes the restriction.

Suppose $q>0$ and $C(x)$ is moved by $P$. Use
\lemref{lem:movedspace}. Its affine outcome needs only ordinary
dimension $w^2$ or less and an extra factor of dimension at most
$|\im\tau|v^2$, with action still through $\tau$.
For the subspace outcome compare orbits under $\GL(W_1)$ on the
last factor as in \hyperref[sec:contract]{Section~\ref*{sec:fixedpoint}}. If this orbit moves, it
is a small orbit, usable directly. Otherwise use the compensation
there when the preserving algebra is semisimple. The resulting
point again has ordinary dimension at most $w^2$ and its extra
action factors through $\tau$. If the radical is nonzero, its image
in $W_1$ is proper nonzero and is moved since $W_1$ is irreducible.
Apply \lemref{lem:virtual} to $R_2\otimes Z_1$, using the joint
projective image on the $Z_\nu$ for the auxiliary group. Its
parameter in \eqref{eq:fixed} is at most $b^4$. The joint kernel
acts by scalars on $R_2$ even after passage to this subquotient.
For outcome (ii) of that lemma the ordinary dimension per position
is at most $(w/t)^2$. For outcome (iii) we have a subspace of
$\ell\otimes Z_1$ and
\begin{equation}\label{eq:extraextension}
             [\ell:k_0](\dim Z_1)^2\le w^2.
\end{equation}
Extend the retained factors and remove $I_0$ from each remaining
$R_j$. All are still nonempty. We describe this last operation
in more detail next.

\subsection{Simultaneous restrictions on several factors}\label{sec:batches}

We are given a proper nonzero subspace of the remaining product
after \eqref{eq:extraextension}. The subgroup $A$ fixes all names
and its matrices span the full algebra, also after extension.
One may have many more factors than names in $I$. More than one
order of removing factors can reach the same subset. We must
combine the resulting subspaces before passing to the next subset.

\lead{Combining predecessors}
Suppose the group at a node permutes a list of predecessor names
through $Q$. Their values are proper nonzero subspaces of a common
space $W'$ on which $A$ still spans the full algebra. Take each
name orbit separately. Compute the algebra $L$ of operators on
$W'$ preserving every member of that orbit. If $L$ is semisimple
we can stop with that orbit. Indeed first take the $\GL(W')$-orbit
of the named family. Its orbit under the acting group factors
through the permutation of the names, of order at most $b4^{s-1}$
for an orbit of size $s$ by \lemref{lem:transitivebound}.
Equality uses \lemref{lem:units}. If this value moves use its
finite orbit. Otherwise \lemref{lem:compensate} with
$T=L'$, $E=\End W'$ gives a point in $T^*\otimes E$.
In the kernel on names we can use the actual matrix as compensation,
so $\beta$ factors through that same permutation image.
This point moves because $A$ fixes the names and cannot fix even
one of the subspaces.

If every orbit has nonzero radical use $(\rad L)W'$ for each orbit.
The orbits themselves have fixed names under the node stabilizer.
Repeat the common algebra test on this list of fixed names.
If it is semisimple stop as above. Otherwise the last radical image
is the single subspace at this node. This rule for continuing
does not order the orbits. Each time a radical image is taken,
it is nonzero and proper.

\begin{lemma}\label{lem:batch}
In the last case of \secref{sec:transportback} one can choose
$P'\le P$ and a $P'$-equivariant operation giving a moved value.
There are integers $z,h$ with
\begin{equation}\label{eq:lastname}
 0\le z\le q,\quad 2^{h\max(1,z)}\le w,\qquad
           [P:P']\le2^q(q+1)2^h(h+1).
\end{equation}
The value is in a small orbit or is a point on
$T^*\otimes\End W'$ for a remaining product $W'$.
The image on $T$ has order at most $\max(P_*,b4^{q+h})$ and
$\dim T\le(\dim W')^2$. For a $P'$-invariant set of $z$ remaining
coordinates, every factor in $W'$ still has a coordinate in that set
from its $R_j$.
\end{lemma}

\begin{proof}
Build the following collection of partially defined operations on
the input subspace. Start at the empty subset of the $q$ remaining
coordinates. From $B'$ allow an edge adding $i$ for every minimum
increment, with all $R_j$ now reduced by $I_0$. The factors to be
removed on this edge are $\calD=\calD(B',i)$. An empty $\calD$
just transmits the value. Otherwise, inside the edge use all
subsets $S\subseteq\calD$, starting with the value at $B'$. For
each predecessor $S-\{j\}$ of $S$, view its value as a subspace
on $X_j\otimes W'$ with $W'$ the product remaining after $S$.
Test the algebra of operators on $W'$ preserving that subspace
when tensored with $1$.
If semisimple, stop with the record $(B',i,S,j)$ and use the
small orbit or compensation of \hyperref[sec:contract]{Section~\ref*{sec:fixedpoint}} with $X_j$
as extra factor. Otherwise take the radical image in $W'$.
Combine these images under the stabilizer of $(B',i,S)$ by the
predecessor rule above, stopping with this record if the rule
stops. The output for $S=\calD$ gives the value from this edge.

At each nonempty outer subset combine the incoming edge values
by the same rule, under the stabilizer of this subset, with the
last added coordinate as predecessor name. All incident values
are in the same space because the removed product is determined
by the subset. If nothing stopped, the last node would have a
proper nonzero subspace in a one-dimensional space.

A node has no continuing value if a required predecessor has none
or if its rule stops. This definition is equivariant under the
transport of nodes and inputs together. The orbit partitions
under node stabilizers are carried by conjugation, and the algebras
and radical images are carried by the indicated matrices. Select
one stop for the given source in topological order, retaining only
the operation at that record, including a chosen orbit if needed.
It is equivariant under the record stabilizer $P'$, which contains
$A$. The value is moved since $A$ spans the full algebra on the
remaining product and fixes the names. Here for an individual
edge test use the product \emph{before} removing $j$ to see that
the subspace moves. A compensation is taken only on its invariant
orbit. The domain consists of inputs for which the needed values
exist and the selected tests apply. Other inputs are marked as
in \lemref{lem:alltranslates}. No order for selecting a first stop
on other inputs is used.

For a stop at an outer subset take $h=0$ and retain all coordinates
outside that subset. For an inner stop take $h=|\calD|$ and
$z=q-|B'|$, keeping $i$ even if it has just been used. This proves
the witness assertion and \eqref{eq:lastname} by \eqref{eq:batchsize}
and the number of records. The predecessor list length is at most
$h$ or $q$, giving the bound on the extra action. A single-factor
test uses $P_*$. There are at most $2^q(q+1)$ outer edges and at
most $2^{|\calJ|}(|\calJ|+1)$ internal operations per edge, with
$2^{|\calJ|}\le n$. All record stabilizers are obtainable by orbit
search. Thus the entire construction and evaluation of the chosen
operation are polynomial in the given parameters, $2^q$ and the
space dimensions.
\end{proof}

\subsection{Cost of the recursive comparisons}\label{sec:movecost}

\begin{proof}[Proof of \thmref{thm:givenint}(ii)]
Use the entry procedure of \secref{sec:entry} and work inside a
leaf. A full comparison repeats restrictions as in
\lemref{lem:charge}. For one restriction, first test the unit and
generators and use the first reductions, \lemref{lem:refactor}
and translation removal. A central splitting always ends the step
with the full calls in \eqref{eq:centercost}. Otherwise use
\eqref{eq:cut} and the subsequent operations. Use exactly one
selected value. For a value chosen in a subgroup, including
\lemref{lem:batch}, use \lemref{lem:alltranslates}, composing all
operations in the final subgroup before taking its cosets. A value
in a finite small orbit can be handled by orbit search and (i).
For point values use full calls on the individual contents and
then (i). At no step do we make full calls on the values at all
predecessors.

We check the recursive data. Use $z=q,h=0$ except for
\lemref{lem:batch}, and $t=1$ except for an internal assignment
of \lemref{lem:virtual}. The ordinary representation is conjugation
on the remaining product, possibly with fixed factors, or a
subquotient of such a representation. Every remaining moving
factor has a retained witness. Therefore \lemref{lem:refactor}(iii)
gives the abelian image required in \eqref{eq:witnesses}, including
after restriction to a position stabilizer and conjugation back to
the chosen position. For an $\End W_O$ in \lemref{lem:virtual}
use its embedding by zero on the other invariant summands for the
position stabilizer. The ordinary representations are actual linear
representations. The number of children, and their dimensions
including field degrees, satisfy
\begin{equation}\label{eq:movedata}
 \begin{gathered}
     \#\text{children}\le (a't)^2,\qquad
     a'\le2^r2^q(q+1)2^h(h+1)\le2^{3r+2h},\\
                n' t\le w^2,\qquad d'\le(d/n)w^2 .
 \end{gathered}
\end{equation}
The last inequality uses \eqref{eq:extraextension} when the field
is extended. An extra action factors through the old $\tau$ or
uses a new table of order at most
\[
                      \max\{b^4 w^4,P_*,b4^{q+h}\}.
\]
The extra dimension is at most $|\im\tau|v^2$ for
\lemref{lem:induced} or at most the size of the corresponding
operator space in all other new comparisons. At the next use
of \eqref{eq:fullsource} we again have $v\le d_Z\le n$.
Neither the old dimension nor the old table order is multiplied
into the new bound on table order.

Define $\lambda(r)=1$ for $r\le4$ and $8(1-4/r)$ otherwise.
For $r\ge20$ the inequalities \eqref{eq:increment},
\eqref{eq:lastname} and \eqref{eq:movedata} imply
\begin{equation}\label{eq:dimensioncost}
       2^h(n't)^{\lambda(z)}\le n^{\lambda(r)},\qquad
                         (d')^{\lambda(z)}\le d^{\lambda(r)} .
\end{equation}
For $z\le4$ bound the first left side by $w^3\le n^3$.
Otherwise $(w^2)^{1-1/z}\le d_Z$ and $2(z-1)\le r$ give
\[
       \lambda(r)-\lambda(z)z/(z-1)
               =8\big(3/(z-1)-4/r\big)\ge8/(z-1).
\]
Use $2^h\le n^{1/z}$. The same proof with $w^2$ in place of $n't$
allows the common multiplier $d/n\ge1$ and yields the second
inequality.

Correctness follows by induction on $(r,n)$ and, for repeated
restrictions at fixed parameters, on group order. In the new calls
$z\le\floor{r/2}+1<r$. In a central split or a proper subquotient
$n$ decreases. Every selected value is moved or gives a direct
solution, and \eqref{eq:translates} retains the entire source
stabilizer and all actual solutions.

We have $d,n\le m^8$, $2^r\le m$ and $2^h\le w\le m^8$.
The weight of a full call is
\[
                         \eta(J,x)2^{32r} n^{8\lambda(r)} .
\]
For a restriction of charge $\gamma$, each child has first factor
at most $\gamma$, even on failure, by \eqref{eq:childcharge}.
Relative to $\gamma$ times the dimension and coordinate factors
of the parent, the sum of child weights for a central split is
at most $t^{2-8}\le1/64$. In \eqref{eq:movedata} it is at most
\[
 (a't)^2 2^{-32(r-z)}
        \frac{(n')^{8\lambda(z)}}{n^{8\lambda(r)}}
        \ \le\ 2^{6r-32(r-z)-4h}t^{2-8\lambda(z)}
        \ \le\ 1/64 .
\]
Here we used \eqref{eq:dimensioncost} and $r\ge20$.
By \lemref{lem:charge} the sum over all immediate children is
at most $1/32$ of the parent weight. The initial weight at a
leaf is at most $(1+\log|J|)m^{96}$. The computations between
full calls use only the previously proved comparisons, elementary
operations and $\Int(J)$ on original cosets. All representations
are stored explicitly afresh. This proves the polynomial bound,
including the separate entry procedure.
\end{proof}

\section{Coset intersection}\label{app:intersection}

The reduction in \thmref{thm:givenint} assumes an algorithm for
coset intersection. To remove this assumption, we first solve
the intersection problems in the images of summand stabilizers.
We then pass through a composition series of the given group
(\thmref{thm:smallint}). The last four subsections supply the results on tuple
orbits and composition factors used in the proof of
\thmref{thm:intersectionmain}.

\subsection{Intersection in an induced action}\label{sec:shortint}

Keep the parameters $B,R$ and the representation by sections from
\secref{sec:givenint}. The same bounds apply to the subgroups in
Sections~\ref{sec:shortint}--\ref{sec:rational}. A list of $r$ positions may have at each position
an object, with a specified isomorphism to the object at its image
under each generator. These isomorphisms compose and can be compared
and inverted. Examples are linear maps, conjugations of matrix
algebras, and isomorphisms of small groups. The image records both
the permutation and the maps. Its kernel is obtained by fixing
each position, then taking the kernels of the individual maps
in turn, whenever their stabilizer images have polynomial order.

\begin{lemma}\label{lem:shortint}
Suppose that at each position the image of its stabilizer
on the corresponding object has order at most $a$. Cosets in
the joint image can be intersected in time
$2^{O(r)}\poly(a,\text{input length})$, counting the indicated
map operations. The algorithm requires no intersection procedure
in the original group.
\end{lemma}
\begin{proof}
For cosets $xU,yV$ seek multiplier pairs in $U\times V$ giving
the same action. First require the same permutation. At a node
work with two updated representatives and a subgroup $\Xi$ of
multiplier pairs. Compare the two permutations on a subset $S$
of size $s$ stabilized by both projections of $\Xi$. If the
representatives send $S$ to different sets, reject. Otherwise the
successful pairs, if any, form a coset in $\Xi$. Indeed after
absorbing one such pair the condition is equality of the two
multiplier restrictions on $S$.

The singleton case is immediate. For $s>1$ choose half of $S$
and enumerate its two simultaneous images under $\Xi$ by orbit
search. There are at most $4^s$ possibilities, and within each
coset the remaining multipliers stabilize both halves. In that
coset we recurse on the first half, absorb a successful
representative and retain the subgroup of all successful
multipliers for the comparison on the second half. Combining
by \eqref{eq:union} gives equality of the position permutations
both for the representatives and for each multiplier pair.
We compare the isomorphisms on all positions by the same recursion. After a
successful alignment, equality of restrictions as maps including
the positions again defines a subgroup, by composition and
inversion. At a singleton the two permutation restrictions are
trivial and the pair of local maps has at most $a^2$ values.
Enumerate this image and use its kernel.

In either recursion the work satisfies
\[
         T(s)\le4^s\big(2T(\ceil{s/2})+\poly(a,\text{input length})\big)
                      \qquad(s>1)
\]
with compressed original groups and maps. The two recursions are
successive. Project the final aligned coset onto the first side in
the joint image. If the actions have a kernel this procedure has
aligned only modulo that kernel.
\end{proof}

\begin{lemma}[Central layers]\label{lem:central}
Let $L\to F$ have kernel $P$ with a given series
\[
       P=P_0\ge\cdots\ge P_c=1,\qquad P_i\normal L,\qquad
            [P,P_i]\le P_{i+1},
\]
where $P_i/P_{i+1}$ is elementary abelian with available coordinates.
Then $\Int(L)$ reduces to $\Int(F)$ with polynomial costs, of
degree independent of $c$.
\end{lemma}
\begin{proof}
Intersect the images in $F$ and lift a common representative to
each coset. For the multiplier group $\Xi$ take pairs of lifts of
generators of the common direction and both separate kernels.
Thus $(x')^{-1}y'$ and $u^{-1}v$, for $(u,v)\in \Xi$, belong
to $P$. Suppose they belong to $P_i$. The action
\eqref{eq:align} on $P_i/P_{i+1}$ is affine with linear part
conjugation by $u^{-1}$. It depends linearly only on the common
image in $F$, by the commutator hypothesis. The kernel in $\Xi$
on that image acts by translations. Divide by their image and
use \thmref{thm:givenint}(ii) in the subgroup of $F$, inverting
for the right action. Correct by translations as in
\secref{sec:weak}. This aligns the representatives at the next
level, with all multipliers stabilizing the identity. Repeating
gives the result. Every invocation uses $\Int(F)$ in the same
group $F$ and its sections.
\end{proof}

For a unitriangular kernel on one or several flags the positive
block distances give such a series. Intersect with the actual
kernel, taking common distances across flags, separating
characteristics if necessary. The commutator of matrices at
distances at least $1$ and $i$ has distance at least $i+1$,
by matrix multiplication. A normal abelian kernel with an
explicit description also suffices. Use successive characteristic
power subgroups, with one elementary quotient at a time.
When $\Int(L_0)$ is available and $L_0\le L$ has known small index,
split both cosets by the left cosets of $L_0$ using orbit search,
remove a common representative, solve inside $L_0$ and combine.
This does not require normality. We use these reductions a bounded
number of times.

\begin{lemma}\label{lem:smallker}
Suppose $\Int(F)$ is available for the quotient of $L$ by a
kernel $K$ of polynomial order, and the conjugation image on
$K$ has polynomial order. Then $\Int(L)$ is available at
polynomial additional cost.
\end{lemma}
\begin{proof}
Take the centralizer of $K$ by orbit search on its conjugation
table. It maps to a subgroup of $F$ with kernel $Z(K)$.
Use \lemref{lem:central}, then the index procedure. The order
bound on the conjugation image is a separate hypothesis.
\end{proof}

\subsection{The stabilizer of a summand}\label{sec:localposition}

\begin{lemma}\label{lem:smallmodule}
For a linear action on an $\FF_p$-space of size $u$, intersection
in the linear image can be computed in time polynomial in $B,u$
and the input length. This works simultaneously for a list of
actions whose space sizes have product at most $u$. One can
include actions on at most $\log u$ other positions with local
map images of order $\poly(B,u)$.
\end{lemma}
\begin{proof}
Take a composition flag on each module. For every simple factor
use \lemref{lem:smalllinear}. There are at most $\log u$ summands
in total and the maps of their stabilizers have polynomial image
orders. Use \lemref{lem:shortint} on all these summands and the
additional positions together. The remaining linear kernel is
unitriangular in the flags. Apply \lemref{lem:central} once.
All kernels are read by successive point stabilizers, table
kernels and additive coordinates.
\end{proof}

\begin{lemma}\label{lem:localposition}
Suppose the faithful permutation image on $u$ positions is primitive
or has a transitive normal subgroup which is elementary abelian
or $T^b$ for a nonabelian simple $T$. In the second case the subgroup
is specified. One can compute intersection in the position image
in polynomial time in $u,B$ and the input length.
\end{lemma}
\begin{proof}
A primitive group of degree greater than one has such a minimal
normal subgroup. In either case fix a point at index $u$.
Conjugation on the prescribed transitive group is then faithful.
An elementary abelian transitive group is regular, so apply
\lemref{lem:smallmodule} with size $u$. For $T^b$ use
\corref{cor:lognames} and \lemref{lem:shortint} on the $b$
factors with local images of order at most $|\Aut T|\le B^2$.
Restore the index. A singleton is immediate.
\end{proof}

In applications there are also letters at these positions.
We shall verify that the kernel on the positions in the needed
joint image is determined by its transformation at one position,
occasionally with one additional common transformation. Each
such transformation has polynomially many values and its
conjugation under that position stabilizer is given by conjugation
in the corresponding local group. Consequently the kernel has
polynomial order, and fixing one position shows that the conjugation
image on the kernel has order at most $u$ times a polynomial.
Then \lemref{lem:smallker} applies. Once intersection in the joint
image is known, one can compare a tuple of explicit letters by
\thmref{thm:givenint}(i). For a single letter and prescribed image
the transporter is just an orbit computation on the lettered
positions.

\subsection{Descent to the prime field}\label{sec:rational}

\begin{theorem}\label{thm:rational}
Let $J$ act affinely on $V=\FF_p^m$ with irreducible linear part.
There is an effective decomposition
\[
        V=\bigoplus_{i\in I} V_i,\qquad \dim_{\FF_p} V_i=m_i,
                                      \qquad \sum_i m_i=m ,
\]
with $J$ transitive on the summands by its linear part. At $i$
take the affine action of $J_i$ by projecting the translations
to $V_i$, and write $\Xi_i$ for its actual image. We can compute
$\Int(\Xi_i)$, the kernels and lifts, and point transporters in this
image in polynomial time in $B,p,m$ and the input length.

If the affine group is faithful on its linear part and a minimal
normal subgroup $N\ne1$ is prescribed, one may require $N$ to
fix every position. In that case, for each $i$ there is an
absolutely irreducible summand $X$ over a field of order $q$,
with
\begin{equation}\label{eq:equalbits}
                    \dim_{\FF_q} X\cdot\log q=m_i\log p ,
\end{equation}
having the following description. Its projective tensor factors
come in families normalized as algebras by the semilinear
stabilizer.
\begin{enumerate}
\item A family is given by $T^b$ with all inner actions present
and $b$ tensor factors of dimensions at least two, or by an
elementary abelian group of order $\ell^{2b}$ contributing
dimension $\ell^b$ for $\ell\ne p$. The linear stabilizer in
the second case acts on that group through $\Sp_{2b}(\ell)$.
The product of the contributed dimensions is $\dim X$.
\item If $N=T_0^h$, the simple factors of $N$ active at $i$
give one such family together, allowing an empty family.
\end{enumerate}
\end{theorem}

\begin{proof}
Change to the endomorphism field $k$ of the irreducible module,
so it is absolutely irreducible and its vector set is unchanged.
We first describe refinements after scalar extension and then
their descent.

\lead{Preserving a prescribed group}
If $N$ is given, take the isotypic components on $N$, splitting
their centers over a common field. These are the primitive
central idempotents of its algebra over a splitting field for
the center. The components are individually fixed by $N$.
For elementary abelian $N$ its prime is different from $p$.
Indeed a $p$-group on a nonzero $p$-space has a nonzero fixed
vector by orbit counting, and normality and faithfulness would
give a contradiction. Its action on each component is now
scalar. For nonabelian $N$ the active simple factors remain
faithful modulo scalars. Their representatives on a component
span a central simple algebra. Remove the entire tensor product
for them by \lemref{lem:simpletensor} before continuing in the
multiplicity space. The action of $N$ there is projectively
trivial. Tensoring back will therefore keep all later positions
fixed by $N$. This argument concerns the linear part. A simple
nonabelian factor trivial on the linear part of a position cannot
act by nontrivial translations on it.

\lead{Choices invariant under field maps}
At any stage we have current absolute summands over $k_1/k$.
They are permuted by $J$ and by $\Gal(k_1/k)$, with the two
actions commuting. On a chosen summand let $S$ be its stabilizer
in $J$, and let $\Xi$ be the stabilizer in
$J\times\Gal(k_1/k)$. Then $S\normal \Xi$ and $\Xi/S$ is cyclic.
Use a $\Xi$-invariant chief series inside $S$, obtained by
\lemref{lem:subnormal} in this direct product. Its permutation
description adds only the cyclic action of degree $[k_1:k]$.
On the current multiplicity space use its first projectively
nontrivial term from the bottom. Its projective image $P$ is
a minimal $\Xi$-normal group in the image of $S$. The test for a
scalar matrix is invariant also under semilinear conjugations.

If the center of the algebra of $P$ splits, use \lemref{lem:split}
on the current space, putting back all previously removed factors.
Take the same refinement on the other summands by transport.
The choice is well defined since it was made invariant under
$\Xi$. Extend scalars simultaneously over all parents by exactly
the degree of a center field. The linear stabilizer of a summand
is absolutely irreducible on it, by transport, also after each
split. Thus the center degrees agree. Every lift of an old field
automorphism preserves the new family.

If there is no central split remove the full algebra of $P$,
recording the family from \lemref{lem:simpletensor}. For an
elementary $P$ keep its entire algebra at this step. It need
not be irreducible as a conjugation module for $S$. The algebra
and its commutant are preserved by the semilinear stabilizer,
so the next step on the multiplicity space is legitimate.
At each new parent take the series in the new stabilizer.
Equivalently, one can restart the factorization on that parent,
always first taking the prescribed $N$-factors together. A
proper split lowers the summand dimension and each factor removed
without splitting has dimension at least two. A projectively
trivial remaining action forces dimension one. This constructs
the stated families, with inner actions since $P$ was taken
inside the image of $S$. The symplectic assertion concerns $S$,
whose conjugations fix the commutator scalars. Semilinear
conjugations need only preserve the kernel on that family.

\lead{Descent}
Write $k'$ for the final field and $\Gamma=\Gal(k'/k)$. Each
extension degree was at most the number of new summands per
parent, so $[k':k]\le\dim_k V$. The action of $\Gamma$ on the
final summands is faithful. Indeed, fixing all of them fixes
all ancestor summands. By induction on the extensions the field
map is then trivial on the preceding field. It permutes the
embeddings of each newly split center field freely, and hence is
trivial on the new field. Since $\Gamma$ commutes with the transitive
$J$-action it is regular on each of its own orbits. Sum the
summands in one such orbit. Its reduced row echelon basis is
unique and therefore defined over $k$. Return to $k$ and then
restrict scalars to $\FF_p$ to obtain $V_i$. This proves
\eqref{eq:equalbits} for $q=|k'|$. It also shows that every
element of $J_i$ can be combined with a field automorphism to
fix the chosen $X$. The stabilizer $S$ of $X$ in $J$ is normal
in $J_i$ with cyclic quotient of order at most $[k':k]$.
On $S$ the kernel on $X$ is exactly the linear kernel on $V_i$.

\lead{Computing in the local image}
Use first the linear stabilizer $S$ on $X$. Record conjugation
on each of its projective groups $P$. For the nonabelian ones
there are at most $\log\dim X$ simple factors in total and
the individual map groups have orders at most $B^2$.
For the elementary groups take the simultaneous linear actions
on their $\FF_\ell$-spaces. The product of their cardinalities
is at most $(\dim X)^2$. Use \lemref{lem:smallmodule} on these
actions with the nonabelian factors as the additional positions,
enlarging $u$ there to $\max(2,\dim X)^2$. The kernel of the
conjugations in the projective image embeds in the product
of the character groups of the elementary $P$ by
\lemref{lem:simpletensor}. Indeed the corresponding factor
algebras together generate $\End X$, and the nonabelian families
have no characters. The values are read by comparing representatives,
testing at most $\ell$ powers of a given commutator generator.
These are abelian coordinates, so \lemref{lem:central} gives
intersection in the projective image. The scalar kernel in the
linear image is central. Read it by the powers in
\lemref{lem:abelianmatrix} and apply \lemref{lem:central} again.
No whole multiplicative group of $k'$ has been enumerated.

Restoring the cyclic index gives the linear image of $J_i$,
since a matrix acting trivially on $V_i$ fixes every absolute
summand there. The kernel of the affine image over the linear
image consists of translations, so \lemref{lem:central} applies
once more. All these kernels are computed in the original
preimage by successive known actions. An element in a specified image
can be lifted by retaining generator expressions or by solving
the corresponding successive map conditions. For point transporters
now use \thmref{thm:givenint}(ii) in $\Xi_i$. The number of
reductions of intersection from one group to another is bounded
by an absolute constant. This finishes the proof.
\end{proof}

\begin{corollary}\label{cor:matrixkernel}
The kernel of any given linear or affine representation of a section
as above can be computed in the same polynomial time without
$\Int(J)$.
\end{corollary}
\begin{proof}
For a linear action take a composition flag and use the construction
of \thmref{thm:rational} without a prescribed $N$ on each simple
factor. Fix positions and read local kernels successively, using
the actual maps. Then read the positive block distances of the
unitriangular kernel. For an affine representation read also
the translations in the linear kernel. These are homomorphism
kernels on already available groups.
\end{proof}

\subsection{Cosets in a common group}\label{sec:weighted}

In passing from one quotient to the next, a diagonal subgroup
may force us to retain a whole orbit of pairs of simple
factors. We bound the total cost of these orbits independently
of the length of the composition series.

\begin{theorem}\label{thm:smallint}
Let $J$ be a section of a permutation group of degree $d$,
with the representation of \secref{sec:permutation}. Suppose
that each nonabelian simple composition factor of $J$ has order
at most $B$. One can compute all of the following deterministically.
\begin{enumerate}
\item The intersection of two cosets of subgroups of $J$.
\item The point transporter in a given affine action of any subgroup
of $J$ on $\FF_p^m$.
\item The transporter of an assignment on explicit positions in
a subgroup of $J$, given the individual transporters as in
\thmref{thm:givenint}\textup{(i)}.
\end{enumerate}
Time is polynomial in the input length, $d,B$, and, in
\textup{(ii)}, $p,m$. The degree of the polynomial is absolute.
\end{theorem}

Increase $B$ to at least $\max(2,d)$ and put
$l=\max(2,\ceil{\log|J|})$. These parameters are fixed once.
A coset in an image can be returned as its full preimage.
We prove (ii) first. We seek one restriction \eqref{eq:weak}
in a current subgroup $L$. A condition is \emph{violated} if
the identity and the generators do not all send its source to
its target. At each step we can replace a violated condition
by one violated equivariant consequence. When the latter factors
through a quotient, pull the resulting restriction back in full.
While finding one restriction we keep $L$ unchanged and work
in $G=L/Z$ for an increasing normal subgroup $Z$ of $L$.
After a restriction we restart the original comparison in the
smaller subgroup, as in \lemref{lem:charge}.

The conditions to be passed on take the following two forms.
The first is an affine point over a prime field. The second
has a transitive set $I$ of explicit positions, with an alphabet
of size $t$ at each position. The action is given by bijections
on the alphabets along the generator permutations, satisfying
the composition law. The respective weights are
\begin{equation}\label{eq:weights}
              m\log p,\qquad \frac34 |I|\log t .
\end{equation}
Here $m,p$ in a weight are the current dimension and prime.
The factor $3/4$ will be used on entering and leaving a comparison
of letters.

\begin{definition}\label{def:letters}
For the second kind of condition, the image $\Gamma$ of a position
stabilizer on its alphabet has a specified normal subgroup $U$
of one of the following forms. The specified subgroups are carried
to one another by the position maps. The nonabelian simple group
$T$ has order at most $B$.
\begin{enumerate}
\item $U=T$ acts by left multiplication on $T/H$, where either
$1<H<T$ and $N_T(H)=H$, or $H=1$ and $C_\Gamma(T)=1$.
\item $U=T_1\times T_2$ acts on cosets of the graph of an isomorphism
between two copies of $T$. After identification, the letters are
$z\in T$, with $(a,b)z=azb^{-1}$. The positions of the two ends
of this action may be exchanged.
\end{enumerate}
\end{definition}

In (i) the centralizer in $\Gamma$ is trivial, since the centralizer
of left multiplication in the full permutation group is the
opposite of $N_T(H)/H$, by the image of $H$. Thus $\Gamma$ embeds
in $\Aut T$. In (ii) the graph is self-normalizing, since $T$
has trivial center. A permutation normalizing $U$, after a
multiplication from $U$, fixes the identity. It then induces
the same automorphism on both copies, possibly followed by
interchanging them. Consequently $C_\Gamma(U)=1$ and $\Gamma/U$ embeds
in $\Out T\times C_2$. In both cases
\begin{equation}\label{eq:letterbound}
 5\le t\le B,\qquad \Gamma/U\text{ is solvable},\qquad [\Gamma:U]\le 2t
\end{equation}
by \eqref{eq:outer}. A nontrivial normal subgroup of $\Gamma$ meets
$U$ nontrivially, since otherwise it centralizes $U$. It contains
at least one simple factor and is transitive. In particular there
is no nontrivial abelian normal subgroup.

\begin{lemma}\label{lem:oneletter}
Suppose a nonabelian simple group $T$ of order at most $B$
is transitive and normal in a permutation group $\Gamma$ on $T/H$,
$H<T$. One can pass equivariantly
to letters of \defref{def:letters}, without increasing the
alphabet size. The specified $T$ still acts transitively and
nontrivially. If a second end occurs, it is supplied by $\Gamma$.
\end{lemma}
\begin{proof}
When $H\ne1$ replace it by $N_T(H)$ until it is self-normalizing.
The normalizer at a strict step is proper, by simplicity.
The stabilizer of the initial point preserves this sequence
under conjugation. Thus each quotient map is equivariant.

For $H=1$ write the point stabilizer at $1$ as a group
$A\le\Aut T$, and put $R_0=\{r\in T:\Inn(r)\in A\}$, using
$\Inn(r)$ for conjugation by $r$. It is $A$-invariant. If
$1<R_0<T$, project to $T/R_0$ and use the first case.
The right translations present in $\Gamma$ correspond precisely to
$R_0$, by composing with left translations. Thus $R_0=1$
gives trivial centralizer, and $R_0=T$ gives the second normal
factor. All computations are in tables of polynomial order.
\end{proof}

\begin{lemma}\label{lem:letterprojection}
Suppose the positions are transitive and $T$ is nonabelian
simple of order at most $B$. At each position a normal group
$A=T^a$ of the position stabilizer or its image acts
transitively on a local set of values with point stabilizer
$H<A$. The factors are transported equivariantly. One can pass
to a transitive set of positions with letters as above. Per old
position the following bounds on the new weight hold.
\begin{enumerate}
\item If some projection of $H$ is proper, the bound is
$\tfrac34\log[A:H]$.
\item Otherwise one can choose any local orbit of unordered
pairs of distinct factors in common diagonal supports of $H$.
For an orbit of length $e$ the bound is
$\tfrac34 e\log |T|$, with $e\le\binom a2$.
\end{enumerate}
The new condition is violated. If $A$ comes from one common
normal subgroup fixing all the old positions, it fixes the new
positions too.
\end{lemma}
\begin{proof}
Choose an origin and write the values as $vH$. In (i) choose
an orbit $O$ of proper projections $H_j$ and use the cosets
$v_jH_j$ for $j\in O$. The product of the indices is at most
$[A:H]$. We apply \lemref{lem:oneletter} at a representative
and transport the choice. In (ii), \lemref{lem:strips} gives
a diagonal support with at least two coordinates. The projection
to such a pair is the graph of an isomorphism, with $|T|$
possible cosets. Exchanging the coordinates inverts the
isomorphism.

For equivariance write a position map, after identifications,
as a left multiplication and an origin stabilizer. Conjugation
by the latter carries all the projected subgroups to the
corresponding subgroups. Two such writings differ by inserting
an element of $H$ and its inverse, which cancels on projected
cosets. A change of origin conjugates the subgroups by elements
of $A$ and leaves the supports unchanged. A common $A$ acts by
inner automorphisms on its factors and cannot permute them.
At each retained position its local action is transitive on
more than one letter. Thus the whole group cannot fix the source,
even if the source and target agree. Projections of $H$ are
computed on generators in groups of order at most $B^2$. No
enumeration of $A/H$ is needed.
\end{proof}

\subsubsection*{Using just the labels that occur}

The label at a position may be an orbit of a group on the local
values. Only the labels occurring on the two sides need be
specified. By a \emph{complete table} we mean the transporters
between all ordered pairs of occurrences, including pairs on
the same side. These are cosets in the acting group, with the
position requirement included. If a normal subgroup $N$ fixes
the positions, the table for $N$-orbits is obtained by projecting
the original table modulo $N$. Indeed $g$ carries one orbit to
the other precisely when $ng$ carries the chosen value to the
chosen value for some $n\in N$.

\begin{lemma}\label{lem:label}
Suppose a label condition on transitive positions is violated
and has a complete table. Assume at most $v$ labels are possible
at one position and the local action factors through an image
$\Gamma_0$ of the position stabilizer. One can reject correctly or
pass to a single violated condition of one of the following forms.
\begin{enumerate}
\item One bit per position.
\item An affine point of weight $\log|A|\le\log v$ per position,
for an elementary abelian chief factor $A$ of $\Gamma_0$.
\item Letters obtained by \lemref{lem:letterprojection} for
a chief factor $A=T^a$ of $\Gamma_0$, with $[A:H]\le v$.
\end{enumerate}
It suffices to have the table in the position stabilizer,
without a separate action on all labels.
\end{lemma}
\begin{proof}
Use position representatives to identify the local sets.
Partition the labels by their orbits under the stabilizer $F$
of a chosen position, using nonemptiness of table entries.
If a color indicator fails for the identity or a generator,
use it in the permutation module over $\FF_2$. Otherwise
transitivity puts all occurrences in the same local orbit.
From the table obtain the stabilizer $S$ of one occurrence
and representatives for the others. Here $S<F$, since the
condition is violated.

From the bottom of a chief series of $F$ find the first step
$P<W$ with $SP<F=SW$. Put
\begin{equation}\label{eq:chiefprojection}
         A=W/P,\qquad H=(W\cap SP)/P,\qquad F/(SP)\simeq A/H
\end{equation}
as sets with the $W$-action. Project the orbit $F/S$ to this
set. If $Z_0$ is the kernel on $\Gamma_0$, then $Z_0\le S$ and
$W\cap PZ_0=P$. Otherwise $W\le PZ_0$, a contradiction.
Thus $WZ_0/PZ_0$ is an isomorphic chief factor in $\Gamma_0$,
with its conjugation action. All intersections here have a
normal operand.

For abelian $A$, $H$ is invariant under $S$ and $W$, hence
zero. In coordinates $wP$ the action of $w_0s$, $s\in S$,
is translation by $w_0P$ after conjugation by $s$. This gives
affine maps between positions and their direct sum is an
affine action. For nonabelian $A$ use
\lemref{lem:letterprojection}. In both cases the retained
projection is nonconstant on a transitive local orbit. Hence
the condition remains violated. Factorization in $WS$,
the subgroup coordinates and the tables used here are supplied
by \secref{sec:permutation}.
\end{proof}

\subsection{The cost of pairs of factors}\label{sec:paircost}

For $a=2$ a pair in \lemref{lem:letterprojection}(ii) costs
at most $\tfrac34\log[A:H]$. Only for $a\ge3$ do we need a
separate bound. Put
\begin{equation}\label{eq:paircost}
 d(T^a)=\frac34\binom a2\log |T|
        \le\frac38(a-1)Y\le\frac3{40}Y^2
        \qquad (a\log |T|\le Y).
\end{equation}
The last inequality uses $\log|T|>5$. In this subsection $d(T^a)$
is a weight, unrelated to the input degree.

\begin{lemma}\label{lem:positioncost}
Let $\Gamma$ be a faithful group on $u$ positions, containing a
transitive normal subgroup $P$ which is elementary abelian or
$T_0^b$ with $T_0$ nonabelian simple. For a nonabelian chief
factor $A=T^a$ of $\Gamma$ with $a\ge3$ we have $d(A)\le u$.
For $P=T_0^b$, $b\ge3$, also $d(P)\le u$. An elementary
abelian chief factor has order at most $2^u$.
\end{lemma}
\begin{proof}
The last assertion follows from
$\nu_p(u!)\log p\le u\log p/(p-1)\le u$.
We record two estimates valid for arbitrary sections $A=T^a$,
$a\ge3$.

For a section of $\Sym(b)$ use $Y=b\log b$ in \eqref{eq:paircost}.
Then $d(A)\le2^b$, since $\log b\le(3/2)\sqrt b$ and
$b^3\le4\cdot 2^b$. The first follows by maximizing
$(\log x)/\sqrt x$, the second by checking $b\le4$ and taking
successive ratios.

For a section of $\GL_r(p)$ put $X=r\log p$, $Y=rX$.
For $X\ge9$, $3X^4/40\le2^X$ by evaluation at nine and the
logarithmic derivative. For $p\ge3$, $r\le 2X/3$, so use
$X^4/30\le2^X$, since $(4/(\mathrm e\ln2))^4<30$.
For $p=2$ and $1\le r\le8$ put
$g_r=\prod_{i=0}^{r-1}(2^r-2^i)$. The largest $a_r$ with
$60^{a_r}\le g_r$ are respectively
\[
                   0,\ 0,\ 1,\ 2,\ 3,\ 5,\ 7,\ 10 .
\]
Substitution gives $g_r^{3\max(0,a_r-1)}\le2^{8\cdot 2^r}$.
Use the first inequality in \eqref{eq:paircost}. This proves
$d(A)\le p^r$ in all cases.

For elementary abelian $P$ the action is regular, and $\Gamma/P$
embeds in the corresponding linear group. Otherwise
$|C_\Gamma(P)|\le u$ by the image of one point. A section there
satisfies the bound by $3(\log u)^2/40\le u$.
In $\Gamma/C_\Gamma(P)$ the inner group is present, the kernel on the
$b$ factor names modulo this group is solvable by
\eqref{eq:outer}, and the remaining image is in $\Sym(b)$.
Here $2^b\le u$ by \corref{cor:lognames}.

To apply this series to a chief factor, intersect the numerator
with successive normal terms, taking images modulo the denominator.
At a step from full to trivial the chief factor is a section of
that layer. In the inner group the corresponding numerator and
denominator are normal under the \emph{whole} $T_0^b$.
Thus $T=T_0$ and $a\le b$. It suffices to bound $d(T_0^b)$
for $b\ge3$.

If all projections of a point stabilizer in $P$ are proper,
$u\ge k^b$ for $k=\mu(T_0)\ge5$. Use $|T_0|\le k!$,
$\log(k!)\le k^2$ and $\binom b2\le 5^{b-2}$. If some
projection is full, \corref{cor:lognames} gives $u\ge|T_0|$
and $u\ge4^b$. Hence $d(P)\le3(\log u)^3/32\le u$, by
maximizing $z^3 2^{-z}$. The argument does not assume transitivity
on the $b$ factors.
\end{proof}

\begin{lemma}\label{lem:slotcost}
For $a\ge3$ the following bounds hold.
\begin{enumerate}
\item If $T\le\PGL_r(q)$ then $d(T^a)\le r^a\log q$.
\item If $T^a$ is a section of $\Sp_{2b}(\ell)$ for a prime
$\ell$ not dividing $q$, then $d(T^a)\le\ell^b\log q$.
\end{enumerate}
\end{lemma}
\begin{proof}
Use $|\PGL_r(q)|\le q^{r^2-1}$. The required inequality is
\[
                  3\binom a2(r^2-1)\le4r^a .
\]
For $a=3,4$ and $r=2$ this gives $27\le32$ and $54\le64$.
For $r\ge3$ replace $r^2-1$ by $r^2$ in these two checks.
Thereafter the ratio on the left is $(a+1)/(a-1)<2$.

For (ii) count symplectic bases. The successive first vectors
in a space of dimension $2i$ have $\ell^{2i}-1$ choices and
their partners have $\ell^{2i-1}$ choices, after which one
passes to the orthogonal complement. Thus
\[
       g=|\Sp_{2b}(\ell)|=\ell^{b^2}\prod_{i=1}^b(\ell^{2i}-1),
           \qquad \log g\le Y=b(2b+1)\log\ell .
\]
The following entries give a starting value $b_0$, an upper
bound $c$ on $\log\ell$, and a lower bound $h$ on $\log q$.
\[
\begin{array}{c|rrrrr}
 \ell &2&3&5&7&11\\ \hline
 b_0 &13&7&4&3&2\\
 c &1&8/5&7/3&3&7/2\\
 h &3/2&1&1&1&1
\end{array}
\]
At $b=b_0$, $3(b(2b+1)c)^2\le40\ell^b h$ in each column.
The ratio of successive $Y^2$ is less than $(1+1/b)^4\le\ell$
from this point. For $\ell=11$, $b=1$ the inequality also
holds directly. For $\ell\ge11$ the function
$(\log\ell)^2/\ell^b$ decreases. Now use \eqref{eq:paircost}.

For completeness the entire remaining integer check is given
below. It uses divisibility by $|T|^a$ and no list of simple
groups. For each of the first four columns and $1\le b<b_0$,
factor $g=\prod s^{v_s}$ by trial division of the displayed
factors. Put $q_0=3$ if $\ell=2$ and $q_0=2$ otherwise.
For $3\le a\le\max_s v_s$ form
\[
                       C=\prod_s s^{\floor{v_s/a}} .
\]
Skip $C<60$, prime powers and $C=96$. In each case $C$
has no divisor that could be $|T|$. For the other entries
check $C^{3\binom a2}\le q_0^{4\ell^b}$. Of the $735$ triples,
$92$ remain and all satisfy the inequality. Equivalently the
counts and inequalities are reproduced by the following loop,
where $\nu_s$ denotes the exponent in an integer.
\begin{quote}\small
For each column and each indicated $b$, start a list with
$v_\ell=b^2$. For $i=1,\ldots,b$ add $\nu_s(\ell^{2i}-1)$ to
the entry at each prime divisor $s$, with missing entries
initially zero. For each indicated $a$ start with $w=1$.
For each entry multiply $w$ by $s$ exactly $\floor{v_s/a}$
times. Unless skipped, square and multiply to compare
$w^{3a(a-1)/2}$ with $q_0^{4\ell^b}$.
\end{quote}
Since $|T|\mid C$, this proves (ii).
\end{proof}

\begin{corollary}\label{cor:affinecost}
In \thmref{thm:rational}, with $N$ prescribed, every nonabelian
chief factor $A=T^a$ of $\Gamma_i$ with $a\ge3$ satisfies
\[
                    d(A)\le m_i\log p .
\]
If $N=T_0^h$ and $b_i\ge3$ of its factors are active at $i$,
the same inequality holds for $T_0^{b_i}$.
\end{corollary}
\begin{proof}
Use the absolute summand $X$ of dimension $n$ over $\FF_q$
in \eqref{eq:equalbits}. Discard the translation kernel, the
cyclic quotient of the rational stabilizer by the linear
stabilizer of $X$, and the scalar kernel when accounting for
nonabelian factors. Consider the simultaneous conjugation
projections of the latter stabilizer on the projective families.
Each kernel is invariant under the rational stabilizer, since
the latter acts with field maps preserving each family. The
joint projective kernel is abelian by the character calculation
in \thmref{thm:rational}. Intersect with the kernels successively
as in \lemref{lem:positioncost}.

On a family $T_1^b$ the image contains all inner automorphisms.
An inner chief factor has type $T_1$ and multiplicity at most
$b$. If $r$ is the least tensor dimension in the family, then
$T_1\le\PGL_r(q)$ and $r^b\le n$. Use \lemref{lem:slotcost}(i).
This also bounds the whole active family of $N$, with no
assumption on its orbits of factors. Above the inner group the
only possible nonabelian contribution is a section of $\Sym(b)$,
of weight at most $2^b\le n$ by \lemref{lem:positioncost}.
For an elementary family the linear conjugation image is a
subgroup of $\Sp_{2b}(\ell)$ with $\ell^b\le n$. Use
\lemref{lem:slotcost}(ii). The field maps need not fix the
values of the commutator pairing. Only invariance of the kernel
was used. Apply \eqref{eq:equalbits}.
\end{proof}

\subsection{Passing through one normal subgroup}\label{sec:passing}

A common construction applies to several kinds of local values.
Let $N\normal G$ fix their positions and suppose all elements
pass the comparison of $N$-orbit labels. Write $x_i,y_i$ for
the values, $H_i=N_{x_i}$, and choose $b_{g,i},c_i\in N$ with
\[
          g x_i=b_{g,i}x_{gi},\qquad y_i=c_i x_i
\]
for generators $g$. To find these data, intersect an actual
local transporter with the normal subgroup $N$, after removing
a position representative if necessary. For example the
transporter from $x_{gi}$ to $g x_i$ is $g$ times the
transporter from $x_{gi}$ to $x_i$. The required tables include
same-side entries. This choice aligns one position at a time.

\lead{A common translation}
If $N$ is elementary abelian, put
\begin{equation}\label{eq:commontranslation}
       V=\bigoplus_i N/H_i,\qquad U=\im(N\longrightarrow V).
\end{equation}
Since $gH_i g^{-1}=H_{gi}$, the affine maps given by conjugation
followed by addition of $b_{g,i}$ define a genuine action on $V$.
It is the action on the product of the common orbits, in the
chosen coordinates. On $V/U$ it factors through $G/N$. Compare
zero with the vector of the $c_i$ modulo $U$. If violated, this
is one condition of weight at most $\sum_i\log[N:H_i]$.
Otherwise correct the identity to reach the target and every
generator to fix the source by a common translation. Adjoin the
kernel of $N\to V$. This gives the complete answer by
\secref{sec:weak}.

\lead{A specified product of simple groups}
For $N=\prod_{j=1}^h T_j$, $T_j\simeq T$ nonabelian simple,
we will obtain letters with $N$ fixing all positions. At each
position either exactly one factor is transitive and the others
trivial, or two factors give the two ends of
\defref{def:letters}(ii) and the others are trivial.
In the first case the local group may supply a second end
outside $N$. Call this the \emph{specified} case. The number
of active $N$-factors per position is constant by transitivity.
We keep the actual $N$ until a condition is passed to $G/N$
or a restriction is found, even if some factors cease to be active.

\begin{lemma}\label{lem:passaffine}
For a violated affine comparison one can find a restriction,
pass a violated condition to a proper quotient, or reach the
specified case. The weight does not increase.
\end{lemma}
\begin{proof}
For a proper nonzero submodule of the linear module, test
the quotient. If the test succeeds, the fiber through the
source is invariant and contains the target, so we use that
fiber with the source as origin. If it fails, we retain only
the quotient. Iteration gives an irreducible linear part.
We then pass to the affine image by \corref{cor:matrixkernel},
rejecting a violation in the trivial image. The translations
in the linear kernel form an invariant subspace. If nonzero
they fill the module and translation correction gives the
complete answer. We may thus assume the linear part faithful.

Take a minimal nontrivial normal subgroup $N$ in this image.
Use \thmref{thm:rational} with $N$ prescribed. Compute the complete
tables for local values and project them to $N$-orbits.
All position sets and all individual transporters in this step
are obtained by the local algorithms of Sections~\ref{sec:shortint}--\ref{sec:rational}.
If the orbit labels fail, use \lemref{lem:label} with $\Gamma_0=\Gamma_i$
on the position stabilizer before projection, inflating the
orbit table there. The resulting action factors through $G/N$,
since $N$ fixes the positions and all the orbit labels.
Indeed in \eqref{eq:chiefprojection} the kernel on those
labels lies in $S$ and centralizes $W/P$, as its intersection
with $W$ lies in $P$. Thus it fixes even the new factor names.
At position $i$ we have $v\le p^{m_i}$. For a proper projection
or at most two factors this bound suffices. For three or more
in a diagonal projection use \corref{cor:affinecost}. The total
weight is at most $m\log p$.

If all orbit labels pass, the elementary abelian case is
\eqref{eq:commontranslation}, with each index at most $p^{m_i}$.
Otherwise $N$ is a simple power. The indices $[N:H_i]$ agree
and exceed one, since equality to one would make the whole
comparison pass. Use \lemref{lem:letterprojection}. Inactive
factors are independent in $H_i$, hence are absent from all
nontrivial projections. Use the second assertion of
\corref{cor:affinecost} for the active factors when there are
at least three, and the index bound in the other cases.
The resulting letters are in the specified case. Here no
quotient by $N$ has yet been taken.
\end{proof}

\subsubsection*{Letters on a block}

Let $E$ range over a transitive family of blocks of $u\ge2$
positions each, with alphabet size $t$. Write $F$ for a
local image of the block stabilizer, carrying the action on
some labels of the block contents and mapping onto its
permutation image $P$ on $E$. Suppose $P$ has a transitive
normal subgroup as in \lemref{lem:positioncost}. Denote the
kernel of $F\to P$ by $K$.

\begin{lemma}\label{lem:blockcost}
Suppose the last stable term $K^{(\infty)}$ of the derived
series is a product of at most two copies of a nonabelian
simple group, allowing the trivial product, and
$[K:K^{(\infty)}]\le 2t$. In \lemref{lem:label} a violated
comparison of the block labels costs at most
\begin{equation}\label{eq:blockcost}
                       \frac34 u\log t
\end{equation}
per block. The hypotheses on $K$ hold if it embeds by
restriction at one position as a normal subgroup of the
local letter group $\Gamma$.
\end{lemma}
\begin{proof}
A chief factor from $P$ satisfies \lemref{lem:positioncost}.
An elementary abelian chief factor of $F$ therefore costs at
most $\max(u,\log(2t))$, within \eqref{eq:blockcost} since
$t\ge5$ and $u\ge2$. For a nonabelian one, use $v\le t^u$
in the index bound for proper projections and pairs with
$a=2$. When $a\ge3$ the factor must come from $P$, since
inside $K^{(\infty)}$ the numerator and denominator are
normalized by the whole product, and its upper quotient in
$K$ is solvable. For the last assertion, the image of $K$
intersects $U$ of \defref{def:letters} in a product of full
simple factors and has solvable quotient of order at most
$2t$ by \eqref{eq:letterbound}. This intersection is perfect.
\end{proof}

\begin{lemma}\label{lem:orbitblock}
Suppose $N\normal G$ is elementary abelian or a power of a
nonabelian simple group, and $E$ is an $N$-orbit of positions
of size at least two. In the image $F$ on positions and
letters of $E$, the kernel $K$ on positions is determined by
one letter action and maps normally into $\Gamma$ there.
The complete tables for the block contents and for their
$N$-orbits can be computed in polynomial time.
\end{lemma}
\begin{proof}
Let $L$ be the image of $N$ in $F$ and $L_0=L\cap K$.
Both are normal in $F$. If $L$ is abelian, $L_0$ has abelian
normal image in each local $\Gamma$ because the position stabilizer
preserves $E$. Hence $L_0=1$ and $K$ centralizes $L$.
Otherwise
\begin{equation}\label{eq:twotypes}
                   L=L_0\times L_1,\qquad L_1=C_L(L_0).
\end{equation}
Now $L_1$ is normal in $F$ and centralizes $K$ by trivial
intersection. It is still transitive on $E$. In either case
$K$ centralizes a transitive group, so its action at one
position determines the others by conjugation. Its restriction
is normal in $\Gamma$ by the same block property. Apply
\lemref{lem:localposition} to the position image and then
\lemref{lem:smallker}, as explained after
\lemref{lem:localposition}. Compare the whole assignments in
this joint image by \thmref{thm:givenint}(i), and lift.
For distinct blocks use a position-set representative first.
Projecting to $G/N$ gives the orbit tables.
\end{proof}

\begin{lemma}\label{lem:passletters}
From a violated comparison of letters one can find a restriction,
pass a violated condition to a proper quotient, or reach the
specified case, without increasing the weight.
\end{lemma}
\begin{proof}
Take the faithful joint image on positions and letters.
If nontrivial take a minimal normal $N\ne1$. If it fixes
the positions, its image at each position is nontrivial by
faithfulness and transitivity. By \eqref{eq:letterbound} and
the normal subgroup description following it, $N$ is nonabelian
and maps at each position into $U$ by perfectness. Each simple
image is a full factor there, since it is subnormal in $U$.
This is the specified case.

Otherwise the $N$-orbits $E$ have a common size $u\ge2$.
Use \lemref{lem:orbitblock}. A violation on the orbit labels
passes to $G/N$ by \lemref{lem:label} with \lemref{lem:blockcost}.
If all pass and $N$ is abelian, its image on the block is
regular on the positions by $L_0=1$ in the preceding proof.
Thus $[N:N_{x_E}]\le u$. Use \eqref{eq:commontranslation}
on the blocks.

In the remaining case let $H=N_{x_E}$. Again $[N:H]>1$ and
$[N:H]\le t^u$. Apply \lemref{lem:letterprojection}, using this
index bound if a projection is proper. If all projections are
full, discard independent inactive factors. In \eqref{eq:twotypes}
$L_0$ has at most two simple factors by its faithful restriction
at one position and \eqref{eq:letterbound}. The other group
$L_1=T^b$ acts faithfully and transitively on $E$. The two
classes are preserved by the block stabilizer.

If a diagonal support contains two factors of $L_1$, take one
orbit of such pairs. Use $d(L_1)\le u$ for $b\ge3$ by
\lemref{lem:positioncost}, and the index bound for $b=2$.
If a support contains two factors of $L_0$, take their unique
pair and use the index bound. Otherwise the nonsingleton
supports form a matching between the two classes. For $z$
such pairs the index is $|T|^z$ and any one orbit costs at
most $\tfrac34 z\log|T|$. Each choice gives
\eqref{eq:blockcost} and reaches the specified case with the
original $N$. A trivial joint image with a violation is rejected.
\end{proof}

\subsection{One active factor at each position}\label{sec:oneend}

Keep the specified $N=\prod_{j=1}^h T_j$, $h\le l$. In this
section exactly one factor $T_j$ of $N$ acts nontrivially at
a given position. Write $I_j$ for its set of occurrences.
Ignore empty sets. The stabilizer $G_j$ of the factor acts
transitively on $I_j$. A block system there can be transported
to all the other occurrence sets. For each resulting block $E$
we have $G_E\le G_j$.

\lead{Combining occurrences}
Suppose a block system with $u=|E|\ge2$ has the following
properties.
\begin{enumerate}
\item The position action of $G_E$ is primitive or has a
specified transitive normal subgroup of the kind in
\lemref{lem:localposition}.
\item The kernel on positions in the joint image on $E$ is
determined by one local action, possibly together with the
common conjugation on $T_j$.
\item The labels $T_j x_E$ of whole block contents are acted
on through an image $F$ satisfying \lemref{lem:blockcost}.
\end{enumerate}
We obtain the actual block tables by Sections~\ref{sec:shortint}--\ref{sec:rational}.
Indeed $|\Aut T_j|\le B^2$ if the extra common action is used.
Project modulo $N$ to obtain the label tables. A violation gives
one condition on $G/N$ of no greater weight. Otherwise restrict
to the common orbit in each block. It is a transitive $T_j$-set
of size at most $\min(|T|,t^u)$ and greater than one. Enumerate
it, restrict the generator maps and use \lemref{lem:oneletter}
if necessary. The result is still violated, has weight no
larger, and has at most half as many occurrences of each active
factor. Store only the new alphabets and maps. This is an
equivariant consequence for the purpose of a restriction,
so the old block values need not be recovered.

We verify that these hypotheses can be attained unless a direct
comparison suffices. For a block on which a primitive group is
needed, take a minimal nonsingleton block in the relevant
transitive action, allowing the whole set. Its stabilizer is
primitive there. Within a previously chosen block this procedure
again gives a block for the original action, since translates
leaving the larger block are disjoint from it.

\begin{lemma}\label{lem:oneend}
In the case of one active factor, one can find a restriction or
pass one violated condition to $G/N$. If the old weight is $w$,
the new weight is at most $\max(w,Bl^3)$. The local work takes
time polynomial in the current input length, $B$ and $l$.
\end{lemma}
\begin{proof}
First suppose $|I_j|\ge2$. Write $\alpha_g$ for conjugation
on $T_j$ by $g\in G_j$.

\lead{Trivial centralizer}
If the centralizer of $T_j$ in the local letter group is trivial,
$gi$ and $\alpha_g$ determine the map on letters at $i$.
Indeed the difference of two choices centralizes $T_j$ at
that position. In a primitive block of occurrences, an element
fixing every position has $\alpha_g$ determined by its
permutation of one alphabet, since $T_j$ acts faithfully there.
This determines every letter map in the block. The image of
the kernel at that one position is normal in $\Gamma$, because its
position stabilizer preserves the block. Use the joint image
itself for $F$ in \lemref{lem:blockcost}. Thus we can combine
the occurrences.

\lead{All right translations present}
In the remaining case use $T_j=T$ as left translations, choosing
an origin at each occurrence. On the letters,
\begin{equation}\label{eq:rightaction}
       g:z_i\longmapsto\alpha_g(z_i)b_{g,i},\qquad
       \beta_{g,i}=\Inn(b_{g,i}^{-1})\alpha_g .
\end{equation}
The latter is the map on the right translations by conjugation.
The $\beta$ maps compose along the position permutations.
The pair $\alpha_g,\beta_{g,i}$ determines $b_{g,i}$ uniquely
by triviality of the center.

Let $K$ be the pointwise stabilizer of \emph{all} of $I_j$
in $G_j$. Then $\beta_i(K)$ is normal in $\beta_i(G_i)$,
which contains $\Inn T$. It is trivial or contains $\Inn T$,
since an automorphism centralizing all inner automorphisms
is the identity. By transitivity the same case holds everywhere.

\lead{Trivial right image on $K$}
The position and $\beta$ maps together now factor through the
faithful position group $P$ on $I_j$. Take a minimal nontrivial
normal subgroup of $P$ and a whole orbit $E$ of it. Its orbits
have common size at least two. Let $F$ be the image of $P_E$
on the positions of $E$ and the $\beta$ maps there. This
determines the orbit label. Indeed if all positions are fixed
and all $\beta_{g,i}=1$ on $E$, then
$\alpha_g=\Inn(b_{g,i})$ there. The $b_{g,i}$ are the same
and the action is a common left translation.

Apply the argument of \lemref{lem:orbitblock} to the image of
the selected normal subgroup in $F$. Each local group of
$\beta$ maps is between $\Inn T$ and $\Aut T$ and has no
nontrivial abelian normal subgroup. Thus the abelian case
again has trivial intersection with the position kernel, and
in the nonabelian case the complementary direct factor in
\eqref{eq:twotypes} is transitive. In either case the kernel
on positions of $F$ embeds normally at one position. Its
stable derived term has at most one simple factor with index
at most $|\Out T|\le t$. This gives \lemref{lem:blockcost}.
For the actual block contents, add the common $\alpha_g$ to
this image and use \eqref{eq:rightaction}. The kernel is still
determined by one local map and the common map. This verifies
all the combination hypotheses. The use of the whole normal
orbit ensures transitivity of the group centralizing the kernel.

\lead{Right image containing the inner group}
Put
\[
         K_0=K\cap\ker\alpha,\qquad
         Z_i=\ker(\beta_i:K_0\longrightarrow \Inn T).
\]
Each $\beta_i$ here is onto. An element of $K$ giving a
prescribed inner map has $\alpha_g$ inner as well. Left
multiply by an element of $T_j$ to cancel $\alpha_g$, leaving
all right maps unchanged. The equalities $Z_i=Z_k$ are
invariant under $G_j$, since $K_0\normal G_j$. For $v$
distinct kernels the joint image has order $|T|^v$ by
\lemref{lem:strips}. Hence $v\le l$. All of these kernels
are computed on the same $K_0$ using small tables.

If an equality class has size greater than one, take a primitive
block $E$ within it. For $i,k\in E$ there is an isomorphism
$\lambda_{ik}$ with $\beta_k=\lambda_{ik}\beta_i$ on $K_0$,
identifying $\Inn T$ with $T$. If $g\in G_E$ fixes all the
positions of $E$, conjugate this equality by $g$ on $K_0$.
Surjectivity gives
\[
               \beta_{g,k}
               =\lambda_{ik}\beta_{g,i}\lambda_{ik}^{-1}.
\]
This holds even if $g$ moves positions outside $E$. The letter
map at $i$ gives both $\alpha_g$ and $\beta_{g,i}$, and therefore
all letter maps on $E$. Its kernel image is normal at $i$ as
before. Use the joint image for $F$ and combine.

If the equality classes are singletons then $|I_j|\le l$ for
every active $j$. Use all the relative values $z_i^{-1}z_k$
on triples $(j,i,k)$, $i,k\in I_j$. Their maps are
\begin{equation}\label{eq:relative}
               z\longmapsto b_{g,i}^{-1}\alpha_g(z)b_{g,k}
\end{equation}
at the transported triples, now using the conjugation
isomorphisms also between factors. The maps compose by
\eqref{eq:rightaction} and $N$ acts trivially. One indicator
vector over $\FF_2$ on triples with their possible values
has weight at most $Bl^3$. Pass it to $G/N$ if violated.
Otherwise at each $j$ one common left multiplier aligns all
occurrences, since fixing one value and all its relative
values fixes the others.

\lead{Finishing with $N$}
If each active factor occurs once, enumerate its table to get
all corrections. If \eqref{eq:relative} passed, the correction
at each active factor is unique. In either case correct the
identity to reach the target and each generator to fix the
source. Include all source stabilizers in the active factors
and all unused factors of $N$. These generate the kernel on
projection to $G/N$ of the full source stabilizer, and the
corrected generators surject onto $G/N$. Thus we have the
complete answer to the current violated condition. Each
combination without a return at least halves the multiplicity.
The polynomial work for it uses the new tables directly.
\end{proof}

\subsection{Two active factors and closed walks}\label{sec:twoends}

It remains to handle letters on which two factors of $N$ act.
Use the $h$ factors as vertices. Each position is an edge on
its unordered pair of active factors. For an oriented edge
$j\to k$ the letter is the isomorphism $\phi:T_j\to T_k$
whose graph is the letter stabilizer in $T_j\times T_k$.
This determines the letter by self-normalization. At one edge
the possible maps form one class under inner automorphisms
of the target. Reversal takes inverses. If $\alpha_{g,j}$ is
conjugation from $T_j$ to $T_{gj}$, transport in the induced
orientation is
\begin{equation}\label{eq:edgetransport}
               \phi\longmapsto
               \alpha_{g,k}\phi\alpha_{g,j}^{-1}.
\end{equation}
This follows by moving its graph.

\begin{lemma}\label{lem:paralleledges}
One can find a restriction, pass to $G/N$, reduce to
\lemref{lem:oneend}, or obtain at most one edge on each
unordered pair. The reductions preceding
\lemref{lem:oneend} do not increase the weight.
\end{lemma}
\begin{proof}
The stabilizer of an unordered pair of ends is transitive on
its parallel edges. If there is repetition, take a primitive
block $E$ of size at least two there. In the actual joint
image, a map fixing the positions in $E$ is determined on
the letters by its action at one of them. That action gives
the conjugation on the two faithful factors, including any
exchange. A difference centralizing these factors at another
position is trivial. The kernel embeds normally in a local
$\Gamma$. Hence the whole block computation and
\lemref{lem:blockcost} apply as in \secref{sec:oneend}.

If the orbit labels pass, take the common orbit of the block
under the two factors. Its point stabilizer is the intersection
of the graphs. A proper projection gives the one-factor case
by \lemref{lem:letterprojection}(i), even if the local group
supplies an extra right action. If both projections are full
the graphs coincide, since the intersection projects onto
the whole domain of each isomorphism. Use their common graph
as one letter, of the same alphabet size. This at least halves
the parallel multiplicity. Therefore the passage to one active
factor can occur only once.
\end{proof}

\lead{Names for walks}
There are now at most $\binom h2$ positions. Take both directions
of every edge, including walks of length zero at all vertices.
A walk from $j$ to $k$ is evaluated by composition in
$\Isom(T_j,T_k)$. At most $B^2$ maps can occur for given ends,
by \eqref{eq:outer}. We must keep track of equality of walks on
both sides without requiring any chosen tree to be preserved.

\begin{lemma}\label{lem:walknames}
One can pass one violated binary point of weight $\poly(B,l)$
to $G/N$, or obtain common finite sets $\calP_{kj}$ of walk names
with an explicit $G/N$-action. They index walks from $j$ to $k$
modulo equality of evaluation, on both sides, with two injections
\[
          \iota^x,\iota^y:\calP_{kj}\longrightarrow
                             \Isom(T_j,T_k).
\]
The map from walks to names commutes with the action on walks.
\end{lemma}
\begin{proof}
Start with the empty walks. For the disjoint union $\calP_r$ of
the names known after $r$ steps form the candidates
\[
 W_r=\calP_r\ \sqcup\
       \{(e,v):v\in \calP_r,\ e\text{ starts at the end of }v\}.
\]
There is already an action on these candidates, trivial on $N$.
Evaluate by retaining the old map or composing an edge on its
left. On each side form the relation on $W_r$ of having the
same ordered ends and the same evaluation. By
\eqref{eq:edgetransport} a transporter carries the source
relation to the target relation, and a source stabilizer
preserves the source relation. Test their indicator vectors
on $W_r^2$. If violated, pass this one condition to $G/N$.

Otherwise the relations coincide and are group invariant.
Their common quotient gives $\calP_{r+1}$ and contains $\calP_r$.
There are at most $h^2B^2$ names and
$|W_r|\le(1+h^2)h^2B^2$. Complete the test also on the first
step without growth. At that point adjoining any one edge is
defined on names, agrees with evaluation on both sides and
commutes with the group action. Induction on length proves
the assertion for all walks.
\end{proof}

\begin{lemma}\label{lem:walkroot}
With these names, one can find a restriction or pass a single
violated condition to $G/N$ of weight polynomial in $B,l$.
\end{lemma}
\begin{proof}
At root $j$ use as label the injection on $\calP_{jj}$ modulo
one common inner conjugation of all its values in $\Aut T_j$.
Thus for $gj=k$ the comparison requires some $c\in\Inn T_k$
with
\begin{equation}\label{eq:root}
    c\,\alpha_{g,j}\iota^x(v)\alpha_{g,j}^{-1}c^{-1}
             =\iota^y(gv)\qquad(v\in \calP_{jj}).
\end{equation}
The action on these labels factors through $G/N$.
Equality of the walk relations alone has not imposed
\eqref{eq:root}.

To compute a table entry, take the coset carrying $j$ to $k$,
if nonempty. Enumerate its possible endpoint maps
$\alpha_{g,j}$ with their fibers, by the conjugation action
at $j$. There are at most $B^2$. For each one try the at most
$B$ choices of $c$. Since the target injection is one-to-one,
the left side of \eqref{eq:root} prescribes the image of every
$v$, or fails at once. Impose these individual point images
in order by ordinary orbit and stabilizer computations in the
current coset. The union over the choices is the transporter
of a label, so use \eqref{eq:union}. This works also on the
same side. Project the resulting table to $G/N$.

If a label condition fails on any orbit of roots, use
\lemref{lem:label} on that orbit. Take as local group the whole
root stabilizer. Its order is at most $2^l$ and the number of
roots at most $l$. The elementary abelian dimensions and the
numbers of simple factors in a chief factor are at most $l$.
Thus even the pair construction uses at most $l\binom l2$
positions of alphabet size at most $B$ when $l\ge2$, and the
single projections and binary points also have polynomial
weight. No bound on the full space of injections is needed.

Suppose all root labels pass. For any given $g$, denote the
edge maps of $gx$ and $y$ by $\phi$ and $\psi$, respectively.
Choose one root per connected component and one feasible
inner map $c$ at it. For a walk $s$ from that root put
\[
                          c_s=\psi_s c\phi_s^{-1}.
\]
It is inner at its endpoint. Indeed on each oriented edge
the two maps at the same position differ by an inner map,
and isomorphisms carry inner automorphisms to inner
automorphisms. Two walks to a vertex give the same $c_s$,
by applying \eqref{eq:root} to their closed concatenation
with one reversed. Consequently for every edge from $j$ to
$k$ the maps at the vertices satisfy
$\psi_e=c_k\phi_e c_j^{-1}$. Conversely any correction in
$N$ gives \eqref{eq:root} by composition. Each inner map
comes from a unique element of its factor. This proves
equivalence to the existence of $n\in N$ with $ngx=y$.

A tree can now be used for propagation. Enumerate the at
most $B$ choices per root and check the edges. Apply the
same construction with target equal to the source to get
all source stabilizers in $N$, generating independently
over components and including isolated factors. Correct the
identity to reach $y$ and the generators to fix $x$. As in
\lemref{lem:oneend}, the result is the complete answer to
the current violated condition.
\end{proof}

\subsection{Proof of the polynomial bound}\label{sec:weightedend}

\begin{proof}[Proof of \thmref{thm:smallint}]
For (ii), start one restriction as in \secref{sec:weighted}.
Use \lemref{lem:passaffine} or \lemref{lem:passletters}
according to the type of the current comparison. If either
produces the specified case, handle its given $N$ immediately
using \lemref{lem:oneend} or Lemmas~\ref{lem:paralleledges},
\ref{lem:walknames} and~\ref{lem:walkroot}. In particular, do not choose a new minimal
normal subgroup in a smaller letter description of the same
comparison.

Each round either terminates this restriction or factors the
condition through a proper quotient. Thus there are at most
$l+1$ rounds. Within a round the prime-field dimension
strictly decreases in the preliminary affine reductions.
Parallel edges and then single-factor occurrences are at
least halved in their respective combinations. Walk names
increase until the final test, with at most $l^2B^2+1$ tests.
There is only one comparison passed on at any step.
For some fixed polynomial $P$ all weights are bounded by
\begin{equation}\label{eq:weightend}
                   \max\{m\log p,\,P(B,l)\},
\end{equation}
where $m,p$ now denote the original input. Indeed only
\eqref{eq:relative}, the walk relations and the root tables
needed an allowance beyond the preceding weight. Each such
allowance depends just on $B,l$. Their polynomial is never
evaluated on the preceding weight. New primes come from
sections of $J$ or are two. The number of letter positions
is bounded by the weight and the alphabet sizes are at most
$B$. Recompute the matrix or letter action on compressed
generators in the original preimage $L$ after every change.

All local computations have polynomial cost in these quantities.
The comparisons on a rational summand use
\thmref{thm:rational}. Those on an orbit or a primitive block
use \lemref{lem:localposition} with the verified kernel
conditions. The uses there of \thmref{thm:givenint} call
intersection only in images for which it has already been
constructed in Sections~\ref{sec:shortint}--\ref{sec:rational}. No intersection in the
current ambient group is used in these reductions. All other
tables use normal intersections, words, orbits and explicit
maps. Pull back a restriction, then restart the original
problem by \lemref{lem:charge}. There are at most $l+1$
starts. This proves (ii).

\lead{From a subgroup to one point}
For $S<L\le J$ take \eqref{eq:chiefprojection} in $L$.
We construct an affine action and a point $v$ with
$S\le L_v<L$. The abelian case is the origin in the affine
action of \lemref{lem:label}. For $A=T^a$ let $H_i$ be the
coordinate projections of $H$ and $H_*=\prod H_i$. If $H_*<A$,
encode $zH_*$ by the direct sum of the indicators of the
$z_i H_i\subseteq T_i$. If $H_*=A$, encode $zH$ by the direct
sum of the indicators of all its ordered two-coordinate
projections. By \lemref{lem:strips} these determine precisely
the coset, since the value at one coordinate of each diagonal
support determines the rest. In either case let $v$ be the
encoding for $z=1$. This encoding has a nontrivial orbit,
is fixed by $S$, and has length at most $(1+Bl)^2$ over
$\FF_2$.

For a generator written $ws$, $w\in W$, $s\in S$, permute
the indicated coordinates and their entries using
$z\mapsto (wP)\,szs^{-1}$ in $A$. Here conjugation means the
induced automorphism. The action on cosets is well defined
since $S$ preserves both $H$ and $H_*$. Different writings can
give different permutations off the encoded orbit. Take
\emph{only the linear span of the orbit} by closing the
marked vector under the chosen generator matrices. Every
relation fixes every encoded orbit vector, hence is the
identity on this span. This gives a genuine linear action
and the required point. All dimensions, including the
elementary abelian case, are at most $(1+Bl)^2+l$.

\lead{Intersecting}
After a left translation seek $H_0\cap aS$. Maintain
$H_0\cap aL=xK$, starting with $L=J$, and stop on the empty
answer. Then $K\le L$ and $x^{-1}a\in L$. For the point just
constructed the next condition on $k\in K$ is
\[
              xk\in aL_v\quad\Longleftrightarrow\quad
                        kv=(x^{-1}a)v .
\]
Applying (ii) replaces $L$ by $L_v$ in each nonempty step.
Since $L_v<L$, at most $l$ comparisons are needed, all
constructed in the original group. This proves (i), from
which (iii) follows by \thmref{thm:givenint}(i).
\end{proof}

\subsection{Orders of large composition factors}\label{sec:cutoff}

We first impose the table of tuple orbits of the unrestricted
operand of a coset intersection. The crucial point is that a
fixed tuple length forces surjectivity on all nonabelian
chief factors of an intermediate group. We establish this
for a normal inclusion by studying the quotient, then remove
normality and use the result to compute the intersection.

For $B\ge1$ let $b_B(G)$ be the product, with multiplicities,
of the orders of the nonabelian composition factors of $G$
of order greater than $B$. We call these factors \emph{large}
and the groups in $\calC_B=\{G:b_B(G)=1\}$ \emph{small}.
There is no bound on the order of a small group.

\begin{lemma}\label{lem:monotone}
For $H\le G$ and $N\normal G$,
\begin{equation}\label{eq:monotone}
 b_B(H)\le b_B(G),\qquad
 \frac{b_B(G)}{b_B(H)}
  =\frac{b_B(N)}{b_B(H\cap N)}
    \frac{b_B(G/N)}{b_B(HN/N)} .
\end{equation}
Equality in the inequality holds if and only if on each large
nonabelian chief factor $U/V$ of any one chief series of $G$
we have $(H\cap U)V=U$. If it holds then it holds for every
chief series and at every larger cutoff.
\end{lemma}
\begin{proof}
Composition factors with multiplicities are independent of
the series. Indeed for two distinct maximal proper normal
subgroups their product is the group, so refine both series
through the intersection and use induction there and in the
two subgroups. Thus $b_B$ is multiplicative on normal series.
Intersect a composition series with $H$. A section of a small
factor is small, and in a large simple factor the contribution
is at most the order of the image of the intersection.
This gives monotonicity, and multiplicativity gives the identity.
Both ratios on the right are at least one. Apply the identity
to a chief series. In a large chief factor the product for
the factor equals its order, forcing surjectivity in case of
equality. Small layers contribute one also in every subgroup.
This proves the equivalences and the assertion on increasing $B$.
\end{proof}

In particular $\calC_B$ is closed under subgroups, quotients,
extensions and finite direct products. We will also use
\eqref{eq:monotone} on sections which are not chief. A ratio
in this identity need not be an integer.

\subsection{Tuple orbits for a normal inclusion}\label{sec:invisible}

We say that $K\le P$ \emph{agree on $r$-tuples} if they
have the same orbits on ordered $r$-tuples, with repetitions
allowed. Equivalently, for each $g\in P$ and each set of at
most $r$ points there exists a single element of $K$ agreeing
with $g$ on that set.

\begin{theorem}\label{thm:invisible}
Suppose $K\normal P$.
\begin{enumerate}
\item If $P\le\Sym(\Omega)$ and $K,P$ agree on $26$-tuples
of points, then $P/K$ is solvable.
\item If $P\le\GammaL(V,F)$ on a finite vector space over
a finite field and $K,P$ agree on $25$-tuples of vectors,
then $P/K$ is solvable.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:tuplekernel}
For $K\normal P\le\Sym(\Omega)$, the action of $P/K$ on
$K\backslash\Omega^{26}$ has solvable kernel. This action
and the full preimage of its kernel are computable in
deterministic polynomial time.
\end{corollary}
\begin{proof}
Enumerate the tuple orbits of $K$, act on them by the
generators of $P$ and compute the kernel $\Gamma$ in $P$.
By definition $\Gamma,K$ agree on $26$-tuples. Use the theorem
on $K\normal \Gamma$.
\end{proof}

\begin{lemma}\label{lem:joinquotients}
Let $K,\Gamma\normal P$, $U=\Gamma\cap K$, and let $a_i$ be a finite family
of homomorphisms on $\Gamma$ with solvable joint kernel. If
$a_i(\Gamma)/a_i(U)$ is solvable for each $i$, then $\Gamma/U$ is
solvable.

In particular suppose $P$ permutes a set of positions and
$\Gamma$ is the position kernel. Let $a_i$ be defined on the
stabilizer $P_i$ of each position, with solvable joint kernel
on $\Gamma$. If the quotient of the position images and all
$a_i(P_i)/a_i(K_i)$ are solvable, then $P/K$ is solvable.
\end{lemma}
\begin{proof}
Put $\Gamma_0=\bigcap_i a_i^{-1}(a_i(U))$ in $\Gamma$. Then $\Gamma/\Gamma_0$
is solvable by its embedding in the product of quotients.
Each $\Gamma_0\cap\ker a_i$ maps onto $\Gamma_0/U$. The left-nested
commutator of these subgroups, taking them successively,
lies in the joint kernel. Hence the corresponding lower
central term of $\Gamma_0/U$ is solvable. This proves the first
assertion, including a trivial family with solvable $\Gamma$.

For the second assertion $[K_i,\Gamma]\le U$. Thus
$a_i(\Gamma)\cap a_i(K_i)$ is central modulo $a_i(U)$ in
$a_i(\Gamma)$. Factoring it out gives a subgroup of
$a_i(P_i)/a_i(K_i)$. Apply the first assertion, then use
$\Gamma K/K\simeq \Gamma/U$ and the quotient of the position images.
In particular, we have not equated a projected intersection
with an intersection of projections.
\end{proof}

We use two elementary ways to specify up to $26$ selected
indices by subsets. With arbitrary subsets, give the selected
indices distinct nonzero five-bit codes and all others zero.
With subsets of size at most two, a list of $s$ distinct
indices $i_1,\ldots,i_s$, $3\le s\le26$, is specified by
\begin{equation}\label{eq:pathcode}
                \{i_j,i_{j+1}\},\qquad 1\le j<s .
\end{equation}
Their incidence lists are distinct and nonempty. For $s=1,2$
use singletons. A permutation matching all the subset images
therefore matches all the indicated indices.

\subsubsection*{The vector assertion}

We prove \thmref{thm:invisible} by induction on the cardinality
of the underlying set. At the same cardinality prove (ii)
first, allowing induction in (ii) on the dimension over the
field in use. Empty sets, singletons and zero spaces are
immediate. Let $q=|F|$ and $d=\dim_F V$.

Suppose $W$ is a nonzero proper $P$-invariant $F$-subspace.
Restriction and lifting preserve agreement on $W$ and $V/W$,
respectively. An element of the joint kernel fixes $W$ pointwise,
so its field automorphism is trivial. The joint kernel therefore
embeds in the additive group $\Hom_F(V/W,W)$. Induction and
\lemref{lem:joinquotients} with $\Gamma=P$ now give the assertion,
and we may assume irreducibility.

Adjoin the scalars $Z=F^\times I$ to both groups. Agreement
persists, and the kernel of $P/K\to PZ/KZ$ is a section of
the scalar group. Assume henceforth that $Z\le K$. Write
$P_0,K_0$ for the linear parts, that is, the subgroups with
trivial field map. If $K_0=Z$, match a given $g\in P_0$
on $v,\alpha v$ for nonzero $v$ and a field generator $\alpha$.
The matching element of $K$ has field map fixing $\alpha$,
so is a scalar. Thus $g$ fixes all lines and is scalar,
as seen on a basis and sums of pairs. The remaining field
quotient is cyclic.

Otherwise choose a minimal nontrivial $P/Z$-normal subgroup
$R/Z$ inside $K_0/Z$. Restriction to $R$ is completely
reducible. The $P$-translates of one simple submodule,
including semilinear translates, are simple and span $V$.
The isotypic components are permuted, since an isomorphism
of modules conjugated by the same semilinear map is linear.
If there are several components, an arbitrary subset is the
support of a vector. Five vectors thus give agreement on
$26$-tuples of component names. There are fewer names than
vectors. For a component stabilizer there is agreement on
$25$-tuples in the component. A nonzero entry forces a match
to stabilize the component, and zero tuples require nothing.
Use both smaller assertions and \lemref{lem:joinquotients}.

With one isotypic component, the center of $F[R]$ is a
field $E$ by \secref{sec:algebra}. If $E>F$, the action
is semilinear over $E$ by conjugation on the center, on the
same set of vectors in smaller dimension. Otherwise
\[
 V=W\otimes_F U,\qquad F[R]=\End_F(W)\otimes 1,\qquad
                          \dim_F W>1 .
\]
If $\dim_F U>1$, $P$ preserves both matrix algebras. Matrix
units, after removing the common field map, give the two
projective semilinear actions. Take the full preimages of the
images of $P$ and $K$ on each factor in its semilinear group,
including all scalars. On $W$ these preimages agree on
$25$-tuples of vectors. Indeed test $w_i\otimes u$ with
the same nonzero $u$ in every entry. If some $w_i\ne0$, the
two images of $u$ span the same line, so \emph{one} scalar
aligns all the first components. The all-zero tuple is
automatic. The argument on $U$ is identical. Use induction
on the two smaller spaces and \lemref{lem:joinquotients} on
the projective actions, whose joint kernel consists of scalars.

It remains that $F[R]=\End_F V$. We use \lemref{lem:simpletensor}.

\lead{Nonabelian projective group}
If $R/Z=\prod_{j=1}^r T_j$, its factor algebras give
$V=\bigotimes_j V_j$ with $\dim_F V_j\ge2$. The group $P$
transports the factors and their projective points. A nonzero
pure tensor determines each of its lines, for example by
contracting the other factors. Take one such tensor, and for
each of five subsets take a tensor changing precisely the lines
in that subset. Agreement gives agreement on $26$-tuples of
factor names, and $r<|V|$. Use (i) at smaller cardinality.
In the kernel on factor names remove first the cyclic field
image and then the outer images, solvable by \eqref{eq:outer}.
An element acting by inner automorphisms on every factor can
be multiplied by an element of $R\le K$ to centralize $R/Z$
projectively. A linear element left over is scalar by
\lemref{lem:simpletensor}. This proves solvability of the
remaining quotient.

\lead{Elementary abelian projective group}
Here $|R/Z|=\ell^{2a}$, $\ell\mid q-1$, $d=\ell^a$,
$a\ge1$. Conjugation on $R/Z$ has kernel in $P_0$ contained
in $R$, by the character assertion of \lemref{lem:simpletensor}.
Thus
\begin{equation}\label{eq:linearkernelorder}
                    |P_0|<q\ell^{4a^2+2a}.
\end{equation}
Each nonscalar element of $R$ has all eigenspaces of dimension
at most $d/\ell$ over an algebraic closure. Its $\ell$th
power is scalar and conjugation multiplies it by all $\ell$th
roots of unity. For a nonscalar $g\in P_0$ outside $R$, choose
$r\in R$ with $r^{-1}grg^{-1}\in R$ nonscalar. An eigenspace
of dimension $e$ for $g$ and its translate for $r^{-1}gr$
at the same eigenvalue intersect in dimension at least $2e-d$.
The commutator just displayed is the identity on this
intersection. Hence $2e-d\le d/\ell$, so $e\le3d/4$.
No semisimplicity of $g$ is needed.

Each nonidentity element of $P_0$ fixes at most a fraction
$q^{-6d}$ of the ordered $24$-tuples. This includes nonidentity
scalars. Since
\[
             1+4a^2+2a<6\cdot 2^a\le6d ,
\]
the sum of these fractions is less than one by
\eqref{eq:linearkernelorder}. The inequality follows by
checking $a=1,2,3$, after which the left side at most doubles.
We obtain a tuple with trivial linear stabilizer. For a
nonzero entry $v$ of this tuple, adjoining $\alpha v$ forces
the field automorphism to be trivial as well. Agreement on
the resulting $25$-tuple implies $P=K$. The argument requires
only the existence of this tuple.

\subsubsection*{The permutation assertion}

For intransitive $P$ the assertion follows by induction on
the orbits and \lemref{lem:joinquotients}. In a transitive
imprimitive action, choosing representatives gives agreement
on $26$-tuples of blocks. A permutation mapping even one
point of a block back into it stabilizes that block, so the
block stabilizers agree on $26$-tuples within a block. Again
induction and \lemref{lem:joinquotients} apply.

We may therefore suppose $P$ primitive and $K\ne1$, since
$K=1$ forces $P=1$. Choose a minimal nontrivial $P$-normal
subgroup $M$ contained in $K$. Primitivity makes $M$
transitive. If $M$ is abelian, it is elementary abelian
and regular, and we identify it with the translation group.
Matching the origin together with $25$ vectors gives the vector
hypothesis for $K_0\le P_0$, the two origin stabilizers.
Since $P/K\simeq P_0/K_0$, this proves the assertion.

Let $M=\prod_{j=1}^r T_j$ be nonabelian. Its centralizer
in $P$ is semiregular, and if nontrivial is transitive.
If this centralizer meets $K$ nontrivially, their intersection
is transitive and equals the centralizer. If the nontrivial
centralizer meets $K$ trivially, it commutes with $K$, so
$K$ is regular as well. Agreement on pairs with a regular
group implies equality, since one point image determines
the matching element. Thus we may take $C_P(M)\le K$.
Modulo $M C_P(M)$ the kernel on factor names embeds in the
product of the solvable outer groups. It is enough to prove
solvability for the quotient of the actions on the names.

Fix $x\in\Omega$ and write $y=ax$, $a\in M$. Since
$P=MP_x$, $P_x$ is transitive on the factors. All projections
of $M_x$ are proper or all are full. We have
$r<|\Omega|$ by \corref{cor:lognames}.

If all projections are proper, the indices $j$ for which
$y\notin(\prod_{i\ne j}T_i)x$ are exactly those where
$a_j$ is outside the corresponding projection. Every subset
can be so specified and the test is equivariant. The point
$x$ and five further points give agreement on $26$-tuples
of names. Use induction.

Otherwise \lemref{lem:strips} gives equal-sized diagonal
supports of size $b\ge2$. The partition is independent of $x$
because conjugation by $M$ preserves the supports. A support
$S$ can be tested by $y\notin(\prod_{i\notin S}T_i)x$,
independently across supports. Thus there is agreement on
$26$-tuples of supports. If $b\le4$, induction on the
supports suffices since the internal permutations have
solvable image. For $b\ge5$, at two indices $j,k$ in the
same support the test
\[
                     y\in\Big(\prod_{i\ne j,k}T_i\Big)x
\]
says that the two coordinates of $a$ agree after identification
by the diagonal isomorphisms. Mark any subset of at most two
indices by taking the same nonidentity value there and identity
elsewhere in these coordinates. Within each support a marked
part, when present, is the strictly smaller equality class.
This prescription is read equivariantly by the pair tests.
Now $x$ and the at most $25$ further points in
\eqref{eq:pathcode} give agreement on $26$-tuples of individual
names. Induction finishes the proof of
\thmref{thm:invisible}.\hfill$\square$

\subsection{Removing the normality hypothesis}\label{sec:inclusion}

Write $\Soc G$ for the group generated by all minimal nontrivial
normal subgroups of $G$. We use the theorem of Praeger and Saxl
\cite[Theorem~1]{PSclosure} that a finite primitive group and
its $k$-closure have the same socle for $k\ge6$. Here the
$k$-closure is the group preserving each ordered $k$-tuple
orbit.

\begin{lemma}\label{lem:six}
Let $T$ be nonabelian simple and $\calC$ a $T$-conjugacy
class of a nonidentity element or a nontrivial proper subgroup
of $T$. Suppose $J\le\Aut T$ preserves $\calC$. If for
every $t\in T$ and every subset of $\calC$ of size at most
six some element of $J$ agrees with conjugation by $t$ on
that subset, then $\Inn T\le J$.
\end{lemma}
\begin{proof}
Identify $T$ with $\Inn T$. The groups $P=TJ$ and $J$ agree
on six-tuples of $\calC$, since each element of $T$ preserves
each $J$-orbit there. As $T$ is centerless and simple, the
class $\calC$ has at least two members. Take a coarsest
$P$-invariant partition with at least two parts. Then $P$
acts primitively on the parts and $T$ acts transitively.
This action of $P$ is faithful because its kernel meets
$T$ trivially, hence centralizes $T$ and is trivial in
$\Aut T$.

Taking representatives gives the same agreement on the parts.
In particular $J$ is transitive and primitive there, since
invariant equivalences are unions of pair orbits. The two
six-closures are identical. Applying the quoted theorem to both
groups gives $\Soc J=\Soc P=T$ in this action. Pull back by
faithfulness.
\end{proof}

\begin{lemma}\label{lem:four}
Let $M=\prod_{j=1}^r T_j$ be a nonabelian minimal normal
subgroup of $G\le\Sym(\Omega)$. Fix a factor $T=T_i$ and
a point $x$ moved by $T$. There is a tuple $W$ of at most
four points including $x$ such that
\[
              gW=tW,\quad g\in G,\quad t\in T
                        \quad\Longrightarrow\quad g\in N_G(T).
\]
\end{lemma}
\begin{proof}
It suffices to treat $t=1$. The set
$\Gamma(x,y)=\{j:y\in T_jx\}$ is transported by conjugation on
factor names. If the projection of $M_x$ at $i$ is proper,
take $a\in T$ outside it. Then $\Gamma(x,ax)=\{i\}$, since an
element $b$ in another factor with $bx=ax$ would give
$b^{-1}a\in M_x$.

Otherwise by \lemref{lem:strips} the full projections occur
independently of the proper ones. The diagonal support of
$i$ has size at least two, since $T$ moves $x$. If its size
is at least three, $\Gamma(x,ax)=\{i\}$ for every nonidentity
$a\in T$, since a two-coordinate element cannot be nontrivial
on this diagonal alone. For a support $\{i,j\}$ we have
$\Gamma(x,ax)=\{i,j\}$ for every such $a$, $T_x=1$, and $T_jx=Tx$.
Identify $Tx$ with $T$ using $x$ as identity. The two actions
are the left and right regular groups. Take noncommuting
$v,w\in T$ and
\[
                         W=(x,vx,wx,vwx).
\]
Fixing these points preserves the factor pair. An interchange
would give a permutation $f$ fixing the identity and conjugating
left to right multiplication. Evaluation at the identity
gives $f(ab)=f(b)f(a)$, contradicting the three further
fixed points. Hence the individual factor is preserved.
\end{proof}

Put
\begin{equation}\label{eq:tuplelength}
              a=26,\qquad u=a^2+4+6=686,\qquad k_*=au=17836 .
\end{equation}

\begin{lemma}\label{lem:containminimal}
If $H\le G\le\Sym(\Omega)$ agree on $u$-tuples, then $H$
contains every nonabelian minimal normal subgroup of $G$.
\end{lemma}
\begin{proof}
Use $M,T,x,W$ of \lemref{lem:four}. Put $H_0=H\cap N_G(T)$
and let $\chi:H_0\to\Aut T$ be conjugation. For any list
$Z=(z_1,\ldots,z_a)$ of $a$-tuples, let $H_Z$ be the subgroup
of $H_0$ fixing each orbit $Tz_i$ setwise. We claim
\begin{equation}\label{eq:inneronlist}
                        \chi(H_Z)\ge\Inn T .
\end{equation}

If $T_x\ne1$ use the class of $T_x$ in \lemref{lem:six}.
For each of at most six specified members take a point
$y\in Tx$ with this stabilizer. Given $t\in T$, match it
by $h\in H$ on $W$, all entries of $Z$ and these extra points.
Their number is at most $u$. By \lemref{lem:four}, $h$
normalizes $T$. It belongs to $H_Z$ and sends $T_y$ to
$T_{ty}=tT_yt^{-1}$. As soon as one member is specified
the automorphism preserves the class, so the class stabilizer
in $\chi(H_Z)$ satisfies \lemref{lem:six}. If $T_x=1$, we
use a conjugacy class of a nonidentity element and the
points $wx$ for its specified members $w$. We then have
$\chi(h)(w)tx=h(wx)=twx$, giving
$\chi(h)(w)=twt^{-1}$ by regularity on $Tx$. This proves
\eqref{eq:inneronlist} also in this case.

Now $H\cap T$ is normalized by $H_0$ and therefore is normal
in $T$. Suppose $H\cap T=1$. Consider
\[
        \rho:N_G(T)\longrightarrow\Sym(T\backslash\Omega^a).
\]
By \corref{cor:tuplekernel}, $\ker\rho/T$ is solvable.
Then $\Gamma=H_0\cap\ker\rho$ is solvable, since $\Gamma\cap T=1$.
Its image under $\chi$ is solvable and normal in a group
containing $\Inn T$. The centralizer argument of
\lemref{lem:six} shows $\chi(\Gamma)=1$. For
$P_0=\chi^{-1}(\Inn T)$ and $C=\ker\chi$ it follows that
\[
                    \rho(C)\normal\rho(P_0),\qquad
                    \rho(P_0)/\rho(C)\simeq T .
\]
But the two images agree on $a$-tuples of orbit names.
Given $b\in P_0$ and representatives $z_i$ of the names,
choose $h\in H_Z$ with $\chi(h)=\chi(b)$ by
\eqref{eq:inneronlist}. Then $bh^{-1}\in C$ matches $b$
on them. The quotient must be solvable by
\thmref{thm:invisible}(i), a contradiction. Thus $T\le H$.
Apply this to each factor.
\end{proof}

\begin{theorem}\label{thm:tuples}
Suppose $H\le G\le\Sym(\Omega)$ agree on $k_*$-tuples.
For every $K\normal G$, every nonabelian minimal normal
subgroup of $G/K$ is contained in $HK/K$. In particular
$b_B(H)=b_B(G)$ at every cutoff $B$.
\end{theorem}
\begin{proof}
Put $\bar G=G/K$, $\bar H=HK/K$. The kernel $\Gamma$ of $\bar G$
on $K\backslash\Omega^a$ is solvable by
\corref{cor:tuplekernel}. The two images agree on $u$-tuples
there by taking representatives, since $au=k_*$.
For a nonabelian minimal normal subgroup $M$ of $\bar G$
we have $M\cap \Gamma=1$, so $M$ maps isomorphically to a minimal
normal subgroup. By \lemref{lem:containminimal}, $M\le\bar H \Gamma$.
Also $[M,\Gamma]=1$. Thus $\bar H\cap M\Gamma$ in $M\times \Gamma$ maps
onto $M$. Its stable derived term still maps onto the perfect
$M$ and maps trivially to $\Gamma$. Hence $M\le\bar H$. Take
$K$ to be the denominator at each step of a chief series
and use \lemref{lem:monotone}.
\end{proof}

\subsection{Intersection when the large factors agree}\label{sec:oneside}

Here and below an algorithm with cutoff $B$ has cost polynomial
in the explicit input length, the original degrees and $B$
by value. We first give a way of choosing a small subgroup
before a stabilizer is known.

\begin{lemma}\label{lem:cover}
Given $X\le\Sym(\Omega)$ one can compute a subgroup
$J\le X$ in $\calC_B$ such that
\[
                 X=JA\qquad
       \text{for every } A\le X\text{ with } b_B(A)=b_B(X).
\]
The assertion holds for a section given by full preimages,
with $J$ the image of a small subgroup of the numerator.
\end{lemma}
\begin{proof}
For a permutation group $C$ with $F\normal C$ and $C/F$
small, first obtain a small subgroup surjecting onto $C/F$.
If $C$ is not small, $F$ is nonsolvable, so it has a
nonnormal Sylow subgroup $P$. Otherwise all its Sylow
subgroups would commute with one another and give a
nilpotent group. We use the deterministic permutation
algorithms of Kantor \cite{Sylow,SylowNorm} for Sylow
subgroups, a conjugator and a Sylow normalizer inside
the given group $F$. The primes to test are at most the
degree. For each generator $c$ of $C$, take $f_c\in F$
conjugating $cPc^{-1}$ to $P$. Thus
\[
     C=N_C(P)F,\qquad
     N_C(P)=\angles{N_F(P),\, f_c c:\ c\text{ a generator of }C}.
\]
The displayed generators surject onto $C/F$ and contain
the full kernel in the normalizer. Repeat with $N_C(P)$
and $N_F(P)$. The group strictly decreases while retaining
the original quotient.

Starting with $S=X$, descend a chief series
$1=N_0<\cdots<N_s=X$ while maintaining $N_i\le S$ and
$S/N_i\in\calC_B$. At a small layer $N_i/N_{i-1}$ we
retain $S$. At a large layer the preceding construction
gives a small subgroup $S'\le S$ surjecting onto $S/N_i$,
and we replace $S$ by $S'N_{i-1}$. In either case the
group modulo $N_{i-1}$ is small and its image modulo $N_i$
is unchanged. Thus the images on higher layers of the
intersections with their numerators are unchanged as well. At the end $J=S$ intersects the numerator
of every small layer in a group surjecting onto that layer.

For $A$ as in the statement, \lemref{lem:monotone} gives
the analogous surjectivity on every large layer. Induct
upwards to prove $N_i=(J\cap N_i)(A\cap N_i)$. For a
small layer remove a representative on the left from $J$,
for a large one on the right from $A$, then use the
assertion at $N_{i-1}$. The section version follows by
applying the construction to the numerator and cancelling
the common denominator in \eqref{eq:monotone}.
\end{proof}

\begin{lemma}\label{lem:equalint}
Let $A,J\le X$, $g\in X$, with $J\in\calC_B$ and
$b_B(A)=b_B(X)$. One can compute $J\cap gA$ in polynomial
time with cutoff $B$, also when $X$ is a represented section.
\end{lemma}
\begin{proof}
Descend a chief series of $X$. For adjacent terms $M<N$
suppose $J\cap gAN=xJ'$ has been obtained, with $J'\le AN$.
Stop on the empty set. Put $a=x^{-1}g\in AN$. If $N/M$ is
large, then $(A\cap N)M=N$ by \lemref{lem:monotone} and
$AN=AM$. Otherwise $\Gamma=J'N/M$ is an extension of the
small group $N/M$ by an image of $J'$, so $\Gamma\in\calC_B$.
Choose $t\in A$ with $at\in N$. Writing bars for images
modulo $M$, compute in $\Gamma$
\begin{equation}\label{eq:equalint}
                    \overline{J'}\ \cap\
                 \overline{at}\ \overline{A\cap J'N}
\end{equation}
by \thmref{thm:smallint}(i). To obtain $A\cap J'N$,
lift generators of $J'$ modulo $N$ into $A$ and adjoin
$A\cap N$. All lifts and the choice of $t$ use only a
normal operand. Since $(AM)\cap(J'N)=(A\cap J'N)M$,
the full preimage of \eqref{eq:equalint} within $J'$ is
exactly $J'\cap aAM$. Multiply back by $x$. The algorithm
keeps only one coset at each step.
\end{proof}

\section{Stabilizers and lifting through a normal series}\label{app:layers}

The equality $b_B(A)=b_B(G)$ for $A\le G$ need not pass to
the stabilizers of a point. We prove that it does pass when
the point has the same orbit under the two groups.
This allows us to recover the action of a subgroup through
a normal series from the inner automorphisms induced by
the known stabilizers.

\subsection{A factorization theorem}\label{sec:factorization}

The proof uses transitive subgroups of affine groups and
subgroups transitive on a Cartesian product. In the latter
case we need transitivity on the entire product.

In Sections~\ref{sec:factorization}--\ref{sec:factorend} assume $B\ge276!$. A group is small if it
belongs to $\calC_B$.

\begin{theorem}\label{thm:factorization}
For finite groups $A,\Gamma\le G$,
\[
 G=A\Gamma,\quad b_B(A)=b_B(G)
                  \quad\Longrightarrow\quad b_B(A\cap \Gamma)=b_B(\Gamma).
\]
\end{theorem}

\begin{corollary}\label{cor:commonorbit}
Suppose $H\le G$ and $b_B(H)=b_B(G)$. In any action with
$Hx=Gx$ we have $b_B(H_x)=b_B(G_x)$. Equality persists
under any common homomorphism of the two stabilizers.
\end{corollary}
\begin{proof}
Use $G=HG_x$ in the theorem, then \eqref{eq:monotone}.
\end{proof}

For a transitive action of $F$ on a set $X$ write the desired
property as
\begin{equation}\label{eq:retain}
                          b_B(F_x)=b_B(F).
\end{equation}
One may factor out the action kernel since it lies in both groups.
If $N\normal F$ is small and \eqref{eq:retain} holds on the
set of $N$-orbits, it holds on $X$. Indeed the stabilizer
of $Nx$ is $NF_x$ and $b_B(NF_x)=b_B(F_x)$.

In a product action on $\prod_{i\in I}Y_i$ a permutation of
the positions is accompanied by a bijection from each $Y_i$
to its destination alphabet, with the composition law. The
\emph{local group} at $i$ is the image on $Y_i$ of the
stabilizer of $i$. Transitivity on the product forces every
local group to be transitive. Otherwise transport a nonempty
proper orbit to all positions of that orbit of positions.
The number of letters in the transported sets is an invariant
which is not constant.

We use two reductions for product actions with all local groups
in a class closed under taking subgroups and quotients. Delete
singleton alphabets and, if desired, take the faithful image.
If there are two nonempty invariant parts of the positions,
project to the first and then act by the stabilizer of a point
there on the second. The latter is transitive by transitivity
on the full product. If the positions are transitive but a
local group is imprimitive, transport a proper nontrivial
block system to every position. Project first to the product
of block sets and then act by the stabilizer of a word of
blocks on its fiber. In both reductions the local groups are
sections of the old ones, both actions are transitive on
strictly smaller sets and their successive point stabilizers
give the original one. These arguments concern the actual
groups, including any kernel in each action.

\subsection{Affine actions without a translation hypothesis}\label{sec:transitiveaffine}

\begin{lemma}\label{lem:transitiveaffine}
Property \eqref{eq:retain} holds for both of the following
transitive actions.
\begin{enumerate}
\item A subgroup of $\AGL_d(p)$ acting on all of $\FF_p^d$.
\item A product action with solvable local groups.
\end{enumerate}
\end{lemma}

\begin{proof}
Induct on the number of points, proving (i) first at a fixed
size. A singleton is immediate. In (i), write $V=\FF_p^d$.
For a proper nonzero invariant subspace of the linear part,
use the quotient and then the action on a fiber, both affine.
Hence assume the linear part irreducible. A nontrivial
intersection with the translations then contains all
translations, proving \eqref{eq:retain}. Otherwise $F$ has
a faithful irreducible linear representation on $V$.
We do not assume the affine action primitive.

Take a minimal normal $M\ne1$ of $F$. Its affine orbits
have the same size, a power of $p$ greater than one. If it
is abelian it must be a $p$-group. Its nonzero linear fixed
space, by counting vectors modulo $p$, would be invariant
under $F$ and contradict faithfulness. Thus
$M=\prod_{i=1}^r T_i$ for isomorphic nonabelian simple groups.
Every $T_i$-orbit on $V$ is also of prime-power size with
prime $p$. In each $M$-orbit the $T_i$-orbits have equal
sizes because $T_i\normal M$.

\lead{A constant affine combination}
If a group $L$ acts linearly on a nonzero completely reducible
module $W$ without trivial constituents, there exist prime-field
coefficients satisfying
\begin{equation}\label{eq:linearaverage}
                  \sum_{g\in L} c_g=1,\qquad
                  \sum_{g\in L} c_g\, g|_W=0
\end{equation}
for modules over the prime field, as used here.
Otherwise sending every such matrix to one would define
a nonzero left-invariant functional on their span. This
span embeds by columns in a direct sum of copies of $W$
and has no trivial quotient. In an affine action with those
linear parts the same combination is a constant map. Any
affine map commuting with the action fixes this constant,
since the coefficients sum to one.

\lead{Separating the factors}
The restriction of $V$ to $M$ is completely reducible by
taking the $F$-translates of a simple submodule. Project to
a simple summand $W$ along the others. This also gives an
affine action of $M$ on $W$, by projecting the translation
vectors. Its $T_i$-orbits still have $p$-power size, as
equivariant images of orbits. A $T_i$ acting nontrivially
on $W$ linearly acts completely reducibly there without
trivial constituents, by normality in $M$ and simplicity of
$W$ as an $M$-module. It cannot have an affine fixed point.
Such a point would be unique and all other orbit lengths
divisible by $p$, contrary to $p\mid |W|$. If a second
factor acted nontrivially, its combination
\eqref{eq:linearaverage} would give just such a fixed point.

Since $V^M=0$, exactly one factor acts nontrivially on each
summand. Grouping the summands gives
\[
 V=\bigoplus_{i=1}^r W_i,\qquad
 W_i=C_V\Big(\prod_{j\ne i}T_j\Big).
\]
These are linear fixed spaces. All are nonzero by faithfulness,
and the linear parts of $F$ transport them with the factors.
The affine $T_i$-action is trivial away from $W_i$ since
on the other summands it can only translate, and $T_i$ is
perfect.

\lead{Bounding one factor}
View $V$ as the product of the $W_i$. The affine local group
$A_i$ on $W_i$ is transitive and contains the faithful normal
$T_i$. By \eqref{eq:linearaverage}, the affine centralizer of
$T_i$ has a common fixed point. Its intersection with $A_i$
is normal there, so fixes every point. Hence
$T_i\le A_i\le\Aut T_i$. Let $m$ be the common size of a
$T_i$-orbit on $W_i$. The number of its orbits divides
$[A_i:T_i]$. Therefore, with $d_i=\dim_{\FF_p} W_i$,
\begin{equation}\label{eq:orbitdim}
              d_i\le\log m+\log|\Out T_i|\le2\log m ,
\end{equation}
using $\mu(T_i)\le m$ and \eqref{eq:outer}. Here $m>1$
is a power of $p$.

If $|T_i|>B$, the faithful action on one orbit gives $m>276$.
By Guralnick's prime-power index theorem
\cite[Theorem~1]{Guralnick}, the remaining possibilities are
$\Alt(m)$ and $\PSL_s(q)$ with $m=(q^s-1)/(q-1)$.
The other indices in the theorem are at most $27$.
In the alternating case choose on each of $\floor{m/5}$
disjoint five-sets a cycle of the same prime length, three
or five, distinct from $p$. The resulting elementary abelian
group acts faithfully and diagonally over an algebraic
closure. Its characters must span its dual, giving
$d_i\ge\floor{m/5}$. In the linear case $p\nmid q$.
The last-column shears form a copy of the additive
$\FF_q^{s-1}$, also in the projective group. Over an
algebraic closure in characteristic $p$ a nontrivial
character occurs by faithfulness. For $s\ge3$ the copy of
$\SL_{s-1}(q)$ is transitive on nontrivial characters by
the trace pairing. For $s=2$ the diagonal matrices induce
multiplication by squares. Thus
\begin{equation}\label{eq:shearbound}
                   d_i\ge(q^{s-1}-1)/2>(m/2-1)/2 .
\end{equation}
Both lower bounds exceed $2\log m$ for $m>276$, by
substitution at $277$ and monotonicity of the linear lower
bounds minus $2\log m$ (use $m/5-1$ in the first).
This contradicts \eqref{eq:orbitdim}.

We have proved $M\in\calC_B$. The $M$-orbits on $V$
are the product of the $T_i$-orbit sets on $W_i$, since
the factors act independently. The local groups there are
quotients of $A_i/T_i$, hence solvable. There are fewer
points, so use (ii) and the small normal subgroup reduction.

\lead{Solvable local groups}
For (ii) first use the product reductions of
\secref{sec:factorization}. With positions transitive and
local groups primitive solvable, a local minimal normal group
is elementary abelian regular. Identify the alphabet with its
vector space and transport the identification using position
representatives. All remaining maps are affine over the same
prime field, since the chosen local group normalizes translations.
The coordinate permutations are linear on the direct sum.
This is (i) at the same size, completing the induction.
\end{proof}

\subsection{A cycle obstruction}\label{sec:cycles}

\begin{lemma}\label{lem:cycle}
On a finite loopless multigraph attach a copy $T_v$ of the
same nonabelian simple group $T$ to each vertex. Orient each
edge $e:u\to v$ and assign an isomorphism
$\alpha_e:T_u\to T_v$ in a prescribed class modulo inner
automorphisms. Allow all choices independently, using inverses
in the reverse direction. If the graph contains a cycle, the
assignments cannot all be equivalent under graph automorphisms
$\pi$ and vertex isomorphisms $\beta_v:T_v\to T_{\pi v}$ with
\begin{equation}\label{eq:vertexmaps}
                  \alpha'_{\pi e}=\beta_v\alpha_e\beta_u^{-1}
\end{equation}
in the transported direction. Two parallel edges count as a cycle.
\end{lemma}
\begin{proof}
Use a real-valued character $\chi$ of $\Aut T$ whose restriction
to $T=\Inn T$ is nonprincipal irreducible. The rational-valued
extension in \cite[Lemma~4.1]{Hung} suffices. For $\Alt(6)$
use the Lie type case there via $\PSL_2(9)$ and the Steinberg
character.

For each simple cycle $C$, counted once by its undirected
edge set, compose its maps from any starting vertex in either
direction. Evaluate $\chi$ on this automorphism in a chosen
identification with $T$, obtaining $z_C$. Changing starting
point or identification conjugates the map. Reversal inverts
it and preserves its real character value. Hence
$Z=\sum_C z_C$ is invariant under \eqref{eq:vertexmaps}.

Choose the edge maps independently and uniformly. Conditional
on all but one edge of a cycle, its product is uniform on
a coset of $T$ in $\Aut T$. For every such coset
\[
        \frac1{|T|}\sum_{t\in T}\chi(at)=0,\qquad
        \frac1{|T|}\sum_{t\in T}|\chi(at)|^2=1 .
\]
For a unitary representation $\rho$ affording $\chi$, the
average of $\rho(t)$ vanishes. Averaging
$\rho(t)\Gamma\rho(t)^*$ gives $(\tr \Gamma/\chi(1))I$ by irreducibility
and trace. Applying this to the matrix units and expanding
the squared trace gives
$\tr(\rho(a)\rho(a)^*)/\chi(1)=1$. Distinct cycles have
an edge belonging to only one of the two, so conditional
averaging gives zero covariance. Thus $Z$ has variance the
number of cycles and cannot be constant.
\end{proof}

\begin{corollary}\label{cor:forest}
Suppose $F$ acts transitively on a full product and has a
normal subgroup $K=\prod_{a\in L}T_a$ fixing the positions,
for copies of one nonabelian simple $T$. At position $i$
let $L_i$ be the set of factors acting nontrivially.
Suppose the image there is transitive with letter stabilizer
a full diagonal across $L_i$. Then the bipartite incidence
graph on positions and factors, with edges $ia$ for
$a\in L_i$, is a forest.
\end{corollary}
\begin{proof}
The kernel at $i$ is a product of whole factors. Thus the
local image is naturally the product on $L_i$. Give the
position a copy $T_i$ and write a reference letter stabilizer as
\[
                   \{(\alpha_{ia}(t))_{a\in L_i}:t\in T_i\}.
\]
Composing each $\alpha_{ia}$ on the left with an independent
inner automorphism gives another letter stabilizer, since it
conjugates by the local product. These choices at different
positions can be realized independently in a word, even if
the conjugators realizing them do not lift simultaneously
to $K$. A transporter of words acts on the factors of $K$
by isomorphisms and transports each of the displayed diagonal
subgroups. The two parametrizations of the source and target
diagonal give a single map on $T_i$ making
\eqref{eq:vertexmaps} hold at all its incident edges.
Transitivity would therefore contradict \lemref{lem:cycle}
if a cycle were present.
\end{proof}

\subsection{Transitive products with small local groups}\label{sec:transitiveproducts}

Call a primitive group \emph{basic} here if it preserves no
nontrivial homogeneous Cartesian decomposition. Such a
decomposition identifies its set with a product of at least
two sets of the same size greater than one so that the group
acts by position permutations and coordinate bijections.

\begin{lemma}\label{lem:basic}
Let $A$ be basic primitive of degree greater than one. A
minimal nontrivial normal subgroup $M$ is transitive. If
abelian it is elementary abelian regular and is the entire
socle. Otherwise the socle is either a transitive simple
group or a product $T^r$, $r\ge2$, with point stabilizer
in the product one full diagonal. In the latter case a proper
nontrivial normal subgroup of $A$ contained in the socle and
smaller than the socle is possible only for $r=2$ with two
regular simple minimal normal subgroups.
\end{lemma}
\begin{proof}
Transitivity follows by normality and primitivity. An abelian
transitive group is regular and its centralizer in the full
symmetric group is itself. Distinct minimal normal subgroups
commute, giving the first assertion. Otherwise write $M=T^s$.
Its centralizer in $A$ is semiregular and, if nontrivial,
is transitive, so both it and $M$ are regular. It is then
the full opposite regular group and is itself minimal normal,
since any nontrivial normal subgroup in it must be transitive.
All minimal normal subgroups other than $M$ lie in it.

As $A=MA_x$, the stabilizer $A_x$ is transitive on the
factors. If all projections of $M_x$ are proper their product
$\Gamma<M$ is normalized by $A_x$. Then $\Gamma A_x$ is proper, since
its intersection with $M$ is $\Gamma$. By maximality of $A_x$
we have $\Gamma=M_x$. For $s>1$ the product of the coordinate
coset spaces gives a forbidden decomposition, so $s=1$.
This includes the regular case. With two regular groups the
stabilizer in their product is a full diagonal. If instead
all projections are full, \lemref{lem:strips} gives equal
diagonal supports. More than one support again gives a
forbidden product, by taking cosets on the separate supports.
Thus there is a single diagonal and no second minimal normal
subgroup. Normal subgroups inside the socle are products of
simple factors invariant under $A$, which proves the final
assertion.
\end{proof}

\begin{theorem}\label{thm:productretain}
If $F$ is transitive on $\prod_{i\in I}Y_i$ by position
permutations and coordinate bijections, and all local groups
belong to $\calC_B$, then $b_B(F_x)=b_B(F)$ for every word $x$.
\end{theorem}
\begin{proof}
Induct on the product size, breaking ties by the largest
alphabet size. Use the reductions in \secref{sec:factorization}.
Assume the product action faithful with $r$ transitive
positions of alphabet size $m\ge2$, and all local groups
equivalent to a primitive group $A$. A homogeneous Cartesian
decomposition preserved by $A$ transports to all positions.
Refine positions using it. Fixing a new position forces its
parent position to be fixed, so local images are still small
and the maximum alphabet size decreases. We can assume $A$
basic. The affine case of \lemref{lem:basic} gives a single
affine action on the direct sum as in
\lemref{lem:transitiveaffine}, so assume $A$ nonaffine.

The kernel $N$ on positions is nontrivial. Indeed, if
$N=1$ then $m^r\mid |F|\mid r!$, whereas at any prime $p\mid m$
we have $\nu_p(r!)<r/(p-1)\le r$. Choose a minimal nontrivial
$F$-normal subgroup $K\le N$. Its images at the positions are nontrivial
by faithfulness and transitivity on positions. They are normal
and transitive locally, hence nonabelian. Write
\[
                   K=\prod_{a=1}^s T_a,\qquad
                   T_a\simeq T,\qquad |T|\le B .
\]
Indeed each image is a product of full factors and its simple
factors are subnormal in $A$. A subnormal nonabelian simple
subgroup lies in the socle, since its distinct conjugates
commute by \lemref{lem:subnormal} and form a minimal normal
product. Thus smallness of $A$ gives the order bound and
\lemref{lem:basic} gives the possibilities for the local images.

Use rows for positions and columns for the factors of $K$,
joining a column to every row where it acts nontrivially.
Column degrees are constant by minimal normality. If each
row has at least two columns its stabilizer in the local
image of $K$ is a full diagonal. \corref{cor:forest}
excludes column degrees at least two, since a finite nonempty
graph of minimum degree two has a cycle. Thus each column
occurs just once and $K$ is transitive on the product.
Now $F=KF_x$ and $K$ is small, proving the result.

There remains one column per row. The supports $I_a$ of
the columns partition the rows into parts of size $c=r/s$.

\lead{Nonregular simple action}
For a row $i\in I_a$ its type is the $T_a$-conjugacy class
of its letter stabilizers. In each column all row types must
be different. To see this, count in a word the pairs of
different rows in a common column having equal actual letter
stabilizers there. This is an invariant of $F$. Within each
type of a column one can make all stabilizers equal, by
choosing letters independently. If a type occurs twice or
more, change one of these stabilizers to a distinct conjugate.
This is possible by simplicity, since the stabilizer is
nontrivial and proper. The count then decreases. This
contradicts transitivity. Consequently the stabilizer of
column $a$ acts on $I_a$ through a subgroup of $\Out T_a$,
so its induced group is solvable by \eqref{eq:outer}.

\lead{Regular simple action}
Now $m=|T|$. If $C_N(K)\ne1$, choose a minimal nontrivial
$F$-normal subgroup $K'$ in this centralizer. Its images
at the rows are transitive and centralize the regular
$T$-actions, hence are the opposite regular groups. If the
columns of either $K$ or $K'$ occur only once, that group
is small and transitive. Otherwise use \corref{cor:forest}
on $K\times K'$. Each row has a full diagonal on two
factors and all columns have degree at least two, a contradiction.

If $C_N(K)=1$, conjugation embeds $N$ into $\Aut(T)^s$.
It fixes each factor since its support is nonempty and the
supports are disjoint. Transitivity gives
\[
                    |T|^r\mid |\Aut T|^s\,r! .
\]
Let $L=\log|T|$. Sum the valuation inequalities over
$p\mid |T|$ with weights $\log p$ and use
$\nu_p(r!)<r/(p-1)$. This gives
\[
        c\left(L-\sum_{p\mid |T|}\frac{\log p}{p-1}\right)
                      <\log|\Aut T|\le2L .
\]
The sum over odd primes is at most half the logarithm of
the odd part, and the term for two if present is one.
Thus the parenthesis is at least $(L-1)/2$. As $L>5$,
$c<4L/(L-1)<5$, so the group induced on $I_a$ is again
solvable.

\lead{Passing to column orbits}
In the remaining cases the column stabilizer acts on its
subproduct by a small group, since its kernel on $I_a$
acts in the product of the small row groups. The set of
$K$-orbits on the words is
\[
                        \prod_a\left(T_a\backslash
                                    \prod_{i\in I_a}Y_i\right).
\]
This product still has small local groups. It is strictly
smaller since $K$ is nontrivial in a faithful action.
Apply induction there, and use smallness of $K$ to return
to the word stabilizer.
\end{proof}

\subsection{Proof of the factorization theorem}\label{sec:factorend}

\begin{proof}[Proof of \thmref{thm:factorization}]
Induct lexicographically on $(|G|,[G:A])$. If $A=G$ or
$\Gamma=G$ the claim is immediate. For $A<C<G$ we have
$G=C\Gamma$, $b_B(C)=b_B(G)$, and $C=A(C\cap \Gamma)$.
First apply induction in $G$ with $C$ in place of $A$,
which decreases the index. Then apply it in $C$, which
decreases the order. We obtain
$b_B(A\cap \Gamma)=b_B(C\cap \Gamma)=b_B(\Gamma)$.

Assume $A$ maximal. If its core is nontrivial, factor out
the core and apply induction. The images of $\Gamma$ and
$A\cap \Gamma$ have the same kernel in this operation and
their image intersection with the image of $A$ has the
required preimage, since the core is in $A$. Thus take
the faithful primitive action on $G/A$ with $x=A$.
The subgroup $\Gamma$ is transitive since $G=\Gamma A$.

Take a minimal normal subgroup $M\ne1$. It is transitive
and $b_B(M_x)=b_B(M)$ by \eqref{eq:monotone} for $A\le G$.
Thus $M$ is small, for a large simple power would have
$b_B(M)=|M|>|M_x|$. If abelian, it is regular and gives
an affine action of $G$. Use \lemref{lem:transitiveaffine}
on $\Gamma$.

Otherwise $M=\prod_i T_i$, $T_i\simeq T$, $|T|\le B$.
Lift the action to the entire product of the $T_i$ by
the surjection
\[
                          M\longrightarrow G/A,\qquad u\mapsto ux .
\]
For each generator $d$ of $\Gamma$ choose $d=mh$ with $m\in M$,
$h\in G_x$. Take the maps $u\mapsto m(huh^{-1})$ together
with all right multiplications by $M_x$, and let $\widetilde \Gamma$
be the group they generate. The lifts induce the given
generators on $G/A$, and right multiplication is transitive
on each fiber. Hence $\widetilde \Gamma$ is transitive on $M$
and maps onto $\Gamma$. This uses no consistency of the choices
of $m,h$ under multiplication.

All these maps permute the positions and use local maps
in $\Hol(T)=T\rtimes\Aut T$ after identification. Indeed
right multiplication is a left multiplication composed with
an inner automorphism. This holomorph is small by
\eqref{eq:outer}. Apply \thmref{thm:productretain} to the
identity word. Let $\gamma:\widetilde \Gamma\to \Gamma$ be the
induced action on the fibers. The fiber of $M\to G/A$
over $x$ is $M_x$. Hence
\[
     \widetilde \Gamma_1\ \le\ \widetilde \Gamma_{\{M_x\}}
           =\gamma^{-1}(\Gamma_x)\ \le\ \widetilde \Gamma .
\]
The two end groups have equal $b_B$, so the middle group
has the same value by monotonicity. Its kernel under $\gamma$
is the whole kernel of $\gamma$. Dividing both products by
$b_B(\ker\gamma)$ gives $b_B(A\cap \Gamma)=b_B(\Gamma_x)=b_B(\Gamma)$.
\end{proof}

\subsection{Intersection queries and automorphisms}\label{sec:access}

The known subgroup may induce every inner automorphism at a
node even when its kernel on higher layers induces none.
To decide which transports can be lifted, we record where
these conjugations first occur in a series of the node
stabilizer. The resulting relations can be tested in the
group we have already computed above the layer.

\begin{definition}\label{def:access}
For a target subgroup $P$ on an explicit set, \emph{intersection
access} at cutoff $B$ means an algorithm returning generators of
$J\cap P$ on input generators of a group $J\in\calC_B$ on that
set. We charge both the number and sizes of these queries. When
$P$ is taken inside a specified ambient group it suffices to
answer queries on its small subgroups.
\end{definition}

A named table is a coloring of an explicit domain, with the
colors required to be preserved individually. For a table
stabilizer use \thmref{thm:smallint}(iii). For a subgroup
specified by generators use \thmref{thm:intersectionmain}. These
conditions can be imposed successively since each intermediate
group is small. More generally suppose
\[
                   A\le X\cap P,\qquad b_B(A)=b_B(X)
\]
and $A,X$ are known. By \lemref{lem:cover} obtain $X=JA$
with $J$ small. Then
\begin{equation}\label{eq:acceptance}
                          X\cap P=(J\cap P)A .
\end{equation}
In a represented section the same argument applies to a table
stabilizer using the action of the small subgroup of the
numerator. Neither normality of $A$ nor knowledge of generators
of $P$ is needed.

\subsubsection*{Representing a simple factor and its maps}

For a nonabelian simple permutation group $T$ we use the
deterministic recognition algorithm in the form stated by
Kantor \cite[p.~83]{KantorICM} and the automorphism generators
on group generators in \cite[Remark~4.1]{LuksAut}.
The input to these algorithms is a faithful permutation
representation. Recognition gives an explicit isomorphism to
a standard group. One may check a proposed isomorphism by
forming the subgroup generated by the pairs of generator
images, checking both projections and comparing its order
with both orders. Where only supplied isomorphisms are being
compared, identifications along trees of such maps suffice.

\begin{lemma}\label{lem:autaction}
For $T$ as above choose a nontrivial orbit $\Delta$.
One can compute a faithful permutation representation of
$\Aut T$ of degree at most $|\Delta|^2$, read an automorphism
given on generators in it, and test and lift inner automorphisms.
Isomorphisms between identified copies are represented by
bijections compatible with composition and inversion.
\end{lemma}
\begin{proof}
The action on $\Delta$ is faithful by simplicity. For an
automorphism $\alpha$ try all images of one point, propagating
the requirement
\begin{equation}\label{eq:propagate}
                         f(sx)=\alpha(s)f(x)
\end{equation}
along the generators $s$. Test consistency and bijectivity.
Membership of a resulting $f$ in $T^\Delta$ is exactly the
remaining test for an inner realization, and a word gives
the element of $T$. This also enumerates the normalizer of
a transitive $T$ modulo $T$, by keeping all realizations for
each outer representative regardless of membership.

From the automorphism generators enumerate representatives
$a_i$ of the cosets $a_i\Inn T$, using the inner test.
There are at most $|\Delta|$ by \eqref{eq:outer}. Identify
$T$ with $\Inn T$. For $\beta a_i=a_jt$ define
\begin{equation}\label{eq:autaction}
                       (i,x)\longmapsto(j,tx).
\end{equation}
The product rule gives an action. At the identity coset its
kernel belongs to $T$ and fixes $\Delta$, proving faithfulness.
Use one model per isomorphism type. Applying this construction
on the disjoint union for the factors also represents all
automorphisms of their direct product, using permutations of
isomorphic copies. Evaluation, composition and inversion
use the original words in generators and in their images.
\end{proof}

\begin{lemma}\label{lem:radical}
Given a section $\Gamma$ of a permutation group one can compute
the full preimage of its solvable radical $\Rad \Gamma$. For
$Q=\Gamma/\Rad \Gamma$ one can compute a faithful permutation
representation by conjugation on $\Soc Q$ and the individual
simple factors of $\Soc Q$. A specified isomorphism of
sections gives an explicit bijection for the induced map of
socles as in \lemref{lem:autaction}. For a specified automorphism
of $Q$ one can decide whether it is inner and, if so, find
the unique realizing element. All costs are polynomial in the
original permutation input length and degree.
\end{lemma}
\begin{proof}
First, in a faithful permutation group $\Gamma_1$ compute $O_p(\Gamma_1)$
by starting with a Sylow $p$-subgroup and intersecting the
current subgroup with its conjugates by generators until
invariant. Each strict step decreases order at least twofold
and preserves $O_p(\Gamma_1)$. The final group is normal, so it
is exactly the required one. Here the intersections have
a solvable side and can use \thmref{thm:intersectionmain} at cutoff
one. We use \cite{Sylow} for the initial group. A solvable
normal subgroup, if nontrivial, has a nontrivial characteristic
abelian subgroup and thus yields some $O_p(\Gamma_1)\ne1$ by
taking prime torsion.

Write $\Gamma=L/K$ on the original point set. Starting at $K_0=K$,
use \corref{cor:tuplekernel} on $K_i\normal L$. If the
kernel preimage grows, take it for the next term. Otherwise
we have a faithful representation of $L/K_i$ in which to
look for a nontrivial $O_p$ and, if found, adjoin its
preimage. Always compute the next orbit names on tuples of
the \emph{original} points. The groups $K_i/K$ are solvable
and normal, and there are at most $\log|L|$ increases.
At termination the quotient has trivial solvable radical.
The product of solvable normal subgroups is solvable, so this
gives precisely the required preimage.

In the resulting faithful $Q$ take a minimal normal subgroup.
It is a product of nonabelian simple groups. Compute its
centralizer as the kernel of conjugation, using
\lemref{lem:autaction} on its factors. If this centralizer
is nontrivial, take a minimal $Q$-normal group in it, and
continue with the centralizer of the product. All as yet
unaccounted minimal normal groups centralize this product,
whose center is trivial. We thus obtain $\Soc Q$ with
$C_Q(\Soc Q)=1$, including the empty product when $Q=1$.

An isomorphism transports the radical and socle. Evaluate
it on lifted factor generators, with the same models on
the two sides, and use \eqref{eq:autaction}. Two such maps
agreeing on the socle agree on $Q$, since the conjugations
by the images of each element agree on the socle. Thus to
test innerness on $Q$ it suffices to test membership in its
faithful conjugation image and lift. The bounds here involve
only a fixed number of changes of permutation degree. Each
iteration starts from the original action or the same
faithful representation of $Q$.
\end{proof}

\begin{lemma}\label{lem:smallclass}
Suppose a normal section of a permutation group $W$ of
degree $d$ is given as a product of nonabelian simple factors.
For each factor $T_i$ one can choose $u_i\ne1$ in $T_i$
such that the orbit of $(i,u_i)$ under conjugation by $W$
has size $d^{O(1)}$. The choices, orbits and stabilizers can
be computed deterministically in polynomial time.
\end{lemma}
\begin{proof}
Give the section a faithful representation by
\lemref{lem:radical}. For one factor take a nontrivial
orbit and a coarsest partition there with at least two parts.
The resulting action is primitive and faithful of degree
$m=d^{O(1)}$. It suffices to find an element with simple-group
class size $m^{O(1)}$, since there are at most $\log|W|$
factors and $|\Out T_i|\le m$. For $|T_i|\le m^8$ take
any nonidentity generator.

Otherwise use Kantor's replacement theorem
\cite[Sections~5--6, Theorem~6.2 and Definition~6.3]{PrimeOrder}
on this primitive simple group. It gives the indicated natural
action on a set $Z$ of size less than $2m$. In the alternating
case take a three-cycle, whose class has size at most $|Z|^3$.
In the projective linear point action, allowing its dual,
$O_p((T_i)_z)$ for the defining prime $p$ is nontrivial of
order $q^{s-1}<|Z|$ in natural dimension $s$, by the shear
matrices and \cite[Lemma~8.2]{PrimeOrder}. In the other
classical cases use the prescribed singular or isotropic
line action, including the replacement prescribed for
$\Sp_{2a}(2)$. By \cite[Lemma~10.2]{PrimeOrder} the point
stabilizer has nontrivial $p$-core and for a nonorthogonal
partner $z'$ the two-point stabilizer has trivial $p$-core.
As $O_p((T_i)_z)\cap(T_i)_{z'}$ is normal in that stabilizer
it is trivial. Hence the point $p$-core has order at most
$|Z|$. Compute the core as in \lemref{lem:radical}. A
nonidentity element of it has conjugacy class of size at
most $|Z|^2$, since its point-stabilizer class stays in the
core. Lift the chosen element by words. Enumerate its
specified orbit under conjugation in the original section
and take its stabilizer.
\end{proof}

\subsection{One layer of simple factors}\label{sec:marked}

Use a cutoff $B\ge276!$. The group $Y$ is a represented
section, with
\begin{equation}\label{eq:layer}
       V=\prod_{v\in\Lambda}V_v\normal Y,\qquad
       V_v=\prod_{i\in I_v}T_i,\qquad \pi:Y\longrightarrow Y/V .
\end{equation}
The $T_i$ are nonabelian simple of orders greater than $B$.
Conjugation by $Y$ transports factors with their grouping
into nodes $v$, and the node action factors through $\pi$.
All factor lists, node actions and homomorphisms are given
or computed by the operations above. A superscript $+$ in
this subsection denotes projection by $\pi$.

Suppose $A\le Y$, $A^+\le Q\le Y/V$, and
\begin{equation}\label{eq:orbitpartition}
       b_B(Q)=b_B(A^+),\qquad Q\text{ preserves the partition
                           into }A^+\text{-orbits on }\Lambda .
\end{equation}
The individual parts can be permuted. At each $v$ let
$I_v^\star\subseteq I_v$ be marked, equivariantly under $A$. Write
\[
               Z_v=\prod_{i\in I_v^\star}T_i,\qquad K=A\cap V .
\]
Assume $K$ projects trivially at unmarked factors, and
conjugation $\rho_v$ on $Z_v$ satisfies
\begin{equation}\label{eq:allinner}
                        \rho_v(A_v)\ge\Inn(Z_v).
\end{equation}
We allow $I_v^\star$ empty. First restrict $Q$ to preserve the
marks using \eqref{eq:acceptance}. This retains
\eqref{eq:orbitpartition}.

\begin{lemma}\label{lem:partitionpoint}
For a group $Q$ as in \eqref{eq:orbitpartition},
$b_B(Q_v)=b_B(\pi A_v)$ at every node.
\end{lemma}
\begin{proof}
For $\Delta=A^+v$ the partition hypothesis gives
$Q_v\le Q_{\{\Delta\}}=A^+Q_v$. The setwise stabilizer
lies between $A^+$ and $Q$ and so retains $b_B$. Apply
\thmref{thm:factorization} inside this stabilizer and use
$(A^+)_v=\pi A_v$.
\end{proof}

\begin{lemma}\label{lem:marked}
There is a computable subgroup $E$ of $\pi^{-1}Q$ with the
following properties.
\begin{enumerate}
\item It contains $A$ and every element of $\pi^{-1}Q$
normalizing $A$ and preserving the marks.
\item If all factors are marked, it contains every
$A\le L\le\pi^{-1}Q$ with $b_B(L)=b_B(A)$.
\item Its kernel in $V$ is the direct product of $K$ with
all unmarked factors. Its projection is the stabilizer in
$Q$ of explicit named tables preserved by $A^+$. Every
successful projected element can be lifted by correcting
any lift by inner automorphisms at marked factors only.
\end{enumerate}
The table lengths and deterministic costs are polynomial in
the original input and $B$.
\end{lemma}

\begin{proof}
Choose a chief series $1=M_{v,0}<\cdots<M_{v,t}=Q_v$ at
a representative of each $Q$-orbit of nodes. Transport this
series by $Q$. Normality in $Q_v$ makes the series independent
of the representative map. The upper simple factors are the
simple factors of its large layers, with their conjugation
maps. These maps are known exactly for a given $q\in Q$.

\lead{Diagonals inside the layer}
The projection of $K$ to each $Z_v$ is normalized by all
inner automorphisms by \eqref{eq:allinner}. It is therefore
a product of full simple factors. Let $I_0$ consist of the
factors which occur. The entire $K$ is a product of diagonals
on a partition of $I_0$. Here and below one can use the
subdirect argument of \lemref{lem:strips} on a list of
possibly different simple groups when all projections are
full. In the induction a surjection from the earlier product
to a simple factor uses one isomorphic factor. Record $I_0$,
its partition including singleton parts, and the isomorphisms
between all pairs in a part. Require a lift to transport this
data by conjugation.

\lead{Diagonals with an upper layer}
For each large layer $S_{v,j}=M_{v,j}/M_{v,j-1}$ record
the subgroup of $Z_v\times S_{v,j}$ given by
\begin{equation}\label{eq:crosslayer}
 \left\{(\rho_v(a),\pi(a)M_{v,j-1}):
 \ a\in A_v,\ \rho_v(a)\in\Inn(Z_v),\ \pi(a)\in M_{v,j}\right\}.
\end{equation}
Identify inner automorphisms with elements by the trivial
center. Both restrictions on $a$ use normal subgroups.
The first projection is normalized by all inner automorphisms
as before. For the second, $\pi A_v\cap M_{v,j}$ maps onto
$S_{v,j}$ by \lemref{lem:partitionpoint} and
\lemref{lem:monotone}. The restrictions are invariant under
$A_v$, so the second projection likewise is normalized by
the full inner group. Thus each projection is a product of
full factors. The subdirect subgroup pairs some of the
factors on opposite sides by isomorphisms, one-to-one, leaving
the rest independent. Require the subgroup to be transported
using the lift on the first coordinate and $q$ on the second.

To see that these requirements determine all the new
coordinates, consider a marked $i\notin I_0$ at $v$.
Follow the first projection with constraints
$\rho_v(a)\in\Inn(Z_v)$ and $\pi(a)\in M_{v,j}$, including
$j=0$ and all small layers. At $j=0$ the factor is absent.
At $j=t$ it is present by \eqref{eq:allinner}. The quotient
of successive first projections is an image of a subgroup
of $M_{v,j}/M_{v,j-1}$, by using the same constraints on
$a$ before projection. Its first appearance must therefore
be in a large layer. At this step independence in
\eqref{eq:crosslayer} would give the whole factor with
second coordinate one, contradicting first appearance.
It is thus paired. At every later step it already occurs
with second coordinate one. Factors in $I_0$ occur this way
from the start. Each marked factor outside $I_0$ has exactly
one prescribed upper partner.

\lead{Necessity}
The two kinds of data are transported by a normalizer of $A$
preserving the marks, since the series and their factors
are transported by $Q$. Now suppose all factors are marked
and $L$ is as in (ii). By \eqref{eq:monotone},
$b_B(L\cap V)=b_B(K)$. The same projection argument shows
$L\cap V$ is a product of large diagonals, so both orders
are their $b_B$ values. Hence $L\cap V=K$.
The node orbit partition is preserved by $L$. Using the
proof of \lemref{lem:partitionpoint} on $A\le L$ gives
$b_B(A_v)=b_B(L_v)$. The two normal restrictions in
\eqref{eq:crosslayer} are defined on $L_v$ as well, since
all factors are marked. Intersecting with them and taking
the common homomorphic image preserves equality by
\eqref{eq:monotone}. The second projection for $L$ still
has the full normalizing inner group since this already
holds for $A$. Both resulting subgroups have order equal to
their $b_B$ values and are nested, so they coincide. Thus
all of $L$ transports the records for $A$.

\lead{Deciding liftability}
A paired projection and its isomorphism can be computed by
the joint order and by lifting generators of one projection
and reading their partners. This uses the section operations
and \lemref{lem:radical}. To handle a recorded arrow
$\theta:T_i\to T_j$, let $\alpha_i,\alpha_j$ be the
factor maps of a proposed transport and $\theta'$ the
destination arrow. The lower maps are determined by $q$
only up to inner automorphism. First require the names,
states of occurrence, partitions and endpoints to agree,
and require
\begin{equation}\label{eq:outerarrow}
                   [\alpha_j][\theta]=[\theta'][\alpha_i],
\end{equation}
where brackets mean modulo inner automorphisms.
For each factor take the set of isomorphisms from its model
modulo inner automorphisms. Its size is $|\Out T_i|$,
polynomial by \eqref{eq:outer} and \lemref{lem:radical}.
Each arrow gives a bijection of such sets, and the action
of $Q$ on the sets is independent of the lower lifts. Record
the function graphs together with endpoint names in a
relation. Preserving these graphs is exactly
\eqref{eq:outerarrow}, since agreement at one model class
determines the outer map. These are named tables of polynomial
length. Compute the stabilizer by \eqref{eq:acceptance},
since $A^+$ preserves the tables.

For a successful $q$ start with any lift. In each diagonal of
$K$, retain the map at one chosen factor. Transport along
the diagonal isomorphisms to prescribe all other maps there.
Composition of the stored isomorphisms gives all pair
requirements. On an arrow to an upper factor, the actual
upper map is known, so $\alpha_j\theta=\theta'\alpha_i$
determines the actual lower map. All required changes are
inner by \eqref{eq:outerarrow}. They occur on disjoint lower
coordinates and can be made simultaneously by multiplication
in $V$, using \lemref{lem:autaction}. The exact transport
conditions define a subgroup by composition and inversion.
For $q=1$ they give precisely the diagonals of $K$ on $I_0$
and identity at all other marked factors, by triviality of
the centers. Add the unrestricted unmarked factors to this
kernel and lift the projected generators. This yields $E$.
\end{proof}

\subsection{Centralizing a subgroup of small index}\label{sec:unmarked}

\begin{lemma}\label{lem:smallcentralizer}
Let $T$ be nonabelian simple, identified with $\Inn T$,
and $R\le\Aut T$, $R_0=R\cap T$, $[T:R_0]\le s$. Then
$|C_T(R)|\le s$. Suppose $T'\simeq T$, and paired
generator images for homomorphisms
$\lambda:L\to R$, $\lambda':L\to\Aut T'$ are given with
$\lambda$ onto. Given an isomorphism $\beta_0:T\to T'$,
one can compute all
\begin{equation}\label{eq:smallintertwine}
       \beta\in\beta_0 T,\qquad
       \beta\lambda(l)\beta^{-1}=\lambda'(l)\quad(l\in L)
\end{equation}
as a coset or the empty set, in time polynomial in $s$ and
the permutation input length.
\end{lemma}
\begin{proof}
For $A\le T$ put $m(A)=|A||C_T(A)|$. For $A,E'\le T$,
\[
             m(A)m(E')\le m(\angles{A,E'})m(A\cap E').
\]
Indeed the intersection of the centralizers centralizes the
generated group and equals its centralizer, and their product
set is contained in $C_T(A\cap E')$. Use the product set
formula also on $A,E'$. Consequently the intersection of all
maximizers is again a maximizer and is characteristic. It is
$1$ or $T$, both with value $|T|$. This gives
$|C_T(R)|\le|C_T(R_0)|\le[T:R_0]$.

Use \lemref{lem:autaction} to check that the paired images
give an isomorphism $\sigma:R\to R'=\lambda'(L)$, and
$\sigma(R_0)=R_0'=R'\cap T'$. Failure rules out a solution.
Enumerate $\beta_0T$ in at most $s$ cosets $\beta_1 R_0$.
First check that $\beta_1$ takes $R_0$ to $R_0'$ by conjugation.
For a successful check, the remaining conjugation by a
member of $R_0$ must induce the specified difference on
$R_0/\Rad R_0$. Use \lemref{lem:radical} to test innerness
and lift, since the difference is given on generators by
$\sigma$ and $\beta_1$. If successful the remaining right
multipliers are precisely $\Rad R_0$, since the quotient
is centerless. This includes the case of trivial quotient.
Within this solvable group impose \eqref{eq:smallintertwine}
on the generators by comparing the graphs of their actual
permutations, after pulling back by the chosen representative.
Conjugation of a permutation transports its graph on pairs,
so \thmref{thm:smallint} applies. Combine the answers from
the cosets by \eqref{eq:union}. The direction when nonempty
is exactly $C_T(R)$.
\end{proof}

Use \eqref{eq:layer} again. Suppose
\begin{equation}\label{eq:unmarked}
 U\normal H\le Y,\qquad U\le C\le H,\qquad [H:C]\le s\le B ,
             \qquad H_v^{\rm conj}\ge\Inn(V_v)
\end{equation}
at all nodes, where the last image is on $V_v$.
Let $Q$ satisfy \eqref{eq:orbitpartition} with $A=U$.

\begin{lemma}
Under \eqref{eq:unmarked},\label{lem:unmarked} one can compute
a subgroup $E$ in deterministic polynomial time with cutoff $B$
such that
\[
 \begin{gathered}
     U\le E\le\pi^{-1}Q,\qquad b_B(E)=b_B(U),\\
     \{g\in\pi^{-1}Q:gUg^{-1}=U,\ [g,C]\le U\}\subseteq E .
 \end{gathered}
\]
Here $[g,C]$ denotes the group generated by
$gcg^{-1}c^{-1}$ for $c\in C$.
\end{lemma}

\begin{proof}
Let $R_v$ be the conjugation image of $U_v$ on $V_v$.
It is normalized by the image of $H_v$. Hence
\[
               R_v\cap\Inn(V_v)=\prod_{i\in I_v^\star}\Inn T_i
\]
for a set $I_v^\star$ of marked factors. An $r\in R_v$ fixes each
unmarked factor pointwise. Otherwise for some $t\in T_i$
at such a factor, $rtr^{-1}t^{-1}$ would project nontrivially
there, though it belongs to the displayed intersection.
The marks are transported by $H$ and by any normalizer of
$U$. Since $K=U\cap V$ has trivial projection at every
unmarked factor, \lemref{lem:marked} with $A=U$ reduces the
problem to constraining the unmarked maps.

Let $\calJ$ be the set of $U$-orbits of unmarked factor
names. In one orbit $j$ the groups $T_i$ are identified
unambiguously by $U$, because a member of $U$ fixing $i$
fixes its node and acts identically on $T_i$. Write $T(j)$
for the identified group. Conjugation by $h\in H$ induces
$\lambda_j(h):T(j)\to T(hj)$. The image of $H_j$ contains
$\Inn T(j)$, by realizing an inner automorphism independently
at one $i\in j$ in \eqref{eq:unmarked}. In particular
\begin{equation}\label{eq:columnindex}
           [T(j):T(j)\cap\lambda_j(C_j)]\le[H_j:C_j]\le s .
\end{equation}
For a lift of $q$ require transport of these identifications
and maps $\beta_j:T(j)\to T(qj)$ satisfying
\begin{equation}\label{eq:propagateC}
             q(cj)=c(qj),\qquad
             \beta_{cj}\lambda_j(c)=\lambda_{qj}(c)\beta_j
                          \qquad(c\in C).
\end{equation}
These are necessary for the indicated normalizing elements,
since $U$ acts trivially after identification. They are
closed under products and inverses.

\lead{Tests in the upper group}
First require $q$ to preserve the $U$-orbit partitions on
the unmarked factor names and on the corresponding sets of
model isomorphisms modulo inner automorphisms. These are
binary equivalence tables. After this restriction we have
the induced action on $\calJ$ and on sets $\calD_j$ of
model isomorphisms to $T(j)$ modulo inner automorphisms.
Next require commutation with the action of each generator
of $C$ on these sets, using the individual function graphs.
In particular $C_j=C_{qj}$.

Finally, for $x\in\calD_j$ and $y\in\calD_k$ use the same
color precisely when the models agree, $C_j=C_k$, and an
isomorphism $\beta:T(j)\to T(k)$ exists with
\[
              [\beta]x=y,\qquad
              \beta\lambda_j(c)\beta^{-1}=\lambda_k(c)
                                           \quad(c\in C_j).
\]
Composition and inversion show that this is an equivalence
relation. The first condition on $\beta$ specifies its outer
class, so we may test the second by \lemref{lem:smallcentralizer}
and \eqref{eq:columnindex}. We check stabilizer equalities by
mutual membership on generators. Since each table has polynomial
length and is preserved by $\pi U$, successive applications of
\eqref{eq:acceptance} impose all the color conditions while
retaining the preceding restrictions.

\lead{Sufficiency and the kernel}
For each $C$-orbit of $j$ choose one representative and one
$x\in\calD_j$. The color test supplies $\beta_j$ matching
$q$ there, with outer class determined by $x$. The extension
by \eqref{eq:propagateC} to the orbit is independent of the
choice of transporter, since the root map intertwines the
full stabilizer $C_j$. Commutation
on the outer classes shows that each propagated map has
the required outer class. Return to the individual factors
using the $U$-identifications. Compared with any lift of $q$
these prescribed maps differ only by independent inner maps,
so correct them in $V$. The corrections do not involve
marked factors.

For $q=1$ each $C$-orbit contributes just one copy of
$C_{T(j)}(\lambda_j(C_j))$, propagated as above. This has
order at most $s$ by \lemref{lem:smallcentralizer}. Use
generators of each group separately. The kernel is their
direct product with $K$, so has the same $b_B$ as $K$.
The image lies between $\pi U$ and $Q$. All the requirements
are satisfied by $U$ and by every element in the stated set.
Lifting generators of the image and adjoining the kernel
proves the lemma.
\end{proof}

\subsection{Lifting through successive layers}\label{sec:layered}

\begin{theorem}\label{thm:layered}
Let $W$ be a permutation group with a given series
\begin{equation}\label{eq:normalseries}
            1=W_0<W_1<\cdots<W_e=W,\qquad W_a\normal W .
\end{equation}
Suppose $H\le P\le W$, with $H$ known and intersection
access to $P$. Each layer is either in $\calC_{B_0}$ or a
product of simple factors of orders greater than $B_0$
as in \eqref{eq:layer}, for $Y=W/W_{a-1}$ and
$V=W_a/W_{a-1}$. For each product layer assume the following.
\begin{enumerate}
\item The grouping into nodes is transported by $W$. The
group $P$ preserves every individual $H$-orbit of nodes.
\item At every node $v$ the conjugation image of $H_v$
on $V_v$ contains $\Inn(V_v)$.
\end{enumerate}
One can find generators for $P$ in deterministic polynomial
time in the explicit input length, original degree and $B_0$,
counting queries at a cutoff at most the maximum of $B_0$
and a fixed polynomial in the original degree. The exponent
is independent of $e$.
\end{theorem}

\begin{proof}
For each factor in each product layer use
\lemref{lem:smallclass} to choose $u_i$. Let $s_*$ be the
largest actual orbit length of $(i,u_i)$ under $W$, or one
if there are none. Fix once
\begin{equation}\label{eq:layercutoff}
                   B=\max(276!,B_0,s_*).
\end{equation}
Split off in each product layer the product of factors of
order at most $B$ as a lower layer. The split is normal
because factor orders are invariant. Omit empty nodes and
retain the induced grouping. For the remaining nodes the
assumptions persist, since the removed factors acted trivially
by conjugation on the others. Renumber the series. At all
later stages $H$ denotes the current known subgroup enlarged
inside $P$. Its node orbits are unchanged and (ii) persists.

\lead{Enlargements retaining the product}
Construct an upper bound $F$ with $H\le F\le W$ and
$b_B(F)=b_B(H)$ containing every intermediate
$H\le L\le P$ with $b_B(L)=b_B(H)$. Start at $W/W_e=1$
and descend. At a small layer take the whole preimage.
At a large layer first restrict the current upper group $Q$
in $W/W_a$ to preserve the individual $H$-orbits on the
nodes, by \eqref{eq:acceptance} with the projected $H$.
In $Y=W/W_{a-1}$ take $A$ to be the image of $H$ and
apply \lemref{lem:marked} with all factors marked.
Every specified $L$ has image with the same $b_B$ as $A$
by \eqref{eq:monotone}, hence its image is retained. The
new kernel equals $A\cap V$ and the projection lies between
$A^+$ and $Q$, so equality of $b_B$ persists throughout
the descent. This constructs $F$ in the original group $W$.

By \eqref{eq:acceptance} we can compute $F\cap P$. If it
properly contains $H$, we restart with this larger subgroup.
Otherwise we have proved
\begin{equation}\label{eq:samelayerstop}
          H\le L\le P,\quad b_B(L)=b_B(H)
                                    \quad\Longrightarrow\quad L=H .
\end{equation}

\lead{An element at one factor}
For every large layer $a$ and each factor $i$ there, compute
\[
          U=H\cap W_{a-1},\qquad C=H_{(i,u_i)},\qquad
                     U\le C,\quad [H:C]\le B .
\]
Here $U$ acts trivially by conjugation on that layer.
Construct one bound $F$ satisfying
\begin{equation}\label{eq:covercommute}
 \begin{gathered}
          U\le F\le W_a,\qquad b_B(F)=b_B(U),\\
          \{g\in W_a:gUg^{-1}=U,\ [g,C]\le U\}\subseteq F .
 \end{gathered}
\end{equation}
Again begin at the trivial group in $W/W_a$ and descend
through layer $a$ and those below it. Keep the projection
of $U$ with equality of $b_B$ in the current upper group.
A small layer takes the full preimage. At a large one,
restrict the upper group to preserve the \emph{partition}
into node orbits of $U$, using \eqref{eq:acceptance}.
Normalizers of $U$ may exchange these orbits and are
retained. In the current section take the images of $H,U,C$
and use \lemref{lem:unmarked}. The normality, index bound
and local inner actions in \eqref{eq:unmarked} persist,
since the denominator fixes the nodes. The lemma retains
the images of all elements required in \eqref{eq:covercommute}
and the equality of products for the kernel calculation.
This proves \eqref{eq:covercommute} upon reaching $W$.

For each such bound use \eqref{eq:acceptance} with $U$ to
find $F\cap P$. If it contains an element outside $H$,
adjoin it and restart with the first calculation.

\lead{Completeness}
Suppose neither calculation enlarges $H$ and $H<P$. Take
the least $a$ with $H\cap W_a<P\cap W_a$. Then
\[
 U=H\cap W_{a-1}=P\cap W_{a-1},\qquad
                 H<H(P\cap W_a)\le P .
\]
The enlargement increases $b_B$ by \eqref{eq:samelayerstop}.
Above $W_a$ the image has not changed, and the two lower
kernels agree. Thus layer $a$ is large. Let $K<L$ be the
images of the two intersections at $a$ in $V$. Both are
normalized by $H$. By (ii) their node projections are products
of full factors. Consequently each group is a product of
diagonals on the factors where it is nontrivial.

Choose a simple diagonal factor of $L$ not contained in $K$.
It meets $K$ trivially. Indeed the projection of $K$ onto
this factor of $L$ is trivial or full, by projecting further
to one of its simple coordinates. In the latter case the
intersection is normal in the full simple factor.
At any $i$ in its support there is a unique element $w$
in this diagonal with coordinate $u_i$. It lies outside
$K$. The group $C$ above normalizes $L$, preserves the
diagonal containing coordinate $i$ and fixes $w$, since
it fixes this coordinate and its value. Take any lift
$g\in P\cap W_a$ of $w$. It normalizes $U$ and
$[g,C]\le P\cap W_{a-1}=U$. Thus its corresponding
\eqref{eq:covercommute} contains $g\notin H$, which would
have given an enlargement.

\lead{Cost}
The number of strict enlargements and the length of the
refined series are each at most $\log|W|$. There are
polynomially many choices of $a,i$. Each descent keeps
one group per step, represented by the full preimage in
$W$ with generators recompressed there. The tables,
representations of factors and lifts used at a layer are
constructed from the original series and the current
generators. No later call takes an earlier auxiliary
permutation set as its new ambient domain. The only target
queries are those of \eqref{eq:acceptance}. This gives
the stated degree bound.
\end{proof}

\section{Overgroups of primitive groups}\label{app:overgroups}

We consider two primitive groups on the same set, one
contained in the other, with the same orbits on ordered pairs.
The first question is which Cartesian decompositions of the
smaller group are preserved by the larger one. The second is
how to list the possible large simple factors of the induced
groups on the individual coordinates.

\subsection{Nested doubly transitive groups}\label{sec:twotrans}

We specify the external bounds used to choose an absolute
constant $m_0$. It can be increased a fixed number of times.
All statements for degrees $m>m_0$ below are uniform.

\lead{Degrees}
We use the classification of finite doubly transitive groups,
in particular the almost simple list with point stabilizers
in \cite[Section~2.2, pp.~8--9]{Reid}. The socle is elementary
abelian regular or nonabelian simple. Outside the degrees
at most $276$ the latter socle is itself doubly transitive.
Besides the natural alternating action, the infinite rows
needed here, up to automorphisms of the socle, are
\begin{equation}\label{eq:twotranslist}
\begin{array}{c|c}
   T & \text{degree }m\\ \hline
   \PSL_s(q) & (q^s-1)/(q-1)\\
   \PSU_3(q)& q^3+1\\
   {}^2 B_2(q)& q^2+1\\
   {}^2 G_2(q)& q^3+1\\
   \Sp_{2a}(2)& 2^{a-1}(2^a\pm1).
\end{array}
\end{equation}
Use only parameters for which the groups and indicated actions
exist. We allow the dual in the projective linear row.
The natural projective representations of the listed groups
in defining characteristic have dimensions at most $2\log m$
for sufficiently large $m$. Indeed these dimensions are
$s,3,4,7,2a$ respectively. The table and \eqref{eq:outer}
give, for a doubly transitive $\Gamma$ not containing $\Alt(m)$,
\begin{equation}\label{eq:doubleorder}
                    |\Gamma|\le m^{4\log m}\le|\Alt(m)|^{1/2}.
\end{equation}
For the linear row use $q^{s-1}\le m$ and
$s^2/(s-1)\le\log m+3$. For the binary symplectic row use
$2a\le\log m+2$. The three fixed dimensional rows give
polynomial order by their matrix groups and $q\le m$.
For affine degree $m=p^s$ use $m^{1+s}$. The alternating
bound follows from $m!\ge(m/2)^{\floor{m/2}}$.

\lead{Cross characteristic}
For a sufficiently large finite simple group $T$ of Lie type,
a nontrivial irreducible projective representation over an
algebraically closed field of different characteristic has
degree at least
\begin{equation}\label{eq:crosschar}
                          16(\log |T|)^3 .
\end{equation}
We use the cross-characteristic degree bounds of
Landazuri and Seitz and their refinements in the tables
of \cite[Sections~2--4, Tables~3--6 and~10--12]{Hasa}.
For clarity, take the linear representation on a universal
central cover. For untwisted rank $r$ and field parameter
$q$ the classical lower bounds are at least $q^{c r}$
for an absolute $c>0$ outside finitely many parameters,
including the rank-one bound $(q-1)/2$ for the linear row.
The exceptional families have bounded rank and a lower bound
by a fixed positive power of $q$, including the twisted rows.
After reducing $c$ these bounds apply uniformly. The order
formulas give $\log |T|=O(r^2\log q)$, so the lower bound
is exponential in $r\log q$ while the right side of
\eqref{eq:crosschar} is at most a fixed constant times
$(r\log q)^6$. The tables therefore give an effective absolute
threshold. If a nontrivial projective action of a nonabelian
simple group is reducible, take a composition factor of its
linear preimage on which the action is projectively nontrivial.
Such a factor exists since otherwise the preimage acts by
scalars on each quotient of a flag and is solvable.

\begin{lemma}\label{lem:samedefining}
Let $R\le T$ be nonabelian simple groups doubly transitive
on the same $m>m_0$ points. If both have Lie type in the
same characteristic $p$, then $R=T$.
\end{lemma}
\begin{proof}
If $p\mid m$, the binary symplectic row is the only possibility.
There $\nu_2(m)=a-1$ determines $a$ and $m$ determines the
sign. If $p\nmid m$ and $m-1$ is not a power of $p$, only
the linear row with $s\ge3$ remains. The $p$-part of
$m-1$ gives $q$, then $m$ gives $s$. In both cases the
groups have equal order.

Otherwise $m-1$ is a $p$-power. In the rows $\PSL_2(q)$,
$\PSU_3(q)$, $\,{}^2B_2(q)$ and $\,{}^2G_2(q)$ the point
stabilizer has a normal subgroup of order $m-1$, respectively
$q,q^3,q^2,q^3$, of index
\[
        (q-1)/(2,q-1),\quad(q^2-1)/(3,q+1),\quad q-1,\quad q-1 ,
\]
where $(a,b)$ denotes the greatest common divisor.
These are the root groups in the point stabilizers of
\cite[Section~2.2, p.~9]{Reid}. In particular each is a unique Sylow
$p$-subgroup there. Thus $R_x$ and $T_x$ have the same
Sylow $p$-subgroup at every point. The resulting groups
generate a nontrivial normal subgroup of $T$, so generate
$T$ inside $R$.
\end{proof}

\begin{lemma}\label{lem:double}
For $m>m_0$, if $A\le \Gamma\le\Sym(m)$, $A$ is doubly transitive
and $\Gamma$ does not contain $\Alt(m)$, then $\Soc A=\Soc \Gamma$.
\end{lemma}
\begin{proof}
If both are almost simple, put $R=\Soc A$ and $T=\Soc \Gamma$.
Perfectness and \eqref{eq:outer} give $R\le T$. By
\eqref{eq:twotranslist} both are doubly transitive groups
of Lie type. If their characteristics differ, restricting
the indicated projective representation of $T$ to $R$
contradicts \eqref{eq:crosschar}, since $|R|\ge m$.
Use \lemref{lem:samedefining} in equal characteristic.

If $\Gamma$ is affine with translations $V$, the linear image of
$A$ is irreducible over the prime field, since an invariant
subspace gives an invariant partition into its cosets.
Thus a nontrivial intersection with $V$ gives $V\le A$,
as required. With trivial intersection the proof of
\lemref{lem:transitiveaffine} gives a nonabelian minimal
normal subgroup of $A$ all of whose factors have order at
most $276!$, using that cutoff in the proof. A doubly
transitive group in this case has just one factor and it
is transitive. This is impossible on increasing $m_0$
past $276!$.

Finally let $A$ have translations $V$ of order $m=p^a$
and $\Gamma$ be almost simple with socle $T$. By
\cite[Theorem~1]{Guralnick} and the doubly transitive list
at this degree the only possibility is
\begin{equation}\label{eq:projectiveprime}
       T=\PSL_s(q),\qquad
       T\le \Gamma\le\PGammaL_s(q),\qquad
       m=(q^s-1)/(q-1)=p^a .
\end{equation}
Here one can take the projective point action, changing
to dual coordinates if necessary. Since
$[\Gamma:T]\le s\log q\le2\log m<m$, $V\cap T$ is nontrivial,
so $V\le T$ by minimal normality in $A$.

We give the elementary details. If $s=uv$
with $u,v\ge2$, both factors of
\[
           m=(1+q+\cdots+q^{u-1})
                 (1+q^u+\cdots+q^{(v-1)u})
\]
are divisible by $p$. Thus $q^u\equiv1\bmod p$ and
$p\mid v$. Taking every prime divisor for $v$ shows that
$s$ is a power of $p$ and $q\equiv1\bmod p$, since the
order modulo $p$ divides $p-1$ and $s$. For odd $p$ the
binomial expansion gives $\nu_p(1+q+\cdots+q^{p-1})=1$
but this divisor of $m$ exceeds $p$. For $p=2$ and
$4\mid s$, $q$ is odd and $q^2+1$ has an odd prime
divisor. Thus $s$ is prime. If $p\mid q-1$ now, $p=s$
and the same argument excludes odd $p$. For $p=s=2$
an elementary abelian $2$-subgroup of $\PGL_2(q)$ has
order at most four. Over an algebraic closure its elements
preserve the unordered pair of eigenlines of a nontrivial
involution, and the diagonal projective group contains
only one nonidentity involution. This is too small for $V$.

We have $p\nmid q(q-1)$ and $q$ has order $s$ modulo $p$.
All the $p$-part of $|\GL_s(q)|$ comes from $q^s-1$.
Field multiplication by $\FF_{q^s}^\times$ supplies a cyclic
Sylow $p$-subgroup whose projection loses no $p$-part.
Thus $a=1$ and $A=\AGL_1(p)$ in its affine labeling, by
double transitivity. In the projective action a generator
of $V$ lifts to an irreducible matrix of order $p$. Its
projective linear normalizer normalizes the lifted $p$-group,
the unique Sylow $p$-subgroup of the preimage of $V$.
It therefore normalizes the field it generates. There are
only field multiplications and at most $s$ relative field
maps, as seen by the image of one and conjugation on the
field. Factoring out scalars and adding base field maps
gives
\[
                 |N_\Gamma(V)|\le p\,s\log q<p(p-1).
\]
This contradicts $A\le N_\Gamma(V)$ and completes the proof.
\end{proof}

\subsection{Cartesian decompositions and pair orbits}\label{sec:tree}

\begin{lemma}\label{lem:setgroups}
Suppose $A\le \Gamma\le\Sym(r)$, $A$ is primitive, and the
groups have identical orbits on subsets. One can choose
$E$ from $A$ alone, containing every such $\Gamma$, with
$b_B(E)=b_B(A)$ for $B\ge m_0!$.
\end{lemma}
\begin{proof}
Use $E=\Sym(r)$ for $r\le m_0$ or $A\ge\Alt(r)$. Otherwise,
if $\Gamma$ contains $\Alt(r)$, $A$ is transitive on the subsets
of each fixed size. In particular it is doubly transitive.
Indeed if the ordered distinct pairs have two orbits, choosing
one gives an invariant tournament. Transitivity on triples
of distinct points as sets makes all its triangles isomorphic.
There is a transitive triangle for $r\ge4$ by taking a vertex
with two out-neighbors. Thus there is no directed triangle,
so the tournament is a total order, impossible for a
transitive group. But \eqref{eq:doubleorder} gives
$|A|\le r^{4\log r}<\binom r{\floor{r/2}}$ for large $r$,
a contradiction. Otherwise $\Gamma$ is primitive and does not
contain $\Alt(r)$. For $r>32$ it has a subset with trivial
stabilizer by Seress's theorem \cite{Seress}.
Equality of the orbit sizes there forces $A=\Gamma$. Hence in
this case use $E=A$. Neither search for the subset nor a
calculation of the full group preserving subset orbits is
required.
\end{proof}

Suppose an input $H_{\rm in}$ has orbits $O$ and
\begin{equation}\label{eq:localpromise}
   H_{\rm in}\le H\le P\le
                     \prod_O (H_{\rm in}^{O})^{(2)} .
\end{equation}
Here $H$ can grow. All decompositions below are chosen
once for $H_{\rm in}$.

\begin{lemma}\label{lem:tree}
In deterministic polynomial time one can find the following
data on each nonsingleton orbit.
\begin{enumerate}
\item A rooted tree of blocks with points as leaves. At each
internal node $v$ the action of $(H_{\rm in})_v$ on the
children $Y_v$ is primitive. It has an explicit decomposition
as an action on a product
\[
                   Y_v=\prod_{i\in I_v} X_i,\qquad
                 |X_i|=m,\quad |I_v|=r ,
\]
with basic primitive groups on the letters of the individual
coordinates. A single coordinate is allowed. We call a
coordinate with its parent a slot.
\item The group $P$ preserves the tree and the decomposition
at each node, transporting the slots. At a fixed slot $i$
the local letter groups of $H_{\rm in}$ and $P$ have the
same orbits on ordered pairs. At a fixed node their position
groups on $I_v$ have the same orbits on subsets.
\item The position action can be replaced for upper bounds
by its own tree of primitive actions on children. At each
new node there is a local choice as in \lemref{lem:setgroups}
valid for every $P$ in \eqref{eq:localpromise}. It has the
same $b_B$ as the local group of $H$ for $B\ge m_0!$.
\end{enumerate}
All nodes, slots and new position nodes in any one orbit of
$H_{\rm in}$ stay in that orbit under $P$.
\end{lemma}

\begin{proof}
Start at the root $O$. At each nonsingleton block take a
coarsest partition having at least two parts invariant under
its stabilizer in $H_{\rm in}$. Starting at equality, try
merging two classes and closing under the generators and
equivalence. Keep a merger when it leaves at least two
classes. If none works the action on the classes is
primitive, since any strictly coarser proper invariant
equivalence would allow a merger. Transport choices by
$H_{\rm in}$ within each orbit of nodes. At each depth
the blocks partition $O$ transitively, and each stabilizer
is transitive within its block. Stop at singletons. Every
such partition is preserved by $P$ since the equivalence
is a union of ordered pair orbits in $O$. For any two
children choose one point in each. Matching the pair under
an element fixing their parent forces the matching element
of $H_{\rm in}$ to preserve that parent. Thus on the children
\begin{equation}\label{eq:childpairs}
              A_v\le P_v^{Y_v}\le A_v^{(2)},\qquad
                          A_v=(H_{\rm in})_v^{Y_v} .
\end{equation}
This argument allows arbitrary kernels on the block.

On the primitive group $A_v$ use the Cartesian embedding
algorithm of Ponomarenko and Vasil'ev
\cite[Theorem~2.3]{PVembed} to find a nontrivial homogeneous
Cartesian decomposition if present. In such an action the
positions are transitive, since equality on a proper
nonempty invariant subset of them would give an invariant
equivalence. The local groups are transitive by the count
in \secref{sec:factorization} and primitive, since a local
block system transports and gives a nontrivial invariant
equivalence of words by simultaneous membership in the
same blocks. If the local action decomposes again, take a
decomposition at a representative coordinate, transport
it to all others and flatten the product. The choice is
well defined since the representative stabilizer preserves
the chosen decomposition. Each new local group is the
corresponding stabilizer image, hence still primitive.
The local degree strictly decreases until all local actions
are basic. The embedding algorithm is used only on primitive
inputs.

A pair of words differing at just one coordinate forms an
edge of the Hamming graph. This relation is a union of
$A_v$-orbits on pairs, so \eqref{eq:childpairs} preserves
the graph. The equivalence on edges generated by edges of
triangles and opposite edges of chordless quadrilaterals
gives exactly the coordinate directions. A triangle uses
one direction, and a chordless quadrilateral alternates
two directions since each changed coordinate has to change
at least twice. On a coordinate line triangles join its
edges, with just one edge when $m=2$. Corresponding edges
of parallel lines are joined by squares obtained by changing
the other coordinates one at a time. Deleting all edges
in one direction gives components indexed by the letter
at that coordinate. Thus every graph automorphism permutes
positions with bijections on letters.

Two words can differ on any given subset of $I_v$. Matching
these words gives the same image of the subset. For two
different letters at a specified slot, use words differing
just there. If the original map fixes the slot, its match
fixes the slot and gives the required two images there.
Equal letters use local transitivity. Consequently, writing
$A(i)$ and $P(i)$ for the respective slot-stabilizer images,
\begin{equation}\label{eq:slotpairs}
                  A(i)\le P(i)\le A(i)^{(2)} .
\end{equation}

Finally take the same block tree construction on the
positions with the action of $(H_{\rm in})_v$ on $I_v$.
The pair equivalences are preserved since they are unions
of orbits on unordered pairs, which are subsets. For a
nonempty subset of children at a position node, use the
union of the positions in those children. A match of this
union under a map fixing the parent must preserve the parent
because the union is nonempty. The empty set is automatic.
This gives the subset agreement for each primitive child
action. Use \lemref{lem:setgroups} and monotonicity for the
intermediate $H$. All choices were transported on a whole
orbit at each depth. Within a tree level these are exactly
the transitive sets of nodes, and the same holds for the
slots and new position nodes of each such level. The number
of tree vertices is less than twice the number of leaves
in every tree. At an internal vertex $r\le |Y_v|$, and
the sum of the numbers of children is the number of edges.
These bounds give polynomial size and construction time.
\end{proof}

\lead{Reference identifications}
Use a representative in $H_{\rm in}$ between corresponding
nodes and between corresponding slots to identify the children
or letters with the reference sets. After such an identification
a map belonging to $H$ is in the local stabilizer image of
$H$, by composing with the inverse representative. This
holds also for maps of an intermediate group between $H$
and $P$. Alternatively the representatives can be chosen
anew in $H$ since the orbits have not changed.

\subsection{Overgroups in the local actions}\label{sec:primitiveupper}

\begin{lemma}\label{lem:twoprimitive}
Let $A$ be basic primitive on $m>m_0$ letters and let
$A\le \Gamma\le A^{(2)}$ with $\Gamma\not\ge\Alt(m)$. Suppose
$B\ge\max(m_0!,m^{64})$.
\begin{enumerate}
\item If $A$ is affine, all such $\Gamma$ preserve the same
translation group as $A$. In affine coordinates write
$A=V\rtimes L$, $\Gamma=V\rtimes L'$. Then $L$ is linearly
primitive, $L'$ is linearly primitive, and $L,L'$ have
the same vector orbits.
\item If $A$ is nonaffine, one can compute a group $E$
containing all such $\Gamma$ with $b_B(E)=b_B(A)$, in
deterministic time polynomial in $m$ and the input length.
\end{enumerate}
\end{lemma}

\begin{proof}
For doubly transitive $A$ use \lemref{lem:double}.
Otherwise Praeger and Saxl \cite[Theorem~2]{PSclosure}
give the following implication. If $A<\Gamma\le A^{(2)}$ and
their socles differ, then both groups are almost simple
or $\Gamma$ preserves a nontrivial homogeneous product. The
latter is excluded by basicness of $A$. The same implication
applies to the entire closure, which cannot be doubly
transitive here.

\lead{Affine case}
The socle is therefore unchanged. In the regular translation
labeling the normalizer is the full affine group, by the
conjugation action of the origin stabilizer. To compute
these coordinates, find a minimal normal subgroup by
\lemref{lem:subnormal}, take a basis of its elementary
abelian group, choose an origin and identify each point
with its unique translation. Subtracting its value at zero
from each generator gives the linear part. Pair orbits are
determined by the orbits of differences, giving the last
assertion in (i). A proper invariant subspace would violate
primitivity, and a nontrivial direct sum permuted by $L$
would give a homogeneous Cartesian decomposition, since
$L$ must be transitive on the summands. This also excludes
such a sum for $L'$.

\lead{A single nonabelian simple socle}
Compute the socle from a minimal normal subgroup and its
centralizer as in \lemref{lem:basic}. The centralizer of a
transitive group in the full symmetric group can be listed
by choosing one point image and using \eqref{eq:propagate}
for the identity automorphism. Test membership in $A$.
If the socle is simple, take its full permutation normalizer
as a first upper group for the case of unchanged socle.
Compute it by \lemref{lem:autaction}. The centralizer has
order at most $m$ and the outer quotient is solvable.
Consequently this upper group and $A$ have the same $b_B$.
In the doubly transitive case it already covers all
required groups.

\lead{A diagonal socle}
Write $M=\Soc A=T^r$, $r\ge2$, with $M_x$ a full diagonal
as in \lemref{lem:basic}. Identify each factor with a fixed
one using the projections of $M_x$, lifting generators in
this subgroup. For $r>2$ the action of $A$ on the factors
is primitive. It is transitive since there is one minimal
normal subgroup. If an invariant nontrivial partition
existed, the product of the diagonal groups on its parts,
using the indicated identifications, would lie strictly
between $M_x$ and $M$. It would be normalized by $A_x$,
since maps preserving the full diagonal use a common
automorphism with the factor permutation. Multiplying by
$A_x$ would contradict its maximality.

When $r\le4$ we may allow all permutations of the
factors. For $r>4$ write $y=ax$ with $a\in M$ and observe
that the test
\[
                    y\in\Big(\prod_{h\ne i,j}T_h\Big)x
\]
detects equality of $a_i$ and $a_j$ independently of the
representative. Every element normalizing $M$ transports
this test on pairs. Any subset of size less
than $r/2$ and greater than zero can be designated as the
smaller of two equality classes. Take complements for sizes
greater than half. For size exactly half, split the
complement into two nonempty smaller classes and use three
different values. This designates the requested class as
the unique largest. The empty and full sets impose nothing.
Hence pair agreement gives subset agreement for the factor
permutations of the closure when the socle is unchanged.
Use the upper group $Q$ of \lemref{lem:setgroups} on the
factor names.

Take $M$, the permutations of factors in $Q$, and simultaneous
automorphisms of $T$ on all factors. The latter two act on
$M/M_x$ since they preserve the diagonal. Compute the action
on points using a representative for each $y=ax$. These
generators give an upper group for the unchanged-socle
case. Indeed after multiplication by $M$ a normalizing
element fixes $x$ and the diagonal, so has exactly the
indicated form and is determined by its conjugation on $M$.
Simultaneous inner automorphisms are already realized by
$M_x$. Modulo $M$ and the name image, only a solvable
outer group remains. Since $M$ is in the kernel on names
and $Q$ retains the product on names, the upper group
has the same $b_B$ as $A$.

\lead{A change of socle}
Assume $A$ is not doubly transitive. We will compute its
entire $2$-closure in (ii). Within the upper group just
constructed, impose the named pair orbit table of $A$
using \eqref{eq:acceptance}. This gives a subgroup of the
closure containing $A$. It equals the closure if the socle
has not changed. The cost can use the local cutoff
$\max(m_0!,m^{64})$ throughout.

In the remaining possibility both $A$ and the closure are
almost simple. If the closure normalized $\Soc A$, it would
have this same socle, since a nonabelian simple normal subgroup
of an almost simple group is its socle. By Liebeck, Praeger
and Saxl \cite[Theorem~1]{LPS} for the full closure of an
almost simple primitive group which is not doubly transitive,
there are six isolated cases and two infinite families.
After excluding the bounded degrees the new socles have
types $\Omega_7(q)$ and $\POm_8^+(q)$, with $q\le m$
in both families. In particular the new socle has order
at most $m^{64}$. The closure is small at the stated cutoff
by \eqref{eq:outer}.

Here is an explicit search which requires no preferred
labeling for these actions. For each prime power $q\le m$
construct the indicated groups by enumerating matrices of
dimension at most eight over $\FF_q$. Use three hyperbolic
pairs and one square in dimension seven, and four hyperbolic
pairs in dimension eight. Keep the isometries, take the
derived group and factor out its center. In even characteristic
one can use $\Sp_6(q)$ for the seven-dimensional type.
These are the standard orthogonal models
\cite[Section~2.1]{KL}. The bounded exceptional parameters
can be absorbed in $m_0$. Check simplicity and order and
use regular representations of the resulting tables.

We use the five-generator bound for maximal subgroups of
almost simple groups \cite[Theorem~1(i)]{LMT}. An almost
simple group itself has at most six generators, by adjoining
one element outside a maximal subgroup. For a candidate
simple group $T$ in the search, list its automorphisms
by the images of a generating tuple of length at most six,
testing the multiplication table. Enumerate subgroups
$T\le \Gamma'\le\Aut T$ by six-tuples. For each try five-tuples
in $\Gamma'$ and keep subgroups of index $m$, forming their coset
actions. For the true group the point stabilizer is maximal
by primitivity, so one of these actions occurs.

For this search $A$ must be almost simple and of order at
most $|\Aut T|$. Check these conditions using the socle,
its centralizer and the order, and find a generating
six-tuple of $A$ by enumeration. Try its images in each
candidate action and the image of a single point. Propagate
the labeling as in \eqref{eq:propagate} and test that it is
a bijection intertwining the generators. Pull back the
candidate, checking containment of $A$ and preservation of
each named pair orbit. Each enumeration has a fixed power
bound in $m$, including $|\Aut T|\le |T|^2$. Take the
group generated by all successful candidates and the
previous subgroup of the closure. Every generator preserves
the pair table and one case supplies the full closure.
The two possibilities for the socle prove the required
equality of $b_B$.
\end{proof}

\subsection{Ordering the local actions}\label{sec:treeorder}

For one orbit the internal nodes at a given depth form a
single orbit of $H_{\rm in}$. At such a depth the slots
also form one orbit. We call each simultaneous collection
of the corresponding local actions a \emph{batch}. Use
separate batches for the levels of the auxiliary position
trees of \lemref{lem:tree}. The position group can have a
different number of levels from the original tree.

\begin{lemma}\label{lem:treeorder}
Choose at each batch a local group containing the current
local image of $H$, and transport it by the reference
identifications. There is an ambient permutation group $W$
on the original leaves allowing exactly these independent
local choices. It has a normal series of batches with
descendants before ancestors, letters before positions at
a common parent, and descendants before ancestors within
each position tree. For any batch where the local upper
group $E$ satisfies
\begin{equation}\label{eq:ordinary}
             b_B(E)=b_B(\text{local image of }H),
\end{equation}
its step can be refined to layers satisfying
\thmref{thm:layered}(ii) at cutoff $B$. Every group
satisfying \eqref{eq:localpromise} and contained in $W$
preserves the individual node orbits in these refinements.
\end{lemma}
\begin{proof}
Identify the subtrees at a depth recursively, using the
sets of children in the reference coordinates and then
the identifications below each child. At a product of
alphabets first identify the positions by their position
tree, and the letters by their own reference sets. A local
generator at one node, or in one slot, acts there with
the indicated permutation and transports the lower sets
by identity maps in their reference coordinates. Such
generators give all independent choices, since after fixing
the higher maps their remaining multipliers are arbitrary
independent lower maps. They include $H$ by the reference
property after \lemref{lem:tree}. This gives the generators
on actual leaves in polynomial time.

At a step of the stated order the subgroup built so far is
the kernel on the remaining higher actions. Its new layer
is a product of the local groups, indexed by all nodes of
that batch, using slots themselves as nodes for letters.
The position permutations of these nodes are already known
above this layer. For \eqref{eq:ordinary}, take a chief series
of $E$ and insert the same series at every copy simultaneously.
The terms are normal in $W$, since between nodes there are
only reference maps followed by members of $E$. By
\lemref{lem:monotone} the local image of $H$ intersects
the numerator of any large layer in a group surjecting
onto the layer. Lifts in the node stabilizer of $H$ thus
induce all inner automorphisms of its product at this node.
They need not fix higher actions at other nodes. The
grouping at each layer is transported by $W$, and the
individual orbits are retained by \lemref{lem:tree}.
\end{proof}

The same proof applies when the group on higher actions has
already been restricted. One takes the full preimage of this
group with the chosen independent actions below. The new
kernel is still the full product. In particular, at an
ordinary batch one can expose its simple layers individually
without making any further choices of local upper groups.

\subsection{Linearly primitive subgroups}\label{sec:linearinput}

We measure cost in the number of vectors of the given module.
The main difficulty is to find all the required embeddings
of algebras and groups in its actual coordinates. We first
list actions on abstract tables, postponing the passage to
matrices until the action has been specified.

Let $V=\FF_p^d$ and $m=p^d$, and let $H\le\GL(V)$ be
\emph{linearly primitive}. Thus $H$ acts irreducibly and
permutes no nontrivial direct sum decomposition. Supergroups
in $\GL(V)$ have this same property. The common permutation
representation on $V$ has degree $m$. The list constructions in
Sections~\ref{sec:linearinput}--\ref{sec:linearcover} are deterministic. A list of groups consists
of generating sets unless an element list is explicitly
specified.

\lead{Normalized algebras}
Every unital $\FF_p$-subalgebra $\calA\le\End_{\FF_p}(V)$
normalized by $H$ is a full matrix algebra over a field.
Indeed the translates of a simple submodule are simple
and span, and more than one isotypic component gives a
forbidden direct sum. Use the algebra description of
\secref{sec:algebra}. In particular a commutative such
algebra is a field. The same proof works for a group
acting projectively semilinearly over $F$ and preserving
no proper nonzero $F$-subspace or nontrivial direct sum
over $F$, for unital $F$-subalgebras. Use the full
preimage, since scalars fix the subspaces and the algebras.

\begin{lemma}\label{lem:rankbound}
Suppose $H$ normalizes a scalar field $F=\FF_q$, $q=p^f$,
and $r=d/f$. It can be generated by $O(\log^2(2r))$ elements
with an absolute constant.
\end{lemma}
\begin{proof}
Choose an inclusion-maximal normalized field $E$ containing
$F$ and put $s=\dim_E V\le r$. The subgroup $H_0$ acting
linearly over $E$ has cyclic quotient in $H$, and its
intersection with $E^\times$ is cyclic. It suffices to
bound the generator number of its projective image.

Start with $\End_E V$. In a normalized full matrix factor
$\calB\simeq\Mat_b(E)$ let $G$ be the action of $H$ on
this algebra and $K$ that of $H_0$. Matrix units identify
$K$ with a subgroup of $\PGL_b(E)$. If $K=1$ stop.
Otherwise choose a minimal nontrivial $G$-normal subgroup
$M$ inside $K$. The span of the linear representatives of
$M$ is normalized by $H$. Its center is a normalized field
containing $E$, hence equals $E$. If the span is a proper
$\Mat_a(E)$, take this factor and its commutant inside
$\calB$, of degrees $a,b/a\ge2$, and repeat. The image
of $H_0$ embeds subdirectly in the two new images, since
the two algebras generate $\calB$.

At a terminal factor with nontrivial $K$ the span is full.
We bound the generator number also of every normal subgroup
of $K$. For elementary abelian $M$, \lemref{lem:simpletensor}
gives $|M|=b^2$ and projective centralizer $M$. Hence
$|K|\le b^2|\Aut M|\le2^{O(\log^2 b)}$. Otherwise $M=T^h$
and $h\le\log b$ by the same lemma. Its projective centralizer
is trivial, so
\[
                        T^h\le K\le\Aut(T)\wreath\Sym(h).
\]
For a normal subgroup of $K$, the intersection with $M$
is a product of full factors needing at most $6h$ generators
by \cite[Theorem~1(i)]{LMT}, as in \secref{sec:primitiveupper}.
The remaining quotient is a subgroup of
$\Out(T)\wreath\Sym(h)$. Every subgroup of $\Out T$ is a
quotient of an almost simple group, so needs at most six
generators also. Take the permutation image and then
successive coordinate kernels to get at most
$\log(h!)+6h$ further generators.

Finally project the original subdirect group successively
to the terminal factors, taking the kernel of all preceding
projections each time. Its next image is normal in the
terminal image by surjectivity, so the normal subgroup bounds
apply. The degrees $b\ge2$ have product at most $s$ and
$\sum_b\log^2(2b)=O(\log^2(2r))$, with multiplicities.
For $s=1$ only the cyclic terms are required.
\end{proof}

\begin{lemma}\label{lem:inducelist}
Let $H\le\GL(V)$ be irreducible. Given a group $L$ by a
multiplication table and an action $\tau:H\to\Aut L$ on
generators, one can list all homomorphisms
\begin{equation}\label{eq:embed}
        j:L\longrightarrow\GL(V),\qquad
                   j(\tau_h l)=h j(l)h^{-1}
\end{equation}
in time polynomial in $m,|L|$ and the input length.
Injectivity is not required.
\end{lemma}
\begin{proof}
These homomorphisms are the extensions of the given
$H$-module to $G=L\rtimes_\tau H$. Each remains simple
by restriction. Form the module
$\Ind_H^G V=\bigoplus_{l\in L} V_l$, with $L$ permuting
the copies by left multiplication, $h$ transporting them
by $\tau_h$ and using its given matrix inside each. Every
extension is a quotient of this module, since the map
$(v_l)_{l\in L}\mapsto\sum_{l\in L}j(l)v_l$ is a surjective
module map by \eqref{eq:embed}. Compute a composition flag
in dimension
$d|L|$ by \lemref{lem:algebra}. For each factor of dimension
$d$ solve the linear equations for $H$-maps from $V$.
A nonzero one is invertible by irreducibility and is
determined by the image of a cyclic vector. There are
at most $m$ maps. Transport the $L$-action back along each
isomorphism. This includes every extension without listing $H$.
\end{proof}

\lead{Lifts with abelian kernel}
We repeatedly prescribe the images of the input generators
of $H$ up to a common abelian group $Z$ normalized by all
specified representatives. Given a presentation as in
\lemref{lem:sectioncalculus}, substitute a representative
times a right correction for each generator. The product
rule
\begin{equation}\label{eq:abelianlift}
                 (a u)(b v)=ab\,(b^{-1}u b)v
\end{equation}
and inversion give linear expressions in the corrections.
A relation whose constant product misses $Z$ rules out
all lifts. Otherwise it gives an inhomogeneous equation
in $Z$. Shared subexpressions are evaluated once. We use
elementary abelian spaces and cyclic groups with explicit
coordinates. For a cyclic modulus, separate prime powers.
Over each local ring choose a nonzero entry of least
valuation, move it into pivot position and remove its
unit part. It divides the remaining entries, so row and
column operations clear its column and row. Continue and
solve the diagonal system, retaining a parametrization
and the exact number of solutions. The primes here can be
found by trial division in the numerical bounds in use.
If $H$ has some generating set of size $k$, the number of
lifts is at most $|Z|^k$. Indeed any fixed word has value
in a single prescribed coset. We need not find a shortest
generating set for this bound.

\begin{corollary}\label{cor:fields}
One can list every unital scalar field normalized by linearly
primitive $H$ in polynomial time in $m$ and the input length.
\end{corollary}
\begin{proof}
For $f\mid d$ construct $F=\FF_{p^f}$ and list the possible
maps $H\to\Gal(F/\FF_p)=C_f$ by the preceding equations.
Their number is at most
$f^{O(\log^2(2d))}=m^{O(1)}$ by \lemref{lem:rankbound}.
For each, take $L=F^\times$ with this action and apply
\lemref{lem:inducelist}. Adjoin zero and check additivity,
the identity and injectivity. Every normalized field appears
under one of its identifications. Compare the resulting
matrix subspaces to remove repetitions.
\end{proof}

\subsection{Actions on matrix algebras}\label{sec:algebraactions}

Prescribe a map $\chi:H\to\Gal(F/\FF_p)$. We want actions
\begin{equation}\label{eq:rho}
       \rho:H\longrightarrow\Aut_{\FF_p}\Mat_b(F)
                  =\PGammaL_b(F)
       \quad\text{inducing $\chi$ on $F$},
\end{equation}
up to $F$-linear change of basis. The equality follows by
removing the field action and using matrix units. We seek
only actions arising on normalized subalgebras. Write $k$
for the generator number of $H$. We also use the procedure
on one subgroup of $H$, with its own $k$.

\lead{Naming a factor}
Let $G=\rho(H)$ and $K=\rho(\ker\chi)$. Suppose $M\le K$
is minimal nontrivial normal in $G$. As a group with $H$-action
it occurs in any chief series $1=H_0<\cdots<H_l=H$.
Indeed put $U=\rho^{-1}(M)$ and take the first $i$ for
which $\rho(U\cap H_i)\ne1$. This image is all of $M$,
and the projection of $U\cap H_i$ on $H_i/H_{i-1}$ is
surjective by minimality. Its kernel maps trivially to
$M$. Thus $H_i/H_{i-1}$ maps onto $M$ equivariantly,
and the kernel is trivial by minimality again. We can try
the chief factors of order at most $q^{b^2}$, with their
actions, using \lemref{lem:subnormal}. No preimage under
the unknown map has to be computed.

\begin{lemma}\label{lem:fullaction}
If the full linear preimage of some such $M$ spans
$\Mat_b(F)$ over $F$, a list covering the actions
\eqref{eq:rho} can be made using
$q^{O(b^2)}b^{O(k)}$ entries per chief factor and polynomial
work in this bound, $m$ and the input length.
\end{lemma}
\begin{proof}
Take the chief factor as the table of $M$. In the
nonabelian case compute its simple factors, say $T_i$,
by minimal normal subgroups. By \lemref{lem:simpletensor}
the required embeddings have tensor dimensions
$\prod_i b_i=b$, $b_i\ge2$. Try these factorizations.
Find at most six generators per $T_i$ by testing tuples.
Try all their images in $\PGL_{b_i}(F)$ and check the maps
on the table. Take tensor products and require injectivity
and full span. Matrix units show that this covers each
model in some basis. The number of trials is
$q^{O(b^2)}$ since $\sum_i b_i^2\le b^2$.
For each generator of $H$ try all elements with the
specified field action inducing the prescribed conjugation
on $M$. At most one succeeds, by the trivial projective
centralizer. Check the relations of $H$.

If $M$ is elementary abelian, say of order $\ell^u$, then
$\ell\mid q-1$, $\ell^u=b^2$, and its projective centralizer
is $M$ by \lemref{lem:simpletensor}. For lifts of a basis
use parameters
\begin{equation}\label{eq:monomials}
     z_i^\ell=\lambda_i I,\qquad
     z_i z_j=\mu_{ij}z_j z_i\quad(i>j),\qquad
     \lambda_i,\mu_{ij}\in F^\times.
\end{equation}
In particular retain the squares when $\ell=2$.
There are $q^{O(u^2)}$ choices. Use ordered monomials
with exponents in $[0,\ell-1]$ as a basis and collect
products by the rules. Check the unit and associativity.
In an actual model the monomials are independent by
the distinct commutator characters. To identify this
algebra $\calE$ with $\Mat_b(F)$, try the left ideals $\calE v$
for all $q^{b^2}$ elements $v$. Require dimension $b$ and
full image there under left multiplication. Rank one
matrices suffice in a true model, and any one identification
suffices by innerness. Check the embedding, span and
projective centralizer. Match conjugations on $M$ as
above. Each nonempty set of choices for a generator is
a right coset of $M$, so \eqref{eq:abelianlift} gives
all lifts with at most $b^{2k}$ solutions.
\end{proof}

\begin{theorem}\label{thm:algebralist}
For fixed $c\ge1$ one can list every normalized unital
subalgebra of $\End_{\FF_p} V$ of size at most $m^c$
in time $m^{O_c(1)}$ plus polynomial input processing.
The output gives the actual matrix subspaces, with matrix
units. In particular one can list all two-factor tensor
decompositions over normalized fields with each of the
two factor algebras normalized.
\end{theorem}
\begin{proof}
Use \corref{cor:fields} for the center $F$. It prescribes
$\chi$. The possible sizes are $q^{b^2}$, $b\mid r$,
$b^2\le cr$. First make action lists recursively for
$(F,\chi,b)$. For $b=1$ take just the field action.
If $K=1$ the action factors through the cyclic group
$\chi(H)$, so try all images of one generator with the
required field part and order dividing $|\chi(H)|$.

For $K\ne1$ consider $M$ as above, and the $F$-span
$\calE$ of its linear preimage. In each action we need to cover,
$\calE$ is an actual normalized subalgebra on the original
space, hence a full matrix algebra over a field. It
strictly contains $F$. Try the following possibilities
independently.
\begin{enumerate}
\item If $\calE=\Mat_b(F)$ use \lemref{lem:fullaction}.
\item If $\calE$ is proper with center $F$, try $b=at$,
$a,t\ge2$. Combine lists for $(F,\chi,a)$ and
$(F,\chi,t)$ by tensor products, using the field action
once. Indeed $\calE$ and its commutant in $\Mat_b(F)$
are normalized, and the tensor identification is unique
up to basis choice.
\item For center $E>F$ try $e=[E:F]\mid b$, $e\ge2$,
and identify $E$ with the standard degree-$e$ extension.
Try all lifts $\chi'$ to $\Gal(E/\FF_p)$ by
\eqref{eq:abelianlift}, at most $e^k$. The centralizer
of $E$ in $\Mat_b(F)$ is $\Mat_{b/e}(E)$ in an $E$-basis.
Recurse on $(E,\chi',b/e)$. For each action represent
the generator images by semilinear matrices and restrict
scalars. In $\PGammaL_b(F)$ all choices with the indicated
restriction form cosets of $E^\times/F^\times$, since a
difference centralizes the whole centralizer algebra
pointwise. The representatives normalize this cyclic
group. Use \eqref{eq:abelianlift} with at most $q^{ek}$
solutions. Any original embedding of $E$ on $F^b$ can be
put in this form by choosing an $E$-basis, and a further
$E$-linear change is allowed over $F$.
\end{enumerate}
All child algebras in these arguments are again unital
subalgebras of the original algebra at the root. We require
coverage only for such realizable actions. Retain only
homomorphisms and use the same presented group throughout.

\lead{Size of the action lists}
For each tree of choices give a node of field degree $f'$
and matrix degree $a$ the two weights $f'a^2$ and $f'a$.
The sum of the first weights of the children is at most
half the parent's weight. For a split use
$u^2+v^2\le(uv)^2/2$ for $u,v\ge2$. The second weight
does not increase in sum, and matrix degrees halve or
better on a path. Hence
\begin{equation}\label{eq:actioncost}
     \sum f'a^2\le 2fb^2,\qquad
     \sum f'a\le fb(1+\log b).
\end{equation}
All local length factors from the table computations are
bounded in product by $p^{O(fb^2)}$. Those from lifts
and $a^{O(k)}$ are bounded by
$p^{O(kfb\log(2b))}=p^{O_c(d)}$ since
$k=O(\log^2(2r))$ at the root and $b^2\le cr$.
There are $O(b)$ nodes. The sum of child degrees never
exceeds the parent degree, each unary step loses at least
one, and there are at most $b$ leaves. Shapes, dimensions,
branch types and chief factor indices give at most
$(2+d\log p)^{O(b)}=p^{O_c(d)}$ possibilities since
$l\le d^2\log p$. These estimates also count partial
trees by stopping at any unfinished nodes. Computing
a list from already generated child entries costs only
polynomial work per trial. In particular the polynomial
cost of solving equations is not raised to a power at
each ancestor. Generator lists can first be compressed
on $V$.

\lead{Embedding at the root}
For each action take $L=\GL_b(F)$, $|L|\le m^c$, and
its induced action on units. Apply \lemref{lem:inducelist}
once at the root. The units span the algebra over $\FF_p$.
For $b\ge2$ subtract $I$ from $I+tE_{ij}$, $i\ne j$,
and take products to obtain the diagonal terms. For
$b=1$ the assertion is immediate. Extend linearly when
possible and test multiplication, the unit, the exact
central embedding and injectivity. These tests recover
precisely the desired algebras. Use row reduction to
identify duplicates.

If $V=X\otimes_F Y$ with $\dim_F X\le\dim_F Y$, the first
factor algebra has size $q^{(\dim_F X)^2}\le m$. Take
$c=1$ and compute its commutant for the second factor.
The matrix units determine tensor coordinates.
\end{proof}

\subsection{Permuted factors and elementary abelian images}\label{sec:permutedtensor}

\begin{lemma}\label{lem:permutedtensor}
Fix a normalized $F$. One can list in polynomial time in
$m$ all sets of tensor factor algebras preserved by $H$
in decompositions
\[
          V=U_1\otimes_F\cdots\otimes_F U_h,\qquad
          \dim_F U_j=t,\quad t^h=r,\quad h,t\ge2.
\]
For each set one can list all elements of its stabilizer
normalizing $F$ in $\GL_d(p)$.
\end{lemma}
\begin{proof}
From matrix units choose a vector spanning the image of
the product of all first diagonal units. Products of the
first column units applied to this vector give a tensor
basis. After removing a field action and a permutation
of factors, the action on each algebra is inner. Removing
these inner actions leaves only scalars. Thus one can
list the stabilizer in these coordinates with bound
\begin{equation}\label{eq:tensorstab}
                         R=f h!\,q^{ht^2}=m^{O(1)}.
\end{equation}
Put $Z=F^\times$, $\bar H=H/(H\cap Z)$ and
$L=\prod_{i=1}^h\GL_t(F)$, with factors distinguished.
We first list actions of $H$ on $L$.

For $h\ge3$, skip the case if $|\bar H|>R$. Otherwise
form its table, including the images of the input
generators, and find generators by trying tuples in
order of length. The search and a trial of all permitted
actions of these generators on $L$ cost polynomial time
by \lemref{lem:rankbound} and
\[
     R^{O(\log^2(2r))}=m^{O(1)}.
\]
Indeed $ht^2\log^2(2t^h)/t^h=O(h^3 t^{2-h}\log^2 t)$
is bounded for $h\ge3$, and $h\le\log r$, $f\le q$.
Try permutations and conjugations of the factors with
the common prescribed field part. Check the maps on
the table. This includes intransitive actions on factors.

For $h=2$ with factors individually fixed we already
have \thmref{thm:algebralist}. Otherwise list the
epimorphisms to $\Sym(2)$ using \eqref{eq:abelianlift}.
There are at most $2^{O(\log^2(2r))}$. For each kernel
$H_1$ take a switching element $s$. The generator number
of $H_1$ is $O(\log^2(2r))$ by Schreier generators.
In a true model the projective semilinear action of
$H_1$ on $U_1$ is irreducible and linearly primitive
over $F$. A proper nonzero invariant subspace, transported
to the other factor by $s$, gives by tensor product a
proper nonzero $H$-invariant subspace. A permuted direct
sum gives a permuted direct sum by taking all pairs of
summands. Both arguments use $s^2\in H_1$.

Apply just the action-list procedure in
\thmref{thm:algebralist} to $H_1,\chi|_{H_1},t$.
All normalized unital $F$-subalgebras encountered in
the actual first factor are simple by the observation
in \secref{sec:linearinput}, even when their centers
increase. This is the only structural hypothesis in the
recursion. The bound \eqref{eq:actioncost} applies with
$t^2=r$ and the same length bound on a chief series.
No irreducibility of $H_1$ on $V$ has been used.
Take $s_1=1,s_2=s$. Choose the second factor basis so
the transport by $s$ from the first factor acts on
matrices by $\chi(s)$ alone. The action of $g$ from
factor $j$ to factor $g j$ is given by the product
\[
                s_{g j}\,(s_{g j}^{-1}g s_j)\,s_j^{-1}.
\]
The middle element belongs to $H_1$, so a listed
first-factor action gives the entire action on $L$.

In all cases requiring embeddings, apply
\lemref{lem:inducelist} to the original irreducible
$H$. The map from $L$ may have a kernel, since scalars
in different factors may cancel. Extend each factor
linearly as in \thmref{thm:algebralist}, testing injectivity
on that algebra and the prescribed center. Require that
the images commute, generate the full endomorphism algebra
over $F$, and are permuted by $H$. The basis construction
at the start proves sufficiency.
\end{proof}

For a projective subgroup $M\le\PGL_r(F)$ let $L$ denote
its full linear preimage. We will use the conditions
\begin{equation}\label{eq:fullnormal}
         H\le N_{\GammaL_r(F)}(L),\qquad
                    \Span_F L=\End_F V .
\end{equation}

\begin{lemma}\label{lem:abelianimage}
For $r\ge2$ one can list all elementary abelian $M$
satisfying \eqref{eq:fullnormal}, and every element of
the indicated normalizers, in polynomial time in $m$.
\end{lemma}
\begin{proof}
By \lemref{lem:simpletensor}, $r^2=\ell^u$ with
$\ell\mid q-1$, $u\le2\log r$. For each choice in
\eqref{eq:monomials} form the group table of a scalar
times an ordered monomial. Test the group axioms,
central scalars and quotient. There are $q^{O(u^2)}$
choices and $(q-1)r^2$ elements per table. Here the
linear combinations of the monomials are never listed.

For a fixed field action the action on $Z=F^\times$
is prescribed. Try $|L|^u$ images of the $z_i$ and
test which extend to automorphisms. In a true model
the kernel on $L$ is $H\cap Z$. Centralizing $Z$ forces
linearity and the span forces scalar action. Consequently
\[
   |\bar H|\le f|L|^u,\qquad
                 (f|L|^u)^{O(\log^2(2r))}\le m^{O(1)}.
\]
Skip oversized quotients, find short generators from
the quotient table as above and try their automorphism
images. For every action so obtained apply
\lemref{lem:inducelist} and check injectivity, the
scalar identification, linearity over $F$ and
\eqref{eq:fullnormal}.

Finally for each embedding $j$, field automorphism
$\sigma$ and table automorphism $\alpha$ with the
prescribed scalar action, solve over $F$ for $W$ in
\[
                 W j(l)^\sigma=j(\alpha(l))W\quad(l\in L).
\]
Every nonzero solution is invertible by full span and
two differ by a scalar factor. Output $W\sigma$ for
all nonzero solutions.
\end{proof}

\subsection{Tables and central extensions}\label{sec:extensionlist}

Let $B_*\ge m$ be an order bound and put
$\lambda=\log(2B_*)$. We measure running times in this
section in the \emph{number} $B_*$. We will use a fixed
power of the initial vector degree for this bound, even
when working in a smaller tensor factor.

\lead{Simple group tables}
One can produce tables covering all nonabelian simple
groups $T$ of order at most $B_*$, allowing isomorphic
copies, in polynomial time in $B_*$. Take natural actions
for alternating groups. All others have a projective
embedding over some field of size $w$ in degree $s$ with
\begin{equation}\label{eq:projectivemodel}
                              w^{s^2}\le |T|^{a_*}
\end{equation}
for an absolute $a_*$. Indeed for classical groups use
the order formulas for the natural modules, with $w=q^2$
for unitary groups over $\FF_{q^2}$ \cite[Section~2.1]{KL}.
Their log orders are $\Omega(s^2\log w)$. Exceptional
families have bounded projective degrees over fields of
size polynomial in $|T|$ \cite[Section~2.1 and Lemma~2.4]{BRM}.
Equivalently one may use the defining characteristic
adjoint actions on the Lie algebras of dimension at most
$248$, taking the simple part in the finite fixed point
group. The action is nontrivial on the simple part and
hence faithful there. The defining twists require fields
of degree at most three over the parameter field.
Finitely many further groups can use regular permutation
matrices, increasing $a_*$.

Enumerate $\PGL_s(w)$ with $w^{s^2}\le B_*^{a_*}$ and
try the subgroups generated by up to six elements,
using \cite[Theorem~1(i)]{LMT}. Test order, noncommutativity
and the normal closure of each nonidentity element. Retain
short generators for each table, including the alternating
tables. All automorphisms can now be found by trying their
images. An embedding in the field of the input is not
needed for this step.

\lead{Extensions with specified coordinates}
Write the cyclic central kernel $Z$ additively. Fix the
identifications of $Z$ and the quotient $G$. A normalized
section gives the table
\begin{equation}\label{eq:extensiontable}
\begin{split}
  (u,x)(v,y)&=(u+v+c(x,y),xy),\qquad c(1,y)=c(x,1)=0,\\
  c(x,y)+c(xy,z)&=c(y,z)+c(x,yz).
\end{split}
\end{equation}
These conditions suffice. Changing section adds
$\partial t(x,y)=t(x)+t(y)-t(xy)$ with $t(1)=0$.
The additive solution group modulo these changes is
$H^2(G,Z)$ with trivial coefficients. To list one
representative per class, compute generators of the
solution group by the modular equations of
\secref{sec:linearinput}. Traverse the quotient with
these generators, testing differences for membership
in the image of $\partial$ by linear equations. This
costs polynomial time in the table lengths and the
number of classes, even when most representatives of
a class cannot be enumerated.

For simple nonabelian $T$ there are at most $|\Mult T|$
classes. In fact the universal central cover lifts to
any extension, and the induced map on its kernel
$\Mult T\to Z$ determines the extension. The product
of the cover with $Z$ maps onto the extension with
kernel the graph of the negative of this map.
A finite abelian group has at most its order many
homomorphisms to a cyclic group. We use the multiplier
tables \cite[Sections~2.5 and~4.2, Table~2.2]{Ersoy}.
They give $|\Mult T|\le |T|^{O(1)}$, since the generic
Lie type part has the order of the diagonal outer
group and the exceptional parts occur for bounded
parameters. Also $|\Mult\Alt(l)|=2$ for $l\ge8$.

\begin{lemma}\label{lem:cycliccore}
For $G=H$, and for $G=E/\Gamma$ where $E\normal H$ and
$\Gamma\normal E$, there are normal subgroups $C\le K$ of
$G$ with $C$ cyclic, $C\le Z(K)$, and
\begin{equation}\label{eq:cycliccore}
       K/C=\prod_i T_i,\qquad
         [G:K]\le 2^{O(\log^2(2\lambda))}
\end{equation}
for nonabelian simple $T_i$, with the empty product allowed.
\end{lemma}
\begin{proof}
For $H$ use the maximal field and the terminal linear
images in \lemref{lem:rankbound}. Take $C$ to be the
intersection with the field scalars. In each terminal
image with elementary abelian minimal group retain the
identity, losing at most $2^{O(\log^2 b)}$ at degree $b$.
In the other nontrivial images retain $T^h$, losing
at most $|\Out T|^h h!$. Here $h\le\log b$ and
$|\Out T|=O(\lambda^2)$ by \eqref{eq:outer} and
$|T|\le|\GL_d(p)|$. Each retained group is invariant
under $H$. Take their simultaneous preimage $K$ in
the linear part. The sum of $\log b$ is at most
$\log d$ and the field index is at most $d$, giving
the asserted index. The projections of $K/C$ are
normal in their terminal images, hence products of
some of the retained simple groups. Now apply
\lemref{lem:strips}. For $E$ intersect both subgroups
with $E$. The image of $E\cap K$ modulo $C$ is normal
in $K/C$. Pass to images in the quotient by $\Gamma$.
\end{proof}

\begin{lemma}\label{lem:centralextensions}
For $G$ as in \lemref{lem:cycliccore} with
$|G|\le B_*^{O(1)}$ and arbitrary cyclic $Z$,
$|H^2(G,Z)|\le B_*^{O(1)}$. Thus one table per class
can be listed in time polynomial in $B_*,|Z|$.
\end{lemma}
\begin{proof}
Take $C,K$ as in \eqref{eq:cycliccore}. First restrict
classes on $K$ to $C$. There are at most $|C|$ possible
restrictions, determined by the $|C|$th power of a lift
of a generator modulo $|C|Z$. In a class trivial on $C$,
choose a splitting of $C$. Commutators with its image
define a map $K\to\Hom(C,Z)$ trivial on $C$. It is zero
since $K/C$ is perfect. Thus this copy is central. On
factoring it out we obtain an extension of $K/C$ whose
pullback is the original extension. Preimages of distinct
simple factors commute, since the central commutator
factors through the perfect factors. Their extensions
therefore determine the product extension by identifying
the copies of $Z$. This gives
\[
                 |H^2(K,Z)|\le |C|\prod_i|\Mult T_i|
                                    \le |G|^{O(1)} .
\]

Now take the kernel upon restriction from $G$ to $K$.
Put $Q=G/K$ and $s=|Q|$. In such an extension the
splittings of $K$ form a translate of $A=\Hom(K,Z)$,
cyclic since $K=C[K,K]$. The action on a splitting
$j$ is
\[
          (g j)(k)=\tilde g\, j(g^{-1}kg)\tilde g^{-1}.
\]
It is independent of the lift, and $K$ acts trivially.
Using $j$ as origin gives an additive translation term
$u(xy)=u(x)+x u(y)$ on $Q$, determined up to $x a-a$
by changing $j$. This class is additive in the extension.
Pair the splittings in the fiber product and add the
two kernel coordinates. When the class vanishes there
is an invariant splitting. Quotient by its normal image
to see that the extension is pulled back from $Q$.
Summing the equation for $u(xy)$ over $y$ shows that
$s$ kills the class. The solutions embed in $A^a$ by
restriction to $a\le\log s$ generators of $Q$. Every
subquotient of this product of cyclic groups needs at
most $a$ generators. Thus there are at most $s^a$
translation classes.

It remains to bound $H^2(Q,Z)$. Summing the second
equation of \eqref{eq:extensiontable} over $z$ shows
that $s$ kills this group. Split the coefficients into
prime parts. On the $\ell$-part restriction to a Sylow
$\ell$-subgroup $U$ is injective. To see this, suppose
a splitting $j$ exists over $U$. For representatives
$r_i$ of $Q/U$ write
\[
 x r_i=r_{xi}v(x,i),\qquad
 \tilde x\tilde r_i=\tilde r_{xi}\,j(v(x,i))\,z(x,i).
\]
Here $v(x,i)\in U$, $z(x,i)\in Z_\ell$ and tildes use
the chosen section. Associativity gives
$c(x,y)=z(x,yi)+z(y,i)-z(xy,i)$. Summing over $i$ shows
that $[Q:U]c$ is a coboundary. Since multiplication by
$[Q:U]$ is invertible on $Z_\ell$, it follows that $c$
itself is a coboundary.

For $|U|=\ell^b$, choose successive generators along
a normal series with steps of order $\ell$. Write each
$\ell$th power and each conjugate of an earlier generator
by a later one in the earlier generators. These
$b(b+1)/2$ relations present $U$, since collection gives
at most $\ell^b$ words. Their errors on lifting generators
to an extension determine it, by the same collection
with an additional central coordinate. The errors add
under addition of extensions, and changes of lifts add
a fixed subgroup of the product of the cyclic coefficient
groups. Hence the class group embeds in a quotient of
this product and is killed by $\ell^b$. We obtain
\[
       |H^2(Q,Z)|\le
       \prod_{\ell^b\parallel s}\ell^{b^2(b+1)/2}
                      \le 2^{O(\log^3(2s))}.
\]
The product of our three bounds suffices since
$\log^3(2s)=O(\log^6(2\lambda))=O(\lambda)$.
Only the count uses $C,K$. The table algorithm uses
\eqref{eq:extensiontable} directly.
\end{proof}

\subsection{Classical groups on auxiliary modules}\label{sec:auxmodules}

We now have a nonabelian simple $M=T$ in
\eqref{eq:fullnormal}, $|T|\le B_*$. We seek all possible
actions $\eta:H\to\Aut T$ in such models. The group
$Z=F^\times$ again denotes scalars. Write $R=[L,L]$.
Since $T$ is perfect, $L=RZ$ and $R=[R,R]$, with
$R/Z(R)=T$. The projective linear centralizer is trivial
by \lemref{lem:simpletensor}. In particular, with
$C=N_{\GammaL_r(F)}(L)$,
\begin{equation}\label{eq:smallouter}
   [C:R]\le f q\,|\Out T|\le m^3,\qquad
              |C|\le f q\,|\Aut T|\le m^3|T|.
\end{equation}
Indeed the kernel of the action on $T$ modulo scalars
embeds in the field group, and $\mu(T)\le m$ by the
faithful action on projective points. We may reject if
$|H|>m^3 B_*$. Hence $H$ and $\bar H=H/(H\cap Z)$
are available as tables.

\lead{Reduction to an inner action}
List the maps $\bar H\to\Out T$ using a normal series
with elementary abelian factors and \eqref{eq:abelianlift},
by solvability in \eqref{eq:outer}. The product of the
branch bounds is at most
$|\Out T|^{O(\log^2(2d))}\le B_*^{O(1)}$.
Intersect each kernel with $\ker\chi$ in $\bar H$,
obtaining $\Gamma\normal\bar H$. A true action satisfies
\begin{equation}\label{eq:inneraction}
                    \eta|_\Gamma:\Gamma\into T,\qquad O_p(\Gamma)=1.
\end{equation}
The first assertion follows by the projective centralizer.
For the second, a nontrivial $p$-subgroup of $T$ normalized
by $\eta(H)$ is impossible. Its full preimage in $L$
has a unique Sylow $p$-subgroup since the central kernel
has order prime to $p$. This nontrivial $p$-group would
be normalized by $H$ and have a nonzero proper fixed
space on $V$, by orbit counting and faithfulness.
Apply this observation to $\eta(O_p(\Gamma))$.

A subgroup of $\Out T$ needs at most six generators as
in \lemref{lem:rankbound}. Since $\bar H/\Gamma$ embeds in
the product of this outer group with a cyclic group, it
needs at most seven. Thus once \eqref{eq:inneraction}
has been listed, try all images in $\Aut T$ of lifts
of seven or fewer quotient generators. Check the entire
map and the outer action on the table. The problem is
to list the indicated restrictions.

\begin{lemma}\label{lem:naturalflag}
Suppose $T$ is a classical group in defining characteristic
$p$ on its natural space $U$ of dimension $s\ge9$ over
$k=\FF_w$, taking $w=q^2$ for the unitary group over
$\FF_{q^2}$ and the symplectic model for odd-dimensional orthogonal
groups in even characteristic. For a true restriction
\eqref{eq:inneraction} take the full preimage $\widetilde \Gamma$
of $\eta(\Gamma)$ in $\GL_s(k)$. Then $U$ is completely
reducible for $\widetilde \Gamma$ or, only in the orthogonal
case in characteristic two, it has a $\widetilde \Gamma$-invariant
flag
\begin{equation}\label{eq:naturalflag}
   0<U_1<U_2<U,\quad
   \dim U_1=\dim U/U_2=1,\qquad
   U_2/U_1\text{ completely reducible}.
\end{equation}
\end{lemma}
\begin{proof}
The natural module here may differ from $V$. Put
$J=\rad k[\widetilde \Gamma]$. If $J=0$ we are done. Otherwise
let $I$ be its last nonzero power. Then $I^2=0$ and
\begin{equation}\label{eq:radicalflag}
       0<L_0=IU\le M_0=\{u:Iu=0\}<U .
\end{equation}
The flag is functorial under semilinear transport.
Use \cite[Theorem~2.1.4]{KL}. Automorphisms of the
projective special linear group are induced by semilinear
maps and inverse transpose. In the other cases they are
induced by semilinear similarities. The exceptional
symplectic graph automorphisms in dimension four and
orthogonal triality in dimension eight are excluded.
The automorphisms in $\eta(H)$ normalize $\eta(\Gamma)$.

In the linear case inverse transpose sends the algebra
to the transpose algebra, since the group is closed
under inversion. The radical is transposed too and
\eqref{eq:radicalflag} goes to the dual flag
$M_0^\perp\le L_0^\perp$. Thus the image in $T$ of
\[
         \{1+x:x(U)\subseteq L_0,\ x(M_0)=0\}
\]
is normalized by $\eta(H)$, also under compositions
involving inverse transpose. Indeed $x^2=0$ and the dual
construction uses $-x^{\rm t}$. This is a nontrivial
additive $p$-group of determinant one matrices, still
nontrivial projectively. This contradicts the exclusion
preceding \eqref{eq:inneraction}.

In the other cases take the adjoint with respect to the
nondegenerate pairing, using the polar form for a quadratic
space. This preserves $k[\widetilde \Gamma]$ as an anti-automorphism,
since the group consists of scalar multiples of isometries.
It preserves $J$ and $I$, so $M_0=L_0^\perp$. In particular
$L_0$ is totally isotropic for the pairing and is preserved by
the semilinear similarities in question. In the orthogonal
case we need a totally singular space. In odd characteristic
this follows at once. In even characteristic the square
root of the quadratic form on $L_0$ is a linear functional
whose kernel is invariant.

We give the contradiction whenever a nonzero totally
isotropic space $Y$ is obtained, requiring total singularity
in the orthogonal case. Take the isometries acting trivially
on the successive quotients of the flag $Y\le Y^\perp$
and intersect with the natural covering group of $T$.
These form a $p$-group by block triangularity, normalized
by the similarities preserving $Y$. To see it is nontrivial
use hyperbolic pairs $e_i,f_i$ with the first $j$ of the
$e_i$ spanning $Y$. Add a nonzero multiple of $e_2$ to
$f_1$ and the compensating multiple of $e_1$ to $f_2$,
leaving all other vectors fixed. For pairings with
$(e_i,f_i)=1$ the second coefficient is chosen so the
new $(f_1,f_2)$ vanishes. The quadratic values are
unchanged as well. The transformation lies in the copy
of $\SL_3(k)$ acting on $\angles{e_1,f_2,e_3}$ and
dually on the paired half, with the field involution
in the unitary case. Hence it belongs to the derived
isometry group. It acts trivially on the indicated
quotients even for $j=1$, and survives projectivization.
This again contradicts the exclusion of normalized
$p$-groups.

The only remaining possibility is an orthogonal space
in characteristic two with $L_0$ a nonsingular line.
Take $U_1=L_0$ and $U_2=L_0^\perp$. On their quotient
the alternating pairing is nondegenerate. If the module
there is not completely reducible, repeat the construction
with the algebra of the induced group and its last nonzero
radical power. The resulting nonzero invariant isotropic
space lifts to a space in $U_2$ of dimension at least
two with zero polar form. The square root functional now
has nonzero kernel, giving the forbidden totally singular
space. This proves \eqref{eq:naturalflag}.
\end{proof}

\begin{lemma}\label{lem:classicalactions}
For simple groups of Lie type the actions on $T$ from all
models \eqref{eq:fullnormal} of order $|T|\le B_*$ are
covered by a list computable in polynomial time in $B_*$.
\end{lemma}
\begin{proof}
First use the hypotheses and coordinates of
\lemref{lem:naturalflag}. List all central extensions
$\widehat \Gamma$ of $\Gamma$ by $k^\times$ using
\lemref{lem:centralextensions}. Indeed $\Gamma$ is a quotient
of its normal preimage in $H$. A true $\widetilde \Gamma$
occurs. Such a group has $O_p(\widetilde \Gamma)=1$ by
\eqref{eq:inneraction}, since its scalar kernel is a
$p'$-group. Its action on the direct sum of the composition
factors of $U$ is faithful. The kernel would be a normal
$p$-group acting trivially on every factor of a flag.
Hence, writing $k_{\rm cl}$ for the number of conjugacy
classes and $d_{\rm gen}$ for the generator number,
\begin{equation}\label{eq:twogenbounds}
     k_{\rm cl}(\widetilde \Gamma)\le w^{5s},\qquad
     d_{\rm gen}(\widetilde \Gamma)\le\floor{3s/2}
\end{equation}
by \cite[Theorem~4.2.1]{Maroti} and \cite[Main Theorem]{KR}
on the faithful completely reducible representation.
These bounds do not assert complete reducibility of the
given natural module.

Discard tables violating the class bound. Compute a
composition flag of the regular module over $k$, adjoining
field multiplication when working over the prime field.
Every simple module occurs since it is a quotient.
Keep those of dimension at most $s$, removing isomorphic
copies by intertwining equations. Their number is at most
the class number. Indeed modulo the radical the group
algebra is a product of matrix algebras over finite
extension fields. The component matrix traces jointly
map onto the sum of the centers as a vector space.
The images of group elements span this space and are
constant on conjugacy classes. Thus even the number
of components is at most the class number.
Ordered lists for direct sums of total dimension at
most $s$ give at most $(1+w^{5s})^s$ choices. For total
dimension $s$ try every change of basis, at most $w^{s^2}$
trials.

Also use \eqref{eq:naturalflag}. Choose two one-dimensional
modules and a semisimple middle module, prescribing the
diagonal blocks. The upper unit block group has order
$w^{2s-3}$ with two elementary abelian layers, first modulo
the top right corner and then the corner. Solve the lift
equations \eqref{eq:abelianlift} on each. For a fixed lower
map, discard a trial if the number of solutions exceeds
the layer size to the power $\floor{3s/2}$. The count is
known before enumeration, and \eqref{eq:twogenbounds}
guarantees that a true table loses nothing. Consequently
even incorrect tables cost at most $w^{O(s^2)}$ trials
including changes of basis. Test the representations for
faithfulness, the scalar labeling and the induced
embeddings in $T$. The bound \eqref{eq:projectivemodel}
suffices throughout.

For bounded natural degree in characteristic $p$, including
the bounded degree exceptional models, use the conjugation
representation of the projective group on its matrix
algebra. A true $\Gamma$ then has a faithful linear representation
of bounded dimension. Its semisimplification is faithful
by $O_p(\Gamma)=1$. The generator bound in \eqref{eq:twogenbounds}
gives an absolute bound on the number of generators.
Try tuples on the table to that length, and all images
in $T$ of one successful tuple.

In cross characteristic, outside bounded order,
\eqref{eq:crosschar} gives $\log |T|\le d^{1/3}$. Hence
\[
        |\bar H|\le f|\Aut T|,\qquad
        (f|\Aut T|)^{O(\log^2(2d))}=m^{O(1)}.
\]
Find short generators by table search and try all their
images in $\Aut T$. This also works for bounded order,
including sporadic groups. The reduction to $\Gamma$ is
unnecessary here.

None of these trials requires an initial type decision.
Try all projective models satisfying the size bound by
mapping up to six generators of $T$. Use the stated
caps in the small degree, small order and cross-characteristic
trials. A trial on a model for which the structural hypotheses
fail is used only for maps passing the table tests, and
is subject to the same numerical caps.
\end{proof}

\subsection{The alternating action}\label{sec:alternatingaction}

Take $T=\Alt(l)$ of order at most $B_*$. For bounded
$l$ we have already given a table search. For
$r\ge l^2/100$, $\log |T|=O(\sqrt r\log(2r))$, so the
last table search of \lemref{lem:classicalactions} still
costs $m^{O(1)}$. Suppose now $l\ge100$, $r<l^2/100$,
and identify $\Aut T$ with $\Sym(l)$. In the perfect
cover $R$ the central kernel has order at most two.
Use cycles of length $\ell=3$ for $p\ne3$ and $\ell=5$
otherwise. Each has a unique lift $\hat x$ of order
$\ell$ in $R$.

\begin{lemma}\label{lem:fivesets}
For such cycles supported in disjoint five-sets,
\begin{equation}\label{eq:fivesets}
                      (\hat x-I)(\hat y-I)=0 .
\end{equation}
The action $\eta(H)$ on the $l$ letters has an orbit
of size at least $l-4$.
\end{lemma}
\begin{proof}
Extend the two five-sets and cycles to $a=\floor{l/5}$
disjoint five-sets with cycles. The preimages of the
alternating groups on disjoint sets commute by perfectness.
The chosen lifts diagonalize simultaneously over an
algebraic closure. Each cycle can be inverted by an
element of its own alternating group of degree five.
All even permutations of the $a$ sets can also be
realized with the cycles transported accordingly, by
using a fixed identification with one labeled five-set.
The corresponding conjugations preserve the chosen
orders and thus the chosen lifts. A common weight with
$b\ge2$ nonidentity coordinates therefore gives at least
$\binom ab2^b$ distinct weights, by moving the support
and taking independent inverses. The consecutive ratios
decrease, so the minimum for $2\le b\le a$ occurs at
an endpoint. Both $2a(a-1)$ and $2^a$ exceed $l^2/100$.
This proves \eqref{eq:fivesets}.

If $\eta(H)$ has an invariant set of size between $5$
and $l-5$, sum the spaces $(\hat x-I)V$ over all the
indicated cycles in this set. This nonzero space is
$H$-invariant by uniqueness of the lifts. It is fixed
pointwise by any chosen lift on the complement and is
therefore proper. This contradicts irreducibility. If
all orbits have size at most four one can take a union
of size between five and eight. The result follows.
\end{proof}

\lead{Recovering the large orbit}
Fix a five-set $I_0$ in the orbit of \lemref{lem:fivesets}
and an indicated cycle $x$ in $I_0$.
Let $z$ be an $F$-line in the nonzero space $W=(\hat x-I)V$.
By \eqref{eq:fivesets} the lifts of all indicated cycles
outside $I_0$ fix $W$ pointwise. Their images generate
the alternating group there, by simplicity. Thus the
projective point stabilizer $T_z$ contains this alternating
group. Connect the supports of all three-cycles of $T_z$,
putting letters in one part when joined by a chain of
overlapping supports. Each part of size at least three
carries its full alternating group inside $T_z$.
Indeed alternating groups on sets of size at least three
intersecting in at least two letters generate the alternating
group on the union, by conjugating triples using common
letters. For intersection one, conjugate a triple using
the common letter and two new letters by the first
alternating group. The resulting triples share the two
new letters and cover the first set. Then use the
two-letter case.

There is a unique large part containing the complement
of $I_0$. It is proper since $T$ fixes no line, by full
span. Its complement $I'$ is nonempty, lies in $I_0$
and is preserved by $\eta(H_z)$. Moreover
\begin{equation}\label{eq:linecost}
                          [H:H_z]\le 2 f l^5 .
\end{equation}
Indeed the pointwise stabilizer in the letter action of
$I_0$ has index at most $l^5$. Two such stabilizer
elements of the same parity on the complement and with
the same field part differ by a linear element inducing
an even permutation of the complement. Cancel a lift
of that permutation which fixes $W$ pointwise. What
remains is scalar by the projective centralizer, proving
the bound. Dropping the field factor here would require
a separate argument about semilinear centralizers.

Try every line, testing \eqref{eq:linecost}. List all
homomorphisms $H_z\to\Sym(5)$ by choosing at most
$\log |H|$ generators greedily and trying their images.
The action on $I'$ with fixed letters added occurs.
Its kernel $J$ fixes a letter in the large orbit.
List all intermediate subgroups from $J$ to $H$. Each
is generated with $J$ by at most $\log[H:J]$ coset
representatives, by successive doubling. The number
of trials is at most
\[
                (240 f l^5)^{O(\log(240 f l^5))}
                                      = B_*^{O(1)},
\]
since $l!\le2B_*$ and $f\le\log m$. A point stabilizer
for the large orbit is among them. Use the coset action,
try any action on the remaining at most four letters
by the same small table search, and try all $l!$
labelings. Check the maps, requiring $H\cap Z$ in
their kernel. This lists the required actions.

\begin{theorem}\label{thm:simplelist}
For $B_*\ge m$, all full linear preimages $L$ in
\eqref{eq:fullnormal} with $M=T$ simple nonabelian,
$|T|\le B_*$, can be listed by tables in polynomial
time in $B_*$ and the input length.
\end{theorem}
\begin{proof}
Use the order test \eqref{eq:smallouter}. For every
simple group table list its central extensions by
$Z=F^\times$ as in \secref{sec:extensionlist}. Use
\lemref{lem:classicalactions} and the alternating
construction to obtain the candidates for $\eta$.
For a generator with action $\sigma$ on the scalars
and $\alpha$ on $T$, the lift on the extension table
must satisfy
\[
  (u,x)\longmapsto(\sigma u+t(x),\alpha x),\qquad
    \partial t(x,y)=\sigma c(x,y)-c(\alpha x,\alpha y).
\]
Solve these equations. The answer if present is unique
since $\Hom(T,Z)=0$. Check the action of $H$ and apply
\lemref{lem:inducelist} to it, using $|L|\le q B_*$.
Test injectivity, scalar coordinates, linearity over
$F$ and \eqref{eq:fullnormal}. Any true embedding has
a table with these identifications and its conjugation
action has been covered, proving completeness.
\end{proof}

\subsection{A list of overgroups}\label{sec:linearcover}

\begin{lemma}\label{lem:semilinearnormalizer}
Suppose $L\le\GL_r(F)$ contains all scalars, spans
$\Mat_r(F)$ over $F$, and has nonabelian simple projective
image $T$. One can generate its entire semilinear normalizer
$C$ in polynomial time in $m=q^r$ and the generator input
length, and \eqref{eq:smallouter} holds.
\end{lemma}
\begin{proof}
Use the action on lines for a faithful representation of
$T$. For each representative $\beta$ modulo inner
automorphisms given by \lemref{lem:autaction}, take
generators $l_i$ of $L$ and lift $\beta(l_i Z)$ to
$s_i\in L$ by words. An implementing map sends $l_i$
to $s_i$ up to a scalar. Generate $R=[L,L]$ by closing
generator commutators under conjugation by the $l_i$.
Keep the corresponding expressions in the $s_i$ at
the same time. Retain generators when they enlarge the
subgroup, so only polynomially many are needed.
Commutators and conjugation remove all unknown scalars.
For each field automorphism $\sigma$, solve
$W\sigma(u)=\tilde u W$ for this list of $u\in R$ and
their prescribed images $\tilde u$. Since $L=RZ$, the
linear span of $R$ is full. Any nonzero solution is
invertible by its kernel and unique up to scalar.
Check one such $W\sigma$ for normalization of $L$ and
the required induced automorphism. Adjoin all successes
to $L$, which provides scalars and inner actions.
This gives $C$ and the index estimate was proved in
\eqref{eq:smallouter}.
\end{proof}

\lead{A projected lower group}
For a normalized tensor structure $V=X\otimes_F Y$
with factors individually preserved, let $\widehat H$
be the full preimage in $\GammaL(Y,F)$ of the action
of $H$ on the second factor algebra. It is obtained
by reading tensor matrices of generators and adjoining
$F^\times$. It is linearly primitive even over $\FF_p$.
An invariant subspace is an $F$-space by the scalars
and could be pulled back by tensoring with $X$. For a
permuted direct sum, every scalar multiple of a vector
in one summand belongs to the union of the summands.
Two nonzero multiples in distinct summands would have
sum outside the union. Thus the summands are $F$-spaces
and again pull back. The same argument allows $\dim X=1$.

\begin{theorem}\label{thm:linearcover}
Let $H\le\GL_d(p)$ be linearly primitive, $m=p^d$ and
$B_*\ge m^{64}$. For every $H\le \Lambda\le\GL_d(p)$ one has
the following alternatives.
\begin{enumerate}
\item If $b_{B_*}(\Lambda)=1$, then $|\Lambda|\le m^{18} B_*$.
\item Otherwise there is a quasisimple $R\normal \Lambda$ with
\begin{equation}\label{eq:linearindex}
 T=R/Z(R),\qquad |T|>B_*,\qquad
             [\Lambda:R]\le m^4,\qquad |Z(R)|\le m.
\end{equation}
There is a normalized field $F$ and an individually preserved
tensor structure $X\otimes_F Y$, of dimensions $a,b$
with $b>64a$, in which $R=1\otimes R_Y$ and $F[R_Y]$
is the full matrix algebra.
\end{enumerate}
Given $H,B_*$ one can list groups $E\ge H$ with
$b_{B_*}(E)=b_{B_*}(H)$ covering every $\Lambda$ with
$b_{B_*}(\Lambda)=b_{B_*}(H)$, in the sense that \emph{one}
listed $E$ contains the whole of $\Lambda$. The time is
polynomial in $m,B_*$ and the input length.
\end{theorem}
\begin{proof}
For the analysis choose a maximal field $F$ normalized
by $\Lambda$, of size $q=p^f$. List all possibilities using
\corref{cor:fields} on $H$. Work over this fixed field.
As long as $\Lambda$ preserves both algebras of a nontrivial
tensor product, follow the larger factor, choosing either
if equal. On it take the full semilinear preimages of
the two projective actions of $H,\Lambda$ just described,
and continue with these as lower and upper groups.
Maximality of $F$ for the upper group persists, since
a larger normalized field containing $F$ on the new
factor would pull back to one on the original space.
At each step the kernel on the larger factor algebra
has order at most $q^{a_j^2}\le m_j$, where the current
vector degree is $m_j=q^{a_j b_j}$ and $a_j\le b_j$
are the split dimensions. More explicitly all possible
pullbacks of a second factor element $C\sigma$ use
\begin{equation}\label{eq:tensorpull}
                  (A\otimes C)\sigma,\qquad A\in\GL_{a_j}(F).
\end{equation}
The next degree is at most $\sqrt{m_j}$, so
$\prod_j m_j\le m^2$, including the terminal degree.

\lead{Terminal groups}
Let $\Gamma$ be the final upper group on the $b$-dimensional
space $Y$, adjoining scalars if necessary, and put $v=q^b$.
For $b=1$ we may take $\GammaL_1(F)$. For $b>1$ the linear
part of $\Gamma/Z$ is nontrivial. Indeed, otherwise a generator
$g$ of the projective image with field part $\sigma$ of
order $e$ would have $g^e$ scalar fixed by $\sigma$.
Multiply $g$ by a scalar to make $g^e=1$, using the
surjective finite field norm. For nonzero $u$, some
$\sum_{i=0}^{e-1}g^i(\alpha u)$ is nonzero as $\alpha$
varies, by linear independence of distinct Frobenius
powers as functions on $F$. This follows also by the
degree bound on the resulting nonzero polynomial in a
coordinate. It gives an invariant line, impossible here.

Choose a minimal nontrivial normal subgroup of $\Gamma/Z$
in that linear part, and take its full linear preimage
$L$. Its $F$-span is simple by primitivity, with center
$F$ by maximality. It is full since a proper nonscalar
factor would give another split. If the minimal subgroup
is elementary abelian use \lemref{lem:abelianimage}.
The normalizer here has order at most $v^{16}$.
Indeed $b=\ell^u$ and the linear projective image has
order at most $b^2|\Sp_{2u}(\ell)|$ by the commutator
pairing. Use $|\Sp_{2u}(\ell)|\le\ell^{4u^2}$ and
$u^2\log\ell\le2\ell^u$, then multiply by $f q$.
For the numerical inequality use $u^2\le2\cdot2^u$
and $\log\ell\le(\ell/2)^u$ for $u\ge2$, with $u=1$
immediate. If the minimal subgroup is $T^h$, $h\ge2$,
the factor algebras are transitively permuted and have
equal degree $t$ by \lemref{lem:simpletensor}. Use
\lemref{lem:permutedtensor}. Its whole stabilizer has
order at most $v^5$ by \eqref{eq:tensorstab},
$ht^2\le2b$ and $h!\le2^{2b}$.

Otherwise the projective group is simple $T$. If
$|T|\le B_*$, use \thmref{thm:simplelist} and
\lemref{lem:semilinearnormalizer}. The entire normalizer
has order at most $v^3 B_*$ and is in $\calC_{B_*}$,
since modulo scalars and the inner group it has only
solvable field and outer actions. These cases, pulled
back using \eqref{eq:tensorpull}, all give groups in
$\calC_{B_*}$ of order at most $m^{18}B_*$.

\lead{Large simple image}
If $|T|>B_*$, group the previous small factors together
as $X$, allowing dimension $a=1$. Thus $m=q^{ab}$ and
$q^{b^2}>m^{64}$ gives $b>64a$. The original $\Lambda$ maps
onto a group containing $T$ on the second factor algebra,
since the scalar completions do not alter projective
images. Take in $\Lambda$ the preimage of $T$ under this map.
Its elements have trivial field action. The kernel
there on the first factor algebra has index at most
$q^{a^2}\le m<|T|$, hence still maps onto $T$ by
normality and simplicity. It acts by the second factor
alone. Its derived subgroup is therefore
$R=1\otimes [L,L]$, since the second factor matrices
of the kernel give all of $L$ upon adjoining scalars.
This group is normal in $\Lambda$. Its center is scalar by
full span and its central quotient is $T$. The full
group of \eqref{eq:tensorpull} for the second factor
normalizer $C$ contains $\Lambda$ and has index over $R$
at most $q^{a^2}v^3\le m^4$ by \eqref{eq:smallouter}.
This proves \eqref{eq:linearindex}.

\lead{Actual list}
At each node use the current lower group. Try every
small terminal case, \emph{also} when a split of the
lower group exists. For every split over $F$ found
by \thmref{thm:algebralist} recurse on the larger
factor. On return retain each whole pullback separately.
Include the first factor linear group and lift each
second factor generator with its field action shared.
For a true small terminal choice a single resulting
group contains $\Lambda$.

In the large case equality of the two $b_{B_*}$ values
forces $H\cap R$ to map onto $T$ by \lemref{lem:monotone}.
Then $R=(H\cap R)Z(R)$ and perfectness gives $R\le H$.
Try the combined split $X\otimes_F Y$ directly, including
$a=1$. On $Y$ the stable term of the derived series
of the projective lower group is exactly $T$, since
it contains $T$ with solvable quotient. Test simplicity
and full span of its linear preimage, compute its
normalizer by \lemref{lem:semilinearnormalizer} and
take the entire pullback as above. This covers $\Lambda$
without listing the large group. For every entry test
containment of $H$ and the required equality, which
hold on the true choices.

Finally each node has $m_j^{O(1)}$ children independently
of $B_*$. Products along each path are $m^{O(1)}$ by
the degree bound. Equivalently charge a leaf the product
of the reciprocal branching numbers along its path.
These charges sum to one and each is at least $m^{-O(1)}$.
The depth is at most $1+\log d$. Each node pays the
polynomial in $B_*$ for its terminal trials once, and
each entry is lifted with polynomial work at each
ancestor. This proves the claimed running time.
\end{proof}

\subsection{The field of the representation}\label{sec:actualfield}

The prime-field algebra of a large quasisimple factor
determines its field of definition, dimension and multiplicity.
For nested groups with the same vector orbits we use these
data to compare their large factors, bound the length of the
local lists and analyze quotients of subgroups of small index.

Let $A\le \Lambda\le\GL_d(p)$ with $A$ linearly primitive
and $m=p^d$. We say that $A$ and $\Lambda$ agree on vectors
if $Ay=\Lambda y$ for each vector of the original space $V$.
Fix an absolute $c_0\ge1024$ sufficiently large for
the dimension estimates below and in
\lemref{lem:projectivecentralizer}. We take $c_0\ge m_0$
of \secref{sec:twotrans}, increasing it also so that
$\binom lj>l^{4\log l}$ for $l>c_0$ and $j$ the nearest
even integer to $l/3$. This is possible by
$\binom lj\ge(l/j)^j$.
Use the \emph{local} cutoff
\begin{equation}\label{eq:localcut}
                            M_0(m)=m^{c_0}.
\end{equation}

Suppose that for some $N\ge M_0(m)$ we have $b_N(\Lambda)>1$.
Take $R,T$ from \eqref{eq:linearindex}. The prime-field
algebra of $R$ is normalized by $A$ and is therefore
simple by \secref{sec:linearinput}. All its simple
constituents are consequently isomorphic, and $R$ acts
faithfully on each. For one such constituent $Y$ put
$k=\End_R Y$ and $w=|k|$. Matrix units give
\begin{equation}\label{eq:actualfield}
   V=X\otimes_k Y,\qquad \FF_p[R]=1\otimes\End_k Y,\qquad
   a=\dim_k X,\quad b=\dim_k Y,\quad m=w^{ab}.
\end{equation}
In particular $b>c_0a$ since $w^{b^2}>m^{c_0}$.
Both groups preserve the two factor algebras, including
the case $a=1$. Take $\widehat A$ to be the second
factor action with scalars adjoined as in
\secref{sec:linearcover}. It is linearly primitive over
the prime field. Agreement on vectors implies
\begin{equation}\label{eq:vectorcontainment}
                   R y\subseteq \widehat A y\qquad(y\in Y).
\end{equation}
Indeed, for $x,y\ne0$ choose an element of $A$ matching
$1\otimes r$ on $x\otimes y$. Its second factor sends $y$
to a scalar multiple of $ry$, and $\widehat A$ contains
the scalars.

\begin{lemma}\label{lem:actualtypes}
In \eqref{eq:actualfield}, $R$ on $Y$ is either an
alternating group on its natural deleted module over
$\FF_p=k$ or a natural classical quasisimple group over
$k$ itself. In the unitary case $k$ is the quadratic
extension of the fixed field of the defining involution.
In the alternating case \eqref{eq:vectorcontainment}
implies $R\le A$.
\end{lemma}
\begin{proof}
Apply Lee and Liebeck \cite[Theorem~1]{LeeLiebeck} to
$R$ itself. Its layer is quasisimple and absolutely
irreducible by \eqref{eq:actualfield}. A base of six
vectors would give $|R|\le |Y|^6$, whereas
$|R|>|Y|^{c_0}$. The two natural families follow.
In a basis over a proper subfield, the prime-field
algebra would consist of matrices over that subfield,
contradicting the presence of every $k$-scalar in
\eqref{eq:actualfield}. The deleted module has a
prime-field model.

Suppose now $R=\Alt(l)$ on the sum-zero space of $l$
coordinates modulo the constants it contains. Thus
$b=l-1$ or $l-2$. The conjugation action of $A$ on $R$
has image $J\le\Sym(l)$. A prescribed letter permutation
on this module already implements the automorphism,
so the actual second factor differs only by a scalar
by \eqref{eq:actualfield}. For any even $j$ with
$2\le j<l/2$, put $1$ on half a chosen $j$-set, $-1$
on the other half and zero elsewhere. The complement
is the unique fiber of size greater than $l/2$.
It can be read even after adding a constant and
multiplying by a nonzero scalar, including in characteristic
two. Since $\Alt(l)$ is transitive on these sets,
\eqref{eq:vectorcontainment} gives transitivity of $J$
on each such level.

In particular $J$ is transitive on pairs of distinct
letters as unordered sets, and on four-sets. It is
transitive on triples as sets too. Subtract the mean
from a triple-orbit indicator to form a real vector
$u$. Its sum over triples in a four-set is constant,
hence zero. Let $M$ be the inclusion matrix from
triples to four-sets and $L$ the one from pairs to
triples, with larger sets indexing rows. Then
\[
                     M^{\rm t}M=(l-6)I+LL^{\rm t}
\]
by comparing intersections of triples. Thus $Mu=0$
forces $u=0$. If $J$ were not doubly transitive, one
of its two orbits of ordered distinct pairs would
orient a tournament. Transitivity on triples would
make all triples cyclic or all transitive. A vertex
with two out-neighbors rules out the first, and in
the second the tournament is a linear order, contrary
to pair transitivity. Now \eqref{eq:doubleorder} and
the level nearest $l/3$ imply $J\ge\Alt(l)$.

The image of $A\cap R$ is normal in $J$ and lies
in the inner group. If trivial, $|J|\le[\Lambda:R]\le m^4$,
too small. Thus $A\cap R$ maps onto the inner group
and perfectness gives $R\le A$. This last argument
works for either type whenever the known conjugation
image contains all inner automorphisms.
\end{proof}

\lead{Classical conventions and estimates}
For the remaining type let $I$ denote the full linear
group, or the full isometry group for the alternating,
Hermitian or quadratic form. In the dimensions used
here $R=I^{(\infty)}$, the stable term of the derived
series. The index is at most $2w^2$ by the determinant
and orthogonal indices \cite[Table~2.1.B and
Theorem~2.1.3]{KL}. Odd dimensional orthogonal natural
modules in characteristic two with a polar radical do
not occur here. The corresponding simple groups use
the symplectic model. With $\kappa=1$ for special linear
and $\kappa=1/2$ otherwise,
\begin{equation}\label{eq:classicalsize}
                     w^{\kappa b^2-4b}\le |R|
                                    \le w^{\kappa b^2+2b}.
\end{equation}
Indeed $|\GL_b(k)|\ge w^{b^2-b}$. The numbers of
alternating forms, quadratic forms and Hermitian forms
are $w^{b(b-1)/2}, w^{b(b+1)/2}, w^{b^2/2}$ respectively.
Use the orbit bound and then the index bound for the
lower estimate. For the upper estimate the images of
$j$ independent vectors prescribe $j$ independent
pairings for the next image, giving at most
$w^{b(b+1)/2}$ choices for all columns in the form cases.

Two nondegenerate invariant pairings, bilinear or
sesquilinear, give identifications with the dual.
Their ratio is a semilinear map commuting with $R$,
hence with $\FF_p[R]$. It commutes with the scalars,
so the involutions agree, and is itself scalar.
In characteristic two the difference of two invariant
quadratic forms with the same polar form is the square
of an invariant linear functional, necessarily zero.
In particular the semilinear normalizer preserves the
relevant form up to a multiplier and field action.

Write $E_0=N_{\GL(V)}(R)$, with $\GL(V)$ over $\FF_p$,
and let $\rho$ be conjugation on $T$. A normalizer
preserves the algebra \eqref{eq:actualfield} and its
commutant. On $Y$ it normalizes $k^\times R$, equivalently
its derived group $R$. Its full group there is given
by \lemref{lem:semilinearnormalizer}. Thus the entire
$E_0$ is constructible by \eqref{eq:tensorpull}, with
\begin{equation}\label{eq:classicalnormalizer}
      [E_0:R]\le m^4,\qquad |\ker\rho|\le m^5,\qquad
      A_0=\rho(A)=\im(\widehat A\to\Aut T).
\end{equation}
Here use $w^{a^2}\le m$ and \eqref{eq:smallouter}.
The kernel on $\widehat A$ is exactly $k^\times$.
Indeed an automorphism of $R$ trivial on $T$ multiplies
each element by a central element, giving a homomorphism
from a perfect group to its center. Thus it is trivial.
A centralizer of $R$ on $Y$ commutes with every element
of $\FF_p[R]$, including all scalars.

\subsection{An index bound for equal vector orbits}\label{sec:indexvectors}

\begin{theorem}\label{thm:indexvectors}
There is an absolute $e$ such that if $A\le \Lambda\le\GL_d(p)$,
$A$ is linearly primitive, $m=p^d$, $[\Lambda:A]\le s$ and
$A,\Lambda$ agree on vectors, then
\begin{equation}\label{eq:indexvectors}
                   b_N(A)=b_N(\Lambda)\qquad (N\ge(ms)^e).
\end{equation}
\end{theorem}
\begin{proof}
Take $e\ge c_0+32$. By \lemref{lem:monotone} we
need consider only $b_N(\Lambda)>1$. Use $R,T$ as above.
It suffices to prove $R\le A$, since $[\Lambda:R]\le m^4$.
This holds in the alternating case by \lemref{lem:actualtypes}.
Assume henceforth $R$ is classical.

Since $|A|\ge |R|/s>m^{c_0+18}$, \thmref{thm:linearcover}
at cutoff $M_0(m)$ gives a quasisimple $R_0\normal A$.
We have
\begin{equation}\label{eq:innerindex}
 |R_0|\ge |R|/(s m^4),\qquad
 |R_0/Z(R_0)|\ge |R|/(s m^5),\qquad R_0\le R .
\end{equation}
Indeed $R_0\cap R$ is normal in $R_0$. A proper normal
subgroup of a quasisimple group is central, since a
subgroup mapping onto its central quotient generates
with the center and thus contains the derived group.
In that case $[R_0:R_0\cap R]>m^4$, impossible.

Use \eqref{eq:actualfield} for both groups with the
lower parameters denoted by subscripts zero. On $Y$
the algebra $k[R_0]$ is normalized by the linearly
primitive $\widehat A$, hence simple. The copy of
$\FF_p[R_0]$ there is still the entire
$\Mat_{b_0}(k_0)$, since its action on $V$ just repeats
the one on $Y$. Its central field $k_0$ and $k$ lie in
the center of $k[R_0]$ and generate there a field $k'$.
Their matrix units show
\begin{equation}\label{eq:compositefield}
 \begin{gathered}
 k[R_0]=\Mat_{b_0}(k'),\qquad u=[k':k],\quad v=[k':k_0],\\
 b=t u b_0,\qquad \log_w w_0=u/v
 \end{gathered}
\end{equation}
for a multiplicity $t\ge1$. This calculation takes the
compositum in one simple algebra.

Since $w^{b^2}> (ms)^e$, we have $b>e$ and
$\log_w(sm^4)<4b^2/e$. By \eqref{eq:classicalsize}
and \eqref{eq:innerindex},
\begin{equation}\label{eq:bothsizes}
 \log_w|R_0|>\kappa b^2-4b-4b^2/e,\qquad
 \log_w|R_0|\le
              \frac{\kappa_0}{t^2uv} b^2+\frac{2b}{tv}.
\end{equation}
The upper bound uses \eqref{eq:compositefield} once
$R_0$ is known to be classical. Indeed the alternating
possibility has order at most $(b+2)!$, with log to
base two at most $(b+2)\log(b+2)<b^2/8$ for $b>1024$,
contrary to the lower bound.

If $\kappa=1$, \eqref{eq:bothsizes} forces
$\kappa_0=1$ and $t=u=v=1$. Both groups are the special
linear group in the same space. Suppose $\kappa=1/2$
and $\kappa_0=1$. Necessarily $t=1$ and $uv\le2$.
In the standard basis for $R_0$ the space is
$(k')^{b_0}$ viewed over $k$. The matrix $I+E_{ij}$
sends a vector in block $j$ to itself plus its copy
in block $i$. Pair this with an arbitrary vector in
block $l$, choosing $j$ distinct from both $i$ and $l$.
Invariance forces the entire pairing between blocks
$i,l$ to vanish, also for $i=l$. This contradicts
nondegeneracy and covers restriction of scalars as well.

Finally if $\kappa_0=\kappa=1/2$ then $t=u=v=1$.
Apply uniqueness of the pairing to $R_0$. The field
involutions agree and the pairings are proportional.
For two quadratic types the forms agree upon rescaling,
by polarization and the characteristic two argument of
\secref{sec:actualfield}. Thus the natural derived groups
coincide except possibly for a symplectic and an orthogonal
group in characteristic two. The symplectic group acts
transitively on nonzero vectors by extending a symplectic
basis, whereas the orthogonal group preserves a proper
nonempty set of nonzero singular vectors. The only
remaining inclusion is $R_0$ orthogonal inside $R$
symplectic. But $\widehat A$ normalizes $R_0$, hence
preserves this singular set by uniqueness. This contradicts
\eqref{eq:vectorcontainment}.
\end{proof}

\subsection{The two lists of local groups}\label{sec:locallists}

\begin{lemma}\label{lem:forms}
For the field $k$ and ordered factors of
\eqref{eq:actualfield} with $b>c_0a$, one can list in
polynomial time in $m$ all natural classical groups on
$Y$ that occur as $R$ in that model and are normalized
by $A$. The list may contain additional natural groups
normalized by $A$.
\end{lemma}
\begin{proof}
First $\Gamma=\widehat A\cap\GL_b(k)$ acts irreducibly over
$k$. Its span is simple, since normalized by $\widehat A$.
Let the commutant be $\Mat_t(k')$ with $k'\supseteq k$.
A lift $g$ of a generator of $\widehat A/\Gamma$ of quotient
order $h$ acts on this algebra by conjugation by a
semilinear map $x$. Its field part has order $h$ since
this holds on $k$ and $g^h$ acts trivially on the
commutant. Hence $x^h$ is a scalar fixed by the field
part. Normalize $x$ by the norm and use the sum of
semilinear images in \secref{sec:linearcover} to obtain
a $k'$-line fixed by $x$. If $t>1$, matrices with image
in that line form an invariant nonzero proper right ideal.
The sum of their images on $Y$ is a proper nonzero
subspace by matrix units. It is invariant under $\Gamma$ and
$g$, a contradiction. Hence $t=1$, giving the assertion.

Try $\SL_b(k)$ directly. For each allowed involution
$\tau$ of $k$, including the identity, seek matrices
$C$ of pairings $u^{\rm t} C v^\tau$ scaled by $\Gamma$.
For each generator $g_i$ take eigenspaces of
$C\mapsto g_i^{\rm t} C g_i^\tau$ for the nonzero
eigenvalues in $k$ and intersect each current space
with them. Discard zero intersections. The spaces
for distinct eigenvalue strings are in direct sum.
Induct on the length of the string, using directness
of eigenspaces at the last step within each preceding
space. Thus their total dimension is at most $b^2$
at every step. Every nonzero final matrix is nonsingular
by irreducibility. Within one space the ratio of two
nonzero pairings commutes with $\Gamma$ on one of the two
modules. Any such commuting operator is determined by
the image of one nonzero vector. Consequently each
space has at most $w^b$ elements including zero.

List them and keep the prescribed alternating, symmetric
or Hermitian forms. For quadratic forms use the symmetric
pairing in odd characteristic. In characteristic two
try, for each alternating polar form, the $w^b$ possible
squares of linear functionals added to any one refinement,
obtained by specifying the values on a basis. Retain
nondegenerate forms scaled under the full $\widehat A$
with the indicated field actions. Uniqueness of invariant
forms in \secref{sec:actualfield} ensures coverage.

For completeness we describe generation from these forms.
We need only the full \emph{isometry} group in order to
take its stable derived term. Use Witt's extension theorem
in the form of \cite[Theorem~3.4]{Witt}. The additional
condition on the intersection with the radical is empty
in the present nonsingular spaces. A map on an arbitrary
subspace preserving the pairing and, in the quadratic
case, the quadratic values, extends to an isometry if
injective. In particular one may try all images of the
next basis vector, imposing independence, its prescribed
pairings with preceding vectors, and its self value.
Each feasible choice can be completed greedily by the
same test. For each prefix fixed pointwise, take one
completion for each possible next image. These are
transversals of a stabilizer chain ending at the identity
and generate the group. This costs polynomial time in
$w^b$, also for $\GL_b(k)$ with just the independence
test. Take the stable derived term, pull it back as
$1\otimes R$, and test normalization by $A$.
\end{proof}

\begin{theorem}\label{thm:locallists}
Let $A\le\GL_d(p)$ be linearly primitive, $m=p^d$ and
$N\ge M_0(m)$. One can give the following two lists,
of combined length $m^{O(1)}$ independently of $N$.
\begin{enumerate}
\item Groups $E\ge A$ with $b_N(E)=b_N(A)$ covering
every $\Lambda\ge A$ agreeing on vectors with $A$ and
satisfying $b_N(\Lambda)=b_N(A)$.
\item Quasisimple groups $R$ in natural classical models
\eqref{eq:actualfield}, normalized by $A$, preserving
each $A$-orbit on vectors and satisfying $|R/Z(R)|>N$,
$R\not\le A$. For every $\Lambda\ge A$ agreeing on vectors
with $A$ and satisfying $b_N(\Lambda)>b_N(A)$ the group in
\eqref{eq:linearindex} occurs.
\end{enumerate}
The time is polynomial in $m$, the input length and the
bit length of $N$.
\end{theorem}
\begin{proof}
Start with the covering list of \thmref{thm:linearcover}
at $M_0(m)$. Each equality there persists at $N$ by
\lemref{lem:monotone}. For a $\Lambda$ missing this coverage
there is a factor $R$ above the local cutoff with
$R\not\le A$. Indeed containment would imply equality.
By \lemref{lem:actualtypes} it is classical. List the
fields and normalized decompositions by \corref{cor:fields}
and \thmref{thm:algebralist}, including $a=1$. Use
\lemref{lem:forms} and test the prime-field algebra,
quasisimplicity, order, normalization, preservation of
each vector orbit and noncontainment in $A$. When
$|T|>N$ keep $R$ on the second list. When
$M_0(m)<|T|\le N$ put its normalizer $E_0$ on the first
list. By \eqref{eq:classicalnormalizer}, $E_0$ is then
in $\calC_N$ and contains $\Lambda$ for the true choice.
All enumeration costs use the local cutoff. Only
order comparisons use $N$.
\end{proof}

We distinguish this statement from \thmref{thm:linearcover}
applied directly at $N$. The latter covers groups even
without agreement on vectors, at a cost polynomial in
the numerical $N$. We will use it for a single batch
at a time. Only the two local lists above will occur
in simultaneous choices over batches.

\subsection{Subgroups of small index in the classical factor}\label{sec:smallclassical}

Fix $n\ge2$ and $N=n^c$, with $c$ an absolute constant
chosen after $c_0,e$. The estimates here hold for all
sufficiently large $c$. They concern $T=R/Z(R)$ on
a natural classical module $Y=k^b$ as above, with
$w^b\le n$ and $|T|>N$. Set $C_*=456$.

\begin{lemma}\label{lem:frame}
If $U$ is a nonzero proper $k$-subspace of $Y$ and
$s=\min\{\dim U,b-\dim U\}$, then
\begin{equation}\label{eq:frame}
                            |R U|\ge w^{bs/16-4}.
\end{equation}
\end{lemma}
\begin{proof}
Pass to the orthogonal complement if necessary, or the
annihilator with the dual group in the linear case.
Take a frame of length $t=\min(s,\floor{b/4})$ in the
$s$-space. In the full linear case there are at least
$w^{(b-1)t}$ images. For a form, after choosing $j<t$
independent images, prescribed pairings cut out an
affine space of dimension $b-j$. In the symplectic
case there is no other form condition. In the orthogonal
and unitary cases we must prescribe a quadratic or
Hermitian value. The direction space is the orthogonal
complement of the previous span, and its pairing has
radical of dimension at most $j$. A complement to this
radical is nondegenerate for the pairing and has dimension
at least $b-2j$. In the even characteristic quadratic
case use the polar pairing for this step. Thus there
is a hyperbolic plane in the direction space, by the
finite field form classification \cite[Section~2.1]{KL}.
For each choice of the other $b-j-2$ coordinates one can
absorb the cross terms on this plane by translation,
by nondegeneracy. The plane represents any required
value, using surjectivity of trace in the unitary case.
There are at least $w^{b-j-2}$ choices. Discard at most
$w^j$ in the old span, leaving at least $w^{b-j-3}$.

The frames extend by Witt's theorem as in
\lemref{lem:forms}. Each $s$-space receives at most
$w^{st}$ frames. Using the index of $R$ in $I$ gives
\[
            |R U|\ge (2w^2)^{-1}
                 w^{t(b-s-3)-t(t-1)/2}.
\]
For $b\ge 64$, $t\ge s/3$ and
$b-s-3-(t-1)/2\ge b/4$, which suffices.
\end{proof}

\begin{lemma}\label{lem:classicalquotient}
If $\Gamma\le T$ and $[T:\Gamma]\le n^3$, then $\Gamma$ has a
nonabelian simple composition factor $S$ such that
\begin{equation}\label{eq:classicalquotient}
                        |T|/|S|\le n^{C_*}.
\end{equation}
Neither this $S$ nor $T$ is alternating. In particular
any quotient of $\Gamma$ between a simple group of order
greater than $N$ and its automorphism group has socle
isomorphic to this $S$.
\end{lemma}
\begin{proof}
Take the inverse image $\widetilde \Gamma$ in $R$, and put
$\lambda=\log_w n\ge b$. We have $b^2>c\lambda$.
Each term in a composition flag for $\widetilde \Gamma$ on
$Y$ has at most $n^3$ images under $R$, hence dimension
or codimension at most $h=112\lambda/b\ge16(3\lambda+4)/b$
by \lemref{lem:frame}. The jump between the two ranges
gives an irreducible section $Y_1$ of dimension $d\ge b-2h$.
The map to its image $L$ has kernel of order at most
$w^{b^2-d^2}\le n^{448}$ by fixing the $d$-dimensional
diagonal block. Thus
\begin{equation}\label{eq:largesection}
            |L|\ge |T|/n^{451},\qquad
            \log_w|L|\ge\kappa b^2-456\lambda ,
\end{equation}
where the lower bound in \eqref{eq:classicalsize} and
$|Z(R)|\le w$ suffice.

Suppose $L$ permutes $t\ge2$ direct summands over $k$.
They have equal size by irreducibility and
$|L|\le w^{d^2/t}t!$. For sufficiently large $c$ only
$\kappa=1/2,t=2$ is possible. Indeed
$\log_w(t!)\le b\log b$ and $456\lambda<456b^2/c$.
In that case the preimage of a summand in the flag
has dimension within $2h$ of $b/2$ and orbit length
at most $2n^3$ under $R$. This contradicts
\eqref{eq:frame}, since $h<112b/c$. These two comparisons
hold, for example, for $c\ge 2^{16}$.

Thus $L^*=k^\times L$ is linearly primitive even over
$\FF_p$. As in \secref{sec:linearcover}, scalar multiples
of a vector in any permuted prime-field direct sum must
all stay in one summand, making it a $k$-space.
Apply \thmref{thm:linearcover} at $M_0(|Y_1|)$.
For $c>c_0+469$ the small case contradicts
\eqref{eq:largesection}. The large case provides $S$
with $|L^*|/|S|\le |Y_1|^5\le n^5$. Scalar completion
and the central preimage of $\Gamma$ add only abelian
factors. This gives \eqref{eq:classicalquotient}, so
the product of the orders of all remaining factors
of $\Gamma$ is at most $n^{C_*}$.

To exclude an alternating $S$, first consider the
model of the quasisimple subgroup of $L^*$ given by
\lemref{lem:actualtypes}. In a deleted model of degree
$b'$ its prime-field algebra is $\Mat_{b'}(\FF_p)$.
It commutes with $k^\times$, since $L^*\le\GL_d(k)$.
Its diagonal matrix units have nonzero disjoint images
as $k$-linear projections with direct sum $Y_1$.
Thus $b'\le d$ and $|S|\le(b+2)!$, impossible since
$\log_w|S|\ge\kappa b^2-461\lambda$.

In a natural classical model of degree $b'$ over $w'$
elements, $|S|\le(w')^{b'^2}$ but $\mu(S)\ge(w')^{b'/3}-1$.
Indeed the cover contains $\SL_j(w')$ for
$j=\floor{(b'-2)/2}$ on a block in the linear case,
and on hyperbolic directions with the appropriate dual
action in the form cases. Use its elementary additive
group from one direction into the remaining $j-1$
directions. This group survives projectivization.
In a faithful complex permutation module at least
one nontrivial additive character occurs. All
$(w')^{j-1}-1$ must occur since $\SL_{j-1}(w')$
is transitive on them by the trace pairing. Here
$j-1\ge b'/3$ as $b'>c-C_*$
since $(w')^{b'}\le n$ and $|S|>n^{c-C_*}$.
If $S\simeq\Alt(l)$ then $l\ge\mu(S)$ and
$l!/2>(w')^{b'^2}$ for these dimensions. The same
reasoning applies directly to $T$. Finally any simple
socle as in the assertion occurs as a composition
factor, so the remaining-factor bound proves uniqueness.
\end{proof}

\begin{corollary}\label{cor:sourcedisparity}
Suppose in addition $T$ comes from $A\le \Lambda$ as in
\thmref{thm:locallists}(ii), with $m\le n$, and
write $A_0$ as in \eqref{eq:classicalnormalizer}.
For $c\ge(C_*+10)e$ subject to the preceding bounds,
the factor $S$ of \lemref{lem:classicalquotient} satisfies
\begin{equation}\label{eq:sourcedisparity}
                            |S|> n^4 |A_0|.
\end{equation}
\end{corollary}
\begin{proof}
Otherwise $|T|\le n^{C_*+4}|A_0|$. Since
$|\Lambda|\le m^5 |T|$ and $|A|\ge |A_0|$ we have
$[\Lambda:A]\le n^{C_*+9}$. Now \thmref{thm:indexvectors}
gives $b_N(A)=b_N(\Lambda)$, contrary to the hypothesis.
\end{proof}

\section{Diagonal subgroups and their lifts}\label{app:diagonals}

A subdirect product of copies of a nonabelian simple group
is determined by its diagonal supports and the isomorphisms
on each support. In our application we are given only a
subgroup of this product. We first show how to recover the
diagonals from the action of this subgroup. We then bound
the number of ways of lifting their action through the
remaining layers.

\subsection{Simple quotients of a direct product}\label{sec:coordinatequotient}

Identify a nonabelian simple group $S$ with its inner
automorphism group. If $S\le \Gamma'\le\Aut S$ then each
nontrivial normal subgroup of $\Gamma'$ contains $S$.
Indeed it either contains $S$ or centralizes it, and
$C_{\Aut S}(S)=1$.

\begin{lemma}\label{lem:onecoordinate}
If $\Gamma$ is a subgroup of a finite direct product and
$\phi:\Gamma\onto \Gamma'$ as above, then $\phi$ factors through
one coordinate projection $\Gamma^i$.
\end{lemma}
\begin{proof}
Let $K_i$ be the coordinate kernels. If all $\phi(K_i)$
are nontrivial they all contain $S$. The successive
left-associated commutator subgroup of the $K_i$ has
image containing the perfect group $S$ but lies in
$\bigcap_i K_i=1$.
\end{proof}

Continue to take $N=n^c$ with $n\ge2$. Increase the
absolute constant $c$ so $l!/2>N$ implies $l>m_0$
and $2^{16(\log l)^2}<(l!/2)^{1/2}$. This is possible
by the factorial bound of \secref{sec:twotrans}.
We use \eqref{eq:indexvectors} and
\eqref{eq:sourcedisparity} with the same cutoff.

\begin{lemma}\label{lem:alternatingquotient}
Suppose $\Gamma\le\Alt(l)$, $[\Alt(l):\Gamma]\le n^3$ and
$\phi:\Gamma\onto \Gamma'$ with $S\le \Gamma'\le\Aut S$, $|S|>N$.
Then $S\simeq\Alt(t)$ on an orbit of size $t$ of $\Gamma$,
and $t\le l\le t^2$.
\end{lemma}
\begin{proof}
Use \lemref{lem:onecoordinate} on the orbits. This gives
a transitive projection $G\le\Sym(t)$ still mapping
onto $\Gamma'$. Since $\Gamma$ preserves that orbit,
\begin{equation}\label{eq:altsubset}
    [\Sym(t):G]\le 2n^3,\qquad
                    (l/t)^t\le\binom lt\le2n^3.
\end{equation}
Also $t!\ge|S|$, so $t$ is sufficiently large. If $G$
is primitive without $\Alt(t)$, Bochert's bound
\cite[Section~3.1]{Maroti} gives
$[\Sym(t):G]\ge\ceil{t/2}!$. But
$t!\le2^t(\ceil{t/2}!)^2\le(\ceil{t/2}!)^4$,
contradicting $|S|>n^c$.

If there are $h\ge2$ blocks of size $b\ge2$ let $K$
be the block kernel. When it has trivial image,
$h!\ge |S|$. The index of $G$ is at least the number
of partitions into such blocks, at least $h!$.
Indeed pair the first $2h$ points in all possible ways
and distribute the remaining points in fixed order
among the pairs ordered by minimum. This gives at least
$\prod_{j=1}^h(2j-1)\ge h!$ partitions. When $K$ has
nontrivial image, this image contains $S$. By
\lemref{lem:onecoordinate} the restriction factors through
one block, hence every block by transitivity and normality
of the kernel of the restriction. On two blocks the
two projected values must agree in the common quotient.
Thus $|K|\le(b!)^h/|S|$ and $|G|\le t!/|S|$, again
impossible.

Consequently $G$ contains $\Alt(t)$, and the kernel of
the surjection is trivial since any nontrivial normal
subgroup would leave a solvable quotient. This proves
$S\simeq\Alt(t)$. By \eqref{eq:altsubset} and
$n^c<t!/2$ we have $l\le 2^{1/t}t^{1+3/c}\le t^2$.
\end{proof}

\subsection{Alternating and classical factors}\label{sec:localactions}

We use a large simple group $T$, a local homomorphism
$\rho$ to $\Aut T$, the known image $A_0$ and
\begin{equation}\label{eq:knowninner}
                             F=A_0\cap T.
\end{equation}
Here $F$ denotes a group. In both cases $|T|>N$ and the
local degree $m$ is at most $n$.
\begin{enumerate}
\item In the alternating case $m=l$, $T=\Alt(l)$ and
$\rho$ is the letter action in $\Sym(l)=\Aut T$.
The known $A_0$ is doubly transitive and does not
contain $T$.
\item In the classical case take $A\le \Lambda$ from
\thmref{thm:locallists}(ii) with the indicated missing
$R$. Use \eqref{eq:classicalnormalizer} and
\eqref{eq:vectorcontainment}. On an affine letter group
we compose $\rho$ with taking the linear part.
\end{enumerate}
In both cases $F<T$, by the last argument of
\lemref{lem:actualtypes} for the classical case. In
the alternating case
\begin{equation}\label{eq:altgaps}
       |A_0|\le l^{4\log l}\le |T|^{1/2},
              \qquad [T:F]>n
\end{equation}
by \eqref{eq:doubleorder}.

\begin{lemma}\label{lem:altsource}
In the alternating case the following hold.
\begin{enumerate}
\item $F\ne1$ and $C_{\Sym(l)}(F)=1$. Given target
values on generators of $F$ one can find the unique
letter permutation inducing them by conjugation if it
exists.
\item If $A_0\le \Gamma\le\Sym(l)$ and $[\Gamma:A_0]\le n$ then
$\Gamma\not\ge T$ and $b_N(\Gamma)=b_N(A_0)$.
\item For $\Gamma\le T$ of index at most $n^3$ and a quotient
$\Gamma'$ as in \lemref{lem:alternatingquotient} one has
$|S|>n^4|A_0|$.
\end{enumerate}
\end{lemma}
\begin{proof}
The subgroup $F$ is normal of index at most two,
nontrivial and transitive by primitivity. For a letter
$x$ every orbit of $F_x$ outside $x$ has size at least
$(l-1)/2$, since $(A_0)_x$ is transitive there. An
element centralizing $F$ must therefore fix $x$.
Since this holds for every $x$, the centralizer is
trivial, and \eqref{eq:propagate} recovers the unique
permutation when it exists.

For (ii), \eqref{eq:altgaps} excludes containment of
$T$, so \lemref{lem:double} applies. In the almost
simple case the quotients above the common socle are
solvable. In the affine case both linear parts
are transitive on nonzero vectors. They are linearly
primitive since the number of nonzero summands in a
permuted direct sum would be invariant. Their index
is at most $n$, so apply \thmref{thm:indexvectors}
with $c\ge2e$.

Finally $l\le t^2$ by \lemref{lem:alternatingquotient},
so $|A_0|\le 2^{16(\log t)^2}<|S|^{1/2}$, which gives
(iii).
\end{proof}

\begin{corollary}\label{cor:sourcequotient}
Let $X=\prod_{\delta\in\calD}T_\delta$ with each $T_\delta$
a copy of the same $T$ in either of the two cases. For
$\Gamma\le X$ of index at most $n^3$ put
$J_0=\{\delta:\Gamma^\delta<T_\delta\}$. Then
\begin{equation}\label{eq:fullcoordinates}
   |J_0|\le3\log n,\qquad
                \Gamma=\prod_{\delta\notin J_0}T_\delta\times \Gamma^{J_0}.
\end{equation}
Any quotient $S\le \Gamma'\le\Aut S$ of $\Gamma$ with $|S|>N$
factors through one $\Gamma^\delta$, and $|S|>n^4|A_0|$.
For alternating $T=\Alt(l)$ we have $S\simeq\Alt(t)$,
$t\le l\le t^2$. For classical $T$ the group $S$ is
not alternating.
\end{corollary}
\begin{proof}
The product of the projection indices is at most
$[X:\Gamma]$. At a full coordinate $\Gamma\cap T_\delta$ is
normal in $T_\delta$, with index at most $[X:\Gamma]<|T|$,
so is the full factor. For the quotient use
\lemref{lem:onecoordinate}, then
\lemref{lem:alternatingquotient} and
\lemref{lem:altsource}, or \lemref{lem:classicalquotient}
and \corref{cor:sourcedisparity}.
\end{proof}

\subsection{The projective centralizer}\label{sec:projectivecentralizer}

Take the classical case of \secref{sec:localactions},
with $Y=k^b$, $w=|k|$ and $m_Y=w^b$. Use the natural
projective model for $T$. For a subgroup of $T$ a tilde
denotes its full preimage in $\GL_b(k)$.

\begin{lemma}\label{lem:projectivecentralizer}
The group $\widetilde F$ is irreducible on $Y$ over
$k$ and $F\ne1$. For $C=C_T(F)$, the subgroup
$\widetilde C$ lies in the multiplicative group of an
extension field of $k$ on $Y$ normalized by $\widehat A$.
In particular $C$ is cyclic of order at most $m_Y$.
\end{lemma}
\begin{proof}
For every nonzero $y$ we have
\begin{equation}\label{eq:longorbit}
   |\widehat A y|\ge |R y|\ge w^{b-5},\qquad
   [\widehat A:\widetilde F]\le|\Out T|
                              \le 3b^2\log w .
\end{equation}
The first inequality uses \eqref{eq:vectorcontainment}.
For the second the linear and symplectic groups are
transitive on nonzero vectors. For the remaining forms
fix a hyperbolic plane and set one hyperbolic coordinate
equal to one. Choose the $b-2$ outside coordinates
arbitrarily and use the other hyperbolic coordinate
to give the required quadratic or Hermitian value.
The latter uses trace. By Witt's theorem all the resulting
vectors are images under the isometry group. Pass to
$R$ at cost at most $2w^2$. For the index, the kernel
on $\widehat A$ is exactly the scalars by
\eqref{eq:classicalnormalizer}. The inverse image of
$F$ is $\widetilde F$, since its inner actions already
have linear representatives in $R$. Use \eqref{eq:outer}.

The algebra $k[\widetilde F]$ is simple by normalization
under $\widehat A$. At multiplicity $t\ge2$, a vector
in one simple summand has $\widetilde F$-orbit of size
at most $w^{b/t}$, contradicting \eqref{eq:longorbit}.
Thus $\widetilde F$ is irreducible and is not just
scalars.

The same normalization gives
$k[\widetilde C]=\Mat_j(k')$ for a field $k'\supseteq k$.
Suppose $j\ge2$. Let $\Gamma\le\widetilde F$ be the kernel
on $k'$, of index at most $b$. Each $d\in \Gamma$ acts on
this algebra by conjugation by some $x_d\in\GL_j(k')$.
Writing the elements of $\widetilde C$ in the algebra,
projective commutation gives
\begin{equation}\label{eq:centralcharacter}
        u x_d u^{-1}=\chi_d(u)x_d,\qquad
                  u\in\widetilde C,\quad \chi_d(u)\in k^\times .
\end{equation}
For equal characters the ratio of the matrices commutes
with the whole algebra and is scalar. Matrices for
distinct characters are independent as simultaneous
eigenvectors, so the image of $\Gamma$ on this algebra has
order at most $j^2$. Its kernel acts only on the
multiplicity space in the tensor decomposition over
$k'$ given by this matrix algebra. At a nonzero pure
tensor $y$ this gives
\[
                |\widehat A y|
                  \le |\Out T|\, b j^2 w^{b/j}.
\]
Indeed that multiplicity space has $w^{b/j}$ elements.
This contradicts \eqref{eq:longorbit}. Both comparisons
hold uniformly for all $w\ge2$ once $b>c_0$ since
$3b^5\log w < w^{b/2-5}$ there. Therefore $j=1$.
\end{proof}

\begin{corollary}\label{cor:innerimages}
Given prescribed images in $T$ of generators of $F$,
one can list all elements of $\Aut T$ inducing these
images in polynomial time in $m_Y$ and the input length.
The list length is $m_Y^{O(1)}$ independently of the
number of generators.
\end{corollary}
\begin{proof}
Take outer representatives by \lemref{lem:autaction}
and remove the candidate outer action from the target
values. For the remaining inner conjugation take
matrix representatives $u_i,v_i$ of the source and
target elements. Solve
\begin{equation}\label{eq:prescribedinner}
               v_i^{-1} W u_i=\lambda_i W,\qquad
                         \lambda_i\in k^\times
\end{equation}
by the successive eigenspace intersections of
\lemref{lem:forms}. Only $b^2$ nonzero spaces survive.
Any nonzero solution is invertible since its kernel
is invariant under $\widetilde F$. For each string a
solution is determined by the image of one nonzero
vector, since its $\widetilde F$-orbit spans $Y$ and
\eqref{eq:prescribedinner} determines the images on
the orbit. Thus there are at most $m_Y$ solutions per
space. Check membership of the projective image in $T$
and all prescribed values. In particular the target
elements need not be in the original copy of $F$.
\end{proof}

\subsection{Extensions of an action}\label{sec:relative}

Suppose the action on $F$ of a group $\Gamma$ is known
and we know its extension to $T$ on a subgroup $U\le \Gamma$.
We will use $l=[\Gamma:U]$. No normality of $U$ is assumed.

\begin{lemma}\label{lem:relativecocycle}
If $\Gamma$ acts by automorphisms on a cyclic group $M$,
the number of maps $z:\Gamma\to M$ satisfying
\begin{equation}\label{eq:relativecocycle}
           z(xy)=z(x)+x z(y),\qquad z|_U=0
\end{equation}
is at most $l|M|^2$. For abelian $M$ of bounded order
the bound is $(2l)^{O(1)}$.
\end{lemma}
\begin{proof}
Take the component of order $\ell^a$ in a cyclic $M$,
and let $K$ be the action kernel on this component.
The restriction to $K$ is a homomorphism vanishing on
$K\cap U$. It factors through $K/[K,K](K\cap U)$,
of order dividing $[K:K\cap U]$, which divides $l$
since $K\normal \Gamma$. By cyclic decomposition there are
at most $\ell^{\nu_\ell(l)}$ such homomorphisms.
For a fixed restriction the difference between two
solutions descends to $\Gamma/K$. This group embeds in
$(\ZZ/\ell^a)^\times$, whose subgroups need at most
two generators. Indeed for odd $\ell$ reduction modulo
$\ell$ gives a cyclic image and the principal units are
generated by $1+\ell$, by successive powering. For two
use the sign and $5$, which generates the units congruent
to one modulo four by the same calculation. Two values
therefore determine the difference, giving at most
$\ell^{2a}$ choices. Multiply over the primes. For
bounded abelian $M$, take the kernel of its entire
action and apply the restriction bound for the bounded
number of cyclic components. The action quotient has
bounded order.
\end{proof}

\begin{lemma}\label{lem:relativelift}
Let $C\normal P_0$ have a series normal in $P_0$ of
bounded length with cyclic or bounded abelian factors.
Given the series, a list of $C$, lifts on generators
of a homomorphism $\Gamma\to P_0/C$, and a homomorphism
$U\to P_0$, one can list all simultaneous lifts
$\Gamma\to P_0$ with that restriction. The time is polynomial
in $l,|C|$ and the input length, using words in the
given target elements and equality modulo series terms.
The number of lifts is polynomial in $l,|C|$.
\end{lemma}
\begin{proof}
Lift one layer at a time. First test the restriction
modulo that layer. Place an unknown correction on the
left of each representative. For the abelian layer
$M$, conjugation is prescribed by the previous map.
The product rule gives a known constant and a linear
expression in the unknowns, as in \eqref{eq:abelianlift}
with corrections on the left. Use the presentation
of \lemref{lem:sectioncalculus}, imposing the values
on generators of $U$ as well as the relators of $\Gamma$.
For a bounded abelian layer one may use cyclic coordinates
and a common prime power modulus per prime. Embed a
coordinate of order $\ell^i$ by multiplying by
$\ell^{a-i}$ modulo $\ell^a$, where $a$ is the maximum
exponent. A homomorphism between two coordinates is
then given on the embedded subgroup by multiplication
by a suitable integer, by the divisibility condition
on its generator image. Thus the modular equations
of \secref{sec:linearinput} suffice in all cases.
The differences of solutions are exactly
\eqref{eq:relativecocycle}. Enumerate the solution
group after solving the equations. The product of
the bounds of \lemref{lem:relativecocycle} is polynomial
since the number of layers is bounded.
\end{proof}

\begin{proposition}\label{prop:actionextension}
In either case of \secref{sec:localactions}, suppose the
action of $\Gamma$ on $F$ is specified on generators, as is
a homomorphism $U\to\Aut T$ implementing its restriction.
One can list all homomorphisms
\[
                            \Gamma\longrightarrow N_{\Aut T}(F)
\]
implementing that action and agreeing on $U$, in time
polynomial in $l,m$ and the input length. Their number
is $(lm)^{O(1)}$.
\end{proposition}
\begin{proof}
For each generator take one implementing automorphism or
reject, using \lemref{lem:altsource} or
\corref{cor:innerimages}. For the identity action this
lists the whole group $C^*=C_{\Aut T}(F)$. The choices
already define a homomorphism modulo $C^*$, since the
action on $F$ is prescribed. Check the relations there.
Take as target the group generated by those choices,
the specified images of $U$ and $C^*$. The alternating
case has trivial kernel.

In the classical case $C^*\cap T$ is cyclic by
\lemref{lem:projectivecentralizer}. We detail a bounded
length normal series for the remaining quotient. Use
the automorphism description in \cite[Section~2.1 and
Theorem~2.1.4]{KL}. Inside the outer group first take
projective linear similarities modulo $T$. For special
linear and unitary groups this part is cyclic by the
determinant, since in the unitary case a scalar norm
removes the similarity multiplier. For symplectic and
orthogonal groups multipliers modulo squares have order
at most two and the isometry quotient has order at most
four, so this part has order at most eight. Take its
characteristic derived series if necessary. Next the
semilinear similarities add a cyclic field quotient.
For the linear type inverse transpose gives at most
one more step of order two, normalizing the previous
groups. The low dimensional graph exceptions do not
occur. All the indicated terms are normal in the
automorphism group after pullback.

To mark these subgroups in the outer table, test for
a linear or semilinear similarity inducing a given
representative. Use \eqref{eq:prescribedinner} with
$T$ in place of $F$ after trying the field part.
The source full linear preimage is irreducible and
the same size bound applies. Check the resulting
matrices for the required form condition, allowing
all invertible matrices for special linear groups.
The tests are unchanged upon multiplying by an inner
action. Intersect the pulled back series with $C^*$
and apply \lemref{lem:relativelift}. The cyclicity used
here is only that of the inner centralizer.
\end{proof}

\subsection{Recovering a diagonal action}\label{sec:hiddendiagonal}

We state the reconstruction in a form allowing arbitrary
actions above and below the batch under consideration.
Use a group $H$, transitive on a set $I$ of $r\le n$
slots. Let $K$ be a group normalized by $H$, fixing the
entire action above the batch, hence the slots individually.
Set $L=HK$. Suppose $H\cap K$ is given, and whenever
we use the action above the batch its kernel on $L$
is $K$. For a slot $s$ use the local action of $H_s$
and $L_s$ on its letters. Fix reference identifications
by $H$ from one slot to all the others. We assume one of
the following.
\begin{enumerate}
\item The local images are $A_0$ and a group containing
$T$ in the alternating case of \secref{sec:localactions}.
\item Both contain the translations and have linear
parts $A\le \Lambda$ as in the classical case there.
\end{enumerate}
In both cases assume the local image of $K$ induces
all of $T$ inside its image under $\rho$. We are given
the model for $\rho$ on each slot. In the classical
case its allowed local domain has linear part $E_0$.
It suffices that the true local images are in this
domain.

For a local group $E$ between the known and actual
letter groups write $K_E$ for the subgroup of $K$
whose local values all belong to $E$. Use the same
letter identifications in every coordinate. Our
hypothesis on the known part is
\begin{equation}\label{eq:saturation}
    K_E\le H
    \quad\text{whenever}\quad b_N(E)=b_N(\text{known letter group}).
\end{equation}
It is sufficient to have this condition for groups
between those two images. We do not assume that $H$
can realize its local actions on independent slots.

Put
\begin{equation}\label{eq:hiddenX}
 X=\rho^I(K)\cap T^I,\qquad
                   U_0=\rho^I(H\cap K)\cap T^I .
\end{equation}
Only $U_0$ is given by the input. These intersections
are kernels of the maps to the coordinate outer groups.
The product of the outer groups is solvable. The stable
derived term of $\rho^I(K)$ therefore lies in $X$ and
projects onto $T$ at each slot. By \lemref{lem:strips},
\begin{equation}\label{eq:diagonalform}
             X=\prod_{\Delta\in\calD}T_\Delta
\end{equation}
is a product of full diagonals on a partition $\calD$
of $I$. We label each $T_\Delta$ by one of its coordinates.
The action of $H$ by transport on these coordinates
normalizes $X$ and permutes the supports transitively.

\begin{theorem}\label{thm:diagonal}
Under the above hypotheses $U_0$ is the direct product
in \eqref{eq:diagonalform} with each root value restricted
to $F=A_0\cap T$. The supports and the restrictions
of all diagonal identifications to $F$ are determined
by $U_0$. In time polynomial in $r,m$ and the given
permutation input length one can list candidates for
$X$ including the true one. The number is $(rm)^{O(1)}$.
Moreover for each support $\Delta$ the group $H_\Delta$
stabilizing it induces on $T_\Delta$ an automorphism
group of order at most $r|A_0|$.
\end{theorem}
\begin{proof}
Choose the reference slot $s$ and let $\Delta$ be
its support. Use the coordinate $s$ to identify this
diagonal with $T$. Its normalizer action gives
\begin{equation}\label{eq:alpha}
   \alpha:H_\Delta\longrightarrow\Aut T,\qquad
   \calB=\alpha(H_\Delta),\qquad
   \alpha(H_s)=A_0,\qquad [\calB:A_0]\le r .
\end{equation}
Indeed $H_s\le H_\Delta$ and its action at $s$ is
the actual known one. For $t\in\Delta$ take the chosen
reference transport $h_t:s\to t$ with identity local
bijection in these coordinates and $h_s=1$. It preserves
$\Delta$. The isomorphism of values from $s$ to $t$ is
\begin{equation}\label{eq:transportinverse}
                          \beta_t=\alpha(h_t)^{-1}.
\end{equation}
Transport of a diagonal with root $u$ gives value
$u$ at $t$ and root $\alpha(h_t)(u)$. This verifies
the inverse in the formula.

\lead{Restricting the root value}
Write $F'=\calB\cap T$. It is normal in $\calB$ and
contains $F$. We claim there is an $E$ as in
\eqref{eq:saturation} containing all actual local
values with $\rho$-image in $F'$. In the alternating
case use $A_0 F'$ intersected with the actual letter
image. It has the required equality by
\lemref{lem:altsource}(ii) and monotonicity.

In the classical case first work on the second factor
$Y$ of \eqref{eq:actualfield}. The group $A_0F'$ has
a full preimage $\Gamma$ in the semilinear normalizer on
$Y$, since $A_0$ is realized by $\widehat A$ and $F'$
has representatives in $R$. By the scalar kernel and
\eqref{eq:vectorcontainment},
\begin{equation}\label{eq:intermediate}
         [\Gamma:\widehat A]=[A_0 F':A_0]\le r,\qquad
                         \Gamma y=\widehat A y\quad(y\in Y).
\end{equation}
In fact $\Gamma$ is generated by $\widehat A$ and the lifts
of $F'$, each preserving every $\widehat A$-orbit.
By \thmref{thm:indexvectors}, $b_N(\Gamma)=b_N(\widehat A)$,
since $m_Y r\le n^2$ and $c\ge 2e$. Remove the scalars
and then pull back by \eqref{eq:classicalnormalizer}.
The small kernels give
\[
                  b_N(\rho^{-1}(A_0 F'))=b_N(A)
\]
on the original linear group. This preimage on $V$
need not agree on vectors with $A$. Intersect it with
the actual linear image $\Lambda$ and adjoin translations.
The resulting $E$ has the required equality by
\lemref{lem:monotone}. This construction uses only
inner actions for the additional lifts in
\eqref{eq:intermediate}. A graph automorphism in
$\calB$ need not act semilinearly on $Y$.

For $u\in F'$ take in $X$ the value $u$ at the root
of $\Delta$ and identity in all other diagonals.
Any lift in $K$ has all $\rho$-values in $F'$ by
\eqref{eq:transportinverse} and normality in $\calB$.
It belongs to $K_E$, hence to $H$. Thus $u\in A_0$
and $F'=F$. This also proves that every value of $F$
can be used independently on this support. Transport
by $H$ gives the assertion for every support since
all reference transports have local values in the
known letter group, whose image normalizes $F$.
Conversely every entry of $U_0$ lies in $F$ by definition.

\lead{Reconstruction}
Compute $U_0$ and the kernels of its projections to
the slots. By \lemref{lem:altsource} and
\lemref{lem:projectivecentralizer}, $F\ne1$.
Equality of kernels is now equivalent to belonging
to the same support. Within a support use lifts of
generators of $F$ to $U_0$ to read the identifications
on $F$. Even for abelian $F$ different supports are
distinguished by independence. Test the slot projections,
the identifications, invariance of the partition and
the order $|F|^{|\calD|}$.

On the projection of $U_0$ to $\Delta$, conjugation
by $H_\Delta$ gives the known action
$\gamma:H_\Delta\to\Aut F$. It is computed on generators
of $F$ by lifting to $U_0$, conjugating and reading
the root again. On $H_s$ we have the entire action on
$T$ by $\rho$. Apply \propref{prop:actionextension}
with $\Gamma=H_\Delta$, $U=H_s$ and $l\le r$. For each
extension use \eqref{eq:transportinverse} simultaneously
for all $t\in\Delta$. Carry this single diagonal to
each other support by a chosen element of $H$. Check
the restriction to $F$, normalization by $H$, and
the order bound from \eqref{eq:alpha} on the resulting
diagonals. These checks use generators and
\lemref{lem:autaction}. In particular only one action
extension is chosen in the entire transitive batch.
Any ill-defined map or failed check may be discarded.
The actual $\alpha$ gives the true $X$.
\end{proof}

\subsection{Simple sections of an upper stabilizer}\label{sec:highersource}

Once we have prescribed the product of diagonal groups at
one batch, we seek a lift of just one element outside the
known group. Although the prescribed group can have
arbitrarily large simple factors, it will suffice to control
the product of the large factors in the kernel of its
action throughout the descent.

We use the two local possibilities in
\secref{sec:localactions}. A missing group at a slot $s$
means that the actual letter image has the stated large
group and the known image lacks it. Write $T'$ for the
simple group there, $A'_0$ for the known conjugation image,
$m'$ for the letter degree. The actual action on $T'$
contains $T'$. In the classical case use primes also for
the known and actual linear parts $A'\le \Lambda'$.

\begin{lemma}\label{lem:ordinarysource}
Suppose $H\le L$ act on a batch of at most $n$ slots,
and there is a missing group at $s$ for this inclusion.
Let $W_*$ be a normal subgroup of an ambient group
containing $L$. Suppose the ambient quotient above $W_*$
has a normal series with each layer either in $\calC_N$
or a product as in \eqref{eq:layer}, with $H_v$ inducing
all inner automorphisms of $V_v$ at every node.
Then the conjugation action
$\phi:L_s\to\Aut T'$ is nontrivial on $L_s\cap W_*$.
In particular $L\cap W_*\le H$ is impossible.
\end{lemma}
\begin{proof}
Suppose the restriction is trivial. Denote the series
by $W_*=W_0<\cdots<W_h$, using full preimages. Take
the first $b$ with $\Gamma'=\phi(L_s\cap W_b)\ne1$.
Normality in $\phi(L_s)$ implies $\Gamma'\ge T'$.
The action factors through the layer, so it is a
large layer. In $V=W_b/W_{b-1}=\prod_i T_i$ put
\[
     L_1=\im(L\cap W_b),\qquad
     \Gamma=\im(L_s\cap W_b),\qquad [L_1:\Gamma]\le n .
\]
Each nontrivial coordinate projection of $L_1$ is full.
Indeed the projection at the corresponding node is
normalized by all local inner automorphisms from $H_v$.
By \lemref{lem:onecoordinate} there is a surjection
$\psi:\Gamma^i\onto \Gamma'$ inducing the indicated action,
and $[T_i:\Gamma^i]\le n$. For $h\in L_s$ preserving the
factor $i$, let $\alpha_i(h)$ denote its map on $T_i$.
Lifting $d\in \Gamma^i$ to $L_s\cap W_b$ and conjugating gives
\begin{equation}\label{eq:conjugatecomparison}
            \psi(\alpha_i(h)(d))
                     =\phi(h)\psi(d)\phi(h)^{-1}.
\end{equation}

At the node $v$ of $i$ let $\Gamma_0\le T_i$ consist of the
elements whose inner actions, trivial on the other
factors of that node, are realized by $H_v\cap H_s$.
Then $[T_i:\Gamma_0]\le n$, since imposing the slot stabilizer
costs at most that index. For $x\in \Gamma_0\cap \Gamma^i$ choose
such an $h$. By \eqref{eq:conjugatecomparison}, $\phi(h)$
and $\psi(x)$ induce the same conjugation on $\Gamma'$.
Its centralizer in $\Aut T'$ is trivial. Thus
$\psi(x)=\phi(h)\in A'_0$ and
\begin{equation}\label{eq:projectionindex}
          [T':T'\cap A'_0]\le[\Gamma':\Gamma'\cap A'_0]
                                 \le[\Gamma^i:\Gamma^i\cap \Gamma_0]\le n.
\end{equation}
In the alternating case this contradicts \eqref{eq:altgaps}.
In the classical case $|\Lambda'|\le (m')^5|T'|$ and
$|A'|\ge |T'|/n$, so $[\Lambda':A']\le n(m')^5$.
Use \thmref{thm:indexvectors} with $c\ge7e$ to contradict
the missing factor. Finally if $L\cap W_*\le H$, the
nontrivial normal image at $s$ would put $T'$ in
$A'_0$, also impossible.
\end{proof}

\subsection{The kernel of a lift}\label{sec:coverinvariant}

In Sections~\ref{sec:coverinvariant}--\ref{sec:missinglower} the given top action
is
\begin{equation}\label{eq:upperdata}
 \begin{gathered}
   G=JX,\qquad X=\prod_{\delta\in\calD}T_\delta\normal G,\qquad
   J\cap X=\prod_{\delta\in\calD} F_\delta,\qquad |\calD|\le n,\\
   1\ne F_\delta<T_\delta,\qquad
   |\im(J_\delta\to\Aut T_\delta)|\le n |A_0|.
 \end{gathered}
\end{equation}
Here $(T_\delta,F_\delta)$ are copies of the same
$(T,F)$ from \secref{sec:localactions}. The action
of $J$ between copies is given. We have an ambient
homomorphism $\tau$ onto $G$, and a known $H$ with
$\tau H=J$. For completeness we will follow a possible
unknown group $L$ satisfying
\begin{equation}\label{eq:trueL}
       H\le L,\qquad \tau L=G,\qquad
       U=\ker(\tau|_H)=\ker(\tau|_L).
\end{equation}
Equivalently, with surjectivity and containment understood,
$L\cap\tau^{-1}J=H$. These conditions persist after
factoring out any ambient normal subgroup of $\ker\tau$,
using the images of $L,H,U$. We construct groups $Q$
in the current quotient with
\begin{equation}\label{eq:coverinvariant}
   H\le Q,\qquad \tau Q=G,\qquad K_\tau=\ker(\tau|_Q),
                    \qquad b_N(K_\tau)=b_N(U).
\end{equation}
Whenever $L\le Q$ it follows that $b_N(Q)=b_N(L)$.

\begin{lemma}\label{lem:cyclicaccept}
Given \eqref{eq:coverinvariant} and intersection access
at $N$ to a subgroup $P$ containing $U$, one can compute
$P\cap K_\tau$ and find a lift in $P\cap Q$ of any specified
$g\in G$, or certify absence. If $P\cap Q$ maps onto
$G$, one can generate the intersection. The same holds
for a named table preserved by $U$ in the current section.
\end{lemma}
\begin{proof}
Apply \eqref{eq:acceptance} to $K_\tau$ with the known $U$.
For $g$ take $Q_g=(\tau|_Q)^{-1}\angles{g}$.
Its cyclic quotient gives $b_N(Q_g)=b_N(K_\tau)=b_N(U)$.
Apply the same procedure to $Q_g$ and test its resulting
image for $g$, taking a lift if possible. Lifts of
generators with the kernel generate the full intersection
in the surjective case. Tables use
\thmref{thm:smallint}(iii) in the represented section.
\end{proof}

In particular we may require preservation of a table
by $Q$ whenever $L$ must preserve it. Test preservation
by $H$ first, impose the table by \lemref{lem:cyclicaccept}
and retain the result only if it still maps onto $G$.
Then \eqref{eq:coverinvariant} persists by monotonicity.
The notation $Q,K_\tau$ will refer to the groups after the
current restrictions. A small layer below $Q$ may
always be added by full preimage. Its kernel is in
$\calC_N$, so the invariant persists.

\lead{Three stabilizers}
At a large layer use the notation \eqref{eq:layer}
with the group $Q$ above the layer and $Y$ its full
preimage. Denote images immediately above and below
the layer by $+,-$ respectively. Thus $\pi H^-=H^+$
and $\pi U^-=U^+$. Assume $L^+$ preserves each
$H^+$-orbit of nodes, as guaranteed for the applications
by \lemref{lem:treeorder}. Require $Q$ to preserve each
such orbit and the partition into $U^+$-orbits. This
is necessary since $U^+\normal L^+$. For a node $v$
write, with $R$ one of $Q,L^+,H^+$,
\begin{equation}\label{eq:stabilizers}
            Z_R=\tau(R_v) X/X,\qquad
            X_R=\tau(R_v)\cap X .
\end{equation}
We drop the superscript $+$ in subscripts.

\begin{lemma}\label{lem:three}
Suppose $L^+\le Q$, with \eqref{eq:trueL} and
\eqref{eq:coverinvariant}, and there are at most $n$
nodes. Then
\begin{equation}\label{eq:projectedconservation}
 \begin{gathered}
  b_N(Q_v)=b_N(L^+_v),\quad
  b_N(Z_Q)=b_N(Z_L),\quad b_N(X_Q)=b_N(X_L),\\
  b_N((K_\tau)_v)=b_N(U^+_v).
 \end{gathered}
\end{equation}
Moreover
\begin{equation}\label{eq:threeindices}
       [G/X:Z_H]\le n,\qquad
       [X:X_Q]\le[X:X_L]\le n,\qquad X_H=X_L\cap J .
\end{equation}
\end{lemma}
\begin{proof}
The groups $Q,L^+$ have the same orbit of $v$ and
equal $b_N$. Use \corref{cor:commonorbit}, then
\lemref{lem:monotone} for the projection and normal
intersection. Use \lemref{lem:partitionpoint} for
$U^+\le K_\tau$. For the indices use $G=JX$, $\tau H^+=J$,
$\tau L^+=G$ and the orbit bound. If $l\in L^+_v$ with
$\tau(l)\in J$, then $l\in H^+_v$ by \eqref{eq:trueL}.
This gives the last equality.
\end{proof}

\lead{Realizing prescribed factor maps}
We use the following operation on $Y$. A series in a node
stabilizer or one of its images is chosen at a representative
node, with terms normal in that stabilizer, and transported
by $Q$. Conjugation then transports all named simple factors
of its large layers. For a lower factor $T_i$ we may be
given an isomorphism $\theta:T_i\to S$ to one such upper
factor. Require that the lift transport this arrow, using
the actual upper map already determined by $q\in Q$.
First require matching endpoints and
\eqref{eq:outerarrow} on the outer classes. These are
the named tables of \lemref{lem:marked}, imposed here
by \lemref{lem:cyclicaccept}. If each such lower factor
has exactly one arrow to an upper factor, the actual
maps are then forced. For an upper transport $\gamma$
and destination arrow $\theta'$ the lower map must be
$(\theta')^{-1}\gamma\theta$. It differs from the map
of any lift of $q$ by an inner action. Correct the lift
independently in these factors of $V$. On disjoint
diagonal blocks within $V$ use one free value per block
as in \lemref{lem:marked}. These requirements are closed
under composition and inversion. For $q=1$ all factors
with upper arrows are forced to the identity. Thus the
exact kernel is known and one can generate the result
by lifting generators. The availability of the full
independent product in $Y$ is essential here.

\subsection{Lifting when all inner actions are known}\label{sec:ordinarylower}

Suppose $V$ is as in \eqref{eq:layer}, all factors
have order greater than $N$, the number of nodes and
the number of factors are each at most $n$, and $H^-_v$
induces all inner automorphisms of $V_v$ for each $v$.

\begin{theorem}\label{thm:ordinarylower}
There is a deterministic polynomial-time algorithm which,
given $Q$ satisfying \eqref{eq:coverinvariant} above this
layer, either rejects or returns a single group satisfying
\eqref{eq:coverinvariant} below it. If $Q\ge L^+$ and
$L^-$ satisfies the stated assumptions, including
\eqref{eq:trueL}, the algorithm returns a group containing
$L^-$.
\end{theorem}
\begin{proof}
Impose the two orbit conditions preceding
\lemref{lem:three}. For each $v$ mark the factors on
which $U^-_v$ induces inner automorphisms independently
of the other factors of this node. More precisely its
image on $V_v$ meets $\Inn(V_v)$ in the product of the
marked inner groups. It is normalized by $H^-_v$
since $U^-\normal H^-$. By the commutator argument
of \lemref{lem:unmarked}, every element of $U^-_v$
acts trivially on every unmarked factor, in particular
fixing its name. Require preservation of the marks by
$Q$, which is necessary since $U^-\normal L^-$.
We have
\begin{equation}\label{eq:lowerkernel}
                K=U^-\cap V=L^-\cap V,
\end{equation}
with trivial projection to the unmarked factors. The
equality uses $V\le\ker\tau$.

\lead{Marked factors}
Use the two records of \lemref{lem:marked} for
$U^-\to U^+$ inside the preimage of $K_\tau=\ker(\tau|_Q)$.
The hypotheses \eqref{eq:orbitpartition} and
\eqref{eq:allinner} hold by the invariant, the orbit
partition test and the definition of marks. We specify
the choice of series at this step. At a representative
of each $Q$-orbit of nodes use the initial segment up
to $(K_\tau)_v$ of a chief series of $Q_v$ passing through
$(K_\tau)_v\normal Q_v$. Transport by $Q$. Its layers in
$(K_\tau)_v$ are small or products of large simple groups,
and $U^+_v$ maps onto the large layers by
\eqref{eq:projectedconservation}. This suffices for
the proof of \lemref{lem:marked} even if these layers
are not chief for $(K_\tau)_v$. The series are transported
by all of $Q$. Since $L^-$ normalizes $U^-$, the
diagonals and the records \eqref{eq:crosslayer} for
$U^-$ are transported by $L^-$, including lifts whose
projections lie outside $K_\tau$. Impose their tables on
$Q$ as above. The free kernel on the marked factors
is precisely $K$.

\lead{Eliminating the action of $X$ on the other factors}
Fix $v$ and write $Z$ for the product of its unmarked
factors. The action of $L^-_v$ on $Z$ factors through
$\tau(L^+_v)$, because $U^-_v$ acts trivially there.
It contains $\Inn Z$ by the hypothesis on $H^-_v$.
We show that $X_L$ of \eqref{eq:stabilizers} acts
trivially on $Z$.

Otherwise its image, normal in a group containing
$\Inn Z$, contains at least one whole $\Inn T_i$.
Indeed a nonidentity action gives a nontrivial
commutator with $\Inn Z$ and the intersection is
normal in $\Inn Z$. Take the stabilizer $\Gamma$ of this
$i$ in $X_L$ and its image $\Gamma'$ on $T_i$. Then
\[
             [X:\Gamma]\le n^2,\qquad
                         T_i\le \Gamma'\le\Aut T_i .
\]
Use \eqref{eq:threeindices} and the number of factors
for the index. By \corref{cor:sourcequotient} this
map factors through $\Gamma^\delta$ at one $\delta$, and
$|T_i|>n^4|A_0|$. Consider those elements of
$H^-_{v,i}$ whose $\tau$-image fixes $\delta$.
Their image on $T_i$ has order at least $|T_i|/n$,
since the first group realizes every inner action
there and fixing $\delta$ costs index at most $n$.
But this action is determined by the action on
$T_\delta$. Indeed these elements normalize $\Gamma$
in the induced top action. If the action on
$T_\delta$ is trivial, conjugation on $\Gamma^\delta$
is trivial and comparison as in
\eqref{eq:conjugatecomparison} forces centralization
of $\Gamma'$, hence trivial action on $T_i$. The image
therefore has order at most $n|A_0|$ by
\eqref{eq:upperdata}, a contradiction.

\lead{Recovering the remaining arrows}
It follows that the action on $Z$ is given by
\begin{equation}\label{eq:lambda}
           \lambda: Z_L\longrightarrow\Aut Z .
\end{equation}
On $Z_H$ its restriction $\lambda_0$ is given by
$H^-_v$ and has image containing $\Inn Z$. Check
factorization on this known subgroup by the kernel
test. Choose a chief series $M_j$ in $Z_Q$, starting
at $M_0=1$, and transport it by $Q$ as above. Let
$I_j$ be the indices $i$ at which
$\lambda(Z_L\cap M_j)$ contains the independent
$\Inn T_i$, and let $I_j^0$ be the corresponding set
for $\lambda_0(Z_H\cap M_j)$. Both groups act trivially
off their respective sets, by normality and the
commutator argument used for marks. We have
\begin{equation}\label{eq:readinterval}
             I_j=I_j^0,\qquad
             [Z_L\cap M_j:Z_H\cap M_j]\le n .
\end{equation}
The index bound follows from \eqref{eq:threeindices}.
If $i$ belonged only to $I_j$, the known image would
act trivially there, costing index at least $|T_i|>n$.

Consider the action on the newly occurring factors
$I_j\setminus I_{j-1}$. Both sets are invariant under
$\lambda(Z_L)$. The action of $Z_L\cap M_j$ there
factors through the layer $M_j/M_{j-1}$ and contains
all inner automorphisms on the new factors. If there
are any, this layer is large. By
\eqref{eq:projectedconservation} the subgroup maps
onto the whole layer. A quotient of its direct product
of simple groups is a direct product of simple groups.
The inner group is normal in this image with trivial
centralizer, so the image equals this inner group.
Each new factor is obtained by an isomorphism from
one upper factor of the layer.

Compute $I_j^0$ and use the joint projection of
$Z_H\cap M_j$ to the layer and to the new inner
actions. For each new $i$ try the upper simple factors,
requiring that the joint image on the two factors
be the graph of an isomorphism surjective at both
ends. The true pair passes, since $I_j=I_j^0$.
Two distinct successful partners would put the image
on their two coordinates in a diagonal of index
$|T_i|>n$. This is impossible by \eqref{eq:readinterval}
and surjectivity of $Z_L\cap M_j$ on the layer.
Thus the isomorphism is uniquely read on the known
group. The true arrows are transported by $L^-$,
since in \eqref{eq:lambda} the first occurrence and
the inducing factor are intrinsic for the transported
series. This argument does not require normality
of $Z_H$ in $Z_L$.

\lead{Completing the step}
Impose the arrow tables and correct lifts as in
\secref{sec:coverinvariant}. A failure of the known
factorizations, uniqueness, matching of names or coverage
of unmarked indices rejects the trial. All unmarked
coordinates are forced and the marked corrections
are independent of these. The kernel in $V$ is $K$.
The restricted projection still maps onto $G$, and
the $b_N$ value of its $\tau$-kernel is $b_N(U^+)$.
The new kernel value is therefore $b_N(U^+)b_N(K)
=b_N(U^-)$. Test the invariant, containment of $H^-$
and all required projections. Every imposed condition
retains $L^-$ under the hypotheses. The computations
use only the known groups, their series and the table
and lifting operations already proved.
\end{proof}

\subsection{Lifting when an inner action is missing}\label{sec:missinglower}

Consider a batch of $r'\le n$ slots, transitive under
$H$, with $m'\le n$ letters. Suppose for $H\le L$
there is a missing group $T'$ here. In the alternating
case take the full symmetric group and expose the
sign quotient first. In the classical case take the
candidate $R'$ from \thmref{thm:locallists}(ii) and
use the affine group with linear part $E'_0$ of
\eqref{eq:classicalnormalizer}. Expose the outer action
on $T'$ first. From above, the next layer in either
case is
\begin{equation}\label{eq:missinglayer}
                             V=\prod_{s\in I}T'_s .
\end{equation}
Indeed the image on $T'$ contains its inner group
and the kernel includes the translations in the
classical case. The preceding outer layer is solvable
and the remaining layer below \eqref{eq:missinglayer}
has factors of order at most $(m')^6$ in the classical
case and is absent in the alternating case. These
small layers are taken by full preimage. Use $Q$ for
the current group immediately above
\eqref{eq:missinglayer}.

\begin{theorem}\label{thm:missinglower}
Given $Q$ satisfying \eqref{eq:coverinvariant}, one can
compute a list of at most $(m')^{O(1)}$ groups below this
batch, each satisfying \eqref{eq:coverinvariant}. Suppose
$Q\ge L^+$, the batch choice is correct and \eqref{eq:trueL}
holds. Then $T$ and $T'$ are both alternating or both
classical, and some group on the list contains the image
of $L$ below the batch.
The work per branch is polynomial in $n,N$ and the input
length, with absolute exponents.
\end{theorem}
\begin{proof}
Fix a slot $s$ and apply \lemref{lem:three} with $v=s$.
The action $\phi:L^-_s\to\Aut T'$ at this layer has
image containing $T'$. The normal subgroup $\phi(U^-_s)$
must be trivial, since otherwise the known action would
contain $T'$. Thus $\phi$ factors through $\tau(L^+_s)$.
We use the same letter for the factored map. If $X_L$ had trivial
image then $\phi$ would factor through $Z_L$, giving
\[
              [\phi(L^-_s):\phi(H^-_s)]
                              \le[Z_L:Z_H]\le n .
\]
This contradicts \eqref{eq:altgaps} or
\thmref{thm:indexvectors} exactly as after
\eqref{eq:projectionindex}. Thus $\phi(X_L)\ge T'$.
By \corref{cor:sourcequotient} applied to
$X_L\le X$, the types agree. If the groups are
alternating of degrees $l$ and $m'$, then
$m'\le l\le (m')^2$, since the orders determine
the alternating degrees here.

\lead{Where to take the isomorphism}
Use \eqref{eq:fullcoordinates} for $X_Q$. Start its
series with the entire product of full coordinates,
omitting this term if empty. In the remaining part
use a series normal in $\tau(Q_s)$, with layers
small or direct products of large simple groups.
Indeed the full coordinates and the remaining part
are separately normalized, since $\tau(Q_s)$
normalizes $X_Q$ and transports the coordinates of
$X$. In the quotient by the full product take the
initial part of a chief series through the remaining
normal subgroup. All terms are transported to the
other slots by $Q$.

Take the first term at which $\phi$ on its intersection
with $X_L$ is nontrivial. The image is normal in
$\phi(\tau(L^+_s))$ and hence contains $T'$. The
map factors through that layer, which must be large.
By \eqref{eq:projectedconservation}, $X_L$ maps onto
the layer from this intersection. As in the proof
of \thmref{thm:ordinarylower}, the quotient containing
$T'$ with trivial centralizer of $T'$ is exactly $T'$.
It is read through one simple factor $S$ of this layer
by the inverse of an isomorphism
\begin{equation}\label{eq:loweriso}
                               \theta:T'\longrightarrow S .
\end{equation}
The kernel on this layer is invariant under
$\tau(L^+_s)$, so the unique factor outside the kernel
is fixed by this group. Conjugating the values on
the surjective layer shows that \eqref{eq:loweriso}
intertwines the full action of $L^-_s$ on $T'$ and
the corresponding action on $S$.

\lead{Only one full coordinate needs to be tried}
The first product in \eqref{eq:fullcoordinates} is
contained in $X_L$ by equality in
\eqref{eq:projectedconservation} and \lemref{lem:monotone}.
For each such $\delta$ the independent copy of
$F_\delta$ belongs to $X_H$ by
\eqref{eq:upperdata} and \eqref{eq:threeindices}.
Thus its generators can be lifted in $H^-_s$.
Check that the known action at $s$ factors through
$\tau(H^+_s)$ and make this test for all full
coordinates. If a full coordinate gives
\eqref{eq:loweriso}, its $F_\delta$ acts nontrivially
on $T'$ and all other independent $F_\epsilon$ at
full coordinates act trivially, since $F_\delta\ne1$.
Keep a full coordinate only if this pattern holds.
There is at most one. Testing all of them takes
polynomial work in $n$ and creates no further choices.

\lead{Counting the remaining factors}
There are at most $3\log n$ deficient coordinates.
If $T$ is classical then $\log |T|\le(\log n)^2$
by its linear representation. Thus at most
$3(\log n)^3$ simple factors need to be tried in the
remaining series. Since $n^c<|T'|\le (m')^{\log m'}$,
this is $(m')^{O(1)}$. If $T$ is alternating, check
$l\le (m')^2$ first. The number is at most
\[
                 3(\log n)\log(l!)
                      \le 3\log(m'!)\log(((m')^2)!)
                      =(m')^{O(1)} .
\]
The test compares the proposed types and degrees,
so this bound applies also when there is no true lift.
The number of factors in a series is bounded here
by the binary logarithm of the order of its group.

\lead{From one slot to the batch}
For each remaining candidate require that $\tau(H^+_s)$
fix $S$. Find an initial identification $T'\to S$ by
\lemref{lem:radical} and \lemref{lem:autaction}, using
the recognition in \secref{sec:access}. With this
identification the problem is one of conjugation in
$\Aut T'$. First restrict the known stabilizer to the
part acting by inner automorphisms on $T'$. Its lower
image is $F'=A'_0\cap T'$. Check that the action on $S$
is inner there and factors through this lower image.
Lift generators of $F'$ and read their required targets
in $S$. Use \lemref{lem:altsource}(i) or
\corref{cor:innerimages} to list the implementing maps,
and check every generator of $H^-_s$ for full compatibility.
In the classical case the candidate is normalized by
the known group and preserves its vector orbits.
Test the irreducibility required in
\corref{cor:innerimages} directly if needed. Thus the
number of isomorphisms per factor is $(m')^{O(1)}$.

Transport one choice of \eqref{eq:loweriso} to all
slots by $H$. For the true choice it is respected by
$L^-$, since the image slot under any element can first
be matched by $H$ and the remaining map is a slot
stabilizer map. Apply the arrow operation of
\secref{sec:coverinvariant}. Each lower factor in
\eqref{eq:missinglayer} has one upper arrow and therefore
trivial free kernel. This agrees with $U^-\cap V=1$,
which follows from triviality of the $U^-_s$ actions
and centerlessness. The invariant follows, and the
remaining small layer can be added. Require all stated
factorizations on the known groups, the numerical
caps, containment of $H$, the specified kernel values
and surjectivity. Reject failed trials. The necessary
tests on known data and the lift procedure use no
generators of $L$.
\end{proof}

\clearpage
\pagestyle{plain}
\phantomsection
\label{sec:bib}
\pdfbookmark[0]{References}{bibliography}

\end{document}